\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype}
\usepackage{xcolor,booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{20,54,89}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Dongzhe Zheng},pdftitle={Eisenstein series, Whittaker coefficients and categorical local Langlands for GL(n)},
 pdfsubject={Eisenstein compatibility and the stable Bernstein center in type A},
 pdfkeywords={Fargues--Scholze, Eisenstein series, Whittaker models, stable Bernstein center}}
\usepackage{fancyhdr,needspace}
\allowdisplaybreaks[1]
\usepackage[nameinlink]{cleveref}
\AddToHook{env/letterthm/before}{\needspace{5\baselineskip}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{letterthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{theorem}{Theorem}{Theorems}
\crefname{letterthm}{Theorem}{Theorems}
\Crefname{letterthm}{Theorem}{Theorems}
\crefname{part}{Part}{Parts}
\Crefname{part}{Part}{Parts}
\Crefname{appendix}{Appendix}{Appendices}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}
\crefname{appendix}{Appendix}{Appendices}
\crefname{remark}{Remark}{Remarks}
\AddToHook{env/lemma/before}{\needspace{4\baselineskip}}
\AddToHook{env/proposition/before}{\needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\needspace{5\baselineskip}}
\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\qs}{q_\sigma}
\newcommand{\id}{\mathrm{id}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\Nrd}{\mathrm{Nrd}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\cInd}{\operatorname{c-Ind}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Vect}{\operatorname{Vect}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\unit}{\mathbf 1}
\newcommand{\QC}{\operatorname{QCoh}}
\newcommand{\IC}{\operatorname{IndCoh}}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Bas}{\operatorname{BasCoh}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Eis}{\operatorname{Eis}}
\newcommand{\CC}{\mathcal C}
\newcommand{\Wh}{\mathsf W}
\newcommand{\Ht}{\mathsf H}
\newcommand{\KK}{\mathscr K}
\newcommand{\DD}{\mathscr D}
\newcommand{\Zsp}{\mathcal Z^{\mathrm{spec}}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\Std}{\operatorname{Std}}
\newcommand{\Speh}{\operatorname{Speh}}
\newcommand{\JL}{\operatorname{JL}}
\newcommand{\Dr}{\mathrm{Dr}}
\newcommand{\FF}{\mathcal F}
\newcommand{\E}{\mathcal E}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\OrdA}{A}
\newcommand{\OrdZero}{A_0}
\newcommand{\Laur}[1]{\mathcal A_{#1}}
\newcommand{\SymZ}[1]{\mathcal Z_{#1}}
\newcommand{\ProjA}{\mathsf P_1}
\newcommand{\ProjB}{\mathsf P_2}
\newcommand{\fsig}{f_\sigma}
\newcommand{\stpi}{\St_2(\pi)}
\newcommand{\sppi}{\Speh_2(\pi)}
\author{Dongzhe Zheng}
\begin{document}
\thispagestyle{plain}\vspace*{1.2em}
\begin{center}
{\LARGE\bfseries Eisenstein series, Whittaker coefficients and\\[4pt]
 categorical local Langlands for $\mathrm{GL}_n$\par}
\medskip
{\large Dongzhe Zheng\par}
\end{center}
\bigskip
\begin{abstract}
We prove the categorical local Langlands conjecture of Fargues and
Scholze for $\GL_n$ over every finite extension of $\mathbb Q_p$,
with coefficients in $\overline{\mathbb Q}_\ell$ for $\ell\ne p$.
The enhanced Whittaker coefficient functor identifies compact lisse
sheaves on $\Bun_{\GL_n}$ with bounded coherent complexes of
quasicompact support on the full stack of $L$-parameters.

The main step is an Eisenstein comparison for the Fargues--Scholze
spectral action. For each standard parabolic of each standard Levi,
the Whittaker functor intertwines geometric Eisenstein series with
spectral Eisenstein series for the opposite parabolic. We construct the
comparison using the maps in the Hecke filtration of a parabolic
reduction. A minimal counterexample would be detected on two
supercuspidal families. For these families we identify the monodromy
operator with a generator of an extension group along the reducibility
divisor. We then apply the comparison in both orders of the slope
blocks and deduce the equivalence from two opposite semiorthogonal
decompositions on the spectral side.

The equivalence extends to quasi-split groups whose adjoint group is
a product of Weil restrictions of projective general linear groups.
For these groups over a nonarchimedean local field of either
characteristic, we identify the stable Bernstein center with the
spectral center and with the endomorphism ring of the Whittaker
representation.
\end{abstract}
\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.25em}{2.1em}}
\renewcommand*\l@part[2]{\addpenalty{-\@highpenalty}\vskip .75em
  \begingroup\bfseries\advance\rightskip by 2.4em
  \parfillskip -2.4em\noindent #1\hfill\makebox[2.4em][r]{#2}\par\endgroup
  \nobreak\vskip .28em}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{n:sec:intro}

Let $F$ be a finite extension of $\mathbb Q_p$ with residue field
of cardinality $q$. Fix a prime $\ell\ne p$ and a square root of $q$
in $k=\overline{\mathbb Q}_\ell$. On semisimple $L$-parameters,
normalized parabolic induction for $\GL_n$ corresponds to taking
a direct sum. What does the order of the summands remember?

Consider two unramified characters with ordered Frobenius eigenvalues
$x_1,x_2$. Work on the open subset of the two-dimensional torus
where $x_1\ne x_2$ and $x_2\ne q^{-1}x_1$, and write $\OrdA$ for its
coordinate ring. In an eigenbasis for geometric Frobenius $\phi$ the
relation $\phi N\phi^{-1}=q^{-1}N$ allows a single entry $y=N_{12}$
of monodromy. The parameter space with this choice of basis has
coordinate ring
\[
 R=\OrdA[y]/(ty),\qquad t=x_1-q^{-1}x_2.
\]
A flag starting with the first eigenline is preserved by $N$ for
every $y$. A flag starting with the second is preserved precisely
when $y=0$. Accordingly, the two orders of induction give the
modules $R$ and $R/(y)$ under the comparison functor
(\Cref{n:prop:node}).

These modules agree after inverting $t$. At a point of $t=y=0$,
even their homological behavior differs. Since the annihilators
of $t$ and $y$ in $R$ are $(y)$ and $(t)$, respectively, there
is a free resolution
\[
 \cdots\xrightarrow{\,y\,}R\xrightarrow{\,t\,}R
       \xrightarrow{\,y\,}R\longrightarrow R/(y)\longrightarrow0 .
\]
Tensoring the free terms with the residue field kills every
differential. Thus $R/(y)$ is coherent but has infinite projective
dimension at the intersection. A comparison on perfect complexes
alone would miss one of the two orders of induction. We will show
how to recover the action of $y$ from geometric Hecke operators
and how this calculation for two constituents enters the proof
in arbitrary rank.

\paragraph{The enhanced Whittaker coefficient.}
For a quasi-split connected reductive group $G/F$ with Whittaker
datum $(U,\psi)$ put
\[
 \CC_G=D_{\rm lis}(\Bun_G,k),\qquad
 W_G=\cInd_{U(F)}^{G(F)}\psi,\qquad \Wh_G=i_{1!}W_G.
\]
Here $W_G$ is the Gelfand--Graev representation and $i_1$ is the
inclusion of the \emph{neutral stratum} (the trivial bundle) in the
stack of $G$-bundles on the Fargues--Fontaine curve. Write $\Par_G$ for
the stack of $L$-parameters. Fargues and Scholze construct an action of
$\Perf(\Par_G)$ on $\CC_G$ \cite[Corollary X.1.3]{FS}. Acting on $\Wh_G$
and extending by colimits gives an adjunction
\[
 a_G:\QC(\Par_G)\ \rightleftarrows\ \CC_G:c_G,\qquad
 a_G(V)=V\star\Wh_G.
\]
For every perfect complex $V$ of quasicompact support the right adjoint
is characterized by
\begin{equation}\label{intro:adjunction}
 \RHom_{\Par_G}(V,c_G X)
 \simeq \RHom_{\Bun_G}(\Wh_G,V^\vee\star X).
\end{equation}
We call $c_G$ the enhanced Whittaker coefficient functor and
suppress the dependence on $\psi$. It records the Whittaker coefficients
of all spectral translates of $X$. The question is whether these coefficients, with their maps as
$V$ varies, recover all morphisms between compact objects.

\subsection{Main results}
We write $C_F(G)$ for \cite[Conjecture X.1.4]{FS} with the given
Whittaker datum. The subscript $\mathrm{qc}$ on $\Coh$ means that a
bounded coherent complex has quasicompact support.

\begin{letterthm}[Categorical conjecture for $\GL_n$]\label{thm:categorical}
For all $n\ge1$ and all finite extensions $F$ of $\mathbb Q_p$ the functor $c_{\GL_n}$
restricts to a $\Perf(\Par_{\GL_n})$-linear equivalence
\[
 D_{\rm lis}(\Bun_{\GL_n},k)^\omega\simeq\Coh_{\rm qc}(\Par_{\GL_n}).
\]
\end{letterthm}

The assertion concerns the functor \eqref{intro:adjunction} on
the entire parameter stack. For a fixed field $F$ it holds in
every rank, including $n\ge p$, without a bound on the ramification
of the parameter.

The main step is a comparison of Eisenstein series. For a standard
upper parabolic $P\subset G$ with Levi $M$ use the correspondence
\[
 \Par_G\xleftarrow{\ p_P\ }\Par_P\xrightarrow{\ q_P\ }\Par_M .
\]
The first map forgets the flag and the second takes successive
quotients. On bundles write $\Eis_P=\Eis_{P^-!}$ for the normalized
geometric Eisenstein functor of the opposite parabolic. We give $M$
the Whittaker datum induced from $G$.

\begin{letterthm}[Eisenstein compatibility]\label{thm:eisenstein}
Let $G$ be $\GL_n$ or any of its standard Levi subgroups. For every
standard parabolic $P\subset G$ with Levi $M$ there is a natural
equivalence of continuous functors $\CC_M\to\QC(\Par_G)$
\[
                    p_{P*}q_P^*\,c_M\simeq c_G\,\Eis_{P^-!}.
\]
\end{letterthm}

On compact objects the comparison takes values in bounded coherent
complexes. The functors in the theorem form the commutative square
\[
\begin{array}{ccc}
 D_{\rm lis}(\Bun_M,k) &\xrightarrow{\quad c_M\quad}& \QC(\Par_M)\\[3pt]
 {\scriptstyle\Eis_{P^-!}}\big\downarrow && \big\downarrow{\scriptstyle p_{P*}q_P^*}\\[3pt]
 D_{\rm lis}(\Bun_G,k)&\xrightarrow{\quad c_G\quad}&\QC(\Par_G).
\end{array}
\]
The spectral flag starts with a subspace, while the geometric reduction
uses the opposite parabolic. Passing to ind-completions and taking
adjoints gives the comparison for constant terms
(\Cref{t:prop:continuous}). The statement is for each $P$ separately.
Higher coherence along chains of parabolics is a separate question.

At rank $n$ we first prove the comparison on each component using
\Cref{thm:categorical} in smaller ranks. We then apply it in
both orders of the slope blocks. The resulting two extensions from
a Newton stratum allow us to test full faithfulness on the stratum
itself. This proves \Cref{thm:categorical} at rank $n$.

\begin{letterthm}[Change of group]\label{thm:descent}
Let $J$ be a quasi-split connected reductive group over $F$ with
\[
 J_{\rm ad}\simeq\prod_i\Res_{E_i/F}\PGL_{n_i}
\]
for finite extensions $E_i/F$. Then $C_F(J)$ holds for every Whittaker datum, and $a_J$
preserves compact objects.
\end{letterthm}

The center of $J$ may be disconnected and need not be split. For example the theorem
applies to $\SL_n$ and to the group of elements of $\Res_{E/F}\GL_n$ whose determinant has
norm one. The condition on the adjoint group excludes outer forms
with nontrivial diagram action on an absolutely simple factor.

\subsection{The stable Bernstein center}
The action on the Whittaker sheaf has a degree-zero consequence.
Write $\Zsp(J)=H^0(\Par_J,\OO)$ and let $Z(J(F))$ be the Bernstein
center of smooth $k$-representations. The composite
\[
 \Zsp(J)\xrightarrow{\Psi_J} Z(J(F))
 \longrightarrow \End_{J(F)}(W_J),\qquad
 W_J=\cInd_{U(F)}^{J(F)}\psi ,
\]
uses the map of \cite[Definition IX.7.1]{FS}. Over a finite extension of
$\mathbb Q_p$, the categorical assertion $C_F(J)$ makes the composite
an isomorphism (\Cref{n:prop:center}). To determine the image of the
first map one must also control the action on representations with
no Whittaker model for $\psi$.

We call a distribution stable if it annihilates the common kernel of
the stable orbital integrals at strongly regular semisimple elements.
Write $Z(J(F))^{\rm st}$ for the stable central distributions.
The following statement concerns the expectation immediately after
\cite[Conjecture I.9.5, p.~35]{FS}.

\begin{letterthm}[Stable Bernstein center]\label{thm:stable}
Let $F$ be a nonarchimedean local field of either characteristic,
$\ell$ different from its residue characteristic, and $J/F$ a quasi-split
connected reductive group with
\[
 J_{\rm ad}\simeq\prod_{i=1}^r\Res_{E_i/F}\PGL_{n_i}
\]
for finite separable extensions $E_i/F$. For every Whittaker datum
$(U,\psi)$ the spectral map and evaluation on $W_J$ give isomorphisms
\[
 \Zsp(J)\xrightarrow[\sim]{\Psi_J}
 Z(J(F))^{J_{\rm ad}(F)}=Z(J(F))^{\rm st}
 \xrightarrow{\ \sim\ }\End_{J(F)}(W_J).
\]
A distribution on $J(F)$ is stable if and only if it is invariant
under $J_{\rm ad}(F)$. Convolution by a stable central distribution
preserves the common kernel of the stable orbital integrals.
\end{letterthm}

Hansen \cite[Theorem 1.1]{Han23} proves the preservation assertion
for the image of the spectral center of every connected reductive
group over a $p$-adic field. Here we identify the kernel itself.
The proof uses a central extension of $J$ in which conjugation becomes
ordinary matrix conjugation with the determinants prescribed. The same
extension lets us compare the three rings by first taking invariants
under character twists and then fixing a central character. This argument
works even when the image of the simply connected cover on rational
points is not open.

\subsection{Proof of the Eisenstein comparison}

The test \eqref{intro:adjunction} applied to $\Eis_P X$ involves a Hecke
modification of a filtered bundle. A filtration of the resulting Hecke
functor by the modifications of the graded pieces determines its
successive quotients. To construct a comparison map one also needs the
arrows of this filtration. \Cref{part:one} retains these arrows in a
functor
\[
 \KK_P:\QC(\Par_P)\times\CC_M\longrightarrow\CC_G,\qquad
 \KK_P(\OO)(X)=\Eis_P X .
\]
The identities in \Cref{s:th:main} describe its behavior under pullback
from $\Par_G$ and $\Par_M$, forgetting subspaces of the flag, and
tensoring by a Levi representation.

Let $X$ have multidegree $\lambda$, with one integer for each Levi
factor. For a perfect coefficient $D$ on $\Par_P$, consider the counit
restricted to a single central weight,
\[
 q_P^*(q_{P*}D)_{-\lambda}\longrightarrow D .
\]
Apply $\KK_P(-)(X)$ and then $\RHom(\Wh_G,-)$. For $D=p_P^*V$ the
result is the test of \Cref{thm:eisenstein} against $V^\vee$. There are
two points to justify. First, the comparison on the Levi side is initially
available only for a finite diagram of coefficients. After taking
Whittaker coefficients, central units on the parameter charts control
the ambiguity and give a natural comparison on all perfect tests
(\Cref{n:prop:natural}). Second, the counit need not be invertible
on the flag stack. Its image under the two functors is the map that
must be proved invertible.

It suffices to take $D=\OO$ and vary the input. Call the cofiber in this
case the defect. We evaluate it on inductions of unramified families of
supercuspidal representations and their translates in degree. For a
sequence of $m$ such factors with degrees $\lambda_i$ put
$\gamma_j=\lambda_1+\dots+\lambda_j$. Assume first that the defect
vanishes for two factors. A counterexample would then have
$m\geq3$. The polygon inequality makes all internal partial degrees
positive. Minimizing $\sum_{j<m}\gamma_j$ and applying the same
inequality to shorter intervals forces
\[
 (\lambda_1,\ldots,\lambda_m)=(1,0,\ldots,0,-1).
\]
Every proper prefix and suffix must then be a single segment in the
unramified coordinates, a string of consecutive unramified twists
of one irreducible Weil representation. The two exchange triangles allow
the last two coordinates to be interchanged at fixed positional degrees.
The two prefix conditions so obtained contradict adjacency of the last
pair (\Cref{r:th:test}).

Two return eigenvalues in an inertial class $\sigma$ are
\emph{linked} if their ratio is $q_\sigma^{\pm1}$, where
$q_\sigma=q^{\fsig}$ and $\fsig$ is the size of the Frobenius
orbit of an irreducible constituent on inertia. For $m=2$ the
segment argument allows precisely this possibility. The equation $ty=0$
from the beginning of the introduction reappears for two unramified
twists of the same supercuspidal representation, with $q$ replaced by $\qs$. The two orders of induction
give maps whose composites are multiplication by $t$. They determine
a connecting morphism on the divisor $t=0$. The monodromy entry $y$
acts by a multiple of this morphism. The multiple has to be a unit
on the whole divisor.

Here we use Dat's calculation of monodromy in the Lubin--Tate tower
\cite{Dat}. On a cover of the divisor the common unramified twist
is a character of the determinant. It disappears on the subgroup
$\Lambda\subset\SL_{2d}(F)$ used to compute derived coinvariants,
where $d$ is the rank of either factor. The resulting inertia action
is constant in the twist parameter \eqref{d:eq:constant}. A nonzero
matrix entry in a single fiber now gives a nonzero constant divisible
by the unknown multiple. This proves the unit assertion, which
descends from the cover.

The reduction to shorter intervals must also work inside a larger flag.
We keep the ambient group fixed and factor the counit into the counits
for two successive flags. An induction on the semisimple rank of the
outer Levi gives the needed comparison in \Cref{r:sec:ambient}.
The categorical theorem in smaller ranks enters twice, in the
naturality argument for the Levi tests and in the calculation for
two factors inside a proper Levi. The two semiorthogonal
decompositions of Bertoloni Meli and Koshikawa \cite{BMK} then complete
the induction on $n$ in \Cref{t:sec:orders}.

\subsection{Relation to other work}\label{n:sec:related}
Hansen and Mann isolate the compatibility of the enhanced
Whittaker coefficient with Eisenstein series as Conjecture~5.4.1
of \cite{HM}. Their Theorem~1.1.1 deduces the categorical conjecture
for $\GL_n$ from this compatibility for every standard parabolic
in every standard Levi. In \cite[\S1.13]{HM} they describe work
in progress with Hamann on the general case and report an
announcement by Hamann and Imai for $\GL_2$.

The precise choice of action matters here. In \cite[Theorem 4.2.1]{HM}
Hansen and Mann state a comparison of the underlying categories
$D_{\rm rel}(\Bun_G,k)$ and $D_{\rm lis}(\Bun_G,k)$, attributed
to work of Gleason and Hansen. They reconstruct the action in the
relative formalism \cite[Theorem 4.5.8]{HM} and discuss separately
the comparison of Hecke actions \cite[Remarks 4.5.7(i)]{HM}.
\Cref{thm:eisenstein} uses the action of \cite{FS} on
$D_{\rm lis}$ from the outset. \Cref{t:sec:weil} specifies which identifications
transport the square between the two formulations. Our proof of
\Cref{thm:categorical} uses the calculations on parameter
stacks and Bernstein blocks in \cite{HM} and proceeds directly for
the lisse action.

The role of Eisenstein series for other groups is explained in
\cite[Theorem 8.3.7]{HM}. In that criterion one also needs information
about generic Bernstein blocks and the multiplicities attached to
discrete parameters. Helm, Solleveld and Xu \cite[Theorem 1.2 and
Corollary 1.5]{HSX} treat the generic blocks for a number of
quasi-split groups and spell out the remaining hypotheses. Here
the calculation with ordered inductions uses the segment description
for general linear groups. \Cref{thm:descent} is obtained
by change of group.

For split groups in residue characteristic greater than the
Coxeter numbers, Liu \cite{Liu} gives an approach to Zhu's formulation
\cite{Zhu1,Zhu2} in a preprint under revision. For $\GL_n$ this
includes the range $p>n$. The comparison of categories in \cite{GHILZ}
is formulated for torsion coefficients. The further question of
compatibility with the transported spectral action is discussed in
\cite[Remark 1.4.4]{Liu}. Specifying the functor by
\eqref{intro:adjunction} fixes both the action and the Whittaker
normalization in \Cref{thm:categorical}.

For earlier computations of the spectral action for general
linear groups see Ansch\"utz and Le Bras \cite{ALB} on averaging
functors and Nguyen \cite{Nguyen} on local shtukas and eigensheaves.
The filtration in \Cref{part:one} has a close antecedent in
Hamann's construction for Eisenstein series attached to torus
parameters \cite[Corollary 6.4]{Ham}. In our application we need a
functor of a complex on $\Par_P$ and of a sheaf on $\Bun_M$.
In particular, we have to apply the functor to the morphism
$q_P^*(q_{P*}D)_{-\lambda}\to D$ even when the filtration does
not split. The distinction already occurs for $ty=0$.

On the neutral stratum we use the coherent Springer theory of
Ben-Zvi, Chen, Helm and Nadler \cite{BZCHN} in the form for individual
Bernstein blocks given in \cite[Theorem 7.2.4]{HM}. For related
semiorthogonal decompositions see \cite{BPT}. Zou \cite{ZouLS}
treats the Langlands--Shahidi locus for $\GL_n$, including integral
and torsion coefficients. Castro \cite{Castro} studies generic
parameters for quasi-split groups under hypotheses including
Eisenstein compatibility. In the example at the start of this paper
the semisimple parameter at $t=0$ admits a lift with $N\ne0$
and is outside this generic locus. Our arguments for change of group use Zou's work
on tori and on central actions \cite{Zou22,Zou26}.

The stable Bernstein center is discussed in \cite{Hai14,SS13,BKV15}. For $p$-adic $F$,
Varma \cite{Var} proves that the stable center is the ring of regular functions on the
variety of infinitesimal characters, under hypotheses on tempered $L$-packets and the
local Langlands correspondence, and verifies these hypotheses for several families of
quasi-split classical groups. For \Cref{thm:stable} the only local Langlands
correspondence we use is that for general linear groups. We include
the reduction for arbitrary central tori to the case of $\GL_1$.

\subsection{Scope and organization}
The categorical assertions concern characteristic-zero coefficients.
The integral and torsion conjecture \cite[Conjecture X.3.5]{FS} is
outside their scope. \Crefrange{thm:categorical}{thm:descent}
retain the hypothesis $[F:\mathbb Q_p]<\infty$ throughout.

\Cref{n:sec:conv} fixes conventions. The diagram shows the two
inductions in the proof. In rank $n$ the geometric construction of
\Cref{part:one} supplies the four identities of \Cref{s:th:main}.
\Cref{part:two} uses the categorical result in lower ranks to
construct the natural comparison and to treat two factors.
\Cref{part:three} keeps $\GL_n$ fixed while varying a Levi
subgroup $L$.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
box/.style={align=center,inner sep=5pt,draw=ink!55,
text width=4.05cm,minimum height=12mm},line/.style={->,draw=ink}]
\node[box] (I) at (0,0) {I. Coefficients on flags\\ $\mathscr K_P$};
\node[box] (h) at (5.25,0) {Lower ranks\\ $\mathrm H(<n)$};
\node[box] (II) at (0,-1.95) {II. Whittaker comparison\\ for one and two factors};
\node[box] (III) at (5.25,-1.95) {III. Induction on $\operatorname{rk} L_{\rm der}$\\
\Cref{thm:eisenstein} in rank $n$};
\node[box] (IV) at (5.25,-3.9) {IV. Opposite orders\\ $\mathrm H(n)$ and \Cref{thm:categorical}};
\node[box] (C) at (0,-3.9) {IV. Change of group\\ \Cref{thm:descent}};
\draw[line] (I)--(II);
\draw[line] (h)--(II);
\draw[line] (h)--(III);
\draw[line] (II)--(III);
\draw[line] (III)--(IV);
\draw[line] (IV)--(C);
\draw[line] (IV.east) -- ++(.52,0) |- (h.east);
\node[rotate=90,anchor=south,font=\footnotesize] at (8.36,-1.95) {next rank};
\end{tikzpicture}
\end{center}

\Cref{part:five} begins with the action on the Whittaker
representation under \Cref{thm:descent}. The proof of
\Cref{thm:stable} in \Cref{v:sec:presentation,v:sec:main}
is independent of Parts~I--IV.

\Cref{o:sec:main} answers \cite[Question VII.1.4]{FS} on solid sheaves
and can be read independently. \Cref{r:sec:monotest} shows why the
exchange triangles alone do not determine $N$. \Cref{d:sec:multi}
proves the multiplicity estimate used in \Cref{d:sec:dat}.\par
\section{Conventions and parameter stacks}\label{n:sec:conv}

\subsection{Categories and the spectral action}
Keep the field $F$, coefficients $k$ and choice of $q^{1/2}$ of the
introduction. Over an extension of residue degree $f$ we use $(q^{1/2})^f$.
For $G/F$ quasi-split we use the notation $\CC_G=D_{\rm lis}(\Bun_G,k)$.
Here $\Par_G$ denotes the stack of continuous Weil parameters, taken
modulo conjugacy by the dual group $\widehat G$ over $k$. We use stable
$k$-linear $\infty$-categories. In particular $\RHom$ is a complex of
$k$-vector spaces. All tensor products, fiber products of parameter stacks,
pullbacks, pushforwards and limits are derived unless stated otherwise.
We write $\QC(S)$ for quasicoherent complexes on a stack $S$ and
$\Perf(S)$ for its perfect complexes. A superscript $\omega$ denotes
compact objects. A continuous functor preserves small colimits. The category $\CC_G$ carries the spectral action of $\Perf(\Par_G)$
constructed in \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=343}{Corollary X.1.3}]{FS}.
We write it as $V\star X$, and keep this normalization throughout.
A \emph{wild chart} means the locus on which a chosen open normal
subgroup of wild inertia acts trivially, with the subgroup small
enough to act trivially on the pinned dual group. We use the
discretized Weil presentation on these charts
\cite[\S VIII.1]{FS}, \cite[Theorem 3.2.6]{HM}. In particular,
all actions, dualities and idempotent projections below can first
be considered on quasicompact open and closed substacks.

For the chosen Whittaker datum, let $\Wh_G=i_{1!}W_G$ be the
extension by zero from the neutral stratum. We use the functors
\[
 a_G:\QC(\Par_G)\to\CC_G,\quad a_G(V)=V\star\Wh_G,\qquad a_G\dashv c_G,
 \qquad \Ht_G(X)=\RHom(\Wh_G,X).
\]
By adjunction $\Ht_G(X)=\Gamma(\Par_G,c_G(X))$. Duals in $\Perf(\Par_G)$ move a
perfect coefficient across the adjunction, so $c_G$ is linear over perfect
complexes. We denote by $C_F(G)$ the following assertion of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=344}{Conjecture X.1.4}]{FS}
over $k$ for the chosen datum.
\begin{quote}
The functor $c_G$ restricts to an equivalence
$\CC_G^\omega\simeq \Coh_{\rm qc}(\Par_G)$.
\end{quote}
Here $\Coh_{\rm qc}(\Par_G)$ denotes bounded coherent complexes with quasicompact
support. Put $\IC(\Par_G)=\Ind(\Coh_{\rm qc}(\Par_G))$. Generation
in a small idempotent-complete stable category means thick generation.
In a presentable category it means generation under cones and small colimits.
For a union of open and closed parameter components we use
\[
 \QC(\Par_G)=\Ind\big(\Perf_{\rm qc}(\Par_G)\big).
\]
Here the subscript on perfect complexes imposes quasicompact support.
Thus the definition of $a_G$ is by continuous extension from these
perfect complexes. On a disjoint union of components its value is the
coproduct of the values on the components, whereas $c_G$ takes values in
the product of their quasicoherent categories.

The Whittaker sheaf is generally an infinite sum. We will use the
following compactness assertion before proving the categorical
comparison.

\begin{lemma}\label[lemma]{n:lem:continuous}
Let $G$ be a product of general linear groups. For each connected
component $\beta$ of $\Par_G$, the object $\OO_\beta\star\Wh_G$ is
compact. The functor $a_G$ preserves compact objects and $c_G$ is
continuous.
\end{lemma}
\begin{proof}
We recall the argument for the lisse action. Compare the general
criteria of \cite[Propositions 5.1.4 and 5.3.3]{HM}.
On compact projective generators extended by zero from the neutral
stratum, $H^0(\Par_G,\OO)$ acts through the homomorphism $\Psi_G$ of
\cite[Definition IX.7.1]{FS}. At finite wild level invariant
functions are generated by excursions, and the action on the unit
of the spectral category is given by the same creation, Weil action
and annihilation maps as those defining $\Psi_G$
\cite[\S VIII.4, Theorem IX.5.2 and Corollary X.1.3]{FS}.
This determines the action of each idempotent on smooth
representations, by taking presentations by sums of these generators.

For $\GL_n$, fixing the multiplicities of the irreducible
constituents of the semisimplified restriction to inertia defines
an open and closed substack. It is connected. In the charts
\eqref{r:M} below, the family $(M_i,sN_i)$, $s\in\mathbb A^1$,
connects every point to the connected zero section
$\prod_i[\GL_{m_i}/\GL_{m_i}]$. The classical correspondence for
supercuspidals identifies the resulting multisets of inertial orbits
with inertial classes of supercuspidal supports. By
\cite[Theorem I.9.6(ii), (vi), (viii), (ix)]{FS} the action of
the idempotent of $\beta$ on an irreducible representation is one
exactly for the corresponding support component, with tuples of
components for a product. This determines the idempotent in the
Bernstein center, since each block center is the coordinate ring
of an irreducible variety \cite{BD}. Thus $\OO_\beta$ selects a
single Bernstein summand of the Whittaker representation.

This summand is finitely generated and projective
\cite{BH,CS}, as recalled in \cite[Theorem 5.1.1(i), (iii)]{HM}. It is therefore a retract of a finite sum of compact
inductions from compact open subgroups, which are compact since
invariants under these subgroups are exact and commute with sums.
Extension by zero from the open stratum preserves compactness by
adjunction with restriction. This proves the first assertion.
A perfect complex of quasicompact support meets only finitely many
components, and its action preserves compactness by duality. This
proves the assertion for $a_G$. Finally the right adjoint commutes
with sums, as one sees by testing against $\Perf_{\rm qc}(\Par_G)$.
It is exact, hence continuous.
\end{proof}

Thus $c_G$ agrees with the continuous extension of its restriction
to compacts. When working over $\beta$ we write $\Wh_G$ also for
$\OO_\beta\star\Wh_G$. This convention is important for the use of
\eqref{intro:adjunction} in families.

\subsection{Degrees}\label{n:sec:degrees}
The geometric degree of $b\in B(G)$ is minus its Kottwitz invariant
$\kappa(b)$. A leg of central weight $\chi$ sends $\kappa$ to $\kappa-\chi$,
so it raises the geometric degree by $\chi$. For $\GL_n$ this follows by taking
the determinant of the modification, with a positive leg sending $\OO$ to
$\OO(1)$ for $\GL_1$. In general see
\cite[\href{https://arxiv.org/pdf/2202.13238v2\#page=21}{Lemmas 5.3.2--3}]{Zou22}.
The sheaf $\Wh_G$ has degree zero. Hence $c_G$ sends the $b$-component to
objects of central weight $-\kappa(b)$.

\subsection{Parabolic subgroups}\label{n:sec:parabolic}
For $G=\GL_n$ let $P$ be a standard upper parabolic with Levi quotient
$M=\prod_{i=1}^r\GL_{n_i}$. Write
\[
 \Par_G\xleftarrow{\ p_P\ }\Par_P\xrightarrow{\ q_P\ }\Par_M ,\qquad
 E_P=p_{P*}q_P^*
\]
for the spectral diagram of $P$ and the spectral Eisenstein functor. On the
geometric side write
\[
 \Eis_P=\Eis_{P^-!}:\CC_M\longrightarrow\CC_G
\]
for the normalized Eisenstein functor of the \emph{lower} parabolic $P^-$.
With these choices the Eisenstein compatibility reads
$E_Pc_M\simeq c_G\Eis_P$. We construct the comparison in the displayed direction.
The corresponding compatibility for the relative spectral action is formulated in \cite[\href{https://arxiv.org/pdf/2606.00983v2\#page=195}{Conjecture 5.4.1}]{HM}.
We order blocks by the subspaces in the flag, starting with the smallest one.

Let $b$ be a Newton class for $\GL_n$ and let $b_M$ be its basic reduction to
the Levi $M$ of its slope blocks, ordered by decreasing isocrystal slope.
Equivalently the geometric slopes increase. Write $J_b^!=i_{b!}^{\rm ren}$ and
$J_b^\sharp=i_{b\sharp}^{\rm ren}$ for the normalized extensions from the stratum
of $b$, called the $!$-extension and the $\sharp$-extension, respectively. On a basic input $C$ of $M$ in the class $b_M$ one has
\begin{equation}\label{n:eq:strata}
 J_b^!C=\Eis_{P^-!}C,\qquad J_b^\sharp C=\Eis_{P!}C .
\end{equation}
These are the lisse formulas of
\cite[\href{https://arxiv.org/pdf/2408.04582v2\#page=11}{Lemma 2.9 and Definition 2.10}]{Tak}.
The functor $J_b^\sharp$ is left adjoint to normalized restriction to the
stratum. Its chart is supported on the generalizations of $b$. For a basic
class $b$ both functors in \eqref{n:eq:strata} are the extension by zero. If all
blocks of $M$ have the same slope, then $\Eis_P$ on basic inputs is extension by
zero after normalized parabolic induction on the inner form.

\subsection{Multiplicity charts}
Let $\sigma$ be an irreducible representation of $W_F$ over $k$. We call its
orbit under unramified twists an \emph{inertial class}. The inertial type of a
semisimple parameter is a multiset of inertial classes.
Index the distinct inertial classes by $i$, choose representatives
$\sigma_i$, and denote their multiplicities by $m_i$.
Fix an irreducible constituent $\tau_i$ of the restriction
of $\sigma_i$ to inertia, and let $f_i$ be its Frobenius
orbit size. Clifford theory for the cyclic quotient gives
\[
 \sigma_i|_{I_F}=\bigoplus_{j=0}^{f_i-1}\tau_i^{\phi^j},
 \qquad d_i=f_i\dim\tau_i .
\]
An irreducible finite inertial type extends to its
stabilizer by choosing a Frobenius intertwiner. The remaining
irreducible multiplicity representation of the infinite cyclic
group has dimension one. An unramified character of value $u$
therefore changes the root by $u^{f_i}$, and the group
of unramified self-twists has order $f_i$.

Use the Weil--Deligne presentation as in
\cite[\href{https://arxiv.org/pdf/2606.00983v2}{\S3.2 and Proposition 7.2.2}]{HM}. On the finite inertial part of the
standard bundle define $V_i=\Hom_{I_F}(\tau_i,\mathrm{Std})$.
Write $\phi$ for geometric Frobenius. Identify the chosen summand
of $\sigma_i|_{I_F}$ with $\tau_i$ and let $u_i$ be the action of
$\sigma_i(\phi^{f_i})$ on this summand. It intertwines the inertia
action with its conjugate by $\phi^{f_i}$. The
\emph{return operator} $M_i$ on $V_i$ sends a map $a$ to
$\mathrm{Std}(\phi^{f_i})\circ a\circ u_i^{-1}$. We call its
eigenvalues the \emph{roots} of this inertial class. In this
normalization the root of $\sigma_i$ is $1$ and the root of its
unramified twist of value $u$ is $u^{f_i}$. Put $q_i=q^{f_i}$. The component is
the product of stacks
\begin{equation}\label{r:M}
 \mathcal X_i=
 [\,\{(M_i,N_i)\in \GL_{m_i}\times\mathfrak{gl}_{m_i}:
           M_iN_i=q_i^{-1}N_iM_i\}/\GL_{m_i}\,].
\end{equation}
To reconstruct the standard bundle, transport $\tau_i\otimes V_i$
around its orbit, take the chosen intertwiner times $M_i$ at
the return, and rescale the transported logarithm according to
$\phi N\phi^{-1}=q^{-1}N$. These operations are inverse on
families with the chosen finite type. In particular the
underlying standard bundle contains $d_i$ copies of $V_i$.

\begin{lemma}\label[lemma]{n:lem:classical}
The scheme of pairs in \eqref{r:M} is a classical complete
intersection of dimension $m_i^2$. In particular $\mathcal X_i$
is classical of dimension zero.
\end{lemma}
\begin{proof}
Conjugation by $M_i$ scales the spectrum of $N_i$ by $q_i^{-1}$.
The spectrum is finite and $q_i$ has infinite order, so $N_i$
is nilpotent at every geometric point. There are finitely many nilpotent orbits.
Over each fixed nilpotent matrix the possible $M_i$ form a torsor
under its centralizer, since a nonzero scalar multiple of a nilpotent
matrix has the same Jordan type. Each of the resulting locally
closed subsets has dimension $m_i^2$, the sum of the orbit dimension and
the centralizer dimension. The $m_i^2$ equations therefore have height
$m_i^2$ in the smooth ambient scheme. They form a regular sequence locally
along their zero locus. The quotient by $\GL_{m_i}$ has
dimension zero and remains classical by smooth descent.
\end{proof}

For parabolic parameter stacks we retain the derived equations.
For a single class $\sigma$ we write $\fsig$ for the orbit length
and $\qs=q^{\fsig}$. Two roots in that class are \emph{linked} if
their ratio is $\qs^{\pm1}$. In the order used below the second
root of a linked pair is $\qs$ times the first.

\subsection{Central weights on a flag}
\begin{lemma}\label[lemma]{n:lem:weights}
Let $P$ be a standard upper parabolic with $r$ blocks in a product of general
linear groups, with Levi $M$. Work on a fixed wild chart.
\begin{enumerate}
\item For $D\in\Perf(\Par_P)$, each fixed central weight of $q_{P*}D$ under
$Z(\widehat M)$ is perfect on $\Par_M$.
\item Every central weight $\mu=(\mu_1,\ldots,\mu_r)$ of $q_{P*}\OO$ satisfies
$\mu_1+\cdots+\mu_j\le0$ for $j<r$ and $\mu_1+\cdots+\mu_r=0$. Its part of
weight zero is $\OO_{\Par_M}$.
\item The objects $q_P^*U$, with $U$ a representation of $\widehat M$, generate
$\QC(\Par_P)$ under colimits and $\Perf(\Par_P)$ as a thick subcategory.
\end{enumerate}
\end{lemma}
\begin{proof}
For two blocks the relative stack is the additive stack of extensions of the
second local system by the first. Its linear complex is
$R\Gamma(W_F^{\mathrm{disc}},\Hom(V_2,V_1))[1]$ in the discrete presentation,
with $W_F^{\mathrm{disc}}$ the discretized Weil quotient. To see this, write the upper
entries as cocycles modulo changes of splitting and keep the relation as a
derived equation. Equivalently the nerve of splittings is the linear action
groupoid of zero-cochains on the derived space of one-cocycles. The complex is
perfect in families by the finite resolution for the tame quotient and averaging
over the finite wild kernel
\cite[Lemma 3.1.10 and the proof following it]{HM}. Its formation commutes with
base change. The relative functions are the symmetric algebra on the dual
complex. For the term in degree $-1$ use additive group cochains, computed by
the exterior Chevalley complex in characteristic zero. One may verify the
formula on a three-term vector bundle presentation by taking the Koszul complex
of the linear equations and the cochains of the additive change of splitting.
Each symmetric degree is perfect, and the part of first weight $-j$ is the
summand of symmetric degree $j$. This proves (1) and (2) for $\OO$ and two
blocks.

For a longer flag apply this calculation to the extension of the last block by
the previous filtered system over $\Par_R\times \Par_{\rm last}$, where $R$ is the
shortened flag. The weight of the last block selects one symmetric degree. The
resulting complex is perfect on this product. Apply the assertion for the
shorter flag relative to the last block. For (2) note that the generators
of the relative functions are dual to cross terms
$\Hom(V_j,V_i)$ with $i<j$, up to shifts. They have weight
$e_j-e_i$, whose partial sums are nonpositive. More explicitly, filter the off-diagonal entries by their distance from
the diagonal. In the associated graded each function, relation and
change-of-splitting cochain involving $(i,j)$ has weight $e_j-e_i$.
For an occurrence count $a_{ij}$ in a monomial of weight $\mu$ we have
\[
 -\sum_{u=1}^{r-1}(\mu_1+\dots+\mu_u)
     =\sum_{i<j}(j-i)a_{ij}.
\]
The equations and the differential preserve the weight. Consequently
only finitely many terms of this filtration contribute to each weight,
including after base change. At weight zero the constant term alone
remains. For a product of groups the argument applies in each factor.

For (3) use the framed Weil charts. The derived equation scheme is affine with
an action of the dual parabolic. On the classifying stack of this parabolic in
characteristic zero, finite-dimensional representations have finite filtrations
by representations trivial on the unipotent radical, and the classifying stack is
perfect. Pullback to an affine scheme over it generates, since pushforward along
an affine map is conservative. The perfect assertion follows by passing to
compact objects. To pass in (1) from $\OO$ to a general perfect complex use (3)
and the projection formula. All the computations are relative, so the assertion
with an additional unchanged factor follows as well.
\end{proof}

\subsection{The flag of two irreducible constituents}
\begin{lemma}[Classicality for two constituents]\label[lemma]{r:lem:noexcess}
Suppose that the Levi has two blocks, each with multiplicity one
for a single inertial orbit as above. Over the corresponding Levi
component the upper parabolic parameter stack is classical. For distinct inertial classes the
flag map to the group component is an isomorphism. For
equal inertial classes it is the stack of a line preserved by the
two operators of \eqref{r:M}. In particular its tautological
sequence is a sequence of the multiplicity bundles, including
the two return actions.
\end{lemma}
\begin{proof}
On ordinary test algebras a flag of Weil representations
is stable under the logarithm, computed by a polynomial
on a sufficiently small subgroup of inertia in the chosen
chart. Removing the exponential therefore preserves this
flag as well. The converse follows by multiplying the finite
part back by the exponential. Take finite inertia projectors
on the subbundle and quotient. These are exact in characteristic
zero, and Frobenius carries the projectors around the orbit.
This gives the asserted flag description on the classical
truncation, on families with their change of frames. For
different orbits the subbundle is the entire prescribed
isotypic orbit. In a single orbit a flag is determined by
one line in the multiplicity space, with both return and
logarithm preserving it. In the chart where the line is
standard, write $x_{\mathcal S}$ and $x_{\mathcal Q}$ for the
roots on the subline and quotient. The matrices take the form
\[
   \begin{pmatrix}x_{\mathcal S}&v\\0&x_{\mathcal Q}\end{pmatrix},
   \qquad\begin{pmatrix}0&n\\0&0\end{pmatrix},
   \qquad (x_{\mathcal S}-\qs^{-1}x_{\mathcal Q})n=0.
\]
The diagonal entries of the logarithm vanish scheme-theoretically
since $1-\qs^{-1}$ is invertible. Before dividing by the upper
Borel this has pure dimension three. Thus in either case the
classical stack has pure dimension zero.

By the extension presentation in \Cref{n:lem:weights} over the smooth atomic Levi stack the relative tangent
complex is perfect in degrees $[-1,1]$ of Euler characteristic
zero. Finite wild invariants are exact and the
Frobenius step on the tame inertia complex takes the
fiber of an endomorphism of a perfect complex.
The Levi stack has dimension zero itself. On a smooth
atlas the extension presentation has just ordinary
coordinates, degree $-1$ equations and a smooth additive
quotient. Its expected dimension is therefore the actual
one at every point by the preceding paragraph. On the
smooth coordinates the ideal of equations has height the
number of equations. They are a regular sequence locally at
every point of the zero locus, so the Koszul presentation
is classical.

When $x_{\mathcal S}\ne x_{\mathcal Q}$ diagonalization removes $v$ and the additive
change of frame. If the only link allowed is $x_{\mathcal S}=\qs^{-1}x_{\mathcal Q}$, the two
orders give respectively the node $(x_{\mathcal S}-\qs^{-1}x_{\mathcal Q})n=0$ and its branch
$n=0$. When both links are absent $n=0$ identically and
the stack is the ordinary incidence of a return-stable line
over the full two-dimensional multiplicity space. Its
equation over the projective bundle is regular: varying
the return operator gives the missing normal coordinate.
The link equation is imposed here before specialization
of the ordered roots.
\end{proof}

\subsection{The ordered chart and specialization}\label{n:sec:ordered}
We distinguish the coordinates $z_j$ on an external family of twists
from the roots $x_j$ on the parameter stack. For $m$ twists of one
inertial class we use
\[
 \Laur{m}=k[z_1^{\pm1},\ldots,z_m^{\pm1}],\qquad
 \SymZ{m}=\Laur{m}^{\mathfrak S_m}.
\]
The $z_j$ are coordinates on the torus of twists modulo self-twists.
For $m=2$ order the two roots on the locus where they are distinct
and the reverse link is excluded. Put
\begin{equation}\label{n:eq:ordered}
\begin{aligned}
 \OrdA&=k[x_1^{\pm1},x_2^{\pm1},(x_1-x_2)^{-1},
                         (x_2-\qs^{-1}x_1)^{-1}],\\
 t&=x_1-\qs^{-1}x_2,\qquad \OrdZero=\OrdA/(t),\qquad
 R=\OrdA[y]/(ty).
\end{aligned}
\end{equation}
Here $y$ is
the upper right entry of the logarithm. The two flag spaces, before
the diagonal torus quotient, are $\Spec R$ and $\Spec R/(y)$.
Both are classical. The derived restriction of the first to the
divisor of linked eigenvalues is nevertheless the two-term complex
\[
 R\otimes_A^{\mathbf L} A_0 \simeq
 \bigl[ R\xrightarrow{\ t\ } R\bigr]\qquad
 \text{in degrees $-1,0$}.
\]
The element $t$ is a nonzerodivisor in $A$, whereas its annihilator in
$R$ is $(y)$. Thus the cohomology in degree $-1$ is $yA_0[y]$ and
that in degree zero is $A_0[y]$. For the other flag the restriction
is $A_0$ in degree zero. All these calculations respect the
diagonal torus action.

This is why we retain the ordered family when comparing the two
parabolics in \Cref{r:sec:assembly}. We will use maps whose
composites in either order are multiplication by $t$. After
ordinary specialization both composites would be zero. At a
double eigenvalue, on the other hand, the diagonalization itself
is unavailable. There we will keep the return endomorphism of
the rank two bundle (\Cref{n:sec:double}).

\medskip
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Notation & Meaning\\
\midrule
$\Par_G,\CC_G$ & Stack of parameters and category of lisse sheaves on $\Bun_G$\\
$W_G,\Wh_G$ & Whittaker representation and its extension $i_{1!}W_G$\\
$a_G\dashv c_G$ & Action on $\Wh_G$ and enhanced Whittaker coefficients\\
$\Ht_G$ & The complex $\RHom(\Wh_G,-)$\\
$E_P,\Eis_P$ & Spectral $p_{P*}q_P^*$ and geometric $\Eis_{P^-!}$\\
$J_b^!,J_b^\sharp$ & Normalized extensions from the Newton stratum of $b$\\
$\phi,M_i,N_i$ & Geometric Frobenius, return operator and monodromy\\
$\fsig,\qs$ & Inertial orbit length and $q^{\fsig}$\\
$\OrdA,\OrdZero,R$ & Ordered chart, link divisor and node, as in \eqref{n:eq:ordered}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\part{Coefficients on the parabolic parameter stack}\label{part:one}
\section{The functors and their four identities}\label{s:sec:statement}

Let $G=\GL_n$ and let $P$ be an upper block parabolic with Levi
quotient $M$. For each $D\in\QC(\Par_P)$ we construct a functor
$\KK_P(D):\CC_M\to\CC_G$. We use the lisse spectral action of
\cite{FS} without induction on $n$. Later parts use only
\Cref{s:th:main}.

For a general linear group $H$ or a product of such groups, write
$T^H_L=L\star(-)$ for the action of $L\in\QC(\Par_H)$ on $\CC_H$.
Recall the parameter correspondence and the normalized constant term
\[
  \Par_G \xleftarrow{p_P} \Par_P \xrightarrow{q_P}\Par_M ,
  \qquad K_P=\CT_{P!}\simeq\CT_{P^-*}.
\]
In the lisse category $\CT_{P^-*}$ denotes the right adjoint of
$\Eis_P=\Eis_{P^-!}$. Our $P$ corresponds to $P^-$ in the notation
of \cite[Proposition 5.4.2]{HM}. Their reformulation takes duals of
functors and uses the inverse Whittaker character. Their coarse
spectral constant term should be distinguished from the right adjoint
on ind-coherent sheaves in \eqref{t:eq:mates}.

For a coarser $Q\supset P$ with Levi quotient $L$, put
$R=P/U_Q\subset L$. The map $i:\Par_P\to\Par_Q$ forgets the finer
flag. We test against perfect complexes on fixed wild charts or with
quasicompact support. A Levi representation defines a bundle by
evaluation at the vertex of the Weil groupoid.

\begin{theorem}\label{s:th:main}
For general linear groups and their products there are functors
\[
 \KK_P:\QC(\Par_P)\times\CC_M\longrightarrow\CC_G ,
\]
continuous, exact and $k$-linear in each variable. They satisfy
$\KK_P(\OO)=\Eis_P$ and admit four comparisons, all natural
in $X\in\CC_M$.
\begin{align}
 \KK_P(q_P^*A)(X)&\simeq \Eis_P(A\star X),\label{s:eq:q}\\
 \KK_P(p_P^*V)(X)&\simeq V\star(\Eis_P X),\label{s:eq:p}\\
 \KK_P(i^*B)(X)&\simeq \KK_Q(B)(\Eis_R X),\label{s:eq:i}\\
 \KK_P(D\otimes q_P^*U)(X)&\simeq
       \KK_P(D)(U\star X).\label{s:eq:u}
\end{align}
In \eqref{s:eq:q} the variable $A$ ranges over a given finite
diagram of perfect complexes of quasicompact support on $\Par_M$.
The comparison respects that diagram and may depend on it.
A diagram is finite if its indexing simplicial set has finitely
many nondegenerate simplices. The comparisons \eqref{s:eq:p}
and \eqref{s:eq:i} are natural in $V\in\QC(\Par_G)$ and
$B\in\QC(\Par_Q)$, respectively. For each fixed finite-dimensional
representation $U$ of $\widehat M$, the comparison \eqref{s:eq:u}
is natural in $D\in\QC(\Par_P)$.
\end{theorem}

\needspace{10\baselineskip}
The constant term $K_P$ is independent of the coefficient
$D\in\QC(\Par_P)$. In the last row, $ {}^\ell(-)$ denotes a left
adjoint. We use this formula for perfect $D$ of quasicompact support
and extend in $D$ by colimits.
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Functor & Source & Target & At $D=\OO$\\
\midrule
$K_P$ & $\CC_G$ & $\CC_M$ & $K_P$\\
$\E_P(D,-)$ & $\CC_G$ & $\CC_M$ & $K_P$\\
$\KK_P(D)={}^{\ell}\!\bigl(\E_P(D^\vee,-)\bigr)$
  & $\CC_M$ & $\CC_G$ & $\Eis_P$\\
\bottomrule
\end{tabular*}
\end{center}

\begin{remark}
The finite diagram in \eqref{s:eq:q} may include loops, shifts and
derived maps. In \Cref{r:sec:units} we make a natural choice after
taking Whittaker coefficients in multidegree zero.
\Cref{s:th:main} gives no comparison for complexes pulled back from
$\Par_R$ through the graded flag.
\end{remark}

We start on the constant-term side. Filtering each modification by
the first term of the flag surjecting onto the quotient gives a grid
of thresholds. The successive quotients carry the Levi action.
The arrows of the grid and the permutations of the modifications
describe the maps between projective generators for polynomial
representations of the parabolic. This turns the grid into an exact
functor. Passing from Weil actions to the parameter stack and
inverting the determinant gives $\E_P$. Taking left adjoints then
gives $\KK_P$ and the four comparisons.

\section{Elementary modifications and smooth excision}\label{s:sec:one}

For a flag with block sizes $n_j$, put $a_j=\sum_{i<j}n_i$,
$b_j=\sum_{i>j}n_i$, and $d(\kappa)=\sum_j(b_j-a_j)\kappa_j$,
where $\kappa_j$ is minus the geometric degree. For the maps $p,u$
of the flag stack to $\Bun_G,\Bun_M$, respectively, use the
left adjoint $u_\natural$ of $u^*$ to write
\[
 K_P X=u_\natural(p^*X\otimes\Delta_P^{-1/2})[-d(\kappa)] .
\]
The line $\Delta_P$ is induced by $\prod|\det_i|^{b_i-a_i}$.
The character $\det\operatorname{Lie}U_P$ is the product of the
determinants of $\Hom(F^{n_j},F^{n_i})$ for $i<j$. Hence
the relative dualizing complex for $u$ is
$u^*\Delta_P[2d(\kappa)]$ by the modulus formula
\cite[Proposition 2.1.2, Definition 2.1.4, Theorem 2.1.5 and
Corollary 2.1.6]{HHS}. The lisse constant term of
\cite[Definitions 2.7 and 2.10, Proposition 2.8]{Tak} uses its
inverse and then the normalizing half power. Reversing the
parabolic inverts the modulus and negates $d$. The left adjoint
is therefore $\Eis_P=\Eis_{P^-!}$ in the convention of
\Cref{n:sec:parabolic}. Base change and the factorization of the
modulus give transitivity. Throughout this part we use base change
for the solid left adjoint $f_\natural$ of $f^*$, including over
variable legs \cite[Proposition VII.3.1]{FS}.

We will filter a smooth correspondence by the block in which
a modification occurs. In the solid category a decomposition into an open
and its closed complement need not give a localization sequence.
We therefore take the cofiber after the smooth projection.

Let $f:Y\to S$ be a separated smooth analytic projection of
relative dimension $e$ and let $i:Y_0\hookrightarrow Y$ be closed,
smooth over $S$ of relative codimension $c$. Write $j$ for the
open complement. We assume that locally on $S$ for the v-topology
and on $Y$ for the analytic topology the pair admits product
coordinates along $Y_0$, with $Y_0$ given by the zero section of
a relative $c$-dimensional polydisc. The analytic spaces may be
taken over the untilt at a variable leg. For a lisse coefficient
$Z$ we construct a natural sequence with nullhomotopic composite
\begin{equation}\label{s:eq:excision}
 (fj)_\natural j^*Z\longrightarrow f_\natural Z
       \longrightarrow (fi)_\natural i^*Z[2c](c).
\end{equation}
We first describe the maps, then prove that this is a cofiber
sequence by reducing to the zero section of a polydisc.

We use coefficients $\Lambda=\mathbb Z_\ell$, $\mathbb Z/\ell^a$
or $k$, with the relatively discrete condensed structure of
\cite[\S VII.6]{FS}. The field $k$ is nuclear since it is a
filtered colimit of finite free $\mathbb Z_\ell$-modules.

\paragraph{Construction of the map.}
The projections and immersions here are locally compactifiable,
representable in locally spatial diamonds and of locally finite
$\operatorname{dim.trg}$, as in \cite[Definition 5.4]{Mann}.
On a spatial chart a lisse coefficient belongs to the nuclear
category. This holds for $g_\natural\Lambda$ with $g$
separated and $\ell$-cohomologically smooth by
\cite[Proposition 8.10]{Mann}, after covering the source by
quasicompact opens. These objects generate under colimits and
shifts by \cite[Definition VII.6.1]{FS}, and nuclear objects are
closed under these operations \cite[Propositions 3.15--3.16]{Mann}.
Nuclear objects satisfy v-descent. At finite coefficient level
the nuclear category is the \'etale category. Locally
on an $\ell$-bounded spatial diamond the reduction of a nuclear
object modulo $\ell$ is \'etale by
\cite[Definition 3.1]{Mann}. For a nuclear $\mathbb Z/\ell^a$-module
$N$, its reduction $N\otimes_{\mathbb Z_\ell}\mathbb Z/\ell^a$
is then \'etale by the finite filtration of $\mathbb Z/\ell^a$
by powers of $\ell$. As an underlying $\mathbb Z_\ell$-complex
it contains $N$ as a retract, since $\ell^a$ acts by zero.
The converse follows from \cite[Theorem 3.9]{Mann}.

For such a smooth projection $f$ the identification on nuclear
coefficients is
\[
 f_\natural Z\simeq f_!(Z\otimes f^!\Lambda)
              \simeq f_!Z[2e](e).
\]
The first isomorphism compares left adjoints as in
\cite[Propositions 8.5 and 8.10]{Mann}. For the second, at finite
level use the smooth trace in analytic coordinates
\cite[Theorem 24.1 and Proposition 24.4]{Dia} and Huber's smooth
duality theorem as in the proof of \cite[Theorem 24.1]{Dia}.
The orientation is invariant under changes of
coordinates and multiplicative under composition. One can check
the finite trace identities on geometric fibers, since the
orientation sheaves, shifted to degree zero, are \'etale lines.
The finite orientations are compatible with reduction. In the
nuclear category over $\mathbb Z_\ell$, $f^!$ is a right adjoint.
Apply it to the limit of $\mathbb Z/\ell^a$, using compatibility
with restriction of scalars \cite[Corollary 5.15(ii)]{Mann}.
This gives the integral Tate line shifted by $2e$. The limits
of the finite constant and Tate lines here are already nuclear,
as one sees after trivializing the twists on a v-cover.
Extension of scalars gives the orientation for $k$
\cite[proof of Proposition 8.5]{Mann}.

In this description the second arrow of \eqref{s:eq:excision} is
\[
 f_!Z[2e](e)\longrightarrow f_! i_*i^*Z[2e](e)
   \simeq (fi)_!i^*Z[2e](e).
\]
This uses the unit for $i^*\dashv i_*$ and properness of $i$
\cite[Proposition 5.6]{Mann}. The first arrow extends from the
open, so $i^*j_!=0$ supplies the nullhomotopy of the composite.
These maps and the nullhomotopy commute
with change of base, with restriction to a smaller open containing
$Y_0$, and with change of coefficients, by the projection formula
and proper base change \cite[Proposition 5.14 and Corollary 5.15]{Mann}.
For a smaller open the first two terms map to the old terms by
extension. Mayer--Vietoris for the cover by the smaller open and
the complement of $Y_0$ identifies the two cofibers. Units for
composite closed immersions compose, so successive independent
coordinate restrictions give the restriction to the common zero
locus with the sum of the indicated even shifts.

\begin{lemma}[Counit for an affine space bundle]\label[lemma]{s:lem:counit}
Let $v$ be the projection of a closed polydisc or an affine space
bundle in the above setting. The counit
$v_\natural\unit\to\unit$ is an equivalence over each $\Lambda$.
\end{lemma}
\begin{proof}
For a closed unit disc, base change and descent reduce the assertion
to the disc over $\widehat{\overline F}$. By
\cite[Theorem 1.4]{Han17} applied to the disc defined over $F$,
its constant $\mathbb F_\ell$-cohomology vanishes in degrees above
one. In degree one the Kummer sequence applies. The one-variable Tate algebra is
principal by Weierstrass division, and its units are constants
times principal units. Constants have $\ell$-th roots in the
ground field, and principal units have them by Hensel's lemma.
Since the disc is connected, the defining adjunction identifies
the dual of the counit modulo $\ell$ with the isomorphism from
$\mathbb F_\ell$ to this cohomology. The complex
$v_\natural\mathbb Z_\ell$ is perfect at the geometric point
by the proof of \cite[Proposition VII.6.5]{FS}. The counit is
therefore an equivalence integrally and then over every $\Lambda$.
Composition gives the result for
polydiscs. Affine space is the increasing union of closed
polydiscs of radii $|\varpi|^{-a}$, $a\ge0$, where $\varpi$ is
a uniformizer of $F$. Their counits agree under extension from
the smaller opens. This proves the assertion for affine spaces,
and descent gives it for affine space bundles.
\end{proof}

\begin{lemma}[A tube around the zero section]\label[lemma]{s:lem:tube}
Let $W_0=Z_0\times\mathbb B^c$ be a spatial product chart over the
field of the untilt, with projection $v$ and zero section $s$.
Let $K=g_\natural\mathbb Z_\ell$ for a quasicompact, separated,
$\ell$-cohomologically smooth map $g:Y'\to W_0$ with spatial source.
For $a\ge0$ write $W_a=\{|T_i|\le|\varpi|^a,\ 1\le i\le c\}$
and $v_a=v|_{W_a}$. For some $a$ the adjunction unit
\begin{equation}\label{s:eq:tube}
 K|_{W_a}\longrightarrow v_a^*v_{a\natural}(K|_{W_a})
\end{equation}
is invertible. On this tube $K|_{W_a}\simeq v_a^*s^*K$.
\end{lemma}
\begin{proof}
First reduce modulo $\ell$. Both
$\bar K=K/\ell$ and $v^*s^*\bar K$ are of the form
$h_\natural\mathbb F_\ell$ for a map $h$ of the same kind as $g$,
by base change. For either such source $L=h_\natural\mathbb F_\ell$
and either such target $N$ we have
\[
 \colim_a\Hom_{W_a}(L|_{W_a},N|_{W_a})
       \simeq \Hom_{Z_0}(s^*L,s^*N)
\]
in the homotopy categories. For $h:D\to W_0$ and
$D_a=D\times_{W_0} W_a$, the groups on the left are
$H^0(D_a,(h^*N)|_{D_a})$. The complex $h^*N$ is bounded below
and \'etale by \cite[Propositions VII.5.2 and VII.6.6]{FS}
and \cite[Proposition 23.12(i)--(ii)]{Dia}. Hence
\cite[Propositions 14.9--14.10]{Dia} apply by finite truncation
in the range contributing to $H^0$. The limit of the spatial
diamonds $D_a$ is $D\times_{W_0}Z_0$, since the intersection
of the tubes is the zero section by
$\bigcap_a\varpi^a R^\circ=0$ on perfectoid test affinoids.

The two objects agree on the zero section. Lift the two inverse
maps and then both inverse identities by this continuity formula.
They give an isomorphism on a single $W_a$. By \Cref{s:lem:counit}
and the projection formula, $v_{a\natural}v_a^*\simeq\id$.
Consequently \eqref{s:eq:tube} is invertible modulo $\ell$.
For the integral conclusion observe that both sides are complete.
The first is a quasicompact smooth generator on $W_a$, and the
second is one too, by composing $g|_{W_a}$ with $v_a$ and then
applying base change. See
\cite[proof of Proposition VII.6.3]{FS}, or pull these two
generators to a strictly totally disconnected cover and use the
quasicompact case of \cite[proof of Proposition 8.10]{Mann}.
Derived completeness and the equivalence modulo $\ell$ now
prove \eqref{s:eq:tube}. Pulling the unit back along the zero
section identifies $v_{a\natural}(K|_{W_a})$ with $s^*K$.
\end{proof}

\begin{lemma}[Excision for the constant coefficient]\label[lemma]{s:lem:constant}
For a relative closed polydisc with its zero section and
$Z=\mathbb Z_\ell$, the sequence \eqref{s:eq:excision} is a
cofiber sequence.
\end{lemma}
\begin{proof}
For $c=0$ the second arrow is the identity. For $c>0$, embed
the polydisc as an open neighborhood of $o=[1:0:\cdots:0]$ in
relative $\mathbb P^c$. Mayer--Vietoris for the cover by the
polydisc and the complement of $o$ identifies the
comparison with the one on $\mathbb P^c$. By base change
we can work over $\widehat{\overline F}$. The three terms there
are perfect over $\mathbb Z_\ell$. For the open term use
the projection $\mathbb P^c\setminus\{o\}\to\mathbb P^{c-1}$
from $o$, which is an affine line bundle, and \Cref{s:lem:counit}.
The projective spaces themselves give perfect
complexes by \cite[proof of Proposition VII.6.5]{FS}.
Modulo $\ell$ the comparison is ordinary \'etale localization.
With finite torsion coefficients the open extension and
proper direct image in the construction are the \'etale ones,
by their adjunctions, and the localization triangle can be
checked on \'etale stalks. Perfection gives the integral equivalence.
\end{proof}

\begin{lemma}[Excision in a relative normal coordinate]\label[lemma]{s:lem:exc}
Let $f:Y\to S$ be a separated smooth analytic projection, and
$i:Y_0\hookrightarrow Y$ a closed immersion of relative codimension
$c$ with $Y_0$ smooth over $S$. Assume the local product coordinates
of \eqref{s:eq:excision} along $Y_0$, locally for the v-topology on
$S$ and the analytic topology on $Y$. For every lisse $Z$ the
sequence \eqref{s:eq:excision} is a cofiber sequence, compatible
with base change on $S$ and successive coordinate restrictions.
\end{lemma}
\begin{proof}
We may pull back to a strictly totally disconnected cover of $S$
and work in product coordinates along $Y_0$. Each term on a union
is the colimit of the corresponding terms on the open \v{C}ech
diagram, and away from $Y_0$ the first map is an equivalence.
On $W_0=Z_0\times\mathbb B^c$ the further projection from $Z_0$
is exact, so it suffices to prove the claim for $v:W_0\to Z_0$.

The functors in \eqref{s:eq:excision} commute with colimits. By
extension of coefficients and open descent on the sources of
the generators we can test on each $K=g_\natural\mathbb Z_\ell$
of \Cref{s:lem:tube}. Mayer--Vietoris for the tube $W_a$ and the
complement of the zero section lets us replace $W_0$ by $W_a$.
There $K$ is pulled back from $s^*K$. The projection formula
factors out $s^*K$, with no finiteness assumption on it, and
\Cref{s:lem:constant} applies to the remaining integral unit.
The construction of the maps gives both compatibilities.

In a tower we may first integrate the later smooth projections
with their open conditions. The coefficient on the earlier chart
is lisse, since extension from opens and $f_\natural$ for smooth
$f$ carry the generating maps to composites of the same kind.
This argument also works over an auxiliary base on which the
coefficient becomes lisse after a v-cover. Nuclearity and the
assertion that the comparison is an
equivalence can both be checked on that cover. The comparison
itself is defined before the cover, by the unit for the closed
immersion. The projections in the tower may therefore use
different untilts.
\end{proof}

\begin{proposition}[A single modification]\label[proposition]{s:prop:single}
Over one leg, the functor $K_PT^G_{\rm std}$ has a filtration
with successive quotients $T^M_{{\rm std},j}K_P$ in increasing
order of $j$, where $T^M_{{\rm std},j}$ acts by the standard
representation of the $j$-th factor of $\widehat M$.
\end{proposition}
\begin{proof}
Write $p_1,p_2$ for the input and output maps of the Hecke
correspondence, retaining the leg in the output. We use the
kernel $S'_V$ of \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=321}{\S IX.2}]{FS},
so that
\[
 T^G_V X=p_{2\natural}\bigl(p_1^*X\otimes S'_V\bigr).
\]
For the standard representation the input $E'$ is a subbundle
away from the Cartier divisor $D$ of the leg, with an injection
$E'\hookrightarrow E$ whose cokernel is a line on $D$
\cite[proof of Theorem IX.7.4]{FS}. On this correspondence
$S'_{\rm std}=\unit[-(n-1)](-(n-1)/2)$ by
\cite[\S\S VII.5 and IX.2]{FS}. Fix a flag $E_{\le h}$ on
the output $E$, with graded bundles $E_h$. The modifications
over it form the projective bundle of line quotients of $E|_D$.
Let $j$ be the first index for which $E_{\le j}$ surjects onto
the line. The condition $j\le h$ is open. In this open the
stratum $j=h$ is cut out by the $a_h$ coordinates on the earlier
blocks, after normalizing a nonzero quotient coordinate in block
$h$. These are the product coordinates of \Cref{s:lem:exc}.
The induced flag on $E'$ has terms $E'_{\le h}=E_{\le h}\cap E'$.
For $h<j$ these equal $E_{\le h}$, and for $h\ge j$ they are
elementary kernels, compatible with base change on the stratum.
Only the graded bundle in block $j$ changes.

Conversely start with the flag on $E'$ and a modification
$E'_j\subset E_j$ of its $j$-th graded bundle. The latter is
specified by a line $L\subset E'_j(D)|_D$. To reconstruct $E$
one chooses a lift of the inclusion of $L$ through
\[
  E'_{\le j}(D)|_D\twoheadrightarrow E'_j(D)|_D .
\]
Take the inverse image of the lifted line in $E'(D)$ under
reduction modulo $E'$, and repeat in each $E'_{\le h}(D)$ for
$h\ge j$. The line projects isomorphically to $L$, so the first
term of the flag surjecting onto the resulting quotient has index $j$.
These operations invert one another. The space of choices is
a torsor under $\Hom(L,E'_{\le j-1}(D)|_D)$, of rank $a_j$.
The sheaf pulled back from the input and the normalizing line
both descend along this affine bundle, so the counit of
\Cref{s:lem:counit} removes it.

The input index is $\kappa'=\kappa+e_j$. Since
$d(\kappa')-d(\kappa)=b_j-a_j$, the shifts satisfy
\[
 -d(\kappa)-(n-1)+2a_j=-d(\kappa')-(n_j-1).
\]
For the twists we have $\det E'_j=\det E_j(-D)$. The
trivializations of the resulting change of degree are given
by the $F^\times$-torsor of sections of $\OO(1)$ with divisor
$D$ \cite[Corollary II.2.4]{FS}. For the input character
$|\cdot|$, the standard torus leg thus gives the output
character tensored with the unramified line on which geometric
Frobenius acts by $|\varpi|=q^{-1}$
\cite[\S II.2.1 and Proposition IX.6.5]{FS}. This is the Tate
line of the leg. Expressing the output $\Delta_P^{-1/2}$ in
terms of the input therefore contributes $(b_j-a_j)/2$.
The total Tate exponent is
\[
 -(n-1)/2+a_j+(b_j-a_j)/2=-(n_j-1)/2 .
\]
Hence the successive open conditions $j\le h$ give the stated
filtration by \Cref{s:lem:exc}. In an iteration the Tate lines
are exterior products on the separate legs and the exponents add
upon restriction to a common leg.
\end{proof}

\section{Bounds on the degrees of subflags}\label{s:sec:cuts}

Let $I$ be a finite set indexing $d$ standard modifications.
An element of $I$ is a \emph{position}, with its own leg.
We work over $S_I=(\Div^1)^I$ including all diagonals, so that
different positions may later use the same leg. Number the blocks
of the flag by $[r]=\{1,\ldots,r\}$.

\begin{definition}[Cost of a modification]\label[definition]{s:def:cost}
Fix strictly increasing positive integer costs
$c_1<\cdots<c_r$. For an effective modification $E'\hookrightarrow E$
of length $m$ with torsion quotient $Q$ and a flag on $E$, put
\[
 h_j(Q)=\operatorname{length}\operatorname{im}(E_{\le j}\to Q),
 \qquad
 b(Q)=m c_r-\sum_{j<r}(c_{j+1}-c_j)h_j(Q).
\]
For a single modification this gives $b(Q)=c_j$ if $j$ is the
first index for which $E_{\le j}$ surjects onto $Q$.
\end{definition}

\begin{lemma}[Additivity and openness]\label[lemma]{s:lem:cost}
In an ordered tower of elementary modifications with the induced
flag at each stage, the cost of any initial segment is the sum
of its elementary costs. On the correspondence of effective
modifications with divisor a sum of $m$ given legs, $b(Q)\le b$
is an open condition, also at coincident legs.
\end{lemma}
\begin{proof}
Intersection with the successive kernels gives a filtration of
the image of each $E_{\le j}$. Taking lengths proves additivity
on each geometric fiber, including when the legs collide.

For openness, $m-h_j$ is the length of the cokernel of
$E_{\le j}\oplus E'\to E$. At a geometric point, over the
discrete valuation ring at each point of the divisor, the
valuation of the ideal of maximal minors is the length of this
cokernel by elementary divisors. The inequality $m-h_j\ge t$
says that all maximal minors vanish on a common effective
subdivisor of length $t$. Such a subdivisor is a sum of $t$
of the specified legs, counted with multiplicity. For each
choice impose vanishing on the first Cartier leg. In a
trivialization this is vanishing of finitely many functions
on the untilt, a closed condition. On that locus the minors
factor uniquely through the invertible ideal of the leg.
Impose vanishing of the resulting sections on the next leg
and repeat. The Cartier property is preserved by change of
the perfectoid base \cite[Proposition II.1.18]{FS}, so this
test applies unchanged at coincident legs. Taking the finite
union over the choices proves closedness. Finally $b(Q)$ is
$mc_1$ plus a nonnegative linear combination of the $m-h_j$,
each of which has values in $\{0,\ldots,m\}$. This proves
the asserted openness.
\end{proof}

\begin{definition}[The diagram of integrals]\label[definition]{s:def:chain}
A chain $C$ consists of strictly nested nonempty subsets of $I$
ending in $I$. Each member is an initial subset of the ordered
decomposition of $I$ into the successive differences, which we
call the blocks of the chain. Morphisms delete members other than
$I$. For $\alpha\in[r]^I$ put $b_A(\alpha)=\sum_{i\in A}c_{\alpha_i}$.
We define the diagram $H_C(\alpha,X)$ for $X\in\CC_G$ as follows.
\begin{enumerate}
\item Start with a flag on the output $E$ and modify from output
to input in the order of $C$. For a block $J$ of the chain use
the kernel $S'_{\mathrm{std}^{\boxtimes J}}$. Write $E_A$ for the
bundle obtained after the modifications in $A\in C$.
\item At each $A\in C$ impose the open bound
$b(E/E_A)\le b_A(\alpha)$. Pull back $X$ at the final bundle and
integrate along the projection $f$ to the graded output and the
legs by $f_\natural$, with the normalization of $K_P$.
\item On deleting a member extend from the smaller open and
compose the two contiguous kernels. For $\alpha\le\alpha'$ use
extension from the smaller open.
\end{enumerate}
\end{definition}

\begin{lemma}[Functoriality of the integrals]\label[lemma]{s:lem:chain}
The diagram of \Cref{s:def:chain} is independent of the choice
of bound on the effective modification correspondence. It is
functorial in the chain, the thresholds and relabelings of $I$.
Within a block $J$ of the chain, one may compute the kernel by
elementary modifications in any order.
\end{lemma}
\begin{proof}
On the bounded correspondence the kernel
$S'_{\mathrm{std}^{\boxtimes J}}$ is the convolution of the
elementary kernels $S'_{\mathrm{std}}$
\cite[Proposition VII.4.3, end of \S VII.5 and \S IX.2]{FS}.
For an ordering of $J$ this means applying $h_\natural$ along
the map $h$ forgetting the intermediate bundles. The elementary
tower factors through the bounded correspondence. Passage to a
larger bound along a closed immersion $a$ preserves the integral
by $(fa)_\natural\simeq f_\natural a_\natural$ and
$a^*a_\natural\simeq\id$, the latter by base change for a
monomorphism.

The inequalities at the retained members are pullbacks of the
inequalities after forgetting intermediate bundles. For a sequence
of deletions we may extend once to the open they define and
then compose the kernels in each new block. Base change, the
projection formula and associativity of convolution identify
this with the successive operations, compatibly with relabeling.
This uses independence of order only within an unrestricted
block of the chain.
\end{proof}

\paragraph{Additional Weil actions.}
An operation in the variables $I$ may have an input already
carrying Weil actions. Put
$\mathcal B_I=\mathrm B W_F^I$ and write $\rho_I:S_I\to\mathcal B_I$
for the canonical map. For every small v-stack $Z$, pullback
along $1_Z\times\rho_I$ is fully faithful on solid complexes
\cite[Corollary VII.2.8]{FS}. This also holds with
another classifying stack among the factors of $Z$.

Let $F_I$ be a chain integral, an ordinary Hecke functor or
the constant term, with $I=\varnothing$ in the last case.
For a base $Y$ denote the same correspondence over $Y$ by
$F_{I,Y}$. If $X$ on $\Bun_G\times\mathcal B_A$ represents an
input with the additional actions indexed by $A$, then
\begin{equation}\label{s:eq:aux}
 F_{I,S_A}\bigl((1\times\rho_A)^*X\bigr)
 \simeq (1\times\rho_A)^*F_{I,\mathcal B_A}(X).
\end{equation}
Base change for pullback, tensor product and $f_\natural$
\cite[Proposition VII.3.1]{FS} gives this equivalence also for
the arrows in \Cref{s:def:chain}, including extension from opens,
and hence for finite limits and cofibers.

Suppose that on ordinary lisse inputs $F_I$ takes values in
the image from $\mathcal B_I$ with lisse underlying object.
Then the right side of \eqref{s:eq:aux} comes from the joint
action of $W_F^I\times W_F^A$. Over each term of the
\v{C}ech nerve of $*\to\mathcal B_A$ the input is pulled back
from its underlying object. Base change gives the required
lift there, and full faithfulness over each term lifts all
the descent maps and their coherences. The joint object
descends by v-descent for solid complexes. This argument
works with any locally profinite group in place of the
auxiliary group, using its classifying stack on the right.
If the auxiliary action is inflated from a
quotient, we may apply the operation over the classifying
stack of the quotient and then inflate. Upon restriction
along a homomorphism from a discrete group this is pointwise
application of $F_I$ to the diagram of the input. Each level
of the discrete nerve is a disjoint union of points. These
identifications commute with diagrams of inputs and with
successive changes of base.

\begin{lemma}[Weil actions on the diagram]\label[lemma]{s:lem:Weil}
For every chain and every threshold, $H_C(\alpha,X)$ lies in
the fully faithful image of the category of lisse objects on
$\Bun_M$ with $W_F^I$-action in
$D_\blacksquare(\Bun_M\times S_I,k)$ of \cite[Proposition IX.1.1]{FS}.
The same holds for finitely many simultaneous cost bounds at
each member of the chain and for finite limits, cofibers and
retracts of these diagrams.
\end{lemma}
\begin{proof}
Resolve each block of the chain into elementary legs in any order.
The bounds pull back without change. Filter the first modification
by its block index $j$ in the flag. We integrate all later legs
with their open conditions before applying \Cref{s:lem:exc}.
On the chart where a quotient coordinate in block $j$ is
invertible, the closed condition in the remaining open is the
vanishing of all coordinates on earlier blocks. On the stratum
the kernel again carries a subbundle flag. By \Cref{s:lem:cost}
each remaining inequality is a cost bound for this flag with
the first cost subtracted.

Iterating this procedure gives, for each complete tuple of block
indices, either zero if an inequality fails or the sequence of
Levi legs on $K_P X$ calculated in \Cref{s:prop:single}. In the
latter case we can forget the lifting coordinates of the first
modification last, or apply the one-step formula repeatedly to
the remaining input. With the indices fixed the diagrams are the
composites of the one-step graded correspondences, since the
intermediate flags are uniquely induced. For the normalized
Levi terms apply \cite[Corollary IX.2.3]{FS}, using
\eqref{s:eq:aux} at each step for the legs already integrated.
Full faithfulness and exactness give a stable essential image.
Each successive extension therefore lies in this image, and
the whole diagram lifts with its arrows and coherences.
\end{proof}

\begin{remark}
Evaluation at one geometric tuple of distinct legs with
trivialized Weil torsors is conservative on this image.
Take an algebraically closed perfectoid field $C$
of characteristic $p$ over $\overline{\mathbb F}_q$ and
choose $x_i\in C$ with positive valuations in distinct
$q^{\mathbb Z}$-orbits. The divisors given by
$\varpi-[x_i]$ are distinct on the curve by
\cite[Propositions II.1.8 and II.1.22]{FS}. At such a tuple
evaluation is the forgetful functor on actions followed by
base change to $\operatorname{Spa}C$, an equivalence on
underlying lisse bundle categories by
\cite[Proposition VII.7.3]{FS}. We use this test only to
detect equivalences of maps already defined over all legs.
\end{remark}

\begin{definition}[The grid of thresholds]\label[definition]{s:def:grid}
For $\alpha\in[r]^I$ define
\[
 \FF^P_I(\alpha,X)=\lim_C H_C(\alpha,X).
\]
These finite limits form a diagram on $[r]^I$ with its coordinate order.
\end{definition}

\needspace{17\baselineskip}
For the upper Borel of $\GL_2$ let $I=\{1,2\}$, $\alpha=(i,j)$
and $t=c_i+c_j$ with $i,j\in\{1,2\}$. In \Cref{s:fig:grid} the
integrals are labeled by their cost bounds, with $X$ suppressed.
Each keeps the total bound $t$. The two intermediate terms also
bound the modification at one position. The limit is the fiber
of the difference of the two maps to $H_I(t)$, so their common
part contributes only once.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={inner sep=3pt}]
\node[text=ink] (grid) at (0,1.35) {$\FF^P_I((i,j),X)$};
\node (left) at (-3.1,0) {$H_{\{1\},I}(c_i,t)$};
\node (right) at (3.1,0) {$H_{\{2\},I}(c_j,t)$};
\node (total) at (0,-1.35) {$H_I(t)$};
\draw[->,ink] (grid) -- (left);
\draw[->,ink] (grid) -- (right);
\draw[->] (left) -- node[below left,font=\footnotesize]{forget $\{1\}$} (total);
\draw[->] (right) -- node[below right,font=\footnotesize]{forget $\{2\}$} (total);
\end{tikzpicture}
\caption{The pullback for two positions in $\GL_2$ with total bound $t=c_i+c_j$.}
\label{s:fig:grid}
\end{figure}

\needspace{10\baselineskip}
\section{Reconstructing the filtration from initial subflags}\label{s:sec:reconstruct}

\begin{lemma}[Recovery from the grid]\label[lemma]{s:lem:prefix}
At distinct legs the simultaneous open $\beta_i\le\alpha_i$
for the individual block indices $\beta_i$ maps equivalently, after
integration, to $\FF^P_I(\alpha,X)$. More generally for any
bounds $b_A$ on a fixed chain $C$, writing $H_C(b,X)$ for the
chain integral with these bounds, the canonical comparison
\begin{equation}\label{s:eq:recover}
 \colim_{\alpha\,:\,b_A(\alpha)\le b_A\ (A\in C)}
      \FF^P_I(\alpha,X)\ \longrightarrow\ H_C(b,X)
\end{equation}
is an equivalence over the full leg space. Costs can be changed
by canonical zigzags through the simultaneous bounds. All
statements hold with several weakly increasing cost systems
provided at least one is strictly increasing. For example,
one may add the costs of a coarser flag to the strictly
increasing fine costs.
\end{lemma}
\begin{proof}
At distinct legs the modifications form a product over the
initial flag. The integral over the simultaneous open maps to each
term by extension and unfiltered factorization. To check the
limit, filter that product by the individual block indices, using
successive opens and \Cref{s:lem:exc}. A fixed tuple $\beta$
contributes one fixed coefficient $V$ to a term if all bounds
hold, zero otherwise. On the nonzero terms the arrows are
identities of $V$ under the common disjoint factorization.

If the total bound fails, all terms vanish. Otherwise put
$x_i=c_{\beta_i}-c_{\alpha_i}$. Call a proper nonempty subset
bad if the sum of its $x_i$ is positive, for at least one of
the chosen cost systems. Call a chain bad if it contains such
a vertex. The diagram on this grade is the fiber of the constant
diagram with value $V$ mapping to the constant bad-chain diagram
extended by zero. Deleting members cannot turn a good chain
into a bad one, so the extension by zero is right Kan extension.
The full chain category has a terminal object, the chain with
only $I$. If bad chains exist, their category is contractible.
Retaining just the bad vertices and the final $I$ is a retraction
with a natural arrow from the identity. This leaves the
subdivision of the poset of bad vertices, up to reversal.
Intersect a bad subset with $J=\{i:\beta_i>\alpha_i\}$. The
intersection is still bad since all omitted summands were
nonpositive for every cost system. The strict system makes
every singleton of $J$ bad and makes $J$ proper when the
total bounds hold. If $J$ is nonempty, it too is bad, giving
the contractions
$A\supset A\cap J\subset J$. It follows that the limit is zero
when a bad vertex exists and $V$ otherwise. The latter case is
equivalent to the simultaneous coordinate bound.

For \eqref{s:eq:recover}, project to the given chain and enlarge
its opens. This defines the map before testing. At distinct
legs, on grade $\beta$ the indexing subposet of nonzero terms
is empty if $\beta$ violates the bounds, and has initial object
$\beta$ otherwise. It is upward closed inside the indexing
poset. The colimit gives the coefficient of the target, so
\Cref{s:lem:Weil} proves the equivalence on all legs. Adding cost systems
gives maps to the smaller lists retaining a strict system,
which are equivalences by the first calculation. All finite lists can be enlarged
simultaneously, giving compatible comparisons.
\end{proof}

\begin{corollary}[The largest threshold]\label[corollary]{s:cor:largest}
At the largest threshold,
$\FF^P_I(r^I,X)\simeq K_PT^G_{\mathrm{std}^{\boxtimes I}}X$.
\end{corollary}
\begin{proof}
In \eqref{s:eq:recover} take the chain consisting only of $I$
with maximal total bound. The indexing poset on the left has
terminal object $r^I$.
\end{proof}

The legs remain independent until we take the finite limits.
Identifying two positions afterwards is restriction along a
diagonal of Weil groups.

\section{Successive quotients for marked legs}\label{s:sec:marked}

Write $T^G_J$ for the ordinary, unrestricted standard legs on a
finite set $J$. If $J$ is empty the operation is the identity.
Set $\FF_\varnothing^P=K_P$. Let $A,B,C$ be disjoint sets of
positions, in this order from output to input. We prescribe
the block indices $\beta\in[r]^A$ on $A$, vary the upper bounds
$\alpha\in[r]^B$ on $B$ and leave $C$ unrestricted. We keep
the Weil legs independent. For a diagram $F$ indexed by
$[r]^A$ write
\[
  \gr_\beta F=\cofib\left(
       \colim_{\delta<\beta}F(\delta)\longrightarrow F(\beta)\right).
\]
In the coordinate order this is also the iterated cofiber of
the cube using $\beta_i-1\to\beta_i$ in each position, with
zero at threshold zero, since the union of the principal lower
ideals of the immediate predecessors is the strict lower ideal.
Their intersections are again
principal or empty. Colimits over a union of lower ideals
are pushouts over the intersection since every chain in
the union lies in one ideal. This description includes the
permutation action on the total cofiber.

\begin{lemma}[Unrestricted positions at the end]\label[lemma]{s:lem:tail}
There is a natural comparison
\[
 \FF^P_{B\sqcup C}(\alpha,r^C,X)
       \ \xrightarrow{\ \sim\ }\ \FF^P_B(\alpha,T^G_C X).
\]
It is equivariant under relabeling and compatible with all
regroupings of consecutive sets of unrestricted positions at the end.
\end{lemma}
\begin{proof}
For nonempty $B,C$, project the limit to chains containing
$B$, with arbitrary earlier members and a final block $C$.
The bound at $B$ makes the total bound automatic since each
added cost is at most $c_r$. Integrating the unrestricted block
first gives the grid applied to the input with its $C$-action
by \eqref{s:eq:aux}. At distinct points the map is an equivalence
by \Cref{s:lem:prefix}, hence everywhere by \Cref{s:lem:Weil}.

For several unrestricted blocks retain all their endpoints after
$B$. Deleting an intermediate endpoint composes the unrestricted
kernels without enlarging the open. The maps of limits are the
projections to the retained chains. Their homotopies for successive
deletions come from \Cref{s:lem:chain} and unfiltered convolution.
If $C=\varnothing$ the comparison is the identity, and if
$B=\varnothing$ it is \Cref{s:cor:largest}.
\end{proof}

\paragraph{The comparison for a fixed order.}
Put $A_j=\beta^{-1}(j)$ and $P_\beta=\prod_j\Sg_{A_j}$.
Write $T^M_\beta$ for the Levi operation with the standard legs
of block $j$ on $A_j$. We first omit $C$ and construct a map
\[
 f_B(X):\gr_\beta\FF^P_{A\sqcup B}(-,\alpha,X)
       \longrightarrow T_\beta^M\FF_B^P(\alpha,X).
\]
For $A=\varnothing$ this is the identity. Otherwise, order $A$
as $v_1,\ldots,v_m$ by increasing block index, with any order
inside each block.
Set $A(0)=\varnothing$ and $h_0=0$. For $1\le j\le m$ put
\[
 A(j)=\{v_1,\ldots,v_j\},\qquad
 h_j=\sum_{u=1}^j c_{\beta_{v_u}} .
\]
The chains we use contain every $A(j)$ for $1\le j\le m$.
Append the sets
$A\sqcup Z$ for $Z$ in a chain $D$ in $B$. Use bounds $h_j$
and $h_m+b_Z(\alpha)$ on these two lists, respectively.
If $B$ is empty we use only the first list.

For each such $D$ write $V_D$ for the resulting open
in the tower with the chosen order on $A$. Let $V_D^-$ be its
open subset where some bound at $A(j)$ is strict. Write
$L_D(V)$ for the integral over an open $V$ of this tower,
with the kernels, input and normalization in the definition of
$H$. There is a square
\[
\begin{array}{ccc}
 \displaystyle\colim_{\delta<\beta}
 \FF^P_{A\sqcup B}(\delta,\alpha,X)&\longrightarrow&
 \FF^P_{A\sqcup B}(\beta,\alpha,X)\\[3pt]
 \downarrow&&\downarrow\\
 L_D(V_D^-)&\longrightarrow&L_D(V_D).
\end{array}
\]
The right arrow projects to the indicated chain. On the left
we project each term to the same chain and extend the open.
This factors through $V_D^-$ because the bound at $A(m)$ is
already strict. The homotopy in the square is the one from the
cone defining the upper right limit and composition of extensions
from opens. For $\alpha\le\alpha'$ these squares map to one
another by enlargement of opens. Deleting a member of $D$ keeps
the first $m$ tests and their strict versions unchanged. The two
lower terms therefore transform by the same convolution on the
two opens. These squares form a diagram with the coherences of the
original cone and convolution. Taking horizontal cofibers yields
a map to the limit over $D$ of
\[
 R_D=\cofib\bigl(L_D(V_D^-)\longrightarrow L_D(V_D)\bigr).
\]

For $J\subset\{1,\ldots,m\}$ replace $h_j$ by $h_j-1$ at the
members $A(j)$ with $j\in J$, leaving other bounds unchanged. This
gives the intersection of the corresponding strict opens.
Consequently $R_D$ is the total cofiber of this cube, by open
descent for the union. Take the cofibers in the chosen order.
After imposing the first $j-1$ equalities, the next two bounds
the conditions that the block index of $v_j$ be $<\beta_{v_j}$
and $\le\beta_{v_j}$, since the costs increase strictly.
\Cref{s:lem:exc} and the affine bundle of \Cref{s:prop:single}
compute the relative cofiber. To check compatibility with the
remaining cube, let $D'$ be any later endpoint. After
the first $j$ equalities the length identity on geometric
fibers is
\[
 b(E/E_{D'})=h_j+b(E_{A(j)}/E_{D'}).
\]
The second cost uses the induced subbundle flag, which exists in
families by the description of the elementary kernels above.
Every later open, strict or weak, is therefore the pullback of
the open for that flag with $h_j$ subtracted from the bound.
The same holds for the later integrand by base change, making
both independent of the affine lift.

First integrate the later kernels with their open conditions as
in \Cref{s:lem:Weil}. Resolving the blocks of the chain shows
that each resulting coefficient is lisse on the current
projection chart. A map obtained by forgetting later endpoints is
a map in this full subcategory. Restricting it to the current
stratum gives the corresponding map for the induced flag,
since extension from an open and the later convolution both
commute with this base change. The map in
\eqref{s:eq:excision} and the affine counit are natural in that
coefficient. This proves inductively an identification
\[
 R_D\simeq T_\beta^M H_D(\alpha,X)
\]
in the diagram of middle chains and thresholds, including
relabelings of $B$. Equation~\eqref{s:eq:aux} identifies the
action on the right with the successive Levi operations
over the $B$-legs. When $B$ is empty the expression on the
right is $T_\beta^M K_P X$. Since $T_\beta^M$ is exact, it
commutes with the finite limit. This gives $f_B(X)$ as a map of
diagrams, natural in $X$.

\begin{lemma}[Comparison at disjoint legs]\label[lemma]{s:lem:disjoint}
At a geometric tuple of distinct legs the map $f_B(X)$ is
invertible. The maps for different orders within the $A_j$
agree there in the homotopy category, after identifying the
Levi operations by permutation of the legs.
\end{lemma}
\begin{proof}
Over this tuple the modifications form a product
over the initial flag. Write $U_A$ for the open given by all
individual bounds $\le\beta$ on $A$, and $U_A^-$ for the union
of its strict coordinate opens. Define $U_B$ by the individual
bounds on $B$, and $U_{B,D}$ by the bounds in $D$ on
$B$ alone. The following inclusions are maps of pairs of opens,
where products are over the initial flag.
\[
\begin{aligned}
 (U_A\times U_B,U_A^-\times U_B)
  &\longrightarrow
   (U_A\times U_{B,D},U_A^-\times U_{B,D})\\
  &\longrightarrow (V_D,V_D^-).
\end{aligned}
\]
For the second inclusion the costs of the disjoint modifications
add. Its inverse image of $V_D^-$ is exactly $U_A^-\times U_{B,D}$.
Equality at every $A(j)$ forces the block indices on $A$ to be
$\beta$ by subtraction of successive equalities. The remaining
bounds are then the bounds for $U_{B,D}$. The middle open and
$V_D^-$ therefore cover $V_D$, and Mayer--Vietoris for this
cover identifies the relative cofibers of the last two pairs.
The relative cofiber of the first pair computes the source by
\Cref{s:lem:prefix} and descent for the union of the strict
coordinate opens.

These inclusions are compatible with all deletions in
$D$ by disjoint factorization. On the middle pair the closed
restriction is the product restriction to the prescribed
block indices on $A$. The normal coordinates of the different
marked legs are independent, and the reverse choices form the
product of their affine bundles. Applying this same restriction
and affine counit to the first two pairs carries the first map
to $T_\beta^M$ applied to extension from $U_B$ to $U_{B,D}$.
Consequently its cone over all $D$ is the canonical cone of
\Cref{s:lem:prefix} for $B$, after applying $T_\beta^M$.
This identifies the map to the limit itself and proves its
invertibility at the disjoint tuple.

To compare orders, the restriction just used is induced by
the unit for the common closed immersion, by composition of
the units in \Cref{s:lem:exc}. The orientations have even
degrees $2a_j$ for the legs in $A_j$. The affine counits
compose to the product counit. Both descriptions are independent
of the order, and apply to the common cone over $D$. For a
transposition within $A_j$ the exterior Satake correction
$(-1)^{u-1}$ in rank $u$
\cite[p.~228, before Definition/Proposition VI.9.4]{FS}
cancels the Koszul sign $(-1)^{(u-1)^2}$ of the two kernels
$S'_{\rm std}$. This applies with $u=n$ and with $u=n_j$. The flag
normalization is a single shift for the whole correspondence.
To see the symmetry on the source, take the colimit over
nonempty subsets of the strict coordinate conditions, ordered
by reverse inclusion, before mapping to the full open. Its
identification with the integral on the union is induced by
extension from each intersection. Hence it is equivariant for
the permutations of the cube, including the signs on any
suspended terms of an iterated cone.
\end{proof}

\begin{lemma}[Compatibility with unrestricted positions]\label[lemma]{s:lem:append}
Fix the order of $A$. Denote the source and target of $f_B(Y)$
by $S_B(Y)$ and $D_B(Y)=T_\beta^M\FF_B^P(-,Y)$, respectively.
For each $C$ there is a commutative square of diagrams on $[r]^B$
\[
\begin{array}{ccc}
 S_{B\sqcup C}(X)|_{r^C}&\xrightarrow{\ f_{B\sqcup C}\ }&
 D_{B\sqcup C}(X)|_{r^C}\\
 \downarrow&&\downarrow\\
 S_B(T_C^G X)&\xrightarrow{\ f_B\ }&D_B(T_C^G X),
\end{array}
\]
with vertical maps from \Cref{s:lem:tail}. The squares are
compatible with relabeling and with regrouping consecutive
unrestricted blocks.
\end{lemma}
\begin{proof}
Retain the extra legs as a base for the geometric correspondences.
To construct the homotopy, project to the chains with $B$ as
an endpoint and $C$ as the final block. Each such chain in the
enlarged tower has the same initial subsets $A(j)$. Its last
inequality is automatic on every intersection of strict opens
in the cube and on the full open. Integrating $C$ first therefore
gives the defining square of
relative cofibers for $B$ with the indicated input. Base change
and the cone of projections give the required identification.
For several unrestricted blocks retain all their endpoints.
Deleting any intermediate endpoint composes the corresponding
kernels. The higher homotopies of \Cref{s:lem:chain} give
compatibility with regrouping. For $B=\varnothing$ retain the
last marked endpoint.
\end{proof}

\begin{lemma}[Equivariance for the marked positions]\label[lemma]{s:lem:marked}
For disjoint sets of positions $A,B,C$ and prescribed block
indices $\beta\in[r]^A$, there is an equivalence of diagrams
\begin{equation}\label{s:eq:marked}
 \gr_\beta\FF^P_{A\sqcup B\sqcup C}(-,\alpha,r^C,X)
 \simeq T^M_\beta\,\FF_B^P(\alpha,T_C^G X).
\end{equation}
It is natural in $X$ and the entire diagram of $\alpha$, including
relabelings of $B$, and equivariant for $P_\beta$ and relabelings
of $C$. Appending or regrouping unrestricted positions at the end
is compatible with \Cref{s:lem:tail}. The equivalences restrict
to any grouping of Weil legs.
\end{lemma}
\begin{proof}
The group $P_\beta$ acts on sources and targets by permuting the
marked Weil coordinates. Let $L$ be the mapping complex
between the two diagrams, with all middle thresholds, their
relabelings, the Weil actions and naturality in the input
included. Include also the squares and regroupings of
\Cref{s:lem:append}. This complex is the limit of the mapping
complexes imposing naturality on those diagrams.
For a single square with vertical maps $a:S'\to S$ and
$b:D'\to D$, the corresponding condition uses the homotopy
fiber of
\[
 \RHom(S',D')\oplus\RHom(S,D)
       \longrightarrow\RHom(S',D),\qquad
 (u,v)\longmapsto bu-va .
\]
The chosen homotopy thus belongs to the data being compared.
All diagrams can first be taken over the leg spaces and then
in the continuous Weil categories by full faithfulness in
\Cref{s:lem:Weil}. Conjugation gives an action of $P_\beta$ on
$L$, and the fixed-order construction gives a point $f$ of $L$.

Since $k$ has characteristic zero, the trivial $k[P_\beta]$-module
is projective. The derived invariants
$\RHom_{k[P_\beta]}(k,L)$ are the summand cut out by the
averaging idempotent. Projecting $f$ to that summand gives
a homotopy equivariant map whose underlying class is
\[
 \frac{1}{|P_\beta|}\sum_{w\in P_\beta}w f .
\]
At any vertex and input all conjugates give the same isomorphism
after disjoint evaluation by \Cref{s:lem:disjoint}. Conservativity
on the image of \Cref{s:lem:Weil} proves the equivalence at every
vertex, hence in the diagram category. Composing with the vertical
equivalences of \Cref{s:lem:append} gives \eqref{s:eq:marked}.
Pullback to grouped legs preserves these squares. Finally, the
action groupoid of the permutation orbit of $\beta$ is equivalent
to $\mathrm B P_\beta$, so an equivariant map for one representative
gives the required family.
\end{proof}

\begin{lemma}[Coarsening]\label[lemma]{s:lem:coarse}
Let the consecutive grouping of the blocks of $P$ for $Q$
be $g:[r]\to[t]$. Let $u(h)=\max g^{-1}(h)$. Then
\[
 \FF^P_I(u\alpha,X)\simeq K_R\FF^Q_I(\alpha,X)
\]
as entire grids with relabelings, compatibly with adjoining
unrestricted positions at the end.
\end{lemma}
\begin{proof}
Give $\mathbb Z^t$ the lexicographic order starting at the
last coordinate. Use the unit vectors $e_h$ as coarse costs
and $(e_{g(j)},j)$ as fine costs, comparing the vector before
the integer. This choice works for all finite sets of positions.
For $d=|I|>0$ a sum of at most $d$ powers of $d+1$ determines
how often each power occurs. The same comparisons of sums are
therefore obtained from the integer costs $(d+1)^h$ and
$N(d+1)^{g(j)}+j$ with $N>2dr$. The opens and comparisons of
\Cref{s:lem:prefix} apply.

At any endpoint the vector of counts for the coarse flag is
obtained by adding the fine counts in each coarse block. This
follows by subtracting consecutive lengths $h_j(Q)$, including
at a collision. At threshold $u\alpha$ a strict difference of
the vectors decides both inequalities. If the vectors agree,
the integer part of the threshold is maximal among all fine
indices with those counts. Consequently the fine opens are
the pullbacks of the coarse opens. Transitivity of
the constant term now gives the assertion, including the
empty set. Its normalization agrees since $b_j-a_j$ is the
sum of the contributions from inside and outside the coarse
block.

To return to costs $c_j=j$ on each side, use the comparisons
through simultaneous bounds in \Cref{s:lem:prefix}. Every
added final inequality is automatic once the preceding endpoint
is retained, separately for each cost. Projection to the
chains of \Cref{s:lem:tail} commutes with each arrow in these
comparisons. The costs being independent of $I$, the same
projections give compatibility for successive unrestricted blocks.
\end{proof}

\section{An exact functor on parabolic representations}\label{s:sec:rep}

The arrows in the grid describe maps between projective generators
for polynomial representations once the blocks are large enough.
We construct functors on those generators and recover the prescribed
block dimensions by localization.

A polynomial representation is one whose matrix coefficients
extend to regular functions on the monoid of upper block matrices.
The representation identity extends by density. For an upper
parabolic $H$, let $\Pol(H)$ be the idempotent completion of the
bounded derived category of its finite-dimensional polynomial
representations, with the ordinary tensor product. We also use
products of these groups, graded by the vector of total degrees,
and allow a group with one block.

\begin{lemma}[Polynomial projectives]\label[lemma]{s:lem:poly}
Fix a degree $d$ and an ordered list of widths $N_j\ge d$.
Write $F_j$ for the standard partial subspace in the defining
representation of the upper block parabolic of these widths.
For homogeneous polynomial representations of degree $d$, the
tensors $F_\alpha=F_{\alpha_1}\otimes\cdots\otimes F_{\alpha_d}$,
indexed by $\alpha\in[r]^d$, are projective generators up to
finite sums and retracts. The maps $F_\alpha\to F_\beta$ have
a basis of permutations of positions followed by the inclusions
allowed by the flag order. Composition is composition of these
labeled permutations.
\end{lemma}
\begin{proof}
Dualize the degree-$d$ coefficient coalgebra of the monoid
of upper block matrices. Denote the resulting finite-dimensional
algebra by $A_N$. Polynomial matrix coefficients are determined
on the group by density. For a diagonal weight $\lambda$ of
total degree $d$, let $e_\lambda$ be its coefficient idempotent.
The projective $A_N e_\lambda$ represents the $\lambda$-weight
space functor. The column decomposition of the coordinate
algebra identifies it with
$\bigotimes_i\Sym^{\lambda_i}F_{j(i)}$, where column $i$
belongs to block $j(i)$. The dual basis consists of monomials
of column degrees $\lambda_i$, with row indices in $F_{j(i)}$.
In characteristic zero divided powers identify with symmetric
powers. Taking distinct columns realizes every $F_\alpha$.
Maps into another such tensor form the weight space for the
chosen distinct indices, giving the claimed basis. Each
$A_N e_\lambda$ is a retract of a tensor by symmetrization, and
$\sum_\lambda e_\lambda=1$ proves generation.

For use with derived categories $A_N$ has finite global
dimension. Group the idempotents by block totals. Nonzero
off-diagonal blocks of the algebra strictly move weight to
earlier blocks, as follows from row and column totals in
the monomial basis. Each diagonal algebra is a tensor product
of ordinary polynomial Schur algebras, semisimple in characteristic
zero by reductivity. Order the finite set of weights by a
linear extension. In the projective cover of a simple the
kernel has only strictly earlier weights, giving a finite
resolution by induction. The same argument works at arbitrary
positive widths.
\end{proof}

\paragraph{Labeled tuples.}
Let $\mathcal W_P(J)$ be the category of triples $(I,\lambda,\alpha)$
where $I$ is a finite set of positions, $\lambda:I\to J$ assigns
labels and $\alpha:I\to[r]$ assigns thresholds. A morphism to
$(I',\lambda',\alpha')$ is a bijection $w:I\to I'$ satisfying
\[
  \lambda'w=\lambda,\qquad
  \alpha_i\le\alpha'_{w(i)}\quad(i\in I).
\]
It acts on tensors by permuting positions and then including the
corresponding partial spaces. Write $\mathcal U_P(J)$ for the
category of perfect right modules over the $k$-linearization of
$\mathcal W_P(J)$. The covariant Yoneda embedding presents it
as the closure of the representables under shifts, finite sums,
cones and retracts.

\begin{lemma}[Exact extension from tuples]\label[lemma]{s:lem:tuples}
For a stable idempotent-complete $k$-linear category $\mathcal T$,
restriction along Yoneda gives an equivalence
\[
 \Fun_k^{\rm ex}(\mathcal U_P(J),\mathcal T)
 \simeq \Fun(\mathcal W_P(J),\mathcal T).
\]
It is natural in the label set and also applies separately in
each variable of a multiexact functor.
\end{lemma}
\begin{proof}
The linearization takes the free $k$-module on each morphism set.
Thus a diagram specifies a linear functor on the representables.
The universal property of perfect modules extends it to an exact
functor, including transformations and their higher homotopies.
The construction respects relabeling. Iterating the equivalence
with exact functor categories as targets gives the last assertion,
since exactness is pointwise.
\end{proof}

There are two realizations of these tuples. The first sends
$(I,\lambda,\alpha)$ to $\FF^P_I(\alpha,-)$ at the given geometric
dimensions $n_h$, restricting the action along $W_F^J\to W_F^I$
via $\lambda$. Relabeling the grid commutes with enlargement of
thresholds, including the homotopies for composition. This gives
a diagram on $\mathcal W_P(J)$. A map $a:J\to J'$ replaces
$\lambda$ by $a\lambda$, so the comparison is restriction of
independent actions along the composite, also for insertion of
an unused label. By \Cref{s:lem:tuples} we obtain exact functors
$\Phi_J$ on $\mathcal U_P(J)$, functorially in $J$.

The second realization takes values in representations,
\[
 \tau_J:\mathcal U_P(J)\longrightarrow\Pol(\widehat P^{\,J}),
 \qquad
 (I,\lambda,\alpha)\longmapsto
   \boxtimes_{j\in J}\bigotimes_{i\in\lambda^{-1}(j)}F_{\alpha_i}.
\]
The $F_h$ have dimensions $\sum_{i\le h}n_i$.
Disjoint union of positions realizes tensor product, and relabeling
tensors the factors with a common new label. These are identities
of diagrams of tuples and hence of exact functors. For a product
of groups take one tuple in each factor and require bijections to
preserve the factor.

\begin{lemma}[Localization in a fixed multidegree]\label[lemma]{s:lem:widths}
The functor $\tau_J$ is a Verdier localization. In multidegree
$(d_j)_{j\in J}$ with $d=\sum_j d_j$, realize the tuples in
auxiliary widths $N_h\ge\max(d,n_h)$. The kernel in this degree
is thickly generated by the simple modules for which a partition
in some block $h$ at some label has more than $n_h$ rows.
\end{lemma}
\begin{proof}
The source and target of $\tau_J$ are sums over multidegrees
$(d_j)_{j\in J}$ with $d_j=|\lambda^{-1}(j)|$. On the polynomial
side this is the decomposition under the scalar torus in each
factor. By \Cref{s:lem:poly},
realizing the tuples in the auxiliary widths identifies the
summand of $\mathcal U_P(J)$ with the bounded derived category
of polynomial modules of that multidegree. The
representables go to projectives with the prescribed basis of
maps and with no higher extensions, and they generate by the
finite global dimension proved there. For several labels one
uses the tensor product of the corresponding finite-dimensional
algebras. The same triangular argument with the tuple of block
totals proves finite global dimension for this product.

Write $A_N$ and $A_n$ for these algebras in the two dimensions.
In each block choose $n_h$ coordinates and let $e$ be the sum
of weight idempotents supported on the chosen coordinates at
all labels. Then $eA_Ne=A_n$, since the corner retains
the dual monomials whose row and column indices are chosen.
In multiplication the contracted indices are chosen as well,
by the intervening idempotent. The functor $Z\mapsto eZ$ takes
each tensor in the larger widths to its counterpart in the
prescribed widths, with the same permutation and inclusion maps.
This uses nonnegativity of all diagonal weights. A tensor has
weight zero on the omitted coordinates exactly when each tensor
factor has weight zero there. Thus this functor identifies
with $\tau_J$ on the specified summand.

The functor $e(-)$ is exact and has fully faithful right adjoint
$\RHom_{A_n}(eA_N,-)$. This adjoint is bounded on
finite-dimensional modules by finite global dimension, and
cutting its value by $e$ gives
$\RHom_{A_n}(eA_Ne,-)\simeq\id$. Hence $\tau_J$ is a Verdier
localization. By exactness and finite length its kernel is
thickly generated by the simple modules killed by $e$.
The unipotent radical acts trivially on a simple module, since
its invariants are nonzero and stable under the full group.
Thus the simples are exterior tensor products, over the labels
and graded blocks, of Schur modules on those blocks. The
idempotent $e$ evaluates each Schur module on the smaller
block, so a simple is killed precisely when a partition in
some block $h$ has more than $n_h$ rows.
\end{proof}

\begin{proposition}[Polynomial coefficients]\label[proposition]{s:prop:poly}
For finite sets $J$ the grids define, functorially in $J$,
exact functors
\[
 \Pol(\widehat P^{\,J})\longrightarrow
 \Fun^L_k(\CC_G,\CC_M^{\mathrm B W_F^J}).
\]
The superscript denotes continuous actions on the values of
the functors as in \Cref{s:lem:Weil}. For $a:J\to J'$ the
comparison identifies
restriction of the action along $W_F^{J'}\to W_F^J$ with restriction
of the coefficient along $\widehat P^{\,J'}\to\widehat P^{\,J}$.
The following comparisons hold naturally in the polynomial
coefficients.
\begin{enumerate}
\item An additional factor restricted from $\widehat G$ acts on
the input. For the remaining coefficient equal to the unit this
gives the ordinary group operation followed by $K_P$.
\item Restriction from $\widehat Q$ gives the operation for $Q$
followed by $K_R$.
\item An additional factor pulled back from $\widehat M$ along
the quotient acts on the output. For the remaining coefficient
equal to the unit this gives the ordinary Levi operation applied
to $K_P$.
\end{enumerate}
The comparisons in (2) and (3) each commute with the extra
group action in (1).
\end{proposition}
\begin{proof}
We first show that $\Phi_J$ kills the kernel of $\tau_J$ described in
\Cref{s:lem:widths}.
Put $F_0=0$. For each graded block use the following projective
resolution in polynomial degree one
\[
 [\,F_{h-1}\longrightarrow F_h\,]\longrightarrow F_h/F_{h-1},
 \qquad F_h\text{ in cohomological degree }0 .
\]
Given $\beta:I\to[r]$, tensor the resolutions of the corresponding
graded blocks. In the auxiliary widths the total complex is a
projective resolution since every term is a sum of
tensors $F_\alpha$. Under $\Phi_J$ it becomes
$\gr_\beta\FF_I^P(-,X)$ with Weil action restricted via
$\lambda$. In this identification the permutation symmetry
is the one on the total cofiber. For example interchanging
two factors in cohomological degree $-1$ introduces a minus
sign in the total complex, just as interchanging two suspended
factors in the cofiber. Equivalently the tensor of the cofibers
is naturally the total cofiber of the tensor cube, with its
permutation action.

Taking $B=C=\varnothing$ in \Cref{s:lem:marked} identifies this
cofiber with $T^M_\beta K_P X$ equivariantly for
$\prod_{h,j}\Sg_{\beta^{-1}(h)\cap\lambda^{-1}(j)}$. A simple
is obtained by applying the corresponding Young idempotents
to the tensor of graded blocks. On $T^M_\beta$ this applies
those same idempotents to the Levi representations of dimensions $n_h$,
by the tensor and permutation compatibilities of Satake
\cite[\S\S VI.9 and IX.2]{FS}. A column of length $>n_h$
antisymmetrizes to zero in block $h$. This proves that
$\Phi_J$ annihilates every generator of the kernel, and
therefore factors through $\tau_J$.

This also proves functoriality of the descended functors. For
a label map $a:J\to J'$ the comparison on the two realizations
of tuples already gives the comparison after precomposition by
$\tau_J$. Precomposition along a localization is fully faithful
on exact functor categories. For a string of label maps the
same argument applies starting at its first object, so the
comparison and all its composition data descend.

Let $\Phi_P$ denote the descended operation, suppressing the
label sets. We can use separate labels for each variable and
then restrict to a common set.

\paragraph{(1) A factor from the group.}
On tuples the first comparison reads
\[
 \Phi_P(B\otimes p_P^*V,X)\simeq \Phi_P(B,T^G_V X).
\]
The tuple for $V$ uses only the full space $F_r$ when restricted
to $\widehat P$, and its permutations are the relabelings of
the unrestricted positions in \Cref{s:lem:tail}. For $B=\OO$
the largest threshold gives $K_PT^G_V X$ by \Cref{s:cor:largest}.

\paragraph{(2) A coarser flag.}
A partial space of the coarser flag with index $h$ becomes the
fine partial space indexed by $u(h)$ in \Cref{s:lem:coarse}.
The same holds for the inclusion maps, so that lemma supplies
$\Phi_P(i^*B,X)\simeq K_R\Phi_Q(B,X)$ on the category of tuples,
including the square for adjoining unrestricted positions.

\paragraph{(3) A factor from the Levi.}
The tuple for a Levi representation $U$ pulls back to a tensor of
graded blocks. In $\mathcal U_P(J)$ we use the two-term complexes
above for those factors and concatenate with the varying parabolic
tuple $B$. Under $\tau_J$ their total cofiber is $q_P^*U\otimes B$.
Under $\Phi_J$ it is the left side of \eqref{s:eq:marked} with
$C=\varnothing$, giving
\[
 \Phi_P(q_P^*U\otimes B,X)\simeq T^M_U\Phi_P(B,X).
\]
Morphisms of Levi tuples permute positions in each factor and label.
The equivariance in \Cref{s:lem:marked} is for the entire
product of the permutation groups of the blocks before any
restriction via $\lambda$. After identifying labels
the same map also respects the new permutations allowed by
the common label. The comparison is natural for every map
of the middle tuple, and adding unrestricted positions gives
the square proved in that lemma.

By \Cref{s:lem:tuples}, the transformations on pairs or triples
of tuple categories extend to multiexact functors on the respective
categories of perfect modules. Both sides of
each comparison factor through $\tau_J$ in the respective
variables, by the preceding descent and the representation
descriptions of the concatenations, restrictions and cofibers.
Fully faithful precomposition in each variable gives the
comparisons and the squares on the quotient categories.
\end{proof}

\section{From the Weil actions to the parameter stack}\label{s:sec:wein}

To pass from the independent Weil actions to coefficients on
the parameter stack we need the analogue of
\cite[Theorem X.1.1]{FS} for a linear functor and a possibly
nonreductive group. The proof of \cite[Lemma X.1.2]{FS} uses
semisimplicity for a filtered limit of reductive groups.
The connected source of our mapping stack lets us keep one
copy of the algebraic group throughout the filtered limit.

\begin{lemma}[Evaluation on a connected classifying space]\label[lemma]{s:lem:map}
Let $H$ be an affine algebraic group over $k$ and $\Gamma$ a
discrete group. For a $k$-linear stable idempotent-complete
target $\mathcal T$, evaluation induces an equivalence between
the category of exact linear functors
\[
   \Perf(\Map(\mathrm B\Gamma,\mathrm B H))\longrightarrow\mathcal T
\]
and the category of systems of exact linear functors
$F_J:\Perf(\mathrm B H^J)\to\mathcal T^{(\mathrm B\Gamma)^J}$ for finite sets $J$.
For $a:J\to J'$ the system includes coherent identifications
\[
 F_{J'}\circ a_*\simeq (a^\Delta)^*\circ F_J ,
\]
where $a_*$ is pullback along $\mathrm B H^{J'}\to \mathrm B H^J$ and
$a^\Delta:(\mathrm B\Gamma)^{J'}\to(\mathrm B\Gamma)^J$ is precomposition
with $a$. Neither the functors nor their transformations
are required to be monoidal.
\end{lemma}
\begin{proof}
We apply Yoneda to finite sets, pass to finite simplicial sets
by realization, and then exhaust the nerve of $\Gamma$ by finite
subcomplexes sharing its vertex.

Write $S$ temporarily in place of $\mathrm B\Gamma$ and set
$C(J)=\Perf(\mathrm B H^J)$. A point of $S^J$ is a map of spaces
$J\to S$, hence gives an evaluation
$\Map(S,\mathrm B H)\to \mathrm B H^J$. Pullback along these evaluations,
followed by the given linear functor, gives the system in the
statement.

\paragraph{Finite sets and their realizations.}
For a finite set $S$ a system amounts to a family of functors
$C(J)\to\mathcal T$ indexed by $\Hom(J,S)$, natural in $J$.
Evaluation at $\id_S$ recovers the functor on $C(S)$, and
precomposition with the maps $C(J)\to C(S)$ recovers the
system. This is Yoneda applied to the represented presheaf
$\Hom(-,S)$ and the presheaf
$J\mapsto\Fun_k^{\rm ex}(C(J),\mathcal T)$.

For general $S$ the same description uses the presheaf of
spaces $J\mapsto S^J$. Finite powers commute with sifted
colimits of spaces, and the category of compatible functors
out of these powers is a limit of functor categories.
Consequently systems send sifted colimits in $S$ to limits.
The argument applies also with $\Fun(K,\mathcal T)$ as target
for every simplicial set $K$, since exactness is pointwise.
This keeps transformations and their coherences.
We are reduced to showing that
\[
 C(S)=\Perf(\Map(S,\mathrm B H))
\]
is obtained from the $C(J)$ by the same realizations and
filtered colimits used to construct $S=\mathrm B\Gamma$ from finite
sets.

\paragraph{Finite cell attachments.}
In characteristic zero $\mathrm B H$ is a perfect stack by
\cite[Corollary 3.22]{BFN}. Perfect stacks are closed under
finite fiber products \cite[Proposition 3.24]{BFN}. For a
diagram $X_1\to Y\leftarrow X_2$ of such stacks there is a
natural equivalence
\begin{equation}\label{s:eq:perfbar}
 \Perf(X_1)\otimes_{\Perf(Y)}\Perf(X_2)
       \simeq\Perf(X_1\times_Y X_2).
\end{equation}
The small two-sided bar construction has in
degree $m$ the category $\Perf(X_1\times Y^m\times X_2)$ by
\cite[Proposition 4.6]{BFN}. Its structure functors are
pullbacks. Applying $\Ind$ gives the quasicoherent bar
construction. This commutes with realization by the universal
property of $\Ind$, since continuous exact functors out of
$\Ind(\mathcal A)$ are exact functors out of $\mathcal A$.
The comparison for the quasicoherent bar construction is
\cite[Theorem 4.7]{BFN}. Taking compacts now gives
\eqref{s:eq:perfbar}. This argument uses that pullback
preserves perfects and that on a perfect stack the perfects
coincide with the compacts.

The relative tensor product in \eqref{s:eq:perfbar} computes
the pushout of these commutative algebra objects in stable
idempotent-complete $k$-linear categories. It follows that
for a finite simplicial set $S$ the mapping stack is perfect
and $C(S)$ is the colimit of the constant diagram at
$\Perf(\mathrm B H)$ indexed by the space $|S|$, in commutative
algebra objects. This holds on a point, on the
empty set and on a simplex, and the mapping stack takes each
boundary attachment to a fiber product. This is also the
calculation underlying \cite[Corollary 4.12]{BFN}.
If $S_m$ is the finite set of $m$-simplices, this gives
\[
 C(S)\simeq\big|\, [m]\longmapsto C(S_m)\,\big|.
\]
Realization is sifted, so this equality still holds after
forgetting the monoidal structures, as in
\cite[Lemma X.1.2]{FS}.

\paragraph{A filtered union with one vertex.}
Take the ordinary nerve of $\Gamma$ and let $S_i$ run through
its finite simplicial subsets containing the vertex. They are
connected, are directed by union and exhaust the nerve.
Evaluation at the vertex makes each $\Map(S_i,\mathrm B H)$ affine
over the same $\mathrm B H$. To see this, pull back to the point of
$\mathrm B H$. The fiber at the trivial torsor is the functor of
pointed maps, equivalently the functor of maps of group
objects from $\Omega|S_i|$ to $H$. A simplicial free group
resolution of the loop group presents it as a sifted colimit
of finitely generated free groups, allowing filtered unions
in each degree. On a free group of rank $m$ the functor is
represented by $H^m$. Its limit is therefore derived affine.
This argument, as in the paragraph preceding
\cite[Theorem X.1.1]{FS}, requires only affineness of $H$.
Changing the trivialization gives the conjugation action.

Write $\Map(S_i,\mathrm B H)=\Spec_{\mathrm B H} A_i$. The same description
gives $\Map(\mathrm B\Gamma,\mathrm B H)=\Spec_{\mathrm B H} A$ with
$A=\colim_i A_i$ in commutative algebras of $\QC(\mathrm B H)$.
For either $A'=A_i$ or $A'=A$, the category of quasicoherent
complexes is the category of $A'$-modules in $\QC(\mathrm B H)$.
The modules $A'\otimes V$ for $V\in\Perf(\mathrm B H)$ are compact
generators by the free-forgetful adjunction, since the
forgetful functor is conservative and preserves colimits.
Their thick closure is the category of perfects. In one
direction these modules are pullbacks of perfects. In the
other direction every dualizable module is compact because
the unit $A'$ is compact. For $V,W\in\Perf(\mathrm B H)$ we have
\[
\begin{aligned}
 \colim_i\RHom_{A_i}(A_i\otimes V,A_i\otimes W)
  &\simeq \colim_i\RHom_{\mathrm B H}(V,A_i\otimes W)\\
  &\simeq \RHom_{\mathrm B H}(V,A\otimes W)\\
  &\simeq \RHom_A(A\otimes V,A\otimes W).
\end{aligned}
\]
By compactness of $V$ the middle arrow is an equivalence. The
functor $\colim_i C(S_i)\to C(\mathrm B\Gamma)$ is fully faithful
on generators, hence on finite cones and retracts, and its
image contains the generators. This proves the required
filtered colimit formula. Combining it with the realizations
and the finite-set calculation proves the lemma.
\end{proof}

\paragraph{Descent through wild inertia.}
Let $J_0$ be an open subgroup of wild inertia normal in $W_F$.
Take the discretized group
$\Gamma=W_{F,\iota}/J_0$ of \cite[Definition 3.1.15]{HM}.
The derived mapping stack of \Cref{s:lem:map} is the
corresponding parameter chart, also for $H=\widehat P$,
by \cite[Proposition 3.1.16, Theorem 3.2.6]{HM}. Use the
split form throughout. The charts are open and closed on
passing to a smaller $J_0$. The condition on the Levi
parameter forces the same wild condition on the parabolic
parameter. This can be checked at geometric points, since the
substacks are open and closed. In characteristic zero the
finite wild quotient has trivial image in the unipotent
radical when its Levi image is trivial. The condition on the
group parameter likewise forces the parabolic condition.

Project the output to the spectral summand of $\CC_M$
for this chart. This projection makes sense on continuous
Weil diagrams. In the decomposition of \cite[\S IX.5]{FS}
the condensed mapping complexes across distinct summands
vanish for compact sources by relative discreteness
\cite[Proposition IX.1.2]{FS}, and for arbitrary sources by writing them
as filtered colimits of compacts in their summands and taking
limits of the mapping complexes. The splitting therefore holds
with the condensed enrichment of \cite[Proposition IX.1.1]{FS}.

For a compact object in this summand, first take a possibly
finer normal level $J'\subset J_0$ given by \cite[Proposition IX.5.1]{FS}.
On the universal standard leg of each Levi factor at this
finer level the operator
\[
    1-\frac{1}{|J_0/J'|}\sum_{w\in J_0/J'} w
\]
vanishes over the specified level-$J_0$ chart. These elements
of wild inertia occur also in the discretized group. By the
evaluation description of the reductive spectral action
\cite[Theorem X.1.1]{FS}, the same projector vanishes on the leg
applied to the compact object. Hence the continuous action
descends through $J_0$ at each position by finite group
averaging. For the quotient map on classifying stacks the
counit from inflated invariants to the original
object is the inclusion of the image of the averaging
idempotent. This can be checked after trivializing the
quotient torsor, where it is the calculation for the finite
group $(J_0/J')^I$. The action descends with its higher
coherences. Inflation commutes with colimits, so the assertion
extends to arbitrary objects of the summand. Each underlying
Levi leg preserves both the summand and its complement by
commutativity of the spectral action. By the condensed splitting
above the same holds with its Weil action. The projection of
a term $T_\beta^M K_P X$ is therefore $T_\beta^M$ applied to
the projection of $K_P X$. Every projected grade
factors through the specified wild quotient, regardless of the
support of $X$.

Inflation for continuous actions is fully faithful with stable
image by the proof of \cite[Proposition IX.5.1]{FS}. For the subsequent
passage to discrete quotients compare \cite[4.3.6 and proof of
4.5.8]{HM}. The finite filtrations place the entire projected
diagrams in the image of inflation. We descend the continuous
actions through the quotient before restricting to $\Gamma$.
At a smaller
wild subgroup, projecting back gives the old diagrams by
full faithfulness, including the comparisons.

\section{Localization at the determinant}\label{s:sec:det}

Continue at one wild level. For $H=\widehat P,\widehat G,
\widehat M,\widehat Q$ write $\mathcal P^+_H$ for the
polynomial version of the colimit of \Cref{s:lem:map}.
Explicitly, in each finite one-vertex subcomplex of the
nerve, realize the categories $\Pol(H^{J_m})$ for
the finite sets $J_m$ of simplices in degree $m$, then
take the filtered colimit. Use symmetric monoidal stable
idempotent-complete categories. All the indexing colimits
are sifted, so their underlying stable categories have
the indicated colimits as well. Applying the linear
description in that lemma to the polynomial categories
gives functors out of $\mathcal P_H^+$ from the corresponding
systems of Weil functors. This uses just Yoneda for finite
sets and the colimit description. The same procedure works
in several variables. For a product of groups the positive
category is the tensor product of the positive categories.
This holds degreewise by the polynomial projectives, and the
diagonal in a sifted indexing category is final. Adjoining
positions, taking tensor products of coefficients and pulling
back along the inclusions and Levi quotients in the flag
diagram therefore agree with the corresponding rules on tuples.

\begin{lemma}[The telescope of determinant twists]\label[lemma]{s:lem:telescope}
Let $\mathcal A$ be one of the polynomial categories or its
realization, and let $D$ be its determinant object. The underlying
stable category of $\mathcal A[D^{-1}]$ is the idempotent
completion of the telescope
\[
 \mathcal A\xrightarrow{-\otimes D}\mathcal A
     \xrightarrow{-\otimes D}\mathcal A\longrightarrow\cdots.
\]
For a finite list of determinants one can take $D$ to be their
product.
\end{lemma}
\begin{proof}
For $L=\mathbb N$ or $\mathbb Z$ put
$\mathcal G_L=\bigoplus_{a\in L}\Perf(k)$ with the tensor
product adding the indices. We use finite support. Writing
$k_a$ for the unit in grading $a$, the rule $k_a\mapsto D^a$
defines a symmetric monoidal functor
$\mathcal G_{\mathbb N}\to\mathcal A$. Permutations of tensor
powers of the line in cohomological degree zero act with the
ordinary trivial symmetry, and realization preserves this
coherent identification. We have
\[
 \mathcal A[D^{-1}]\simeq
 \mathcal A\otimes_{\mathcal G_{\mathbb N}}\mathcal G_{\mathbb Z}.
\]
To verify the universal property, a symmetric monoidal exact
linear functor from $\mathcal G_L$ is specified by the images
of $k_a$ with their coherent multiplication and symmetry.
These are maps of commutative monoid spaces from $L$ to the
space of objects and equivalences of the target, with tensor
product. If $D$ becomes invertible, the map on $\mathbb N$
lands in the grouplike subspace of invertible objects. It
extends uniquely up to contractible choice along the group
completion $\mathbb N\to\mathbb Z$. This group completion
is discrete since $\mathrm B\mathbb N\simeq \mathrm B\mathbb Z$, as one sees
by dividing the contractible nerve of the ordered set
$(\mathbb Z,\le)$ by translations. The pushout property of the
relative tensor product now gives the displayed equivalence.

As a module over $\mathcal G_{\mathbb N}$, the category
$\mathcal G_{\mathbb Z}$ is the colimit of copies of
$\mathcal G_{\mathbb N}$ with transition $-\otimes k_1$.
Stage $j$ identifies with the summands of degrees
$\ge-j$ by $k_a\mapsto k_{a-j}$. This union contains every
object of finite support with all its maps. Taking the relative
tensor product preserves colimits, giving the stated telescope.
By symmetry, inverting a product inverts each factor.
\end{proof}

\begin{lemma}[Inverting the determinant]\label[lemma]{s:lem:loc}
Let $D_H$ be the product of the block determinants of $H$,
evaluated at the vertex. Then
\begin{equation}\label{s:eq:loc}
  \mathcal P_H^+[D_H^{-1}]
       \simeq\Perf(\Map(\mathrm B\Gamma,\mathrm B H)).
\end{equation}
\end{lemma}
\begin{proof}
For a finite set $J$ first invert the determinants at its labels.
Each rational representation becomes polynomial after these twists, by localization
of the matrix coordinate ring at the determinants.
The assertion holds also for bounded complexes. All terms
of a finite diagram of complexes, their maps and homotopies,
and any finitely many quasi-isomorphisms used in its
description admit a common twist. Polynomial complexes are
a full subcategory at the level of complexes and twisting
reflects quasi-isomorphisms. The filtered colimit on
bounded complexes, followed by inversion of quasi-isomorphisms,
gives the bounded derived category of rational representations.
Equivalently the localization by the marked quasi-isomorphisms
commutes with these colimits by its universal property.

This bounded derived category identifies with $\Perf(\mathrm B H^J)$.
The heart consists of finite-dimensional rational representations.
These compute the same Yoneda extensions as all rational representations. A finite extension between finite ends can be
replaced by a finite-dimensional one by taking finite-dimensional
subrepresentations containing finitely many lifts, starting
at the quotient end. Apply the same enlargement to diagrams
of extensions witnessing equivalence. Equivalently use that
rational representations are the Ind-category of their
finite-dimensional subcategory. Derived invariants are
computed by rational group cohomology, via the cofree
resolution, and the corresponding complexes on the
classifying stack are the usual descent complexes. Truncation
then gives the identification on bounded objects with
finite-dimensional cohomology, which are the perfects by
pullback to the point.

Under realization the determinant at any simplex is equivalent
to the determinant at the vertex by a vertex map. By
\Cref{s:lem:telescope}, a monoidal functor out of the polynomial
colimit inverting $D_H$ therefore inverts every line used in the
finite-set calculation. Applying that calculation and
\Cref{s:lem:map} proves \eqref{s:eq:loc}. For a block of size
$m$ the determinant comes from the $m$-th exterior power in the
auxiliary widths. It becomes a line after truncation. The exterior
power of the auxiliary size would vanish if that size exceeded $m$.
\end{proof}

Write $e_K^H$ for projection to the chosen chart $K$ for
$H=G,M$ and $\iota_H$ for the functor from
$\mathcal P^+_{\widehat H}$ to the right side of
\eqref{s:eq:loc}. We regard its values as coefficients on
the whole parameter stack by extension by zero.
Write $\E_P^+(B,X)$ for the realization of the polynomial
operation of \Cref{s:prop:poly} after projection by $e_K^M$.
Then $\E_P^+(\OO,X)=e_K^M K_P X$. We also write $p_P^*$,
$q_P^*$ for the maps of positive categories.

\begin{lemma}[Comparisons before localization]\label[lemma]{s:lem:positive}
For positive coefficients $A,B,V$ there are equivalences
\begin{align}
 \E_P^+(B\otimes q_P^*A,X)
   &\simeq T^M_{\iota_M A}\E_P^+(B,X),\label{s:eq:positive-M}\\
 \E_P^+(B\otimes p_P^*V,X)
   &\simeq \E_P^+(B,T^G_{\iota_G V} X)
                 \qquad (X=e_K^G X).\label{s:eq:positive-G}
\end{align}
Each is natural in both coefficients and in $X$ in the indicated
range. The comparisons respect the square for appending an
unrestricted factor.
\end{lemma}
\begin{proof}
On the systems of \Cref{s:lem:map}, use separate labels
$J,J'$ for $B$ and $A$ or $V$ before
identifying any of them. In \eqref{s:eq:positive-M} the
inner operation is the $J$-diagram with output projected
to $e_K^M$. We may project there since the Levi legs
commute with the projection. Its $J$-action descends through
$(W_F/J_0)^J$ by \Cref{s:sec:wein}. Apply the Levi
correspondence over the classifying stack of this quotient.
By \eqref{s:eq:aux} its restriction to $\Gamma^J$ applies
the Levi correspondence to the diagram pointwise. The
$J'$-action of the latter descends on the projected inputs.
After trivializing the auxiliary torsor this is the
single assertion about Levi legs proved above, and full
faithfulness of inflation lifts the descent data. Restricting
also to $\Gamma^{J'}$ gives the composition of the two discrete
diagrams. In \eqref{s:eq:positive-G} the inner operation is the
ordinary $J'$-diagram on $X$. The hypothesis on $X$ gives its
descent. We apply the projected diagram of chain integrals to
it in the same way, using \eqref{s:eq:aux} before projection
and then the splitting of the category of actions.

For the reductive factors the discrete diagrams are the
restrictions of $T^H_{\iota_H(-)}$ to the finite sets of
labels by \cite[Theorem X.1.1 and Corollary X.1.3]{FS}, first
on compact inputs and then by continuity. The two comparisons
of \Cref{s:prop:poly} thus identify the systems of the two
sides, including the maps for changes of labels. Realization
in both variables gives \eqref{s:eq:positive-M} and
\eqref{s:eq:positive-G}, since composition of the continuous
functors is exact in each variable. This also identifies the
square for appending an unrestricted factor and accounts for
the maps in the realized categories arising from Weil transport.
\end{proof}

Write $D_G,D_M,D_Q,D_P$ for the determinant lines at the
vertex, so $p_P^*D_G=q_P^*D_M=D_P$.

\begin{lemma}[The determinant on the input]\label[lemma]{s:lem:last}
For every positive $B$, there is a natural comparison
\begin{equation}\label{s:eq:last}
   \E_P^+(B D_P,X)\simeq\E_P^+(B,T^G_{D_G}X)
                 \qquad (X\in\CC_G).
\end{equation}
It commutes with \eqref{s:eq:positive-M} and extends the
polynomial operation to a functor $\E_P$ on the fixed wild chart
that is continuous in each variable.
\end{lemma}
\begin{proof}
The functor $T^G_{D_G}$ acts on the whole category. We take
one extra label for the determinant in \Cref{s:prop:poly}
and forget its Weil action before descending the remaining
actions. This is evaluation at the vertex in that variable.
The extra leg then acts by the ordinary determinant functor
on the input, an equivalence. Only the $B$-labels remain,
so projection on the output suffices for their descent.
The same argument with the square of \Cref{s:prop:poly}
shows that \eqref{s:eq:last} commutes with
\eqref{s:eq:positive-M} for all $X$.

At stage $j$ of the telescope in \Cref{s:lem:telescope}
define the functor by
\[
       B\longmapsto
          \bigl(X\longmapsto\E_P^+(B,T^G_{D_G^{-j}}X)\bigr).
\]
The comparison \eqref{s:eq:last} gives the transition. An
$\mathbb N$-indexed sequence is free on its consecutive
edges, so the consecutive transitions suffice. A comparison
extends once we have a commuting square at each transition.
The compatibility with adjoining unrestricted factors holds
before descent for the entire middle diagram by \Cref{s:lem:append}.
Ind-extension from the compact perfects of the chart
now gives $\E_P$ with continuous coefficients. Its
automorphic input remains continuous, since all finite
limits, cofibers and colimits of the operations in use
preserve this property.
\end{proof}

\begin{lemma}[A fixed Levi representation]\label[lemma]{s:lem:fixed}
On the fixed wild chart, for each finite-dimensional representation
$U$ of $\widehat M$ evaluated at the vertex there is an equivalence
\begin{equation}\label{s:eq:fixed}
 \E_P(B\otimes q_P^*U,X)\simeq T^M_U\,\E_P(B,X)
\end{equation}
natural in $B$ and $X$.
\end{lemma}
\begin{proof}
Suppose $U$ is polynomial. At stage $j$ use
\eqref{s:eq:positive-M} with $T^G_{D_G^{-j}}X$ as input.
The square for the transitions is the square for unrestricted
positions in \Cref{s:lem:marked}
followed by the group determinant projector. Abbreviate the
positive operation by $F$ and write $u=q_P^*U$, $T=T^G_{D_G}$
and $L=T^M_U$.
If $a_B:F(BD_P)\to F(B)T$ and $b_B:F(uB)\to LF(B)$
are the positive comparisons, the required homotopy is
\[
             (b_B T)a_{uB}\simeq (L a_B)b_{BD_P}.
\]
It is the square included in the mapping complex before
the average, with the unrestricted block projected to the
determinant at the vertex. This vertex is used by degeneracy
throughout the realization. The maps $b_B T^{-j}$
together with this homotopy give a map of telescopes. The assertion
extends to all $B$ by continuity.

To treat negative powers, apply \eqref{s:eq:fixed} to the
polynomial representation $U=D_M^a$ with $a\ge0$
and middle object $B\otimes q_P^*D_M^{-a}$. Invert
$T^M_{D_M^a}$ to get \eqref{s:eq:fixed} for $D_M^{-a}$.
For rational $U$, choose $a$ so that $U D_M^a$ is polynomial,
apply the polynomial comparison to it with that same
middle object, and then use the inverse comparison just
obtained. Each comparison is natural in the varying middle
object.
\end{proof}

\begin{lemma}[Finite diagrams of Levi coefficients]\label[lemma]{s:lem:finite}
Let $A$ vary in a given finite diagram of perfect complexes on
the Levi chart. There is an equivalence of diagrams, natural in $X$,
\begin{equation}\label{s:eq:finite}
          \E_P(q_P^*A,X)\simeq T_A^M K_P X.
\end{equation}
On the right $K_P X$ carries its projection to the given chart.
\end{lemma}
\begin{proof}
The diagram lifts to one polynomial stage in \eqref{s:eq:loc},
so write $A=A_+ D_M^{-a}$ with one $a$ for the whole diagram.
For this lift, note that the filtered
colimit of idempotent-complete stable categories here
is already idempotent complete. Any homotopy-category
projector descends to a stage since its equation is
finite data, and then splits there. Mapping from a
finite simplicial set commutes with filtered colimits
of categories, so that all given arrows and higher
simplices may be lifted together. With any such lift we obtain
\[
 \E_P(q_P^*A,X)
   \simeq T^M_{D_M^{-a}}\E_P(q_P^*A_+,X)
   \simeq T^M_{D_M^{-a}}T^M_{A_+}K_P X
   \simeq T_A^M K_P X .
\]
The first comparison uses \eqref{s:eq:fixed} in the varying
middle object. The second is \eqref{s:eq:positive-M} with
$B=\OO$, and the last uses the monoidal spectral action
on the Levi. All three comparisons respect the given diagram
and are natural in $X$.
\end{proof}

\begin{lemma}[Support and change of wild level]\label[lemma]{s:lem:support}
Let a fine level $K$ contain a coarse level $H$ as a
clopen subchart. Write $e^M,e^P,e^G$ for the coarse projectors
inside the fine ones $e_K^M,e_K^P,e_K^G$, and $\E_P^K$ for the
operation at level $K$. For every $X\in\CC_G$ and every
coefficient $D$ on the fine chart,
\[
 e^M\E_P^K(D,X)\simeq \E_P^K(e^PD,X)
                  \simeq \E_P^H(D|_H,X).
\]
These comparisons compose for nested levels and yield a continuous
operation $\E_P$ on the union with \eqref{s:eq:fixed} and
\eqref{s:eq:finite} on each chart.
\end{lemma}
\begin{proof}
For the first isomorphism we rule out both
off-diagonal functors. Test on $D=q_P^*U$ for representations
of the dual Levi. Since $e^P=q_P^*e^M$, apply
\eqref{s:eq:finite} to $e^M U$ and $(e_K^M-e^M)U$ separately.
The resulting objects lie respectively on the coarse output
and its complement. Such $D$ generate, since
the framed parameter chart is derived affine, free modules
on perfects generate as in \Cref{s:lem:map}, and finite
parabolic representations have filtrations by Levi
representations. Exactness and continuity give the two
vanishings on the entire category. The natural comparison
is now given by splitting the idempotents. The off-diagonal
pieces are zero functors with contractible spaces of choices
of zero identifications.

For the second isomorphism project the positive grids,
including all maps, down to the coarse level. Inflation and
projection agree there by \Cref{s:sec:wein}. Restriction
on coefficients is pullback along the clopen inclusion
by functoriality in the discrete quotient. The determinant
transition uses the same vertex at both levels, so these
comparisons pass to the telescope. For three nested levels
the comparisons compose, since the inflation functors are
fully faithful and the coefficient restrictions are pullbacks
along the successive inclusions. We can now sum the operations
on disjoint clopen pieces. For instance, partition by the
kernel of the action of wild inertia on the standard
representation. Inside a given chart only finitely many such
kernels occur, as they come from subgroups of the finite
wild quotient. Each piece is clopen there by taking
differences of the subcharts on which the kernel contains a
specified normal subgroup. It lies in the chart for its own
kernel. This defines $\E_P$ with the stated support and
with \eqref{s:eq:fixed} and \eqref{s:eq:finite} on every fixed
chart. For the finite comparison take a single chart
containing all the supports, restricting on the output
by these canonical splittings.
\end{proof}

\begin{lemma}[Group coefficients and coarser flags]\label[lemma]{s:lem:ordinary}
For $V\in\QC(\Par_G)$, $B\in\QC(\Par_Q)$ and $X\in\CC_G$ we
have natural equivalences
\begin{align}
 \E_P(p_P^*V,X)&\simeq K_P T^G_V X,\label{s:eq:full}\\
 \E_P(i^*B,X)&\simeq K_R\,\E_Q(B,X).\label{s:eq:coarse}
\end{align}
\end{lemma}
\begin{proof}
First suppose $X=e_K^G X$. In \eqref{s:eq:positive-G}
take $B=\OO$ and replace $X$ by $T^G_{D_G^{-j}}X$. The
determinant preserves the given summand. At stage $j$ this
identifies the two sides of
\begin{equation}\label{s:eq:bounded}
 \E_P^K(p_P^*V,X)\simeq e_K^M K_P T^G_V X
            \qquad (V\in\Perf(K_G)),
\end{equation}
where $K_G$ denotes the chosen chart of $\Par_G$ and
$V=\iota_G(V_+)D_G^{-j}$ for a positive coefficient $V_+$.
To check the transition on the left, the map for
$p_P^*V_+\otimes D_P$ first separates the last unrestricted
block and then uses the largest threshold for $p_P^*V_+$.
The alternative separates both blocks together before applying
the ordinary group operation. Regrouping as in \Cref{s:lem:tail}
identifies these maps, with the determinant projector on the
last block. On the right this gives the tensor constraint
of the group action. We obtain an
equivalence on the telescope, natural in every perfect
coefficient, and by continuity on $\QC(K_G)$.

Let $H\subset K$ be a coarse subchart as above. The pullback
of $e^G$ is $e^P$, since the standard representation detects
the wild kernel. For $V=e^G$, \Cref{s:lem:support} and
the empty tuple give
\[
          e_K^M K_P(e^G X)\simeq e^M K_P X
                  \qquad(X=e_K^G X).
\]
If $X=e^G X$, its image under $K_P$ has zero projection to
every $e_K^M-e^M$ as $K$ increases. These projections exhaust
the complement of $H$. If $e^G X=0$ and $X$ has bounded
wild level, choose a common finer $K$ to get $e^M K_P X=0$.
The same holds for arbitrary $X$ in the complement by
continuity. This proves $K_P e^G\simeq e^M K_P$ by splitting
the two idempotents. Moreover $\E_P^H(D,X)=0$ when $e^G X=0$.
For $D=q_P^*U$ this follows from \eqref{s:eq:finite}, and
the general case follows by generation. We may therefore
apply \eqref{s:eq:bounded} on each disjoint piece of the
partition by wild kernels, projecting the input to the
same piece. Taking sums proves \eqref{s:eq:full}.

Apply $K_P e^G\simeq e^M K_P$ also to the parabolic $R$ of $L$.
Projecting $K_R\Phi_Q$ on the output is then
equivalent to projecting $\Phi_Q$ before applying $K_R$,
also with the continuous Weil actions by the condensed
splitting. The second comparison of \Cref{s:prop:poly} now
passes to the positive categories, since \eqref{s:eq:aux}
for $K_R$ identifies the right side on the discrete systems
with pointwise application of $K_R$. The pullback of $D_Q$
is $D_P$. The square for the last unrestricted block in
\Cref{s:lem:coarse}, evaluated on the determinant at the
vertex, identifies the two transitions \eqref{s:eq:last}.
This proves \eqref{s:eq:coarse} on the telescope and hence
by continuity and the same disjoint decomposition on all
coefficients.
\end{proof}

\section{Left adjoints and the four identities}\label{s:sec:mate}

\begin{proof}[Proof of \Cref{s:th:main}]
For a perfect $D$ of quasicompact support set
\[
              \KK_P(D)={}^{\ell}\!\big(\E_P(D^\vee,-)\big),
\]
where the superscript denotes the left adjoint and the
dual is for the ordinary tensor product of perfects.
Existence of the adjoints can be checked on generators.
On a wild chart the pullbacks of finite-dimensional Levi
representations generate the perfect category as a thick
subcategory. The framed chart is derived affine over
$\mathrm B\widehat P$, so the free modules in \Cref{s:lem:map}
generate, and the unipotent radical acts trivially on all
simple subquotients of finite-dimensional representations.
For Levi pullbacks, existence follows from \eqref{s:eq:finite},
spectral duality for perfects and $\Eis_P\dashv K_P$. Functors
admitting a left adjoint are closed under finite cones and retracts.
Passing to the \emph{mate} of a map, its transpose under the
adjunctions, reverses its direction. The equivalence between the
category of right adjoints and the opposite of the category of
left adjoints takes diagrams to opposite diagrams. Dualizing the
coefficients first gives a covariant exact functor in $D$,
including its derived maps. We extend it by colimits.

Taking left adjoints in \eqref{s:eq:full} and \eqref{s:eq:coarse}
reverses the order of composition and gives \eqref{s:eq:p}
and \eqref{s:eq:i}. For \eqref{s:eq:u} we apply \eqref{s:eq:fixed}
with $U^\vee$, keeping naturality in the varying $D^\vee$.
For \eqref{s:eq:q} we dualize the given finite diagram, apply
\eqref{s:eq:finite} and take mates.

These comparisons hold on the support charts. Since the level
projectors are self-adjoint and the pullbacks preserve levels,
the unrestricted comparisons extend by sums. For the finite
comparison we take a common level containing the finitely many
support charts. On a clopen piece with Levi projector $e^M$,
the empty tuple gives $e^M K_P$, whose left adjoint is
$\Eis_P e^M$. Summing over the pieces gives $\KK_P(\OO)=\Eis_P$,
also when the global unit has nonquasicompact support.

For a product of general linear groups take a separate set
of positions for each factor.
The operations use their exterior products, with the
same restrictions to shared Weil legs. The polynomial
projective and localization arguments above already
allow this product.
\end{proof}

\paragraph{Naturality in the coefficient.}
Let $D_1\to D_2$ be a morphism of perfect complexes on $\Par_P$.
For a fixed Levi representation $U$, \eqref{s:eq:u} gives a
commutative square
\[
\begin{array}{ccc}
 \KK_P(D_1\otimes q_P^*U)(X)&\longrightarrow&
 \KK_P(D_2\otimes q_P^*U)(X)\\
 \downarrow\scriptstyle\sim &&\downarrow\scriptstyle\sim\\
 \KK_P(D_1)(U\star X)&\longrightarrow&\KK_P(D_2)(U\star X).
\end{array}
\]
For the counit in \Cref{r:sec:arrow}, the square moves $U$ to
the input. For a coarser flag in \Cref{r:sec:ambient},
\eqref{s:eq:i} does the same for induction. On the group side
\eqref{s:eq:p} respects all tests at once. On the Levi side
\eqref{s:eq:q} respects finite diagrams. After applying Whittaker
coefficients we reconcile the latter comparisons by the central
unit calculation of \Cref{r:sec:units}.
\clearpage
\part{Whittaker coefficients of supercuspidal families}\label{part:two}
\section{Whittaker coefficients and the comparison morphism}\label{r:sec:arrow}

Fix $G=\GL_n$ and a standard upper parabolic $P$ with Levi
$M=\prod_{i=1}^r\GL_{n_i}$. For $P=G$ put $\KK_G(V)(X)=V\star X$. We say that
$X\in\CC_M$ has multidegree $\lambda=(\lambda_1,\ldots,\lambda_r)$ if it is
supported on the component of $\Bun_M$ with these geometric degrees. This
section constructs the comparison
\begin{equation}\label{r:1}
     p_{P*}q_P^*c_M(X)\longrightarrow c_G(\Eis_P X)
\end{equation}
on each finite diagram of perfect tests. We shall use a vanishing
criterion for the Whittaker coefficient to identify its source.
The passage to a natural transformation on all tests is made in
\Cref{n:prop:natural}.

The first use of induction on the rank is the passage from finite
diagrams to a natural comparison. For a general
linear group $H$, write $\Bas(\Par_H)^\mu$ for the weight $\mu$
part of the coherent basic subcategory of
\cite[Corollary 18.2.7]{BMK}. More explicitly, take the thick
subcategory generated by cuspidal coherent objects and by spectral
Eisenstein series of cuspidal coherent objects on proper Levi
subgroups in basic degrees with basic image in $H$, then take
central weight $\mu$. In the sign convention of \Cref{n:sec:degrees}
the weight attached to $b$ is $-\kappa(b)$. In particular a Levi
degree with basic image has equal slopes on its factors.

\begin{hypothesis}[Induction on the rank]\label[hypothesis]{n:hyp:rank}
Write $\mathrm H(n)$ for the conjunction of the following statements
for $G=\GL_n$ over $F$.
\begin{enumerate}
\item The map \eqref{r:1} is an equivalence for each standard parabolic.
\item The functor $c_G$ satisfies $C_F(G)$.
\item For each basic class $b$, the essential image under $c_G$ of
the compact objects supported on the stratum of $b$ is
$\Bas(\Par_G)^{-\kappa(b)}$.
\end{enumerate}
Write $\mathrm H(<n)$ for $\mathrm H(d)$ for every $1\le d<n$.
\end{hypothesis}

\subsection{Polygons}\label{n:sec:polygon}
Draw the Newton polygon of a stratum of $\Bun_{\GL_n}$ with \emph{increasing geometric
slopes}, starting at the origin. Order polygons with the same end point by
height. A basic stratum gives the chord, which lies above every other polygon.

\begin{lemma}[Polygon bound]\label[lemma]{n:lem:polygon}
Let $X=\boxtimes_iX_i$ with $X_i$ extended by zero from the basic stratum of
degree $s_i$ in $\GL_{n_i}$. Let $U$ be the path from the origin joining the
points $(n_1+\cdots+n_j,\ s_1+\cdots+s_j)$. Every stratum on which $\Eis_PX$ has
nonzero restriction has polygon at most $U$. Only finitely many strata occur.
\end{lemma}
\begin{proof}
We can allow an arbitrary complex on the product of the indicated
basic strata. The external products generate there, as one
sees by compact induction from products of compact open subgroups.
The assertion that a restriction vanishes is closed under colimits
and cones. Combine adjacent equal slopes by ordinary induction on
a basic stratum as in \Cref{n:sec:parabolic}. If all the remaining
slopes increase, then $\Eis_PX$ is the extension by zero from the stratum with
polygon $U$.

Otherwise choose an adjacent strict descent with slopes $\alpha>\beta$ and
widths $a,b$. Let $C$ be the chord of this part of $U$ and let $S$ be its
increasing rearrangement. The induction of these two blocks is the $\sharp$-extension from the stratum $S$. This $\sharp$-extension is supported on the open
of polygons $H\ge S$, since it factors through the $\sharp$-extension into this
open by composition of left adjoints. Thus $S\le H\le C\le U$ on
the chosen interval for every stratum $H$ that occurs. The new slopes
$\lambda_i$ lie in $[\beta,\alpha]$. Their denominators are at most
$a+b$, so only finitely many such strata occur. Filter by extensions
by zero from them and apply transitivity of $\Eis$. This replaces
the chosen part of $U$ by $H$ and can only decrease the path.
With $w_i$ the new widths, the sum of the squared slopes weighted
by their widths decreases by
\[
 a\alpha^2+b\beta^2-\sum_iw_i\lambda_i^2
 =\sum_i w_i(\lambda_i-\beta)(\alpha-\lambda_i)\ge0.
\]
Equality forces $H=S$. In this case the sum of the products of
widths over inverted pairs of blocks decreases by $ab$. Merging
equal slopes preserves both sums and decreases the number of blocks.
These three quantities in lexicographic order decrease at every step
and have only finitely many possible values, since the widths are
bounded by $n$ and the slopes remain between the original extremes.
The resulting filtration proves both assertions.
\end{proof}

\begin{lemma}[Restriction to the neutral stratum]\label[lemma]{n:lem:zerocut}
Let $X\in\CC_M$ have multidegree $\lambda$.
\begin{enumerate}
\item If $\Ht_G(\Eis_PX)\ne0$, then $\lambda_1+\cdots+\lambda_r=0$ and
$\lambda_1+\cdots+\lambda_j\ge0$ for all $j$.
\item If $\lambda=0$, there is an isomorphism
$\eta_P:\Ht_M(X)\simeq\Ht_G(\Eis_PX)$, natural in $X$ and compatible with
transitivity of induction.
\end{enumerate}
\end{lemma}
\begin{proof}
The sheaf $\Wh_G$ is supported on the neutral stratum, which is open. So
only the restriction of $\Eis_PX$ to this stratum matters. Filter $X$ by
extensions by zero from strata and refine $P$ to the slope Levi of each stratum.
This is possible for complexes by the open and closed triangles and continuity.
If some partial sum of $\lambda$ is negative, the path $U$ of
\Cref{n:lem:polygon} goes below the horizontal axis and the neutral stratum
does not occur. The total degree has to be zero. This proves (1).

Let $\lambda=0$. A nonbasic stratum in some factor has a strictly negative
initial slope, so $U$ again goes below the axis. Hence only the restriction of
$X$ to the neutral stratum of $M$ contributes, and there $\Eis_P$ is
normalized parabolic induction. The assertion is now Whittaker reciprocity for
parabolic induction. The Jacquet module of $\cInd\psi$ for the opposite
parabolic is the corresponding representation of $M(F)$ \cite{BH}. Transitivity
of these Jacquet modules, with compatible Whittaker data and Haar measures, gives
the last claim.
\end{proof}

\subsection{Components}\label{n:sec:components}
For the idempotents $e_s$ of the components of $\Par_G$ and $e_\tau$ of the
components of $\Par_M$ one has
\[
 p_P^*e_s=\bigoplus_{\tau\mapsto s}q_P^*e_\tau .
\]
The sum is finite since an inertial multiset has only finitely many distributions
into blocks. The identities \eqref{s:eq:q} and \eqref{s:eq:p} give
\begin{equation}\label{r:10}
 e_s\star\Eis_P X\simeq
 \bigoplus_{\tau\mapsto s}\Eis_P(e_\tau\star X).
\end{equation}
If $X=e_\tau\star X$, then $\KK_P(D)(X)$ depends only on
$D\otimes q_P^*e_\tau$ and belongs to the component $s$ under $\tau$.
This follows first for perfect Levi pullbacks by \eqref{s:eq:q} and
\eqref{r:10}, then by generation and continuity. We henceforth
work on one such component and use the compact summand of $\Wh_G$.
On this component $c_G$ preserves colimits. For any perfect
$V$ the functor $\RHom(V,c_G(-))$ is corepresented by the compact
object $V\star\Wh_G$, and the perfect complexes generate. Thus
perfect linearity of $c_G$ extends to quasicoherent complexes by
colimits. The same holds for $M$.

\subsection{The counit on a single weight}
A representation of $\widehat M$ of central weight $\mu$ raises the multidegree
by $\mu$. Let $X$ have multidegree $\lambda$ and let $D\in\Perf(\Par_P)$. Weight
inclusion and the counit of $(q_P^*,q_{P*})$ give a map
$q_P^*(q_{P*}D)_{-\lambda}\to D$. Applying $\KK_P(-)(X)$ and then $\Ht_G$ gives
\begin{equation}\label{r:8}
 \Theta_{P,X}(D):
 \Ht_G\bigl(\KK_P(q_P^*(q_{P*}D)_{-\lambda})(X)\bigr)
 \longrightarrow \Ht_G(\KK_P(D)(X)).
\end{equation}

\begin{lemma}\label[lemma]{r:lem:unit}
Fix a component of the input and a multidegree $\lambda$.
\begin{enumerate}
\item On every finite diagram of perfect $D$ the source of \eqref{r:8}
identifies with $\Ht_M((q_{P*}D)\star X)$, naturally in $X$.
\item Let $D=p_P^*V$. The two sides of \eqref{r:8} identify with
$\Gamma(\Par_G,V\otimes p_{P*}q_P^*c_M(X))$ and $\Gamma(\Par_G,V\otimes c_G(\Eis_PX))$.
\item If $\Theta_{P,X}(\OO)$ is invertible for all $X$ in all multidegrees, then
$\Theta_{P,X}(D)$ is invertible for all $D$ and $X$.
\end{enumerate}
\end{lemma}
\begin{proof}
The complex $(q_{P*}D)_{-\lambda}$ is perfect by \Cref{n:lem:weights}. By
\eqref{s:eq:q} the source of \eqref{r:8} is
$\Ht_G\Eis_P((q_{P*}D)_{-\lambda}\star X)$, with an input of multidegree zero.
\Cref{n:lem:zerocut} identifies it with $\Ht_M((q_{P*}D)_{-\lambda}\star X)$. The
other weights of $q_{P*}D$ move $X$ to nonzero multidegrees, where $\Ht_M$
vanishes. This proves (1).

For (2) the source is $\Gamma(\Par_M,q_{P*}p_P^*V\otimes c_M(X))$ by linearity of
$c_M$. Apply the projection formula first for $q_P$ and then for $p_P$.
For $q_P$ it holds with the arbitrary coefficient $c_M(X)$ since
$q_{P*}$ preserves colimits. $q_P^*$ takes compact generators
to perfect complexes on the chosen chart by \Cref{n:lem:weights}.
The target is
$\Ht_G(V\star\Eis_PX)$ by \eqref{s:eq:p}.

For (3) let $U$ be a representation of $\widehat M$ of weight $\mu$. For
$D=q_P^*U$ the coefficient map is
\[
 (q_P^*(q_{P*}\OO)_{-\lambda-\mu})\otimes q_P^*U
 \longrightarrow \OO\otimes q_P^*U .
\]
This is the map for the unit in multidegree $\lambda+\mu$, tensored with
$q_P^*U$. By \eqref{s:eq:u}, applied directly to this arrow, it becomes
$\Theta_{P,U\star X}(\OO)$. The objects $q_P^*U$ generate by
\Cref{n:lem:weights}, and both sides of \eqref{r:8} are exact in $D$.
\end{proof}

For any fixed finite diagram of tests $V$, part (2) gives a comparison
between the restrictions of the two Yoneda functors in \eqref{r:1}
to the dual diagram. These restricted comparisons may depend on the diagram.
\Cref{n:prop:natural} identifies the source on the full category
of perfect tests. We can already form the cofiber of the counit.

Write $\DD_P(X)$ for the cofiber of $\Theta_{P,X}(\OO)$. It is exact and
preserves colimits in $X$ on a fixed component. We call it the \emph{defect}.

\begin{lemma}[Vanishing for two blocks]\label[lemma]{n:lem:binary}
Let $P$ have two blocks. Then $\DD_P(X)=0$ if $X$ has multidegree
$(\lambda_1,\lambda_2)$ with $\lambda_1+\lambda_2\ne0$, or with $\lambda_1<0$, or
with $\lambda_1=\lambda_2=0$.
\end{lemma}
\begin{proof}
In the first two cases the target of $\Theta_{P,X}(\OO)$ vanishes by
\Cref{n:lem:zerocut}. The source vanishes because
$(q_{P*}\OO)_{-\lambda}=0$ by \Cref{n:lem:weights}. In the last case the
coefficient map is the identity of $\OO$.
\end{proof}

\subsection{The action of the center}
\begin{lemma}[Center on an induced family]\label[lemma]{r:lem:centeraction}
Let $f$ be an invariant function of the semisimple parameter for $G$ and let $g$
be its restriction to $M$ under the block sum. On every $X\in\CC_M$ the action
of $f$ on $\Eis_P X$ is $\Eis_P$ of the action of $g$ on $X$.
\end{lemma}
\begin{proof}
Work on fixed components. We first show $p_P^*f=q_P^*g$ in
$H^0(\Par_P,\OO)$. By \Cref{n:lem:weights} the part of weight zero of $q_{P*}\OO$ is
$\OO_{\Par_M}$. Taking global sections over $\Par_M$ keeps just this weight, so $q_P^*$
is an isomorphism on derived global sections of the structure sheaf. The Levi
section of $q_P$ induces the inverse, and the restriction of $p_P$ to this
section is the block sum.

Apply $\KK_P$ to the resulting endomorphism of the unit. The identities
\eqref{s:eq:q} and \eqref{s:eq:p} on this one endomorphism give the scalar $f$ on
the output and the induced scalar $\Eis_P(g_X)$. The two identifications of
$\KK_P(\OO)(X)$ with $\Eis_PX$ differ by an automorphism natural in $X$. It
commutes with $\Eis_P(g_X)$. Therefore the two endomorphisms agree.
\end{proof}

On a basic stratum the spectral action of invariant functions is known. Inner
twisting by the basic bundle identifies it with the neutral stratum for the
inner form. The semisimple parameters there are given by
\cite[\href{https://arxiv.org/pdf/1709.06651v4\#page=81}{Theorem 6.6.1}]{HKW}. Since
the Bernstein center is reduced and is detected on irreducibles, this determines
the action on compact projective generators and then on all complexes.
The maps between these generators are concentrated in degree zero,
so a natural endomorphism of the identity is determined by its restriction
to the ordinary category of projectives, followed by exact extension and
passage to colimits. A nonbasic
stratum is the image of a basic input on its slope Levi by \eqref{n:eq:strata}.
\Cref{r:lem:centeraction} therefore gives the action there. A natural scalar on
$\CC_G$ restricts to the scalar on objects extended by zero from a stratum, and
the counit from the $\sharp$-extension shows that its restriction on a stalk is the
same scalar. In particular invariant functions act on every basic restriction of
$\Eis_PX$ through the semisimple parameter of that stratum. None of this uses
\eqref{r:1}.
\section{Generators from supercuspidal families}\label{r:sec:atom}

\subsection{A single supercuspidal family}
Let $\sigma$ be an irreducible Weil representation of dimension $d$.
We also use $\sigma$ to denote its inertial class. The corresponding component of
$\Par_{\GL_d}$ is $\mathbb G_m\times \mathrm B\mathbb G_m$ by \eqref{r:M} with
multiplicity one. Let $x$ be the coordinate on the first factor, which is the
space of unramified twists modulo self-twists. Let $\mathcal L_\sigma$ be the
multiplicity line, of central weight one.

\begin{proposition}[Multiplicity one]\label[proposition]{n:prop:letter}
Every object in the component of $\sigma$ in $\CC_{\GL_d}$ is supported
on the basic strata. In degree $t$ this component has the compact generator
$A_\sigma(t)=\mathcal L_\sigma^{t}\star\Wh_{\GL_d}$. Its derived endomorphism
algebra is $k[x^{\pm1}]$ in degree zero. On the basic stratum it is a shift
of a projective generator. The functor $c_{\GL_d}$
is an equivalence on this component and sends $A_\sigma(t)$ to
$\mathcal L_\sigma^{t}$.
\end{proposition}
\begin{proof}
On each nonbasic stratum the component idempotent acts through a proper
Levi by \Cref{r:lem:centeraction}. Its restriction to that Levi is zero
because a single irreducible Weil representation has no proper flag.
Thus extension by zero from the basic open identifies the component with
the corresponding summand on that open. In
degree zero we have a supercuspidal Bernstein component. The Whittaker summand
is a projective generator with endomorphism ring $k[x^{\pm1}]$
\cite[Theorems 3.3 and 3.4]{CS}. The spectral coordinate is the usual unramified
coordinate by the comparison of semisimple parameters for $\GL_d$
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=36}{Theorem I.9.6}]{FS}.
The two functions agree on every irreducible twist and
the Bernstein center is reduced. We give the identification of
the Laurent coordinate in \Cref{b:sec:top}.
In weight zero $c_{\GL_d}$ is therefore the Morita functor
$\RHom(\Wh_{\GL_d},-)$ with this Laurent algebra acting by precomposition.
In particular $c_{\GL_d}\Wh_{\GL_d}=\OO$.
The line $\mathcal L_\sigma$ is invertible and raises the degree by one. Linearity
over perfect complexes gives the other degrees. The component of $\Par_{\GL_d}$ is
smooth, so perfect and bounded coherent complexes agree.

For the assertion about shifts, take a nonzero compact projective $Q$
in the smooth representation category of the basic summand. Such objects
are obtained by projecting compact inductions from compact open subgroups.
Under the equivalence in degree $t$, $Q$ gives a perfect complex over
$k[x^{\pm1}]$ without self-extensions in nonzero degrees. Over this
hereditary principal ideal domain a bounded complex splits into its shifted
cohomology modules. For $R=k[x^{\pm1}]$ and any nonzero nonunit
$h\in R$, the resolution by multiplication by $h$ gives
$\Ext_R^1(R/(h),R/(h))=R/(h)$. This excludes torsion summands,
and two free summands in different shifts
would give a nonzero map in a nonzero degree. Thus $Q$ corresponds to a
finite free module in a single shift. The idempotent projecting to
one free summand splits on $Q$ in the abelian category. Its image
is a projective generator because it is a shift of $A_\sigma(t)$.
In degree zero this shift is zero.
\end{proof}

In particular $C_F(\GL_d)$ holds on each such component.

\subsection{Induction from supercuspidal families}
Let $\sigma_1,\ldots,\sigma_m$ be irreducible Weil representations of dimensions $d_1,\ldots,d_m$ and let
$\lambda\in\Z^m$. The \emph{word} $Y(\lambda)$ is
$\Eis_P(A_{\sigma_1}(\lambda_1)\boxtimes\cdots\boxtimes A_{\sigma_m}(\lambda_m))$
for the parabolic with blocks $d_1,\ldots,d_m$. Each pair
$(\sigma_i,\lambda_i)$ is a letter. The actions of the coordinates on
the inducing objects give the word an external action of
\[
 \Laur{m}=k[z_1^{\pm1},\ldots,z_m^{\pm1}].
\]
Put $\gamma_j=\lambda_1+\cdots+\lambda_j$ and $\gamma_0=0$. A word is \emph{pure}
if all its letters have the same inertial class $\sigma$. In the pure case horizontal
distances on a Newton polygon are measured in units of $d$. In a pure component
of $\GL_{dm}$ the width of each slope block is a multiple of $d$, since its
parameter has semisimplification a sum of unramified twists of $\sigma$.

\begin{proposition}[Generation by words]\label[proposition]{n:prop:generate}
In every component of $\CC_{\GL_n}$ the words generate as a localizing
subcategory. For products of general linear groups the external products
of words generate.
\end{proposition}
\begin{proof}
We induct on the largest rank of a factor. At any stage
the assertion for products follows from the assertion for each factor.
Extensions by zero from product strata generate, and on such a
stratum compact inductions from products of compact open subgroups
generate. They are external products. The component projections act
factorwise, and the external product is continuous in each variable.
The multiplicity-one case follows from \Cref{n:prop:letter}. Let
$\mathcal T$ be the subcategory generated by the words of a component. It is
stable under the standard leg and its dual. $p_P^*\Std$ has a finite
filtration whose graded pieces are pullbacks from $\Par_M$. By \eqref{s:eq:q} and
\eqref{s:eq:p} the object $\Std\star Y(\lambda)$ has a finite filtration by
words in which one $\lambda_i$ is increased by one, with multiplicity
$d_i$. For the dual, one $\lambda_i$ is decreased by one.

Consider degree zero. The extensions by zero from strata generate. For a
nonbasic stratum the object $J_b^!C=\Eis_PC$ is induced from a proper Levi, and
the induction hypothesis and transitivity put it in $\mathcal T$. On the split
basic stratum the Bernstein block is generated by parabolic induction of the
regular supercuspidal families. Each irreducible is a quotient
of a normalized induction for some ordering of its cuspidal support.
The corresponding regular families map onto the inducing data. Their
induction is projective by second adjointness and exactness of the opposite
Jacquet functor \cite[Corollary 1.3]{DHKM24}. Such projectives detect
all modules by lifting along a simple quotient of a nonzero cyclic
submodule, and hence detect all cohomology groups. Their extensions by
zero are the words with $\lambda=0$ by the equal-slope induction formula
of \Cref{n:sec:parabolic}.

For $s>0$ let $T=\Std^{\otimes s}$ and for $s<0$ let
$T=(\Std^\vee)^{\otimes(-s)}$. For any object $Y$ of degree $s$,
$T^\vee\star Y$ has degree zero. Coevaluation followed by the trace
divided by $\dim T$ exhibits $Y$ as a summand of
$T\star(T^\vee\star Y)$, proving the assertion.
\end{proof}

\subsection{Basic strata in a pure component}
\begin{proposition}\label[proposition]{n:prop:basic}
Let $\sigma$ have width $d$ and consider the pure component of type $\sigma^m$ on
the basic stratum of degree $s$ for $\GL_{dm}$.
\begin{enumerate}
\item If $\gcd(m,s)=1$, it is one cuspidal Bernstein component of the inner form.
Its semisimple parameters are the segments
$\{x,\qs x,\ldots,\qs^{m-1}x\}$.
\item In general let $c=\gcd(m,s)$. The component is generated by normalized
parabolic induction from $c$ copies of the component in (1) for
$(m/c,s/c)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $g=\gcd(dm,s)$ and $e=dm/g$. The inner form is $\GL_g(D_e)$, where $D_e$ is
the division algebra of degree $e$ with the given slope. A cuspidal factor with
this inertial type transfers to a discrete segment of minimal length
$e/\gcd(e,d)$, by the classification for inner forms
\cite[\href{https://arxiv.org/pdf/1507.04119v2\#page=54}{Proposition 12.2 and its proof}]{MS}.
Their formula (12.2) for Speh representations has $r=r's_0$ with
$s_0=e/\gcd(e,d)$. Applying the Zelevinsky involution on both sides gives
the corresponding discrete series. The inner representation is cuspidal
exactly when $r'=1$. Uniqueness there and compatibility of transfer with
unramified twists give one inertial class of such factors. Since
$e\mid dj$ is equivalent to $m\mid sj$, the least positive such $j$ is
$s_0=m/\gcd(m,s)$.

If $\gcd(m,s)=1$, no proper Levi of the inner form supports this inertial
multiset, and the cuspidal support is a single segment of length $m$. This is
(1), with the parameters of inner forms as in \cite{HKW}. In general the basic
block has cuspidal support on $c$ such factors of the same slope,
each on $\GL_{g/c}(D_e)$. Inductions of their block projectives detect simple
modules by cuspidal support and adjunction with the opposite Jacquet functor.
This functor is exact, so the induced projectives are projective. To detect any
nonzero module, take a nonzero cyclic submodule, pass to a simple quotient and
lift a nonzero map back to the submodule. This covers repeated parameters as
well.
\end{proof}

\begin{lemma}[Support]\label[lemma]{n:lem:support}
Let $Y(\lambda)$ be a pure word of length $m$ and degree $s$ with
$\gcd(m,s)=1$. Its restriction to the basic stratum is supported, as an
$\Laur{m}$-module object, on the closed set of points $(z_1,\ldots,z_m)$ whose
underlying multiset is a segment of length $m$ and step $\qs$.
\end{lemma}
\begin{proof}
Let $f$ be a symmetric Laurent polynomial which vanishes on all segments of
length $m$. By \Cref{r:lem:centeraction} its action on $Y(\lambda)$ through $\Laur{m}$
is the action of an invariant function of the parameter. On the basic stratum
this function acts through the parameters in \Cref{n:prop:basic}, so it acts by
zero. Inverting $f$ therefore kills the restriction. The ordered segment
$z\mapsto (z,\qs z,\ldots,\qs^{m-1}z)$ is a closed immersion, and the
permutation quotient is finite. Thus the unordered segments form a closed
set cut out by these $f$.
\end{proof}

Here and below support of an object with an action of a ring means the set of
primes at which its localization is nonzero. Localization at an element is the
telescope of the endomorphism. It belongs to the localizing subcategory generated
by the object after forgetting the action.
\section{The Bernstein order for two supercuspidal factors}\label{b:sec:top}
A repeated inertial class gives two coordinate systems on the Bernstein
block. A type gives an affine Hecke algebra, and the Jacquet functor
records the ordered twists in the inducing family. We use the induced family as a
projective generator. Its image under the type functor lets us compute the cokernel of its action on the Whittaker summand.
The generic constituent on the reducibility divisor determines which
ideal the action preserves in Jacquet coordinates.

\subsection{The Jacquet functor and the Whittaker summand}
We normalize induction and Jacquet functors compatibly and use
geometric reciprocity. Write $\chi_u$ for the unramified character
with uniformizer value $u$, inflated through the determinant.
Let $\pi$ be an irreducible supercuspidal representation of $\GL_d(F)$
with Weil parameter $\sigma$. For the orbit length $\fsig$ we have
\[
 \pi\chi_u\simeq\pi\quad\Longleftrightarrow\quad u^{\fsig}=1,
 \qquad z=u^{\fsig},\qquad \qs=q^{\fsig}.
\]
The inertia constituents form a single orbit. On one isotypic
space $\phi^{\fsig}$ is a fixed intertwiner on the irreducible
factor times an automorphism of its multiplicity space. An invariant
line in this last factor and its translates force multiplicity one.
Twisting multiplies the return operator by $u^{\fsig}$, proving the criterion by
transport around the orbit and compatibility of local Langlands with twists
\cite[\href{https://arxiv.org/pdf/1010.1540v1\#page=35}{Theorem 14.1(ii)}]{Sch13}.
The twist $|\det|_F$ multiplies the quotient coordinate by $\qs^{-1}$.
If the other square root of $q$ is used for normalization, for equal
blocks the change is a simultaneous unramified quadratic twist to
the power $d$ on the two inputs. With matching Jacquet normalization
this does not change the ratios or the ordering.

The Whittaker summand $\tau$ in the block of $\pi$ is a projective generator. Its
endomorphism ring is $k[z^{\pm1}]$, and its fiber at $u^{\fsig}$ is
$\pi\chi_u$. These assertions follow from \cite[Theorems 3.3 and 3.4]{CS} in
the case of a single supercuspidal factor. The Laurent generator acts on
the type line of $\pi\chi_u$ by a Laurent unit in $u$. The
compact type is unchanged and each Hecke function, including the inverse
generator, has compact support. The values separate the twists up to
the self-twists. The unit is
therefore a constant times $u^{\pm\fsig}$, giving the asserted coordinate.

For $G=\GL_{2d}(F)$, let $P$ and $P^-$ be the upper and lower
parabolics with two blocks of width $d$ in the same order. Write
$W_{G,\mathfrak s}$ for the Whittaker summand in the repeated block
$\mathfrak s$. We study it through the induced family
\[
 \Pi=i_{P^-}^G(\tau\boxtimes\tau),\qquad
 H=\End_G(\Pi)^{\op},\qquad
 \mathcal W=\Hom_G(\Pi,W_{G,\mathfrak s}).
\]
The external Laurent ring $\Laur{2}$ acts on the inducing data and
by precomposition on $\Hom_G(\Pi,-)$. Its symmetric subring is
$\SymZ{2}=k[e_1,e_2^{\pm1}]$, with $e_1=z_1+z_2$ and $e_2=z_1z_2$.
The forward ordering on the linked divisor singles out the ideal
\[
 I=(\qs z_1-z_2)\Laur{2},\qquad
 \Delta=(\qs z_1-z_2)(\qs z_2-z_1)\in\SymZ{2}.
\]

\begin{lemma}[The induced projective generator]\label[lemma]{b:lem:generator}
The functor $\Hom_G(\Pi,-)$ identifies the block with left $H$-modules.
Restriction to $\Laur{2}$ corresponds to applying
$\Hom(\tau\boxtimes\tau,-)$ to the upper Jacquet module.
Lower induction corresponds to $H\otimes_{\Laur{2}}-$.
The center of $H$ is $\SymZ{2}$, over which $H$ is free of rank four.
\end{lemma}
\begin{proof}
By second adjointness
(\cite[\href{https://arxiv.org/pdf/2203.04929v2\#page=2}{Corollary 1.3}]{DHKM24}, with normalized functors), we have
\[
 \Hom_G(\Pi,-)\simeq
 \Hom_{\GL_d(F)\times\GL_d(F)}(\tau\boxtimes\tau,r_{P}(-)).
\]
This is exact and commutes with sums. For any simple in the block,
the ordered cuspidal support occurs in upper Jacquet for some ordering,
by \cite[\href{https://www.numdam.org/article/ASENS_1980_4_13_2_165_0.pdf\#page=10}{\S1.10}]{Zel}.
The functor therefore detects all nonzero modules by lifting from a simple
quotient of a nonzero cyclic subrepresentation. This proves the
projective generator assertion. The left adjoint of restriction to
$\Laur{2}$ is tensor induction, giving the formula for $i_{P^-}^G$.

The geometric lemma
\cite[\href{https://www.numdam.org/article/ASENS_1977_4_10_4_441_0.pdf\#page=9}{2.12}]{BZ}
gives a filtration of $H$ by the diagonal and interchanged $\Laur{2}$-bimodules.
All other pieces contain a proper Jacquet module of one of the
supercuspidal factors and hence vanish. The two remaining pieces
are free as left and as right $\Laur{2}$-modules. It follows that $H$ is free of rank
two on each side, even at a double root. To check centrality of
the symmetric elements, specialize on the right over $\Laur{2}$ at
a pair $\mathbf z$ of distinct unlinked characters. Then
$H\otimes_{\Laur{2}} k_{\mathbf z}=\Hom_G(\Pi,\Pi_{\mathbf z})$ by exactness and preservation of sums. The
two Jacquet characters are distinct, so both actions of a symmetric
element coincide there. Density and right freeness give equality
everywhere. Since $\Laur{2}$ is free of rank two over $\SymZ{2}$, $H$ is $\SymZ{2}$-free of rank four. At such $\mathbf z$ the
induced representation is simple, so the central fiber of $H$ maps
onto the full two-by-two matrix algebra by irreducibility and is
isomorphic to it by dimension. A central element of $H$ is scalar
there, with value one fourth of its regular trace. Subtract this
element of $\SymZ{2}$ and use density again. This proves the center claim.
\end{proof}

\subsection{Simple objects and the type}
At any closed central character outside $D=V(\Delta)\subset\Spec\SymZ{2}$
the unique simple has two-dimensional image under $\Hom_G(\Pi,-)$,
including at a double root. On $D$ there are two simples with one-dimensional images. In the order $\qs z_1=z_2$ the
lower induction has quotient $\St_2(\pi')$ and subobject
$\Speh_2(\pi')$, where $\pi'$ is the common middle twist.
Conjugation turns this induction into upper induction in the order
$(\pi'|\det|_F^{-1/2},\pi'|\det|_F^{1/2})$. The upper Jacquet of the quotient
is in the original forward order by second adjointness. The
geometric lemma gives total dimension two in the induced module,
and each of its two constituents contributes at least one dimension.
These assertions follow
from \cite[\href{https://www.numdam.org/article/ASENS_1980_4_13_2_165_0.pdf\#page=11}{Propositions 1.10--1.11}]{Zel} and the convention for
$\St_2$ in \cite[\S3.2]{CS}. The quotient $\St_2(\pi')$ is generic and receives
a nonzero map from $W_{G,\mathfrak s}$ by \cite[proof of Theorem 3.4]{CS}.

\begin{lemma}\label[lemma]{b:lem:index}
The action $H\to\End_{\SymZ{2}}(\mathcal W)$ is injective. The $\SymZ{2}$-module $\mathcal W$ is
locally free of rank two. The cokernel of the action is an invertible
module over $\SymZ{2}/(\Delta)$.
\end{lemma}
\begin{proof}
Take a Bushnell--Kutzko type for the repeated block, with the
presentation and sign module of Chan and Savin
\cite[\href{https://arxiv.org/pdf/1702.01259v2\#page=3}{(2.2)},
\href{https://arxiv.org/pdf/1702.01259v2\#page=9}{Theorems 3.3 and 3.4}]{CS}.
Denote the abstract algebra by
$\mathcal H_{Q_{\rm typ}}$ with parameter $Q_{\rm typ}>1$, torus $\mathcal A_{Q_{\rm typ}}=k[v_1^{\pm1},v_2^{\pm1}]$
and center $\mathcal Z_{Q_{\rm typ}}=\mathcal A_{Q_{\rm typ}}^{\mathfrak S_2}$. Under the type,
$W_{G,\mathfrak s}$ corresponds to $\mathcal A_{Q_{\rm typ}}$ with the sign action
\[
  Tf=-s(f)+(Q_{\rm typ}-1)v_1\frac{f-s(f)}{v_1-v_2},
\]
where $s$ interchanges $v_1,v_2$. We compare the two sets of
coordinates through the centers.

As a left $\mathcal A_{Q_{\rm typ}}$-linear map, the action on this module is given by
the columns of $1,T$ evaluated on $1,v_1$. Its matrix and determinant
are
\[
 \begin{pmatrix}1&-1\\ v_1&(Q_{\rm typ}-1)v_1-v_2\end{pmatrix},
 \qquad Q_{\rm typ}v_1-v_2 .
\]
The determinant is a non-zero-divisor. The cokernel is
$\mathcal A_{Q_{\rm typ}}/(Q_{\rm typ}v_1-v_2)$, free of rank one over the
reduced divisor $D_{Q_{\rm typ}}$ in the center cut out by
$(Q_{\rm typ}v_1-v_2)(Q_{\rm typ}v_2-v_1)$. On the line the sum is $(Q_{\rm typ}+1)v_1$
and the product $Q_{\rm typ}v_1^2$. Off $D_{Q_{\rm typ}}$ every fiber is a full matrix
algebra. On $D_{Q_{\rm typ}}$ the two distinct ordered characters admit
one-dimensional modules with $T=-1$ at $Q_{\rm typ}v_1=v_2$ and $T=Q_{\rm typ}$
at $Q_{\rm typ}v_2=v_1$, by the Bernstein relation. These exhaust the simple
modules since the sum of squares of dimensions is at most four
and a one-dimensional module must have one of these two values
and the corresponding ordered character.

Let $\mathcal I$ be the image of $\Pi$ in the type. It is a finite projective
generator. The identification of centers carries $D$ to $D_{Q_{\rm typ}}$ by
the count of simple objects and reducedness. At every closed central
point, $\mathcal I$ and the regular left $\mathcal H_{Q_{\rm typ}}$-module have the same
dimensions of Hom to each simple, by the preceding computation of
the Jacquet modules. Their reductions modulo that maximal ideal
are isomorphic projectives over the finite-dimensional fiber algebra
by comparison of the multiplicities of the projective covers. Localize
the center at the point and lift the isomorphism by projectivity over
the localized Hecke algebra. Nakayama's
lemma gives surjectivity and the split kernel vanishes by the same
lemma. Hence $\mathcal I$ is locally regular at every such point. The pair
\[
  \big(\End_{\mathcal H_{Q_{\rm typ}}}(\mathcal I)^{\op},\
                   \Hom_{\mathcal H_{Q_{\rm typ}}}(\mathcal I,\mathcal A_{Q_{\rm typ}})\big)
\]
is locally the abstract action just computed. This proves the lemma.
\end{proof}

\subsection{Recovering the order}
\begin{theorem}\label{b:th:order}
Under the equivalence of \Cref{b:lem:generator} there is a
$\Laur{2}$-linear identification $\mathcal W=\Laur{2}$ for which
\begin{equation}\label{b:1}
    H=\{b\in\End_{\SymZ{2}}(\Laur{2}):b(I)\subset I\},\qquad
    \End_G(W_{G,\mathfrak s})=\SymZ{2}.
\end{equation}
With $s$ interchanging the variables, this is the affine Hecke
presentation with left $\Laur{2}$-basis $1,T$ and
\[
 Tf=-s(f)+(\qs-1)z_1\frac{f-s(f)}{z_1-z_2},\qquad
 (T-\qs)(T+1)=0 .
\]
In particular $\mathcal W=H\otimes_{k[T]}\sgn$, with $T$ acting on the
generating line by $-1$.
\end{theorem}
\begin{proof}
At any closed point of
$\Spec \Laur{2}$ the two parameters at the point below in $\Spec \SymZ{2}$ are
a regular sequence on $\mathcal W$ by \Cref{b:lem:index} and localization. The local
ring upstairs is regular of dimension two. Auslander--Buchsbaum
gives local freeness wherever the module is nonzero. The generic rank
is one since
$[\operatorname{Frac} \Laur{2}:\operatorname{Frac} \SymZ{2}]=2$. The Picard
group of the Laurent ring vanishes. Choose $\mathcal W=\Laur{2}$.

At every closed point of $V(I)$, the surjection $W_{G,\mathfrak s}\to\St_2(\pi')$ gives an
$H$-linear quotient of $\mathcal W$ with that $\Laur{2}$-character. Its kernel is
the ideal of the point. Intersect over all such points. This shows
that $H$ preserves $I$. The stabilizer in \eqref{b:1} has cokernel in
$\End_{\SymZ{2}}(\Laur{2})$ given by the surjective map
\[
   b\longmapsto b(z_1)-z_1 b(1)\pmod I
                      \quad\text{to}\quad \Laur{2}/I=\SymZ{2}/(\Delta).
\]
The equality $z_1=e_1/(\qs+1)$ in this quotient and the $\SymZ{2}$-basis $1,z_1$ show that
$I$ is generated over $\SymZ{2}$ by $\Delta$ and
$z_1-e_1/(\qs+1)$, so this one congruence tests preservation of $I$.
The two cokernels are now invertible modules over the same reduced
ring by \Cref{b:lem:index}. The surjection between them is an
isomorphism. This gives the equality in \eqref{b:1} over the whole center.

Repeating the matrix computation with $\qs,z_i$ shows that the
indicated $1,T$ span this same stabilizer. Adding the first column to
the second gives the column $(0,\qs z_1-z_2)^t$.
The formula gives the Bernstein relation and the quadratic relation
directly, with $T(1)=-1$. The left $\Laur{2}$-basis $1,T$ then identifies the sign-induced
module with $\mathcal W$. The commutant acts by
multiplications since it commutes with $\Laur{2}$, and these multipliers
are symmetric by the formula for $T$. This proves \eqref{b:1}.
\end{proof}

\subsection{The ordered arrows and the double root}\label{n:sec:arrows}
\paragraph{Spectral normalization.}
On the neutral stratum, symmetric regular functions of the roots act by the elements of $\SymZ{2}$ with the same names.
A natural action on the projective generator in degree zero
commutes with its endomorphisms, so lies in $\SymZ{2}$. Its value on
every simple is given by the usual semisimplified parameter, by
\cite[\href{https://arxiv.org/pdf/1709.06651v4\#page=81}{Theorem 6.6.1}]{HKW}. On the dense unlinked
set the normalized cuspidal support gives the roots $u_i^{\fsig}$
with the origins fixed by $\pi$. Equality follows in the
reduced ring $\SymZ{2}$. The equality holds on $W_{G,\mathfrak s}$
and $\Pi$ over the center before any specialization.

Use the ordered chart $\Spec\OrdA$ of \Cref{n:sec:ordered}, with
$\SymZ{2}\to\OrdA$ given by the elementary symmetric functions of
$x_1,x_2$. The two factors of
$\Laur{2}\otimes_{\SymZ{2}}\OrdA=\OrdA\oplus\OrdA$ correspond to
$(z_1,z_2)=(x_1,x_2)$ and its reverse. The ideal $I$ becomes
$t\OrdA\oplus\OrdA$, so \Cref{b:th:order} gives
\[
 \mathcal H=H\otimes_{\SymZ{2}}\OrdA=
   \begin{pmatrix}\OrdA&t\OrdA\\ \OrdA&\OrdA\end{pmatrix},\qquad
 \mathcal W_{\OrdA}=\binom{\OrdA}{\OrdA}.
\]
This base change is a localization of the finite \'etale ordering cover
away from the discriminant. Write $e_{ij}$ for matrix units in the
ambient algebra. The lower regular inductions in forward and reverse
order give $\ProjA=\mathcal H e_{11}$ and $\ProjB=\mathcal H e_{22}$. The first column is $\mathcal W_{\OrdA}$. Right
multiplication by $e_{21}$ gives the inclusion $\iota:\ProjB\to\ProjA$,
and right multiplication by $t e_{12}$ gives $j:\ProjA\to\ProjB$.
The two maps satisfy $j\iota=t$ and $\iota j=t$. Their cokernels
give the exact sequences
\[
 \begin{aligned}
  0&\longrightarrow \ProjB\xrightarrow{\iota}\ProjA\xrightarrow{p} B_0\longrightarrow0,\\
  0&\longrightarrow \ProjA\xrightarrow{j}\ProjB\longrightarrow T_0\longrightarrow0 .
 \end{aligned}
\]
Here $B_0$ and $T_0$ are $\OrdZero$ at the first and second vertices
respectively. The map $\Hom(\ProjA,j)$ sends $1$ to the basis $t$ of
$t\OrdA$. Choose the sign of the connecting morphism
$\delta:T_0[-1]\to\ProjA$ so that postcomposition with $p$
represents the pushout of the second sequence along $p$. Then
$\RHom(T_0[-1],B_0)=\OrdZero\cdot p\delta$.
The resulting extension remains nonsplit at every point of the divisor.
The pushout has $\OrdZero$ at both vertices, with
$t e_{12}$ acting by one and $e_{21}$ by zero. In the algebra fiber
$t e_{12}$ is a generator of its corner, even where $t=0$.
Equivalently the intertwiner
$T-(\qs-1)/(1-z_2/z_1)$ sends the forward weight in $\mathcal W_{\OrdA}$ to the
reverse with coefficient $(x_1/x_2-\qs)/(1-x_1/x_2)$, a unit.
These identities fix the orientation of \eqref{r:14} below.

\paragraph{The double root.}
After inverting $\Delta$ alone, $H=\End_{\SymZ{2}} \Laur{2}$ and the regular
projective, with its external ordered action, is
$\mathcal W\otimes_{\SymZ{2}} \Laur{2}$. The identification $\End_{\SymZ{2}} \Laur{2}=\Laur{2}\otimes_{\SymZ{2}} \Laur{2}^\vee$ sends the right
action of $\Laur{2}$ to precomposition on $\Laur{2}^\vee$. The functional
extracting the coefficient of $z_1$ in $1,z_1$ makes the pairing
on $\Laur{2}$ have matrix $\left(\begin{smallmatrix}0&1\\1&e_1\end{smallmatrix}\right)$.
It follows that $\Laur{2}^\vee\simeq \Laur{2}$ even on the discriminant. Forgetting the ordered
action gives two copies of $W_{G,\mathfrak s}$. Retaining it gives the full algebra
over a double root, including its nilpotent coordinate.

\paragraph{Distinct inertial classes.}
For two inequivalent inertial classes, of possibly different widths,
write $\mathfrak s$ for the resulting Bernstein block. In this case
the projected Jacquet computation keeps just the identity ordering.
The induced regular family is a projective generator by irreducibility
and exchange \cite[\S\S1.9--1.11]{Zel}, with endomorphism algebra the
Laurent ring of the product torus. The Whittaker summand is finite projective
\cite{BH}, \cite[proof of Theorem 3.4 and Corollary 8.6]{CS}.
Every simple is generic and occurs as a quotient with multiplicity
one, by \cite[\href{https://www.numdam.org/article/ASENS_1977_4_10_4_441_0.pdf\#page=15}{\S\S4.4--4.7}]{BZ} and Whittaker uniqueness.
The corresponding module is therefore projective of rank one, hence
free. In either order the inducing coordinates agree with the
Bernstein coordinates by their values on simple modules. Both
induced families identify with $W_{G,\mathfrak s}$ compatibly with the external
action after matching the two inertial classes.
\section{Central units and natural comparisons}\label{r:sec:units}
To make \eqref{r:1} natural in a perfect test, we must reconcile
the choices of \eqref{s:eq:q} on different finite diagrams. After
taking the Whittaker coefficient in multidegree zero, the ambiguity
is an automorphism of a fully faithful functor. We first compute
these automorphisms on the multiplicity charts. The calculation
allows twisted conjugation, although the application below uses
only ordinary conjugation for products of general linear groups.

\begin{theorem}[Units with twisted Frobenius]\label{r:th:units}
Let $(H_i)$ be a finite family of connected reductive groups over an algebraically closed
field $k$ of characteristic zero. Fix pinned automorphisms
$\theta_i$ of finite order, and $c_i\in k^\times$ of infinite
order. Put
\[
 Y=\prod_i Y_i,\quad H=\prod_i H_i,\qquad
 Y_i=\{(\varphi_i,N_i)\in H_i\theta_i\times\mathfrak h_i:
      \operatorname{Ad}(\varphi_i)N_i=c_i N_i\}
\]
with conjugation action and the ordinary equation scheme.
Write $\theta=\prod_i\theta_i$ and let $\varphi=(\varphi_i)$. For any irreducible algebraic
$H$-representation $V$, write $P_V=\OO_Y\otimes V$ on
$[Y/H]$. Then
\[
 Z\big(\End(P_V)\big)^\times
     =\{ a\chi(\varphi\theta^{-1}): a\in k^\times,\
            \chi\in X^*(H)^\theta\}\id_{P_V}.
\]
Fix a character of $Z(H)^\theta$ and consider all $P_V$ with
this character. Any family of automorphisms commuting with all
maps between these bundles acts by a common such scalar. More precisely, every finite list of these
representations can be enlarged to a finite list on which commutation
with all maps forces a common scalar. For $\theta=1$ the original list
suffices. For $H_i=\GL_{m_i}$ and $\theta_i=1$ the units
are precisely constants times products of determinant powers.
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{Independence of the logarithm.}
Let $u$ be a central unit. Work in one factor, suppressing
its subscript, and keep all others as parameters. For
$e=\operatorname{ord}(\theta)$ in this factor, $\varphi^e$
takes values in the connected group. The matrix $V(\varphi^e)$
is an equivariant endomorphism, so commutes with $u$.
Equivariance for conjugation by this element gives
\[
 u(\varphi,c^e N)=V(\varphi^e)u(\varphi,N)V(\varphi^e)^{-1}=u(\varphi,N).
\]
This holds on the universal scheme. The coordinate ring
is graded in $N$ and $c^e$ has infinite order. Hence
$u(\varphi,N)=u(\varphi,0)$, as a scheme-theoretic identity.

\smallskip\noindent\emph{Restriction to a closed orbit.}
Choose the pinned torus $T$. For generic $t\in T$, $(t\theta)^e$
is regular semisimple, since the sum of the roots in an orbit
of a positive root is nonzero. Also avoid the fixed locus
of every nonidentity Weyl element for $(t\theta)^e$.
The norm image contains the image of the strictly
dominant invariant cocharacter $2\rho^\vee$. Thus even
the full centralizer of the power is $T$. Then the centralizer of
$t\theta$ in $H$ is $T^\theta$, possibly disconnected, and
the orbit is closed. To see closedness, project by the $e$-th power to
the closed regular semisimple orbit of $(t\theta)^e$. Over
that element any root $\varphi$ of this power commutes with it
and hence belongs to $T\theta$ (the power is $\theta$-fixed).
Conjugation by $T$ on the fiber gives translates of the
image of $1-\theta$ on $T$, a closed subtorus. Descent
along the orbit torsor proves closedness. Conjugates of the
torus coset are dense because the differential of the conjugation
map from $H\times T$ spans the full tangent space. $1-\operatorname{Ad}(t\theta)$ is invertible on all root
spaces taken together at such a point.

Use products of these orbits with $N_i=0$. All endomorphisms
commuting with the stabilizer lift on a closed orbit by
affineness and exact invariants. Thus $u(t\theta,0)$ is
scalar on each $T^\theta$ weight space. This identity extends
to the entire torus. Each scalar and its inverse are Laurent polynomials. On the ordinary $T$-weight spaces write
the scalars $u_\lambda(t)$, which are Laurent monomials times
constants.

\smallskip\noindent\emph{Comparison along root spaces.}
Suppose $dV(E_\alpha)$ is nonzero from weight $\lambda$
to $\mu=\lambda+\alpha$ for some root $\alpha$ in the
chosen factor. The reverse operator is nonzero as well,
by rank-one strings. Let the orbit of $\alpha$ have size
$r$, put $\beta=\sum_{j<r}\theta^j\alpha$ (starting at
$j=0$), and let $\epsilon$ be the scalar of $\theta^r$
on that root line. The operator $\operatorname{Ad}(t\theta)$ cycles the
$r$ root lines with product of transition factors $\epsilon\beta(t)$.
Hence on the divisor $\beta(t)=c^r/\epsilon$ it has an eigenvector
$N$ of eigenvalue $c$ with all $r$ components nonzero. Commutation
with the equivariant endomorphism $dV(N)$ gives
$u_\mu/u_\lambda=1$ there, since the indicated weight entry receives only the
$\alpha$ component. The same calculation on the opposite
root orbit gives equality on $\beta(t)=c^{-r}/\epsilon$
since the opposite scalar is $\epsilon^{-1}$. A Laurent
monomial ratio equal to one on the entire first fiber has
the form $(\epsilon\beta(t)/c^r)^d$ for some integer $d$,
by triviality on $\ker\beta$, including its components.
The second fiber gives $c^{2rd}=1$, hence $d=0$.
Connectivity of the weight diagram follows from
irreducibility, since each connected component would be
stable under the torus and the root operators. Thus $u$
is scalar on the entire coset by density. An invertible
function on a connected reductive group is constant along all root
subgroup cosets by the units of the affine line. It therefore descends
to the abelianization, a torus, and is a constant times a character. Twisted conjugation invariance imposes
$\theta$-invariance. Conversely all these scalars work.

\smallskip\noindent\emph{A common scalar.}
It remains to compare different irreducibles. A shared
$T^\theta$-weight suffices, since on each generic closed orbit a
nonzero intertwiner lifts as above. For the same character
of the full $Z(H)$ there is a shared ordinary weight.
In each irreducible, choose a weight of minimal
squared norm for a Weyl-invariant metric and make it
dominant. Its pairing with every positive coroot is at
most one by the root-string rule and minimality. It lies
in the closed fundamental alcove for the dual affine Weyl
group $W\ltimes\mathbb Z\Phi$ on the semisimple part.
Two such weights with the same central character have the
same central projection and differ by a root-lattice element.
They agree by the fundamental domain property of the closed
alcove for the dual root system \cite[Ch.~VI, \S2]{Bou}.

Finally characters of $Z(H)$ equal on $Z(H)^\theta$ differ
by $(1-\theta^*)\xi$ for some $\xi\in X^*(Z(H))$, by
diagonalizable duality. Lift $\xi$ to a torus weight and
take an irreducible $U$ of this central character by
Weyl conjugation to the dominant chamber. In
$V\otimes U\otimes (U^\vee\circ\theta)$ some irreducible
constituent shares a $T^\theta$-weight with $V$. A
weight and its twisted dual on the last two factors cancel
on $T^\theta$. The constituent's full
central character is shifted by $(1-\theta^*)\xi$.
It therefore connects $V$ to the other representation.
This proves both assertions on families.
\end{proof}

For example, for $\GL_2$ on the locus $N=0$, $\varphi$ itself on the
standard bundle commutes with all endomorphisms by density of the
regular semisimple locus. It is a nonscalar unit. If $c$ has finite
order $r$, then $\varphi^r$ centralizes the pair and gives the same
obstruction on the equation scheme itself.

\begin{lemma}[Gluing comparisons]\label[lemma]{r:lem:glue}
Let $\mathcal P=\Perf([Y/H])_\eta$ for one character
$\eta$ of $Z(H)^\theta$. Let $S,T$ be exact $k$-linear functors
from $\mathcal P$ to an idempotent-complete $k$-linear stable category,
with $S$ fully faithful. Suppose that on every finite graph of
the bundles $P_V$ of character $\eta$ and chosen arrows there is
a simultaneous isomorphism from $S$ to $T$.
Then $S\simeq T$ as exact functors. One can prescribe a
comparison on a fixed reference bundle $P_{V_0}$ provided it
intertwines all endomorphisms of $P_{V_0}$. With this normalization the space of
comparisons is contractible. The analogous statement holds
with opposite categories.
\end{lemma}
\begin{proof}
Let $Z_0=k[Y]^H$. Each Hom between two free bundles is
concentrated in degree zero and finite over the finite type
algebra $Z_0$, by reductivity and finite generation of
covariants. On any finite list of generators use as arrows
algebra generators of $Z_0$ on each term and $Z_0$-module
generators for each Hom. An identification commuting with
these arrows commutes with all maps on this list.

Include $P_{V_0}$ in the list and then add the intermediate
representations of \Cref{r:th:units}. For two identifications $f,g$
on the enlarged list, $g^{-1}f$ is a natural automorphism of the
source diagram. Full faithfulness and \Cref{r:th:units} identify it
with multiplication by a common unit. Any prescribed identification
on the reference bundle intertwining its endomorphisms differs from
the one obtained by such a unit, which acts on every bundle. Hence a
normalized identification exists and is unique on each enlarged list.
To compare two lists take an enlargement of their union and restrict.
This proves agreement on overlaps, even if the overlap itself contains
no connecting representations.

For the enhanced assertion, the full subcategory of the target
on these images has discrete mapping spaces with $k$-linear
Hom complexes in degree zero. The same is true with both
lists of images together since corresponding objects are
isomorphic. Thus the preceding argument gives a linear
natural equivalence on the whole category of generators.
Free irreducibles generate the perfect category of the fixed
character under finite sums, shifts, cones and retracts. $\RHom(P_V,-)$ takes the $V$-multiplicity space in the underlying
rational $H$-module, so these functors preserve sums and jointly
detect vanishing in that character.
Thus $\mathcal P$ identifies with the category of perfect modules
over this ordinary $k$-linear category of generators. Exact
linear extension yields the asserted equivalence, with the
same space of normalized choices.
\end{proof}

\subsection{Normalized comparisons}
We now invoke $\mathrm H(<n)$ of \Cref{n:hyp:rank} for the first
time. We also need the three assertions for products of smaller
groups. In each completed rank the comparison on compacts extends to all
inputs by \Cref{n:lem:continuous} and the first two paragraphs of
the proof of \Cref{t:prop:continuous}. Those paragraphs use only
the comparison in that rank.
For the categorical assertion the product statement follows from the product
argument of \Cref{t:sec:weil}. For the comparison of inductions use
the external product of the equivalences for the factors. The
two induction diagrams for a product are the products of the
respective diagrams, so their functors agree with these external
products on the generating inputs and hence by continuity. The
basic pieces are likewise taken factor by factor.

\begin{proposition}[Natural comparison]\label[proposition]{n:prop:natural}
Assume $\mathrm H(<n)$. Let $P$ be a proper standard parabolic of $\GL_n$ with
Levi $M$. Fix a component of $\Par_M$ and a multidegree $\lambda$. On perfect
complexes $A$ on $\Par_M$ of central weight $-\lambda$ there is an equivalence
\[
 \Ht_M(A\star X)\simeq\Ht_G(\KK_P(q_P^*A)(X)),
\]
natural in $A$ and in $X$ of multidegree $\lambda$. Consequently \eqref{r:8} has
source $\Ht_M((q_{P*}D)\star X)$ naturally in $D\in\Perf(\Par_P)$, and \eqref{r:1}
is a natural transformation on each component. It is an equivalence if
$\Theta_{P,X}(\OO)$ is invertible for all $X$.
\end{proposition}
\begin{proof}
Consider both sides as exact functors of $A$ with values in the category
of continuous $k$-linear functors of $X$ to complexes of $k$-vector spaces.
On any finite diagram they agree by \eqref{s:eq:q} and
\Cref{n:lem:zerocut}, since the action of $A$ takes the input to
multidegree zero.

The first functor is fully faithful in $A$. Its values are corepresented by
$a_M(A^\vee)$ in degree $\lambda$, which is compact since we work on a fixed
component. For perfect $P_0$ the unit $P_0\to c_Ma_M(P_0)$ is a map of
bounded coherent objects by $C_F(M)$. For compact $X$ the composite
\[
 \RHom(a_M(P_0),X)\longrightarrow
 \RHom(c_Ma_M(P_0),c_MX)\longrightarrow\RHom(P_0,c_MX)
\]
is adjunction, and the first map is invertible by $C_F(M)$. The second
map is precomposition by the unit. Since the $c_MX$ exhaust the coherent
objects on this component, the unit is invertible. Hence $a_M$ is fully faithful on perfect
complexes. Duality and the corepresentable Yoneda embedding reverse arrows once
each.

The chart is a product of charts as in \Cref{r:th:units} with $\theta_i=1$ and
$c_i=q_i^{-1}$, by \eqref{r:M}. Its scalar centers refine the multidegree. Split
into their characters, which are mutually orthogonal since these centers act
trivially on the equations. Apply \Cref{r:lem:glue} on each character and combine
by finite direct sums. This gives the displayed equivalence. The normalization
may be chosen separately for each character. The argument yields naturality after applying $\Ht_G$.

Use this equivalence with $A=(q_{P*}D)_{-\lambda}$, which is perfect by
\Cref{n:lem:weights}. For $D=p_P^*V$ the two sides of \eqref{r:8} are the values
on $V^\vee$ of the two sides of \eqref{r:1}, naturally in $V$ and $X$. Restricted
Yoneda gives the natural transformation \eqref{r:1}. The last assertion is
\Cref{r:lem:unit}(3). The formulas extend from compact to all inputs on a fixed
component, since the Whittaker summand and its perfect translates are compact and
the spectral pushforwards on the charts are continuous.
\end{proof}
\section{Transport of the monodromy operator}\label{r:sec:gap}

\subsection{Transport by one leg}\label{n:sec:transport}
For two occurrences of $\sigma$ let $V$ be the multiplicity
bundle of rank two with return operator $M_\sigma$. Write $Y(a,b)$ for the word
of degrees $(a,b)$ formed from the two generators of \Cref{n:prop:letter}.
On the two-letter flag let $\mathcal S$ and $\mathcal Q$ denote the
tautological subline and quotient of $p_P^*V$. Both the exact sequence
and the action of $M_\sigma$ on it are defined on the flag by
\Cref{r:lem:noexcess}. The two end terms are pullbacks of the respective
multiplicity lines from the Levi. Applying $\KK_P(-)$ to the sequence
and using \eqref{s:eq:p} and \eqref{s:eq:q} gives a triangle
\begin{equation}\label{r:11}
 Y(a+1,b)\ \longrightarrow\ V\star Y(a,b)\
                 \longrightarrow\ Y(a,b+1).
\end{equation}
The two inducing families act through their external coordinates
$z_1,z_2$. We reserve $x_1,x_2$ for the roots on the spectral side.
On a one-letter family the external coordinate agrees with the
root by \Cref{n:prop:letter}. Naturality in the inducing object
gives both external actions on the whole triangle. The return
operator on the tautological sequence gives a further endomorphism
with components $z_1,M_\sigma,z_2$, by including the two endomorphisms
of the Levi lines in the finite diagram in \eqref{s:eq:q} and
applying \eqref{s:eq:p} to $M_\sigma$.

For distinct inertial classes the two multiplicity lines already
pull back from the group and from their respective Levi factors.
They give separate translations by equivalences in every degree.

\paragraph{Ordering the roots.}
The elementary symmetric functions of $z_1,z_2$ on $Y(a,b)$ agree
with the corresponding spectral functions by \Cref{r:lem:centeraction}.
This equality holds with the external actions retained. For $a\ne b$,
the word comes from the two-slope stratum by a fully faithful
$\sharp$- or $!$-extension, with a block interchange in the
$\sharp$ case, by \eqref{n:eq:strata}. For $a=b$ it is the extension
by zero of an ordinary normalized induction on the basic stratum.
By \Cref{n:prop:letter} the two inputs are shifted projectives, and
ordinary induction preserves projectives by second adjointness.
In each case the derived endomorphism algebra of $Y(a,b)$ is concentrated
in degree zero. We can therefore check the relations between its two scalar actions in the ordinary endomorphism ring.

Extend scalars from $\SymZ{2}$ to the cover ordering the distinct roots,
\[
 A^\circ=k[x_1^{\pm1},x_2^{\pm1},(x_1-x_2)^{-1}],
 \qquad (e_1,e_2)\longmapsto (x_1+x_2,x_1x_2).
\]
Since $\Laur{2}$ is free over $\SymZ{2}$, the external algebra
on $Y(a,b)$ after this base change splits as
\[
 \Laur{2}\otimes_{\SymZ{2}}A^\circ
     \simeq A^\circ\oplus A^\circ,
 \qquad z_1\longmapsto(x_1,x_2),\quad z_2\longmapsto(x_2,x_1).
\]
Acting by $V$ gives the same decomposition on $V\star Y(a,b)$.
To take the first summand throughout \eqref{r:11}, form the telescope
of $z_1-x_2$ on the triangle. It is invertible on the first summand
of each term and zero on the second. This construction only uses the
relations term by term. In the transport and exchange formulas
on this cover, $Y(a,b)$ denotes the summand with $z_i=x_i$.

Next subtract $x_2$ from the endomorphism of this triangle induced by
the return operator and take its telescope. On the left this inverts $x_1-x_2$,
and on the right it inverts zero. On the middle term Cayley--Hamilton
gives the two projectors
\[
        \frac{M_\sigma-x_2}{x_1-x_2},\qquad \frac{M_\sigma-x_1}{x_2-x_1}.
\]
The middle telescope is the image of the first projector.
Subtracting $x_1$ instead gives the complementary image.
For $L_i$ the eigenline of $M_\sigma$ with root $x_i$ this proves
\begin{equation}\label{n:eq:transport}
 L_1\star Y(a,b)\simeq Y(a+1,b),\qquad L_2\star Y(a,b)\simeq Y(a,b+1).
\end{equation}
All the maps are $A^\circ$-linear, with the external coordinates
acting by $x_1,x_2$. The other summand gives the reversed ordering
with the labels interchanged.

On the divisor $x_2=\qs x_1$, the monodromy operator can have a
nonzero entry from the second eigenline to the first. We shall
identify its action with the class of a nonsplit extension in
\Cref{n:sec:arrows}. Orthogonality to $\sharp$-extensions determines
the two representations up to shifts. To determine both shifts we use
middle cohomology on a proper quotient of the Drinfeld tower and a
bound on projective dimension after fixing a discrete central character.

\subsection{The scalar multiplying the logarithm}
Fix a uniformizer $\varpi$ of $F$. Let $\sigma$ be an irreducible Weil representation of dimension
$d$ and $\pi$ the corresponding supercuspidal representation.
Put $G=\GL_{2d}(F)$. The representations $\stpi$ and $\sppi$ are the
discrete series and its Zelevinsky dual at the pair
$\sigma|\cdot|^{1/2},\,\sigma|\cdot|^{-1/2}$.
Put $D_-=\End(\OO(-1/(2d)))$ and let $\rho$ be the
Jacquet--Langlands transfer of $\stpi$ to $D_-^\times$. After a
common unramified twist of the data we assume $\rho(\varpi)=1$.
Twisting $\pi$ by $\chi_u$ twists $\stpi$ by $\chi_u$ on
$\GL_{2d}$ and $\rho$ by $u^{v_F\circ\Nrd}$. The central value on
$\varpi$ is multiplied by $u^{2d}$, and $k$ is algebraically closed.
We choose the intertwiner defining the return operator so that
this twist of $\sigma$ has root one. We vary the twist again in \Cref{d:sec:family}.

Let $b_-$ be the basic class of the degree $-1$ bundle $\OO(-1/(2d))$.
Write $C$ for the standard Hecke transform of $i_{b_{-}!}\rho$ at
a geometric leg $\infty$, in the convention of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=338}{proof of Theorem IX.7.4}]{FS}. Here geometric degree is opposite
to the Kottwitz invariant. A modification is
\begin{equation}\label{d:1}
      0\to \OO(-1/(2d))\xrightarrow{m}\mathcal E
                        \to i_{\infty *}\kappa(\infty)\to 0 .
\end{equation}
Here $i_\infty$ is the inclusion of the leg and $\kappa(\infty)$
is its residue field. The target is trivial at every geometric point. A positive-degree
proper subbundle would intersect the source in degree at least zero,
contrary to stability of $\OO(-1/(2d))$. Hence $\mathcal E$ is semistable
of degree zero and so is isomorphic to $\OO^{2d}$. We regard $C$ as a
complex of smooth $G$-representations, or equivalently as its extension
by zero from the neutral stratum, with its Weil action.

In the ordered chart of \Cref{n:sec:ordered} let $D=L_1L_2^{-1}$.
The central character of $i_{b_{-}!}\rho$ has the ordered lift
\[
             x_1=\qs^{-1/2},\qquad x_2=\qs^{1/2}
\]
by \cite[\href{https://arxiv.org/pdf/1709.06651v4\#page=81}{Theorem 6.6.1}]{HKW}.
Inner twisting by the basic bundle identifies its stratum with the
neutral stratum for the inner form
(\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=101}{Proposition III.4.2 and Corollary III.4.3}]{FS}). This twisting acts on both ends of a
modification. Locally trivializing the bitorsor identifies the
local modification diagrams, and a change of trivialization
acts by an inner automorphism. The equivariance of the
Satake kernels thus identifies the Hecke and excursion
actions under this equivalence. This applies also to the
extension by zero defining $i_{b_{-}!}\rho$.

At this point, as on the whole chart, the logarithm has a single
possible coefficient $y:L_2\to L_1$, or $y:\unit\to D$.
We write line actions by juxtaposition. Recall the families
$B_0,T_0$ over $\OrdZero$ from \Cref{n:sec:arrows} and the maps
$p:\ProjA\to B_0$ and $\delta:T_0[-1]\to\ProjA$.

\begin{theorem}\label{d:th:main}
At the chosen point we have
\begin{equation}\label{d:2}
 \begin{gathered}
  L_1 i_{b_{-}!}\rho\simeq\stpi,\qquad
  L_2 i_{b_{-}!}\rho\simeq\sppi[-1],\\
  y\bigl(\sppi[-1]\bigr)\ \text{generates}\ \Ext_G^1(\sppi,\stpi).
 \end{gathered}
\end{equation}
Over the divisor $t=0$ there is an $\OrdZero$-linear identification
$D T_0[-1]\simeq B_0$. Under this identification, forgetting the
external $\OrdZero$-action gives
\[
        y(T_0[-1])=v\,p\delta\ \in\Ext^1(T_0,B_0),
        \qquad v\in \OrdZero^\times .
\]
\end{theorem}

To obtain \eqref{d:2} we shall show that for some torsion-free
discrete subgroup $\Lambda\subset
\SL_{2d}(F)$, cocompact in $\SL_{2d}(F)$, the logarithm is nonzero on
\begin{equation}\label{d:3}
            H^0\bigl(k\otimes^{\mathbf L}_{k[\Lambda]}
                      \Res_{\Lambda} C\bigr).
\end{equation}
The map on $C$ may induce zero on every $H^i(C)$ and still be
nonzero on \eqref{d:3}. We therefore take derived coinvariants
before cohomology. A finite level of the tower will identify
\eqref{d:3} with a summand of middle cohomology on a smooth
proper variety, with its inertia action.
The two vertices alone leave the logarithm undetermined,
as \Cref{n:ex:contraction} shows.

\subsection{The two vertex calculations and their shifts}
To extend scalars from the symmetric center $\SymZ{2}$ of
\Cref{b:sec:top} to $\OrdA$, we take $\OrdA$-module objects in the
automorphic category relative to the given $\SymZ{2}$-action. The base change
is obtained by inverting the discriminant, adjoining the ordered roots
by a finite \'etale algebra, and localizing once more.
The object $i_{b_{-}!}\rho$ above, with its prescribed central character, has a
single lift on this chart. In the finite \'etale step the two orderings
give two summands, and the last localization removes the reverse
ordering at this point. For compact $U$ and any $U'$ the base change map
\[
 \RHom(U,U')\otimes_{\SymZ{2}}\OrdA \longrightarrow
 \RHom_{\OrdA}(U\otimes_{\SymZ{2}}\OrdA,U'\otimes_{\SymZ{2}}\OrdA)
\]
is an equivalence by adjunction, the telescope formula for localization
and additivity for finite projectives. If the central character of $U'$
is the prescribed point, its maximal ideal annihilates the cohomology
of the left Hom complex before base change. The residue algebra of
$\OrdA$ at this central character is $k$, so the Hom groups are unchanged.

The ordered lower inductions on the neutral stratum give $\ProjA$
and $\ProjB$ in orders $12$ and $21$. In \Cref{n:sec:arrows} the
two diagonal corners of the order are $\OrdA$, the two off-diagonal
corners are free of rank one, and both arrow products are $t$.
We will use the resolutions
\begin{equation}\label{d:4}
  0\to\ProjB\xrightarrow{\iota}\ProjA\xrightarrow{p} B_0\to 0,\qquad
  0\to\ProjA\xrightarrow{j}\ProjB\to T_0\to 0.
\end{equation}
On $t=0$ the modules $B_0$ and $T_0$ have a single nonzero
vertex, the first and second respectively. Their residue modules at the
chosen point are $\stpi$ and $\sppi$. The direction uses normalized
lower induction with the root $x_1$ first
in the convention $x_1=\qs^{-1}x_2$.

\begin{lemma}\label[lemma]{d:lem:vertex}
There are integers $a,b$ with $L_1 i_{b_{-}!}\rho=\stpi[a]$ and $L_2 i_{b_{-}!}\rho=\sppi[b]$.
\end{lemma}
\begin{proof}
Both complexes are nonzero because the two lines act by equivalences.
After forgetting the Weil action we have
\[
                  C\simeq (L_1 i_{b_{-}!}\rho\oplus L_2 i_{b_{-}!}\rho)^{\oplus d}.
\]
This follows from the inertia decomposition and the $\fsig$ translates of
the chosen constituent. Hence both objects are supported on the neutral
stratum by \eqref{d:1}.

The inverse translation $L_1^{-1}\ProjB$ lowers the second inducing
degree in order $21$, and $L_2^{-1}\ProjA$ does the same in order $12$.
This follows by applying \eqref{n:eq:transport} with second degree $-1$. Both objects are lower inductions
in degrees $(0,-1)$. These are normalized $\sharp$-extensions from the
proper stratum of geometric slopes $-1/d,0$ by \eqref{n:eq:strata}
after interchanging the blocks. Since the restriction of $i_{b_{-}!}\rho$ to this
stratum is zero,
the $\sharp$-adjunction gives
\[
          \RHom(\ProjB,L_1 i_{b_{-}!}\rho)=0,\qquad \RHom(\ProjA,L_2 i_{b_{-}!}\rho)=0.
\]
The maximal ideal of the prescribed central point kills both objects
by spectral linearity. The sole remaining vertex of each cohomology
group is therefore a vector space over $k$, giving sums of $\stpi$ and $\sppi$,
respectively.

These sums are finite and occur in finitely many degrees. $\rho$
is finite-dimensional since it factors through the compact quotient
$D_-^\times/\langle\varpi\rangle$. For $K=\OO_{D_-}^\times$ one has
$D_-^\times/K\simeq\mathbb Z$. Tensoring the two-term regular resolution
of the trivial representation of $\mathbb Z$ with $\rho$ gives a
resolution of $\rho$ by two copies of
$\cInd_K^{D_-^\times}(\rho|_K)$. Both are compact projective. It follows that $i_{b_{-}!}\rho$ is
compact, and the standard leg preserves compactness. A compact object
supported on the neutral stratum is compact there, by full faithfulness and
continuity of extension by zero. Under \Cref{b:th:order} it is a perfect
module over an algebra finite over its center. With the central character
fixed this gives the claimed finiteness.

By \eqref{d:4}, $\RHom(B_0,B_0)=\OrdZero$ and
$\RHom(T_0,T_0)=\OrdZero$. Specialize each source by the
one-element resolution of the chosen point in $\OrdZero$ and
test against its residue module, again by \eqref{d:4}. This yields
$\Ext^{>1}(\stpi,\stpi)=\Ext^{>1}(\sppi,\sppi)=0$.
The same vanishing holds before ordering by the preceding observation
on Hom at the point. Each Postnikov tower splits, since its connecting
classes are in Ext degrees at least two. The degree-zero endomorphism
ring of each complex is $k$, by invertibility of the line action and
Schur's lemma for $i_{b_{-}!}\rho$. Each complex consequently has a single simple summand.
\end{proof}

\begin{lemma}[Discrete central quotient]\label[lemma]{d:lem:projective}
For a torsion-free discrete subgroup $\Lambda$ as in \eqref{d:3},
both $\stpi$ and $\sppi$ have projective dimension at most one
on restriction to $k[\Lambda]$.
\end{lemma}
\begin{proof}
Work first on $\bar G=G/\la\varpi I_{2d}\ra$. Both modules
factor through this group by the normalization of $\rho$
and central character compatibility. Under the Bernstein
presentation of the split block, the imposed equation for
the central element is
\begin{equation}\label{d:5}
             c(x_1x_2)^{d/\fsig}=1
\end{equation}
for a fixed nonzero scalar $c$. An unramified twist
of each width-$d$ factor by $u_i$ has parameter $u_i^{\fsig}$
and changes its central value by $u_i^d$. Inverting the
two sides gives the same equation under the inverse
reciprocity convention. The central quotient of the
Bernstein order computes this block on $\bar G$, since
requiring the scalar action of a central group element to
be the identity amounts to passage to its algebra quotient.

Write $w=c(x_1x_2)^{d/\fsig}-1$. Along $t=0$ its restriction
is $c\qs^{d/\fsig}x_1^{2d/\fsig}-1$, a nonzero Laurent polynomial
with simple roots in characteristic zero. Hence multiplication
by $w$ is injective on each of $B_0,T_0$. Reducing \eqref{d:4}
modulo $w$ preserves exactness, with projective terms over the
quotient order. Each cokernel is a direct sum of the simple
modules at the separate roots, including the desired one.
This local bound gives the same projective dimension bound in
the whole smooth $\bar G$ category. The Bernstein block is a direct factor and the assertion on
this algebra finite over its center can be tested locally.
Take a finite free presentation, then test projectivity
of the first syzygy by localizing its $\Ext^1$ against
arbitrary modules. Finite free resolutions in each degree
commute with such localizations and a faithfully flat
\'etale test near the central point. Off the point the
module is zero.

The image of $\Lambda$ in $\bar G$ is still discrete and
injective, since the determinant valuation of $\Lambda$ is
zero. Restrictions of projectives of $\bar G$ are projective
over $k[\Lambda]$. The compact inductions of the
trivial representation from compact open subgroups are
projective generators, and their restrictions are free because
the action of $\Lambda$ on each coset set has finite, hence
trivial, stabilizers. Restrict a length-one resolution.
\end{proof}

\begin{proposition}\label[proposition]{d:prop:test}
Nonzero logarithmic inertia on \eqref{d:3} implies \eqref{d:2}.
\end{proposition}
\begin{proof}
By \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=343}{Corollary X.1.3}]{FS}, the Weil action on the standard leg
is that of the universal matrices. On sufficiently small
inertia its logarithm is the matrix coefficient $y$,
repeated on the inertial multiplicities with nonzero
scalar factors. Its only possible blocks
go from $L_2 i_{b_{-}!}\rho$ to $L_1 i_{b_{-}!}\rho$, since $\phi^{\fsig} N\phi^{-\fsig}=\qs^{-1}N$
and the other three entries are forced to vanish.
Inertia on this open subgroup has the form $1+t_\ell(g)N$.
It suffices to use a single $g$ from the discretized Weil
subgroup in the proof of \cite[Corollary X.1.3]{FS}. At a common wild
level the intersection of the kernel of the finite inertial part
with the open subgroup on which inertia acts unipotently on
\eqref{d:3}
contains a positive power of a lift of the tame generator,
and such a power has $t_\ell(g)\ne0$. We can therefore test $g-1$ on the complex before taking cohomology.

By \Cref{d:lem:vertex} the only possible block of $g-1$ is
a matrix of multiples of a class in $\Ext_G^{a-b}(\sppi,\stpi)$.
Nonvanishing on \eqref{d:3} implies $a>b$ since the simples
are distinct. For $U=\stpi,\sppi$ one has
\[
 H^0\bigl(k\otimes^{\mathbf L}_{k[\Lambda]} U[s]\bigr)
       =\operatorname{Tor}^{k[\Lambda]}_{-s}(k,U).
\]
By \Cref{d:lem:projective} this vanishes unless $s\in\{-1,0\}$.
The source and target of the nonzero map on \eqref{d:3}
must both survive, so $a=0$ and $b=-1$.
The group $\Ext^1_G(\sppi,\stpi)$ is one-dimensional. On any
extension the maximal central ideal acts by maps from $\sppi$ to $\stpi$,
hence by zero. In the fiber of the order, the two vertices are
one-dimensional, the arrow out of the submodule $\stpi$ is zero, and
the arrow from the quotient vertex $\sppi$ to $\stpi$ has one free parameter.
This is the class detected by the logarithm.
\end{proof}

\subsection{The passage through the tower}\label{d:sec:geom}
Fix the untilt $\widehat{\overline F}$ for the geometric leg and denote
the resulting geometric point by $*$. Inertia acts trivially on
$\breve F\subset\widehat{\overline F}$, the completion of the maximal
unramified extension. We will compare the modifications in \eqref{d:1}
with the Drinfeld tower over $\breve F$ to keep this inertia action.

\paragraph{Duality conventions.}
Write $D_+=\End(\OO(1/(2d)))$. For $g\in G$ and $h\in D_-^\times$ put
$g'={}^tg^{-1}$ and $h'=(h^{-1})^\vee$. Duality identifies $D_+$ with
$D_-^{\op}$, so the inverse in $h'$ makes $h\mapsto h'$ an
isomorphism of groups. The following table tracks the two actions
from a framed modification to Dat's tower.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Presentation & Split action & Division action\\
\midrule
Framed map $m$ & $m\mapsto gm$ & $m\mapsto mh^{-1}$\\
Dual map $m^\vee$ & $m^\vee\mapsto m^\vee(g')^{-1}$
                  & $m^\vee\mapsto h'm^\vee$\\
Lubin--Tate frame $s$ & $s\mapsto s\circ(g')^{-1}$ & $s\mapsto h's$\\
Drinfeld frame $\check s$ & $g_{\Dr}=g'$ &
             $\check s(a)\mapsto\check s(ah')$\\
\bottomrule
\end{tabular}
\end{center}
All four rows describe left group actions. The right frame action $m\mapsto mh$
yields the displayed left action by inversion. On cohomology a left
action is by pullback along the inverse.

\paragraph{Framed modifications.}
Trivialize the target in \eqref{d:1}. The locus of quotient maps
with stable kernel is the complement of the $F$-rational
hyperplanes in quotient projective space. A
destabilizing subbundle has rank $j<2d$ and degree at
least $-j/(2d)$, hence at least zero. As a subbundle of the trivial bundle
it has degree zero, so it is trivial and contains an $F$-line. Conversely
such a line destabilizes the kernel. Denote this Drinfeld domain by
$\Omega$. Trivializing the source as well gives the
$D_-^\times$-torsor $\mathcal M$ of framed maps $m$,
with left action
\begin{equation}\label{d:6}
             (g,h)m=g m h^{-1},\qquad
             (g,h)\in G\times D_-^\times.
\end{equation}
This is the one-leg infinite-level local modification
space. To compare with the customary positive
Lubin--Tate convention we dualize \eqref{d:1} to obtain
\[
             \OO^{2d} \xrightarrow{m^\vee}\OO(1/(2d)).
\]
The cokernel is still of length one at the leg, by dualizing
over the regular local ring there.
The action on the dual map is
\begin{equation}\label{d:7}
 m^\vee\longmapsto h'm^\vee(g')^{-1}.
\end{equation}

\paragraph{The Lubin--Tate space.}
The identification of the doubly framed modification with the
Lubin--Tate space is the one used in \cite[proof of Theorem IX.7.4]{FS}, before
a representation is chosen. For the infinite-level description see
\cite[\S23.3]{SWB}. The comparison for EL data with the level torsors is
\cite[\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/scholze-berkeley.pdf\#page=186}{Corollary 24.3.5}]{SWB}. For $F/\mathbb Q_p$
use the EL datum with scalar algebra $F$, Tate space $F^{2d}$ and
one-dimensional Lie quotient at the chosen embedding, with trivial
modification at the other embeddings. A bundle for
$\mathrm{Res}_{F/\mathbb Q_p}\GL_{2d}$ amounts to a bundle
on the curve with coefficients $F$, by
\cite[\href{https://arxiv.org/pdf/2208.09962v2\#page=10}{Proposition 1.7 and Corollary 1.8}]{LH}.
In the modification
description the completed coefficient algebra at the
geometric leg splits by embeddings and only the distinguished
factor changes. To fix the variance, the covariant
Dieudonn\'e construction in the proof of
\cite[\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/scholze-berkeley.pdf\#page=184}{Theorem 24.2.5}]{SWB} gives
$0\to\mathcal E_{\rm Tate}\to\mathcal E_b
\to i_{\infty *}\operatorname{Lie}X\to0$. The full Tate frame
trivializes the first bundle. For the basic formal
$\OO_F$-module $\mathbb X$ of height $2d$ the middle
bundle over the coefficient curve has rank $2d$ and
degree one, hence is $\OO(1/(2d))$. Its endomorphism algebra
is $\End_F^0(\mathbb X)=D_+$ by the basic isocrystal
description. This fixes both the positive modification
and the division group used in duality.
On the period chart
the $F$-linear sections of $\OO(1/(2d))$ give the images
of the Tate basis in the universal cover in
\cite[\href{https://arxiv.org/pdf/1211.6357v2\#page=67}{Theorem 6.5.4}]{SW}. At a geometric
point an $F$-independent frame has full generic rank. A
saturated image of smaller rank in $\OO(1/(2d))$ would have degree
at most zero by stability and be generically generated, hence would
be trivial of smaller rank. The determinant condition puts the
length-one defect at the chosen untilt. The cited EL comparison
gives the identification in families.

\begin{lemma}[The Drinfeld framing]\label[lemma]{d:lem:framing}
Over $\breve F$ the duality between the infinite-level Lubin--Tate
and Drinfeld spaces carries \eqref{d:7} to Dat's split framing action
by $g_{\Dr}={}^tg^{-1}$ and left level action by $h'=(h^{-1})^\vee$.
\end{lemma}
\begin{proof}
Scholze--Weinstein duality
\cite[\href{https://arxiv.org/pdf/1211.6357v2\#page=70}{Theorem 7.2.3 and \S7.3}]{SW}
identifies the infinite-level Lubin--Tate and Drinfeld spaces over
$\breve F$ with their two commuting actions and interchanges the period
maps. On rational data a frame $s$ of the Lubin--Tate universal cover
gives the dual frame $\check s$ by evaluation,
\[
              \check s(a)(v)=a(s(v)),\qquad a\in D_+,\quad v\in F^{2d}.
\]
Postcomposition by $h'$ on $s$ becomes precomposition by right
multiplication by $h'$ on $a$.

The rational dual has a model
$\check H=\mathbb X^{2d}$ with diagonal $D_+$-action. Its integral
Lie multiplicities need not be special. Choose a uniformizer
$\varpi_{D_+}$ of $D_+$ normalizing a maximal unramified subfield, with
conjugation inducing a generator of the residue Galois group.
On copy $i$, $0\le i<2d$, replace the action of $b$ by
$\varpi_{D_+}^i b\varpi_{D_+}^{-i}$, which preserves the maximal order.
The resulting $\mathbb Y$ is special because on its Lie algebra
each of the $2d$ embeddings over the distinguished embedding
occurs once. The original Lie algebra of $\mathbb X$
is one-dimensional and conjugation by $\varpi_{D_+}$ permutes these
embeddings transitively. The map
\[
 j_{\rm fr}=\operatorname{diag}(1,\varpi_{D_+},\ldots,\varpi_{D_+}^{2d-1}):
                 \check H\dashrightarrow\mathbb Y
\]
is a division-linear quasi-isogeny. Transport the split framing
action by $j_{\rm fr}$. This compares the generic fibers of the EL and special
formal module towers.
In the EL description over the distinguished embedding the Lie
quotient is a simple module for the split matrix algebra, so
each of the unramified characters occurs once. On $p$-torsion-free
test rings the scalar action of $\OO_F$ on Lie and the ranks
of the unramified idempotent pieces can be checked after inverting
$p$, by local freeness. See \cite[Theorem 6.5.4]{SW} and
\cite[\href{https://www.math.uni-bonn.de/people/rapoport/myalggeom/preprints/Drinfeldproblem.pdf}{Remark 4.2 and \S\S5--6}]{RZ}.

For the level structures of
\cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=16}{\S\S3.1.3--7}]{Dat}, write $\beta:\mathbb Y\to X$ for the framing
quasi-isogeny on the special fiber and $\alpha$ for the
left $\OO_{D_+}$-linear Tate basis, viewed rationally on
$D_+$. In the rational universal cover coordinates,
write $\check s=j_{\rm fr}^{-1}\beta^{-1}\alpha$, using the lift of the
quasi-isogeny on the universal covers
(\cite[\href{https://arxiv.org/pdf/1211.6357v2\#page=22}{Proposition 3.1.3(i)--(ii)}]{SW}, applied on nilpotent
thickenings, and Theorem 6.5.4). For $h'\in D_+^\times$
the action on these data is
\[
 (X,\beta,\alpha)\longmapsto
 \bigl({}^{h'}X,\ \beta\circ\mathbb Y(h'^{-1}),\
                  a\mapsto\alpha(h'^{-1}a h')\bigr).
\]
Here $\,{}^{h'}X(b)=X(h'^{-1}b h')$. The last formula is
linear for this new action and preserves the level lattices
even for a nonunit, since conjugation preserves the unique
maximal order. The transformed rational coordinate is
\[
 \check s'(a)=j_{\rm fr}^{-1}\mathbb Y(h')j_{\rm fr}\check s(h'^{-1}a h')
             =\check s(a h').
\]
This is Dat's left level action.

For the split action write $\check s(a)$ as a column of
values on a fixed basis of $F^{2d}$. Replacing $s$ by
$s\circ(g')^{-1}$ multiplies this column by
$((g')^{-1})^t$. Dat uses the change of framing
$\beta\mapsto\beta\circ({}^t g_{\rm Dr})_{\mathbb Y}$,
which acts on the same column by $(g_{\rm Dr}^t)^{-1}$.
Hence $g_{\Dr}=g'$. This accounts for the
inverse transpose in \cite[\S7.3]{SW} relative to the usual Drinfeld action.
\end{proof}

We choose the lattice on Dat's side and take its inverse image by
$g\mapsto{}^tg^{-1}$. The preceding isomorphisms over $\breve F$
respect inertia descent after extension to $\widehat{\overline F}$.
We use this descent on the complexes before taking cohomology.

\paragraph{The two contragredients.}
Define $\rho_+$ by $\rho_+(h')=\rho(h)$. If $h\in D_-^\times$
matches a regular elliptic element $g\in G$, then $h'$
matches $g^{-1}$. The character relation
\cite[Theorem 2.1.2]{Dat} gives
\[
 \Theta_{\JL(\rho_+)}(g^{-1})
   =(-1)^{2d-1}\Theta_{\rho_+}(h')
   =(-1)^{2d-1}\Theta_\rho(h)=\Theta_{\stpi}(g).
\]
Here $\Theta$ denotes the character and $\JL$ denotes transfer to the
split group. It follows that $\JL(\rho_+)=\stpi^\vee$ and $d_{\rho_+}=2$ in Dat's
segment notation.

The second dual arises in passing from the coefficient on the
torsor to a multiplicity space. For the right frame action
$m\mapsto mh$, the associated
coefficient is obtained by descent for the diagonal left action
\[
                 (m,v)\longmapsto (mh^{-1},\rho(h)v).
\]
Under \eqref{d:7} this is the left level action paired with
$\rho_+$. The finite deck group for a sufficiently deep level $a>0$ is
\[
 \overline D=D_+^\times/(K_a Z'),\qquad
 K_a=1+\varpi^a\OO_{D_+}\subseteq\ker\rho_+,\qquad Z'=\la\varpi\ra .
\]
Since $\rho_+$ is trivial on $Z'$, it factors through $\overline D$.
For a left $\overline D$-module $M'$ averaging gives
\[
 (M'\otimes\rho_+)_{\overline D}\simeq(M'\otimes\rho_+)^{\overline D}
 \simeq\Hom_{\overline D}(\rho_+^\vee,M').
\]
The index in Dat's decomposition is $[\bar\rho_+]$.
His bracket takes coinvariants of the diagonal action, and the
factor on which the division group acts is $\rho_+^\vee$.
See the decomposition preceding
\cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=45}{(5.2.7)}]{Dat}.

\paragraph{Finite level and the central lattice.}
Put $U=\mathcal M_{\Dr,a}/Z'$ on the Drinfeld tower. The map
$U\to\Omega$ is a finite \'etale $\overline D$-torsor.
The infinite level over the Drinfeld level $a$
is the $K_a$-torsor given by the compatible level bases.
The transition maps are finite \'etale torsors as in
\cite[\S3.1.4]{Dat} and \cite[\S6.5]{SW}. The height components
at level zero are translates of $\Omega$, and $Z'$ translates them
by $2d$ steps. The remaining level over each component
is a torsor under $\OO_{D_+}^\times/K_a$. Equivalently,
quotienting the original pro-\'etale torsor by the open
normal subgroup $K_a Z'$ of finite index gives this
finite torsor. The central actions of the split and
division groups are inverse since the diagonal center
acts trivially. Increasing $a$ gives the same coefficient
by averaging the kernel of the map of finite deck groups.
All these quotients are taken on the space before passing to
cohomology.

\begin{lemma}[The modification at finite level]\label[lemma]{d:lem:level}
Let $g_U:U\to *$ be the structural map. For a discrete subgroup
$\Lambda\subset G$ acting on $U$ by $g\mapsto{}^tg^{-1}$,
there is an inertia-equivariant isomorphism of complexes with
$\Lambda$-action
\begin{equation}\label{d:8}
            C\simeq
   \bigl((g_U)_\natural k\otimes_k\rho_+\bigr)^{\overline D}
                       [1-2d]((1-2d)/2).
\end{equation}
\end{lemma}
\begin{proof}
The Hecke kernel of \cite[\S IX.2]{FS} uses
the left adjoint of pullback, which commutes with base change by
\cite[Proposition VII.3.1]{FS}. On the smooth minuscule orbit of
dimension $2d-1$ the ordinary Satake sheaf is $k[2d-1]((2d-1)/2)$.
Relative Verdier dual followed by ordinary dual in the
solid kernel of \cite[\S\S VII.5 and IX.2]{FS} gives $k[1-2d]((1-2d)/2)$.
Extension by zero at the source restricts to $\Omega$
on the trivialized target. Pulling the source coefficient
to the trivializing finite torsor gives the constant
representation $\rho_+$. Finite \'etale pushforward
followed by the averaging idempotent recovers its
descent, and the idempotent commutes with the left
adjoint. The coefficient in \eqref{d:8} selects the
$\rho_+^\vee$-isotypic multiplicity space on cohomology,
Dat's bracket $[\bar\rho_+]$ in (5.2.7).

For simultaneous equivariance, pull the target chart back
to $\mathrm B\Lambda$ and use \cite[Proposition VII.3.1]{FS} on each term of the
\v Cech nerve of $*\to\mathrm B\Lambda$. Every comparison above
is natural both in a change of target frame and in the
inertia descent of the leg. By
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=320}{Proposition IX.1.1 and Corollary IX.2.3}]{FS} the latter action is the restriction
of the Weil action on the Hecke functor. For each
$g\in I_F$ the comparison intertwines $g$ in the category
of complexes with coherent discrete $\Lambda$-action.
This suffices to test $g-1$ after derived coinvariants.
\end{proof}

\subsection{Monodromy on a proper quotient}\label{d:sec:dat}

\paragraph{Choice of lattice.}
We use the discrete cocompact torsion-free lattices of
\cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=44}{\S5.2.5}]{Dat}. We may start with a lattice
$\Gamma=\Lambda'\times Z'$ with
$\Lambda'\subset\SL_{2d}(F)$ torsion-free cocompact.
One standard construction uses a totally real number
field with a completion $F$ (approximate a defining
polynomial at $p$ and a polynomial with distinct real
roots at infinity), and a totally imaginary quadratic
extension split at that finite place. The special unitary
group of the positive identity form is compact at all
archimedean places and split at the specified finite place. The
anisotropic arithmetic lattice theorem gives
a cocompact lattice in the finite factor, and Selberg's
lemma gives a torsion-free subgroup of finite index.
Adjoining $Z'$ gives a cocompact lattice in $G$ since
$F^\times/\langle\varpi^{2d}\rangle$ is compact. Its
intersection with the center is $Z'$ since
$\Lambda'$ is torsion-free and the scalar subgroup of
$\SL_{2d}(F)$ is finite.

We choose $\Lambda'$ so that the multiplicity
\[
 m^\emptyset_{\rho_+,\Gamma}=
 \dim\Hom_G\bigl(\JL(\rho_+),C^\infty(G/\Gamma,k)\bigr)
\]
is positive, as required in \cite[Proposition 5.2.9]{Dat}.
\Cref{d:sec:multi} proves that a finite-index subgroup of
$\Lambda'$ has this property while keeping $Z'$ fixed.
Set $\Lambda=\{g\in G:{}^tg^{-1}\in\Lambda'\}$ in accordance with
\Cref{d:lem:framing}. Since the split and division actions of
$Z'$ are inverse we obtain the identification
\[
           U/\Lambda'=\mathcal M_{\Dr,a}/\Gamma .
\]
By \cite[Fact 5.2.6]{Dat} this quotient with its descent is the
analytification of a proper smooth variety $S_{\Gamma,a}$ over
$F$, with the action of the finite group $\overline D$. The action of
$\Lambda'$ is free and properly discontinuous on the height
components at level zero by Drinfeld uniformization, and the
finite levels are equivariant covers.

\begin{lemma}[Derived coinvariants at finite level]
There is an inertia-equivariant identification
\begin{equation}\label{d:9}
 H^0\bigl(k\otimes^{\mathbf L}_{k[\Lambda]} C\bigr)
       \simeq
 \bigl(H^{2d-1}_{\rm\acute et}(S_{\Gamma,a,\bar F},k)
                                    \otimes_k\rho_+\bigr)^{\overline D}
                                       ((2d-1)/2).
\end{equation}
\end{lemma}
\begin{proof}
For a discrete free action as above let $h:U/\Lambda'\to *$.
By adjunction and descent
\begin{equation}\label{d:10}
                ((g_U)_\natural k)_{h\Lambda'}
                      \simeq h_\natural k .
\end{equation}
Here the subscript denotes homotopy coinvariants. In the solid
category of \cite{FS}, mapping the left side to a complex $M$ on the
point gives
\[
 \RHom_U(k,g_U^*M)^{h\Lambda'}
      \simeq \RHom_{U/\Lambda'}(k,h^*M).
\]
This is descent along the torsor $U\to U/\Lambda'$, and is natural
for inertia and the residual finite group. Tensoring by $\rho_+$
and applying the finite averaging idempotent commute with
\eqref{d:10}.

To identify the result with ordinary derived coinvariants, use
\cite[Propositions VII.7.1 and VII.6.5]{FS} on the neutral stratum
and at the geometric point. After the finite averaging and the shift
in \eqref{d:8} the input to the bar construction is lisse, with the
action restricted from the smooth representation $C$ along
$\Lambda\simeq\Lambda'$. At simplicial degree $j$ this construction
uses the direct sum of copies of $C$ indexed by $\Lambda^j$, with
the given action in the face maps. The embedding of complexes of
discrete modules in the solid category at the point preserves these
sums and the geometric realization by the extension-of-scalars
description in \cite[Propositions VII.6.4 and VII.6.5]{FS}. Hence the resulting complex is
$k\otimes^{\mathbf L}_{k[\Lambda]} C$, functorially for each element
of inertia.

The map $h$ is now proper smooth of dimension $2d-1$. By
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=260}{Proposition VII.3.5}]{FS},
$h_\natural k=Rh_*k[2(2d-1)](2d-1)$. Here $Rh_*k$ computes ordinary
$\ell$-adic cohomology. Take the torsion comparison, pass to the
inverse limit on this proper space and extend scalars, as in
\cite[Proposition VII.6.5 and proof of Theorem IX.3.1]{FS}. The proper analytic--algebraic
comparison is the one in \cite[Fact 5.2.6]{Dat}. Combining the shift
and twist with $[1-2d]((1-2d)/2)$ in \eqref{d:8} gives $[2d-1]((2d-1)/2)$, which
proves \eqref{d:9}.
\end{proof}

\begin{proposition}\label[proposition]{d:prop:proper}
The right side of \eqref{d:9} has nontrivial logarithmic inertia.
\end{proposition}
\begin{proof}
In Dat's notation the dimension parameter is $2d$, the level is $a$,
the representation is $\rho_+$ and $\Gamma_Z=Z'$. The integer
$d_{\rho_+}$ is the length of the segment defining $\JL(\rho_+)$.
By \cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=30}{Theorem 4.3.1}]{Dat}
the logarithm $N_{\rho_+}$ on $R\Gamma_c[\rho_+]$ has nilpotence
order $d_{\rho_+}=2$. This is condition (i) of
\cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=46}{Proposition 5.2.9}]{Dat}.
Its cohomological hypothesis is
\cite[\href{https://arxiv.org/pdf/math/0604020v1\#page=28}{Theorem 4.1.2 (Boyer)}]{Dat},
and $m^\emptyset_{\rho_+,\Gamma}>0$ by the choice of $\Gamma$.
Condition (ii) therefore gives
\[
 N_{\rho_+,\Gamma,2d-1}\ne0
   \quad\text{on}\quad H^{2d-1}(S_{\Gamma,a,\bar F},k)[\bar\rho_+].
\]
By the description following \cite[(5.2.7)]{Dat}, this operator
is the logarithm of inertia on the multiplicity space just computed.
The twist in \eqref{d:9} is unramified, so the same nonvanishing
holds on \eqref{d:3}.
\end{proof}

This proves \eqref{d:2} by \Cref{d:prop:test}.
Dat's theorem applies to the right side of \eqref{d:9}, a summand
of the middle cohomology of the proper variety up to a Tate twist.

\subsection{The extension class along the divisor}\label{d:sec:family}
The unramified self-twists of $\pi$ form $\mu_{\fsig}$ by
\Cref{b:sec:top}. A common twist preserving the two adjacent
roots cannot interchange them since $\qs^2\ne1$. The representation $\stpi$, and
hence also $\rho$, has the same self-twists. Put $R_u=k[u^{\pm1}]$
and consider the map
\[
 \iota_u:\OrdZero\longrightarrow R_u,\qquad
       x_1\longmapsto\qs^{-1/2}u^{\fsig},\qquad
       x_2\longmapsto\qs^{1/2}u^{\fsig} .
\]
This is the finite \'etale cover of the divisor by unramified twists.
It makes $R_u$ free over $\OrdZero$ with basis $1,u,\ldots,u^{\fsig-1}$.
We will show that after this base change the action of inertia on
\eqref{d:3} is constant. A single nonzero matrix entry of that action
minus the identity will then prove the unit assertion.

\paragraph{The external action.}
Write $\mathcal D_{\rm ord}$ for the automorphic category
over the ordered chart $\Spec\OrdA$. The commuting external
$\OrdZero$-actions on $T_0,B_0$ will be retained. Specifically we work
in $\operatorname{Mod}_{\OrdZero}(\mathcal D_{\rm ord})$ formed over $k$,
so the internal spectral algebra is still $\OrdA$. The two actions
are independent on general objects. The functor
$D$ and the transformation $y$ act on these module objects.
Their compatibility with extension of the external scalars follows from the
two-sided bar construction, since both the action and its morphisms
are continuous and linear. The same argument applies with $R_u$
in place of $\OrdZero$.

On the neutral stratum these conventions have a useful
module description. In the Bernstein block of \Cref{b:sec:top}
extend the compact projective generator $\Pi$ freely from the
symmetric center $\SymZ{2}$ to the ordered chart $\OrdA$. The result is a
compact generator by adjunction, since restriction of scalars
preserves sums and detects zero objects. Its derived endomorphism
algebra is $(H\otimes_{\SymZ{2}}\OrdA)^{\op}$ in degree zero. The chart
is flat over $\SymZ{2}$ and $\Pi$ is compact projective. Adjoining the
external $\OrdZero$-action tensors this algebra over $k$ with $\OrdZero$,
by the same free module argument. Derived Morita theory therefore
computes extensions of objects in the heart by ordinary module
extensions over the resulting algebra.

\paragraph{Unramified twists of the modification.}
Normalize $v_F(\varpi)=1$. Put $\rho_u(h)=\rho(h)u^{v_F(\Nrd h)}$
and let $C_u$ be the standard Hecke transform of $i_{b_{-}!}\rho_u$.
On $i_{b_{-}!}\rho_u$ the symmetric center acts through
$\SymZ{2}\to\OrdA\to \OrdZero\xrightarrow{\iota_u}R_u$. An
$R_u$-linear equivariant endomorphism of the representation
is scalar over $R_u$ by untwisting and Schur's lemma, and
these scalars are determined at closed points by \cite[Theorem 6.6.1]{HKW}.
Specialization at $u=\lambda$ commutes with the leg
and its central action since it is the cofiber of $u-\lambda$.
We lift $i_{b_{-}!}\rho_u$ to the indicated ordering using the two roots in $R_u$.
This action is defined on the representation itself, whose mapping
space of endomorphisms is discrete.

\begin{lemma}[Constancy on the lattice]\label[lemma]{d:lem:constant}
There is an inertia-equivariant isomorphism
\begin{equation}\label{d:eq:constant}
 H^0(k\otimes^{\mathbf L}_{k[\Lambda]} C_u)
    \simeq H^0(k\otimes^{\mathbf L}_{k[\Lambda]} C)\otimes_k R_u .
\end{equation}
\end{lemma}
\begin{proof}
Fix a reference determinant $s_0$ of a modification
at our geometric leg. On the doubly framed diagram \eqref{d:6} put
\[
          b(m)=v_F(\det m/s_0).
\]
Both determinants have divisor $\infty$. Their ratio is thus
an automorphism of the trivial line on the relative curve,
a section of $\underline{F^\times}$ by the description
of the neutral stratum. Therefore $b$ is
locally constant and
\[
 b(gmh^{-1})=b(m)+v_F(\det g)-v_F(\Nrd h).
\]
It is inertia invariant, since the change of $s_0$ under
inertia has valuation given by a continuous homomorphism
from a profinite group to $\mathbb Z$. Multiplication of the
coefficient at $m$ by $u^{b(m)}$ intertwines the two descent data by
the identity
\[
 u^{b(gmh^{-1})}\rho_u(h)
        =u^{v_F(\det g)}\rho(h)u^{b(m)}.
\]
This identification commutes with inertia. Applying the Hecke kernel
and the left adjoint, which commutes with extension of scalars by the
projection formula, gives an isomorphism of complexes with $G$ and
inertia actions
\[
      C_u\simeq(C\otimes_k R_u)\otimes u^{v_F\circ\det}.
\]
This calculation precedes any quotient by $\langle\varpi\rangle$,
since $\rho_u(\varpi)=u^{2d}$. The twist is trivial on
$\Lambda\subset\SL_{2d}(F)$, so the isomorphism induces
\eqref{d:eq:constant} by extending the bar complex term by term
and using flatness of $R_u$ over $k$.
\end{proof}

\begin{lemma}[The two lines over the divisor]\label[lemma]{d:lem:descent}
With the external $R_u$-action we have
\[
L_1 i_{b_{-}!}\rho_u\simeq B_0\otimes_{\OrdZero}R_u,\qquad
 L_2 i_{b_{-}!}\rho_u\simeq (T_0\otimes_{\OrdZero}R_u)[-1].
\]
Over $\OrdZero$ there is an identification $D T_0[-1]\simeq B_0$
respecting the external action.
\end{lemma}
\begin{proof}
After forgetting the Weil action the two ordered transforms $L_i i_{b_{-}!}\rho_u$
are retracts of $C_u$. They are supported
on the neutral stratum. In each degree their type spaces
are finite projective over $R_u$, since a compact open
type subgroup sees no unramified twist and the type
spaces of $C$ are finite-dimensional. The same holds for the two
vertex functors. Before ordering, the induced regular
projective $\Pi$ of \Cref{b:sec:top} is a summand of a finite sum of
copies of the type projective. After extension of the center the
two vertex functors split off from the functor represented by $\Pi$,
whose values on ordered objects are computed before ordering by
extension--restriction adjunction.

For either vertex, cohomology commutes with specialization at $u=1$
because $u-1$ acts injectively on these projective modules. Since
$\Spec R_u$ is connected, this one fiber determines their ranks.
By \eqref{d:2} the only nonzero ranks are one at the first vertex
in degree zero for $L_1 i_{b_{-}!}\rho_u$ and one at the second vertex in degree
one for $L_2 i_{b_{-}!}\rho_u$. The two rank-one modules are free over the Laurent
principal ideal domain $R_u$. The internal $\OrdA$-action on each is
induced by $\OrdA\to \OrdZero\xrightarrow{\iota_u}R_u$, and the off-diagonal
corners act by zero. These conditions give the two identifications over $R_u$.

The identity $D L_2 i_{b_{-}!}\rho_u=L_1 i_{b_{-}!}\rho_u$ gives
\[
           (D T_0[-1])\otimes_{\OrdZero}R_u
                      \simeq B_0\otimes_{\OrdZero}R_u
\]
with the external action. Restrict $D T_0[-1]$ to the complement
of the neutral stratum. Its scalar extension to $R_u$ vanishes,
so it already vanishes over $\OrdZero$, since forgetting scalars
after extension gives a direct sum of $\fsig$ copies.
On the neutral stratum apply the two vertex functors. By faithful
flatness the result is concentrated in degree zero, with a
projective module of rank one at $\ProjA$ and zero at $\ProjB$.
The internal $\OrdA$-action
on the line equals the external one via $\OrdA\to \OrdZero$, as
can also be checked after this base change. Since
$\operatorname{Pic}(\OrdZero)=0$ this proves
$D T_0[-1]\simeq B_0$ with the external action.
\end{proof}

\begin{lemma}[Forgetting the external action]\label[lemma]{d:lem:forget}
The forgetful map
\[
 \Ext^1_{\mathcal H\otimes_k \OrdZero}(T_0,B_0)
    \longrightarrow \Ext^1_{\mathcal H}(T_0,B_0)
\]
is an isomorphism of free $\OrdZero$-modules of rank one with
generator $p\delta$.
\end{lemma}
\begin{proof}
In any $\mathcal H$-extension of $T_0$ by $B_0$,
multiplication by $t$ factors through a map $T_0\to B_0$,
which is zero by the disjoint vertices. Hence the internal action
factors through $\OrdZero$, supplying a commuting external action.
It is unique, since the difference of the internal action of $a\in\OrdA$ and the
external action of its residue $\bar a\in \OrdZero$ vanishes
on submodule and quotient, so again factors through $T_0\to B_0$.
Every equivalence of extensions respects this action.

In the ordinary quotient $\mathcal H/t\mathcal H$ the
upper-right corner is $t\OrdA/t^2\OrdA$, free of rank one
over $\OrdZero$. Evaluating the matrix entries at $t=0$
instead would lose this entire corner. The two vertex
modules are free of rank one, the arrow out of $B_0$
vanishes, and the arrow from the $T_0$ vertex to the
$B_0$ vertex has one free coefficient $v\in \OrdZero$.
The product relations impose no further equation.

Choose the basis $t e_{12}$ of this corner, with $e_{ij}$
the ambient matrix units. Right multiplication by $t e_{12}$
is $j$ in \eqref{d:4}, as in \Cref{n:sec:arrows}. Forgetting
the external action sends coefficient one to $p\delta$
in the notation
\[
       p:\ProjA\to B_0,\qquad \delta:T_0[-1]\to\ProjA
\]
of \eqref{d:4}. The pushout of the second resolution along
the quotient from the first has $t e_{12}$ acting by one
and $e_{21}$ by zero. Applying
$\RHom(-,B_0)$ to that resolution gives $\OrdZero$ from the
$\ProjA$ term and zero from $\ProjB$. Hence $p\delta$ generates both groups.
\end{proof}

\begin{proof}[Conclusion of the proof of \Cref{d:th:main}]
Under the identification of \Cref{d:lem:descent}, $y(T_0[-1])$
is an extension of $T_0$ by $B_0$ with external $\OrdZero$-action.
Objects extended by zero from the neutral stratum are closed
under extensions by the localization triangle. On this open the
external module category is the derived category of modules over
$\mathcal H\otimes_k\OrdZero$, where
$\mathcal H=H\otimes_{\SymZ{2}}\OrdA$ as in \Cref{n:sec:arrows}. The class therefore
has an ordinary short exact sequence representative. By
\Cref{d:lem:forget} we may write
\[
 y(T_0[-1])=v\,p\delta,\qquad v\in\OrdZero .
\]
After extension to $R_u$, the morphism $y(L_2 i_{b_{-}!}\rho_u)$ is divisible
by $\iota_u(v)$ in the category with external $R_u$-action.
This follows from \Cref{d:lem:descent} and translation by $D$.
Any change of the isomorphism for $L_1 i_{b_{-}!}\rho_u$
multiplies the class by an element of $R_u^\times$.

Take $g$ in the open inertia subgroup used in \Cref{d:prop:test}
with $t_\ell(g)\ne0$. The finite inertial part is unchanged by
the twist. To apply the compatibility with the Weil
action, note that $i_{b_{-}!}\rho_u$ is compact even after forgetting $R_u$.
For $K=\OO_{D_-}^\times$ the valuation of the reduced
norm identifies $D_-^\times/K$ with $\mathbb Z$. As smooth
representations we have
\[
 \rho_u\simeq\rho\otimes_k k[D_-^\times/K]
       \simeq\cInd_K^{D_-^\times}(\rho|_K).
\]
Multiplication by $u$ is the shift on the regular representation of
$\mathbb Z$. Naturality on compact objects in
\cite[Corollary X.1.3]{FS} identifies the action of $g$ with the
universal matrix compatibly with this automorphism, hence with
the external $R_u$-action. In the decomposition of $C_u$ into copies
of $L_i i_{b_{-}!}\rho_u$ the entries of $g-1$ are therefore multiples of
$y(L_2 i_{b_{-}!}\rho_u)$. It follows that the action of
$g-1$ on the left of \eqref{d:eq:constant} is divisible by
$\iota_u(v)$. On the right it is the scalar extension of a nonzero
$k$-linear map by \eqref{d:9} and \Cref{d:prop:proper}. Choosing a vector and a
linear functional over $k$ with nonzero pairing against this map
shows that $\iota_u(v)R_u$ contains a nonzero constant. Hence
$\iota_u(v)$ is a unit, and $\OrdZero/(v)=0$ by faithful flatness.
We have proved
\[
           y(T_0[-1])=v\,p\delta,\qquad v\in \OrdZero^\times .
\]
Changing the original unramified twist rescales both $x_i$ by
the same nonzero constant, preserving the divisor and its units.
\end{proof}
\section{Exchange triangles at a node}\label{r:sec:assembly}

\subsection{The node}
Consider the component of $\sigma^2$, with $\dim\sigma=d$.
We work on the ordered chart of \Cref{n:sec:ordered}. The other
chart interchanges $x_1$ and $x_2$. In an eigenbasis of $M_\sigma$,
\eqref{r:M} kills all entries of $N$ except the one from the second
line to the first. The corresponding stack is the quotient
\[
    [\Spec R/\mathbb G_m^2],\qquad R=\OrdA[y]/(ty).
\]
Write $L_1,L_2$ for the eigenlines and $D=L_1L_2^{-1}$. As a function
$y$ has character $D^{-1}$, so multiplication gives the universal
map $\OO\to D$ and the transformation $y:\id\to D$ on the automorphic
category. We use the same letter for a line and its action.

On the neutral stratum let $\ProjA,\ProjB$ be the two ordered
inductions of \Cref{n:sec:arrows}. We use the same notation for
their extensions by zero. In the order of \Cref{b:th:order}
they are the first and second columns, and $\ProjA$ is the
Whittaker sheaf on the chart. Extension by zero takes the two
$\mathcal H$-projective resolutions \eqref{d:4} to the following
triangles. Their cokernels $B_0,T_0$ are annihilated by $t$.
\begin{equation}\label{r:14}
 \begin{gathered}
 \ProjB\xrightarrow{\iota}\ProjA\xrightarrow{p}B_0\to,\qquad
 T_0[-1]\xrightarrow{\delta}\ProjA\xrightarrow{j}\ProjB\to,\\
 j\iota=t,\quad \iota j=t,\quad
 \RHom(\ProjA,j)\ \text{invertible},\qquad
 \RHom(T_0[-1],B_0)=\OrdZero\cdot p\delta .
 \end{gathered}
\end{equation}
By \Cref{d:th:main},
\begin{equation}\label{r:15}
          DT_0[-1]\simeq B_0,\qquad y(T_0[-1])=v p\delta,
                        \quad v\in \OrdZero^\times.
\end{equation}
We shall use the invertibility of $v$ to show that the unit of the
Whittaker adjunction generates every nonzero weight space of $c_G\ProjA$.

We continue to denote the adjoint functors by $a_G,c_G$ after the
central flat base changes of \Cref{r:sec:gap}. For $c_G$ this convention
can be checked by testing on a perfect complex $U$. The corepresenting
object $a_G(U)$ is compact on our component. Maps from it commute with
principal localization by the telescope formula and with finite
\'etale extension by writing the extension as a summand of a finite
free module. The same computation applies to retracts of extended
tests. These include every character of the ordering torus, since
$L_1,L_2$ split off from $V$, their duals split off from $V^\vee$,
and tensor products give the other characters.

\begin{proposition}\label[proposition]{n:prop:node}
On the ordered chart the unit identifies $c_G\ProjA$ with $R$.
One can identify $c_G\ProjB$ so that $c_Gj$ is the quotient
by $(y)$ and $c_G\iota$ is multiplication by $t$. The three other
images are
\[
 c_G\ProjB\simeq R/(y),\qquad c_GB_0\simeq R/(t),\qquad
 c_GT_0\simeq (y)[1].
\]
\end{proposition}
\begin{proof}
For $a\in\mathbb Z$ put
\[
 H_X(a)=\RHom(\ProjA,D^a X)\simeq\Gamma(D^a\otimes c_GX)
                         =(c_GX)_{D^{-a}} .
\]
All other weights vanish
for $X=\ProjA,\ProjB$ because the total degree is zero. By
\eqref{n:eq:transport} the inducing degrees of
$D^a\ProjA,D^a\ProjB$ are $(a,-a)$ and $(-a,a)$, respectively. The polygon
bound in \Cref{n:lem:polygon} excludes the neutral stratum when
the first degree is negative. We obtain
\[
     H_{\ProjA}(a)=0\ \ (a<0),\qquad H_{\ProjB}(a)=0\ \ (a>0).
\]
The same bound gives $\RHom(K,D\ProjB)=0$ for every $K$ extended by zero
from the neutral stratum.

Let $s=D\delta:B_0\to D\ProjA$ using \eqref{r:15}. Its cone is $D\ProjB$,
so postcomposition with $s$ is invertible on maps from any such $K$.
Naturality gives
\[
         y(\ProjA)\delta=s\,y(T_0[-1])=s\,v\,p\delta.
\]
Precomposition by $\delta$ takes $\RHom(\ProjA,B_0)=\OrdZero p$ isomorphically
onto $\RHom(T_0[-1],B_0)$ by \eqref{r:14}. Applying the preceding
observation to both sources gives
\[
                            y(\ProjA)=s\,v\,p.
\]
Here $v$ acts on $B_0$, which is killed by $t$. Any lift of
$v$ to $\OrdA$ induces the same automorphism of $B_0$.

Under adjunction, multiplication by $y$ on
$\RHom(D^{-a},c_G X)$ is precomposition with the arrow
$D^{-a-1}\otimes y:D^{-a-1}\to D^{-a}$. On $H_X(a)$ this is
\[
 f\longmapsto (Df)y(\ProjA)=y(D^aX)f=(D^a y(X))f.
\]
The last equality uses that $D$ is a line in cohomological
degree zero. This identifies the maps between weight spaces,
as well as the spaces themselves.

For $a\ge0$ the two translated triangles of \eqref{r:14} give
\[
 \cofib\bigl(H_{\ProjB}(a)\xrightarrow{\iota_*} H_{\ProjA}(a)\bigr)
       \simeq H_{B_0}(a)
       \xrightarrow[\sim]{(D^a s)_*} H_{\ProjA}(a+1).
\]
At $a=0$ the first arrow is the inclusion $t\OrdA\hookrightarrow \OrdA$.
For $a>0$ its source vanishes. Multiplication by $y$ from $H_{\ProjA}(a)$
to $H_{\ProjA}(a+1)$ is the map through this cofiber followed by
$v$ and the displayed isomorphism, since $y(D^a\ProjA)=D^ay(\ProjA)$.
It follows that $H_{\ProjA}(0)=\OrdA$, all positive terms are $\OrdZero$, and the successive
images of the identity generate them. The unit $R\to c_G\ProjA$ is
therefore invertible on every weight.

It remains to rule out negative $a$ for $\ProjB$. We have $H_{T_0}(0)=0$ because $\RHom(\ProjA,j)$ is invertible.
For $a<0$ the two triangles and $B_0\simeq DT_0[-1]$ give
\[
     H_{T_0}(a)\simeq H_{\ProjB}(a)\simeq H_{B_0}(a)[-1]
                    \simeq H_{T_0}(a+1)[-2].
\]
Descending induction gives zero in all these degrees. Only
$H_{\ProjB}(0)=t\OrdA\simeq \OrdA$ remains, so $c_G\ProjB$ is concentrated in
cohomological degree zero, with $y$ acting by zero.

Identify $c_G\ProjB$ with $R/(y)$ by using $j$ as the generator of
$H_{\ProjB}(0)$. The map $c_G j$ sends $1$ to that generator, so it is
the quotient. The identity $\iota j=t$ then forces $c_G\iota$ to
be multiplication by $t$. This is injective because
$\operatorname{Ann}_R(t)=(y)$. Taking the two cofibers in
\eqref{r:14} gives $R/(t)$ and $(y)[1]$, with their torus actions.
\end{proof}

As an equivariant module $(y)$ is $D^{-1}\otimes R/(t)$, since $y$ has weight
$D^{-1}$ and annihilator $(t)$. In particular $c_GB_0$ and $c_GT_0$
are supported on the same branch of the node, as shown in
\Cref{n:fig:node}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, line cap=round, line join=round]
  \draw[ink,line width=1.1pt] (-3.8,0) -- (4.5,0);
  \draw[teal!70!black,line width=1.1pt] (0,-1.4) -- (0,1.65);
  \fill[ink] (0,0) circle (2pt);
  \node[anchor=south east,text=ink] at (4.5,0.04)
       {$y=0\qquad c_G\ProjB\simeq R/(y)$};
  \node[anchor=north west,text=teal!70!black,align=left] at (0.12,-0.08)
       {$t=0\qquad c_GB_0\simeq R/(t)$\\[2pt]
        $\phantom{t=0\qquad}c_GT_0\simeq (y)[1]$};
  \node[anchor=east,align=center] at (-0.8,1.04)
       {Both branches\\[2pt]$c_G\ProjA\simeq R$};
  \draw[black!60,thin] (-0.73,1.05) -- (0,1.05);
  \draw[black!60,thin] (-2.0,0.54) -- (-2.0,0);
\end{tikzpicture}
\caption{Supports on the node $ty=0$, transverse to the common divisor
$\Spec\OrdZero$. The horizontal branch is $y=0$ and the vertical branch is $t=0$.}
\label{n:fig:node}
\end{figure}

Without \eqref{r:15}, the separate weight spaces do not determine
$c_G\ProjA$. In \Cref{n:ex:contraction} the same weight spaces occur
with zero maps between successive weights.

\subsection{The exchange triangles}\label{n:sec:exchange}
On the chart meeting $x_2=\qs x_1$ and excluding $x_1=\qs x_2$,
let $a,b\in\mathbb Z$. We keep each degree attached to its root
when reversing the two letters,
\[
 \begin{array}{c|cc}
        &\text{first factor}&\text{second factor}\\ \hline
   Y(a,b)  &(x_1,a)&(x_2,b)\\
   Y'(a,b) &(x_2,b)&(x_1,a).
 \end{array}
\]
Set $B(a,b)=L_1^aL_2^bB_0$.

\begin{proposition}[Exchange]\label[proposition]{n:prop:exchange}
\begin{enumerate}
\item Two adjacent letters of different inertial classes may be interchanged, together
with their degrees. The same holds for two letters of the same inertial class on the open
where their roots are distinct and not linked.
\item Near a linked pair with distinct roots there are triangles
\begin{equation}\label{r:3}
 \begin{aligned}
 Y'(a,b)&\longrightarrow Y(a,b)\longrightarrow B(a,b)\to,\\
 B(a,b)&\longrightarrow Y(a+1,b-1)\longrightarrow Y'(a+1,b-1)\to .
 \end{aligned}
\end{equation}
\end{enumerate}
Both statements hold for two adjacent letters in a longer word, with the external
actions of all letters.
\end{proposition}
\begin{proof}
Applying $D$ to the second triangle of \eqref{r:14} makes its
first term $B_0$ by \eqref{r:15}. Translation of this triangle
and the first triangle of \eqref{r:14} by $L_1^aL_2^b$ now gives
\eqref{r:3} by \eqref{n:eq:transport}. On the unlinked open
$\iota,j$ are isomorphisms, proving (1) for equal inertial classes.
For different inertial classes the comparison over the external
Laurent ring in \Cref{n:sec:arrows} permits separate translation
of each letter.

For equal inertial classes the coordinates in induction order
act by $(x_1,x_2)$ on the forward summand and by $(x_2,x_1)$
on the reverse summand. We permute the external variables with
the letters, so each original variable acts by the same root on
both sides.
The maps in \eqref{r:14} are $\OrdA$-linear and the identification in
\eqref{r:15} respects the external action. Hence the translated
triangles also respect the actions of the original two coordinates.
The two factors form a single block in a coarser parabolic.
Induction with the remaining factors is exact and transitive,
which gives the last statement.
\end{proof}

\Cref{r:sec:ceil,r:sec:overlap} use the common term $B(a,b)$ and linearity
over the coefficients. The roots of the remaining letters may
coincide with either root of the pair.
\section{The comparison for two factors}\label{r:sec:pair}
Let $n=d_1+d_2$ and let $P$ be the parabolic of $\GL_n$ with blocks
$d_1,d_2$. Assume $\mathrm H(<n)$ as in \Cref{n:hyp:rank}. We fix the component for two irreducible Weil representations
$\sigma_1,\sigma_2$ of these widths.

\begin{proposition}\label[proposition]{n:prop:two}
For every $X$ on the chosen Levi component and every
$D\in\Perf(\Par_P)$, the map $\Theta_{P,X}(D)$ is invertible. In particular
\eqref{r:1} is an equivalence on this component.
\end{proposition}

For a repeated inertial class the comparison has to be checked
on two opens. Where the roots are distinct we can use
\Cref{n:prop:node}. Near a double root the eigenlines no longer
separate. There we use the tautological quotient on the flag and
test the adjunction unit against tensor powers of the multiplicity
bundle. The induction hypothesis applies only to the Levi.

\subsection{An exact comparison on the flag}\label{r:prop:relax}
Let $X=A_{\sigma_1}(0)\boxtimes A_{\sigma_2}(0)$. Then $c_MX=\OO$ by
\Cref{n:prop:letter}. For perfect $D$ on $\Par_P$ apply \eqref{r:8} to the
coefficient $p_P^*V'\otimes D$, with $V'$ a varying perfect test on $\Par_G$. By
\Cref{n:prop:natural} the source is $\Gamma(\Par_G,V'\otimes p_{P*}D)$. Define
$\mathcal Y(D)\in\QC(\Par_G)$ by
\[
 \Gamma(\Par_G,V'\otimes \mathcal Y(D))=\Ht_G(\KK_P(p_P^*V'\otimes D)(X)).
\]
The duals of perfect tests form a set of compact generators.
Restricted Yoneda therefore represents the exact $k$-linear functor
of $V'$ in this form. The comparison gives a morphism of exact functors
\[
                \Upsilon(D):p_{P*}D\longrightarrow \mathcal Y(D).
\]
For any perfect $V$, replacing $D$ by $D\otimes p_P^*V$ replaces $V'$
by $V'\otimes V$ in the same counit, naturally in both tests.
Moving $V$ across the pairing with $V'$ gives
\[
        \Upsilon(D\otimes p_P^*V)\simeq \Upsilon(D)\otimes V
\]
as an equivalence of arrows. This reindexing makes $\Upsilon$ linear
over the symmetric Laurent center. On the principal open
defined by inverting $f$ in this center we may use maps between
restrictions of perfect coefficients and take retracts there.
The Hom complexes of such coefficients localize by the
telescope formula, and the functor to localized arrows inverts
multiplication by $f$. It therefore extends to these localized
Hom complexes and to the idempotent completion.
By \eqref{s:eq:p} we have $\mathcal Y(\OO)=c_G(\Eis_P X)$. On global sections
$\Upsilon(\OO)$ is the comparison at multidegree zero and is invertible by
\Cref{n:lem:binary}.

\begin{lemma}\label[lemma]{n:lem:reduce}
\Cref{n:prop:two} follows if $\Upsilon(D)$ is invertible for all perfect $D$.
\end{lemma}
\begin{proof}
Taking global sections shows that $\Theta_{P,X}(D)$ is invertible for all $D$. By
\eqref{s:eq:u} this gives $\Theta_{P,U\star X}(\OO)$ for every representation $U$
of $\widehat M$. Given $a,b\in\mathbb Z$ take the external product of
$\Sym^{|a|}(\Std_1)$ and
$\Sym^{|b|}(\Std_2)$, dualizing the corresponding
representation for a negative exponent. On the fixed component this
is a nonempty finite sum of copies of
$\mathcal L_{\sigma_1}^{a}\boxtimes\mathcal L_{\sigma_2}^{b}$.
It follows that $\Theta_{P,X'}(\OO)$ is invertible for
$X'=A_{\sigma_1}(a)\boxtimes A_{\sigma_2}(b)$. These objects generate, and
$\Theta_{P,-}(\OO)$ is exact and continuous. Now
\Cref{r:lem:unit,n:prop:natural} give the claim.
\end{proof}

\subsection{Different inertial classes}
By \Cref{r:lem:noexcess} the map $p_P$ is an isomorphism on this component, so
$p_{P*}\OO=\OO$. We claim $c_G(\Eis_PX)\simeq\OO$. The component is a product of
two copies of $\mathbb G_m\times \mathrm B\mathbb G_m$. It suffices to compute
$\Ht_G(\mathcal L_{\sigma_1}^a\mathcal L_{\sigma_2}^b\star\Eis_PX)$ for all $a,b$.
By \Cref{n:sec:transport} this is the Whittaker coefficient of
the word $Y(a,b)$. It vanishes if $a+b\ne0$. If $a+b=0$
and $a\ne0$, order the letters with the negative degree first by
\Cref{n:prop:exchange} and use \Cref{n:lem:zerocut}. For $a=b=0$
the coefficient is the regular module over
$k[z_1^{\pm1},z_2^{\pm1}]$ by \Cref{n:lem:zerocut,n:prop:letter}
and \Cref{r:lem:centeraction}. This proves the claim. Both sides of
$\Upsilon(\OO)$ are concentrated in character zero, so invertibility on
global sections suffices. Since $p_P$ is an isomorphism, every $D$
is a pullback from $\Par_G$, proving invertibility of $\Upsilon(D)$.

\subsection{One inertial class, distinct roots}
On the ordered distinct-root cover take the chart of
\Cref{r:sec:assembly} and its translate by the transposition.
On the first chart the node has ring $R$ of \eqref{n:eq:ordered}. A line stable under the return
operator is one of the two eigenlines. These choices give disjoint open
and closed pieces of the flag. The first eigenline is always stable under
$N$. The second is stable on the closed subscheme $y=0$
by \Cref{r:lem:noexcess}. Base change of the original word $Y(0,0)$ of
\Cref{r:sec:atom}, before selecting an ordering of its external
coordinates, gives the two summands
$\ProjA,\ProjB$ of \Cref{n:sec:arrows}. By \Cref{n:prop:node},
\[
 p_{P*}\OO=R\oplus R/(y),\qquad
 \mathcal Y(\OO)=c_G\ProjA\oplus c_G\ProjB\simeq R\oplus R/(y).
\]
On this chart global sections take the character-zero summand.
They commute with the flat base change, so $\Upsilon(\OO)$ is an
isomorphism on $\OrdA\oplus\OrdA$ in character zero. This summand
generates the target over $R$, proving surjectivity. After choosing
any isomorphism of the displayed modules we have a surjective
endomorphism of a Noetherian module. The kernels of its powers
stabilize, so it is injective. This argument allows the map to mix the
two summands.

The same proof works on the transposed chart. Faithfully flat descent
therefore gives invertibility of $\Upsilon(\OO)$ on the distinct-root locus.
On the flag over this locus the sequence
$\mathcal S\to p_P^*V\to\mathcal Q$ splits by the two eigenprojectors
of \Cref{n:sec:transport}. The ordered roots on the flag are regular
functions, given by the return operator on $\mathcal S$ and
on $\mathcal Q$. Hence $\mathcal Q$ is a retract of $p_P^*V$ there.
The splitting uses only the inverse discriminant from the center, since
$(x_1-x_2)^{-1}=(x_1-x_2)/(x_1-x_2)^2$. Reindexing and passing to
retracts give invertibility of $\Upsilon(\mathcal Q)$. We return to
generation by powers of $\mathcal Q$ and pullbacks at the end of the section.

\subsection{One inertial class, double roots}\label{n:sec:double}
For the repeated inertial class of width $d$, write $p=p_P$.
We use the rank-two multiplicity bundle $V$ and the tautological
subline $\mathcal S$ and quotient $\mathcal Q$ of \Cref{n:sec:transport}.

\begin{proposition}[Comparison away from the linked divisor]\label[proposition]{r:prop:gap}
On the open set $\Delta\ne0$ of \Cref{b:sec:top}, including the double
roots, the maps $\Upsilon(\OO)$ and $\Upsilon(\mathcal Q)$ are equivalences. On this
open set $c_G\Wh_G\simeq\OO$ and
$c_G Y(0,1)\simeq c_G Y(1,0)\simeq V$.
\end{proposition}

In the proof of \Cref{r:prop:gap} and the calculation of the ordered
action that follows, all objects and the rings $\SymZ{2}$ and
$\Laur{2}$ are localized at $\Delta$. We retain $\Wh_G$ for the
localized Whittaker sheaf. First we split the degree-one triangle
and compute the test against $V$ for the quotient line. These two
calculations reduce the comparison to the adjunction unit, which
we test against tensor powers of $V$. Finally we recover the ordered
action at a double root.

\begin{lemma}[The degree-one inductions]\label[lemma]{n:lem:degree-one}
There is an isomorphism $Y(0,1)\simeq Y(1,0)$. The object $Y(0,1)$
is compact with derived endomorphism algebra $\Laur{2}$ in degree
zero, and
\begin{equation}\label{r:12}
 Y(0,1)^{\oplus2}\simeq (V\star\Wh_G)^{\oplus2},\qquad
 \mathcal Y(\mathcal Q)^{\oplus 2d}\simeq (V\otimes c_G\Wh_G)^{\oplus 2d}.
\end{equation}
\end{lemma}
\begin{proof}
By \Cref{n:sec:arrows}, forgetting the ordered variables gives
$Y(0,0)\simeq\Wh_G^{\oplus2}$. Let $b$ be the two-slope stratum
with geometric slopes $0,1/d$,
and let $U$ denote the input $A_\sigma(0)\boxtimes A_\sigma(1)$ on
this stratum. By \eqref{n:eq:strata}, after interchanging the blocks
in the second induction, $Y(0,1)$ and $Y(1,0)$ identify with
$J_b^!U$ and $J_b^\sharp U$, respectively. The map $J_b^\sharp U\to J_b^!U$ corresponding to the
identity of the normalized restriction is an isomorphism on $b$.
Its cone is supported on strict generalizations of $b$. Each slope
block in a pure component has width divisible by $d$. A nonbasic
generalization therefore has two blocks of width $d$, with first
degree an integer at least $0$ and strictly less than $1/2$. It must
equal $b$. The only strict generalization left is the basic stratum
of degree one, which is killed by inverting $\Delta$ by
\Cref{n:prop:basic}. This proves the isomorphism with the prescribed
normalizations, including at a double root.

The object $Y(0,1)$ is compact since extension by zero along the
stratum preserves compact objects \cite[Proposition VII.7.4]{FS}.
Its derived endomorphism algebra
therefore localizes. By full faithfulness of extension by zero,
\Cref{n:prop:letter} and \Cref{r:lem:centeraction}, it is the
two-variable Laurent ring localized at $\Delta$, concentrated in degree
zero. The connecting class of \eqref{r:11} at $(0,0)$ belongs to
$\Ext^1(Y(0,1),Y(1,0))=0$ by the isomorphism just proved.
The resulting splitting gives the first formula of \eqref{r:12}.

For the second formula apply \eqref{s:eq:u} to the standard
representation of the second width-$d$ factor, whose flag pullback
is $\mathcal Q^{\oplus d}$. Keep $p^*V'$ variable over all perfect
tests in that identity before localizing. By \eqref{s:eq:p} and
restricted Yoneda this gives
\[
             \mathcal Y(\mathcal Q)^{\oplus d}\simeq
                       \bigl(c_GY(0,1)\bigr)^{\oplus d}.
\]
After taking two copies, the first assertion of \eqref{r:12}
and perfect linearity of $c_G$ give the second formula.
\end{proof}

\begin{lemma}[A test for the quotient line]\label[lemma]{n:lem:quotient-test}
We have $p_*\OO\simeq\OO^{\oplus2}$ and $p_*\mathcal Q\simeq V$.
The map $\Upsilon(\mathcal Q)$ induces an equivalence
\begin{equation}\label{r:13}
 \RHom(V,V)\longrightarrow \RHom(V,\mathcal Y(\mathcal Q)).
\end{equation}
\end{lemma}
\begin{proof}
By \Cref{r:lem:noexcess} the stable-line flag is the zero locus of a
regular section of $\Hom(\mathcal S,\mathcal Q)$ on the projective
bundle $\pi:\mathbb P(V)\to \Par_G$. Its ideal is the relative canonical
line $\mathcal S\mathcal Q^{-1}$. The pushforwards under $\pi$ of
this ideal, of $\OO$, and of $\mathcal S$ are $\OO[-1],\OO,0$,
respectively. In the divisor sequence
the map $\OO[-1]\to\OO$ vanishes by affineness of the framed chart
and reductivity. This gives $p_*\OO\simeq\OO^{\oplus2}$. Tensoring
the divisor sequence with $\mathcal Q$ and using the tautological
sequence on $\mathbb P(V)$ gives $p_*\mathcal Q\simeq V$.

On the flag tensor the tautological sequence by
$\mathcal Q\,p^*(\det V)^{-1}$ to obtain
\[
        \OO\longrightarrow p^*V^\vee\otimes\mathcal Q
                     \longrightarrow \mathcal Q^2p^*(\det V)^{-1}.
\]
Apply $\Gamma\Upsilon$ to this triangle. The first comparison is
invertible by \Cref{n:lem:binary}. Both terms of the last comparison
vanish. On the flag the last line has Levi weights $(-1,1)$ and
$q_{P*}\OO$ has nonpositive first weights. On the automorphic side
the finite comparison \eqref{s:eq:q} and \Cref{n:lem:zerocut} give
vanishing by the negative first degree. These two vanishings hold on
the full component before localization. The middle comparison,
after reindexing by $V^\vee$, gives \eqref{r:13}.
\end{proof}

\begin{lemma}[Reduction to the adjunction unit]\label[lemma]{n:lem:adjunction-test}
The maps $\Upsilon(\OO)$ and $\Upsilon(\mathcal Q)^{\oplus 2d}$
identify with the adjunction units at $\OO^{\oplus 2}$ and
$V^{\oplus 2d}$, respectively, followed by target automorphisms.
For every perfect $T$,
\begin{equation}\label{n:eq:transfer}
 \RHom(T,\Upsilon(\mathcal Q))\text{ is invertible}
 \quad\Longleftrightarrow\quad
 \RHom(T,V\otimes\Upsilon(\OO))\text{ is invertible}.
\end{equation}
\end{lemma}
\begin{proof}
By \Cref{n:lem:degree-one,n:lem:quotient-test} we can identify the sum of $2d$ copies of
$\Upsilon(\mathcal Q)$ with an arrow $V^{\oplus 2d}\to c_Ga_G(V^{\oplus 2d})$.
Let $b$ be its adjoint endomorphism of $a_G(V^{\oplus 2d})$.
By \eqref{r:13}, on taking matrices and using adjunction the map
\[
 \End(V^{\oplus 2d})\longrightarrow \End(a_G(V^{\oplus 2d})),\qquad
                         f\longmapsto b\,a_G(f)
\]
is an isomorphism of modules over the symmetric Laurent center.
To check finiteness over this center, we compute
\[
 \End(V)=\SymZ{2}\cdot 1\oplus\SymZ{2}\cdot M_\sigma
      \simeq \SymZ{2}[z_2]/(z_2^2-e_1z_2+e_2).
\]
An equivariant endomorphism of $V$ is a regular matrix-valued
function of the return operator $M_\sigma$, since $N=0$ on this open. Evaluate it
on the companion matrix
$M_c=\left(\begin{smallmatrix}0&-e_2\\1&e_1\end{smallmatrix}\right)$.
The value commutes with $M_c$ by equivariance. Its first column
$(a,b')^t$ determines the second, so it is $a+b'M_c$ with $a,b'\in\SymZ{2}$.
Every cyclic matrix is conjugate to its companion matrix, and cyclic matrices
are dense in the reduced framed chart. This proves the formula.

The target ring of $f\mapsto b\,a_G(f)$
is therefore finite over the Noetherian ring $\SymZ{2}$. Surjectivity
gives $b$ a right inverse. Left multiplication by $b$ is then
surjective on this finite module and hence injective, so $b$ is a unit.

The same argument with $\OO^{\oplus 2}$ applies to $\Upsilon(\OO)$.
Its source is $\OO^{\oplus 2}$ by \Cref{n:lem:quotient-test}, and
its target is $\mathcal Y(\OO)=c_GY(0,0)\simeq c_G(\Wh_G^{\oplus 2})$.
The test in this case is invertible on global sections by
\Cref{n:lem:binary}. For each comparison the adjoint endomorphism
is therefore invertible. By the adjunction formula the comparison
is the unit followed by the image of this automorphism under $c_G$.
The unit for $V$ is $V$ tensored with the unit for $\OO$ by perfect
linearity. A finite nonempty direct sum of copies detects
invertibility, which proves \eqref{n:eq:transfer}.
\end{proof}

\begin{proof}[Proof of \Cref{r:prop:gap}]
For $m,j\ge0$ and $s\in\mathbb Z$ consider the assertion
\[
        \RHom((\det V)^s V^{\otimes j},\Upsilon(\mathcal Q^m))
                         \text{ is invertible}.
\]
When $j=0$ the corresponding input degrees are $(-s,m-s)$.
If $m\ne2s$, total degree gives zero on both sides. If $m=2s>0$,
the first degree is negative and the two vanishings used in
\eqref{r:13} apply. The remaining case $m=s=0$ follows from \Cref{n:lem:binary}.

Suppose the assertion holds at $j-1$ for every $m,s$. By
$V^\vee\simeq V(\det V)^{-1}$ the test at $j$ equals the test of
$V\otimes\Upsilon(\mathcal Q^m)$ by $(\det V)^{s+1}V^{\otimes(j-1)}$.
For $m\ge1$ apply $\Upsilon$ to the tautological triangle tensored by
$\mathcal Q^m$. In the category of arrows this gives a triangle
\[
 \det V\otimes\Upsilon(\mathcal Q^{m-1})\longrightarrow
 V\otimes\Upsilon(\mathcal Q^m)\longrightarrow\Upsilon(\mathcal Q^{m+1}).
\]
The induction hypothesis applies with exponents $s$ and $s+1$,
respectively. For $m=0$ use \eqref{n:eq:transfer} and the hypothesis
for $m=1$ and exponent $s+1$. This completes the induction.
The tests generate since every irreducible representation of
$\GL_2$ is a summand of some $(\det V)^s V^{\otimes j}$, and the framed
chart is affine. It follows that $\Upsilon(\OO)$ and $\Upsilon(\mathcal Q)$ are
equivalences. By \Cref{n:lem:adjunction-test} the unit at $\OO$
is invertible as well, so $c_G\Wh_G\simeq\OO$.

To deduce the assertion about $Y(0,1)$ from \eqref{r:12}, consider
the subcategory of retracts of finite sums of $Y(0,1)$. It is identified by
$\Hom(Y(0,1),-)$ with finite projectives over its endomorphism ring.
The object $V\star\Wh_G$ is such a retract, of rank one since two copies
correspond to the free module of rank two. A localization of a Laurent
polynomial ring is factorial, so this projective is free. Therefore
$Y(0,1)\simeq V\star\Wh_G$. Applying $c_G$ gives $V$ as claimed.
\end{proof}

\paragraph{The ordered action.}
On this open set the ordered algebra is
$\Laur{2}=\SymZ{2}[z_2]/(z_2^2-e_1 z_2+e_2)$. In degree zero
the regular Whittaker coefficient is
$\RHom(\Wh_G,Y(0,0))\simeq\Hom_{\SymZ{2}}(\Laur{2},\SymZ{2})$
by \Cref{n:sec:arrows}.
Taking the coefficient of $z_2$ gives a Frobenius pairing with
matrix $\left(\begin{smallmatrix}0&1\\1&e_1\end{smallmatrix}\right)$,
invertible even at the double root. On $c_G Y(0,1)\simeq V$,
the second coordinate acts by $M_\sigma$ and the first by $e_1-M_\sigma$
on the distinct-root open. On each assignment of the roots,
\eqref{n:eq:transport} identifies the induction with the translate of
the degree-zero Whittaker sheaf by the eigenline of the second coordinate.
The stabilizer has different characters on the two eigenlines,
so changing the isomorphism does not affect the identities.
They extend over equal roots by equality of bundle maps on the
smooth reduced framed chart. The map $\Laur{2}\to\End(V)$ is the
isomorphism computed in \Cref{n:lem:adjunction-test}. Over a central character
with both roots equal to $\alpha$, the class of $z_2-\alpha$ remains
nonzero in the central fiber of this algebra, as one sees on the
companion matrix. For $Y(1,0)$ interchange the coordinates.

\begin{proof}[End of the proof of \Cref{n:prop:two}]
By \Cref{n:lem:reduce} we need invertibility of $\Upsilon(D)$ for all perfect $D$. Only
the repeated inertial class remains. The distinct-root locus and the open
$\Delta\ne0$ cover this component since $\qs\ne1$. By the calculation
on the first open and \Cref{r:prop:gap} on the second,
$\Upsilon(\OO)$ and $\Upsilon(\mathcal Q)$ are invertible everywhere.
Tensoring the tautological sequence with $\mathcal Q^m$ and using
$\mathcal S=p_P^*\det(V)\otimes\mathcal Q^{-1}$ gives
\[
 p_P^*\det(V)\otimes\mathcal Q^{m-1}\longrightarrow p_P^*V\otimes\mathcal Q^m
 \longrightarrow\mathcal Q^{m+1}.
\]
Invertibility of $\Upsilon$ on $\mathcal Q^{m-1}$ and $\mathcal Q^m$ gives it on
$\mathcal Q^{m+1}$, and in the same way one descends in $m$. Every
Levi representation on this component splits into copies of lines
$\mathcal S^a\mathcal Q^b=p_P^*(\det V)^a\otimes\mathcal Q^{b-a}$.
Reindexing the tests and applying \Cref{n:lem:weights} therefore
gives the claim for every perfect $D$.
\end{proof}
\clearpage
\part{Eisenstein compatibility}\label{part:three}
\section{Generators and the Newton polygon}\label{r:sec:ceil}
Fix an inertial class $\sigma$ of dimension $d$ and a multiplicity
$m$. We use horizontal units of length $d$ in the Newton polygon.
In degree $s\in\mathbb Z$ the basic polygon then has height $js/m$
at the $j$-th cut. We shall generate the whole component by words
whose partial degrees lie below the ceilings of these heights.
For coprime $s,m$ the polygon bound forces equality at every cut
of such a word with nonzero basic restriction.

\begin{lemma}[The primitive chord]\label[lemma]{r:lem:primitive}
If $\gcd(s,m)=1$, the basic restrictions of the words with
$\gamma_j=\ceil{js/m}$ for $1\leq j\leq m$ generate the basic block
at $(m,s)$. Here $\gamma_j$ is the sum of the first $j$ degrees in
the order of induction.
\end{lemma}
\begin{proof}
For $m=1$ this is \Cref{n:prop:letter}. In general it suffices by
\Cref{n:prop:generate} to generate the basic restriction of an arbitrary
word. By \Cref{n:lem:support} this restriction is supported over the
finite union of translates by permutations of
\[
 \Sigma=\{(z,\qs z,\ldots,\qs^{m-1}z)\}
        \subset\Spec \Laur{m}.
\]
For each translate label the coordinates along the segment by
$1,\ldots,m$. Take the open on which all roots are distinct,
the pairs $i,j$ with $|i-j|>1$ are unlinked, and
$z_i\ne\qs z_{i+1}$ for $i<m$. This open contains the specified
translate since $\qs$ has infinite order. We localize the external
actions on these opens.

Fix one of the opens. Direct each edge of the path
$1,\ldots,m$ from the earlier to the later label in the word.
All linear extensions of this partial order give isomorphic words.
Moving the desired first label to the front and repeating
on the rest uses only adjacent interchanges of incomparable labels.
Such labels are unlinked, so \Cref{n:prop:exchange}(1) applies. Write $r_i$
for the degree carried by label $i$ and put
\[
          b_j=\sum_{i\le j}r_i-js/m,\qquad 1\le j<m .
\]
No $b_j$ is zero. If edge $j$ points forward, an order can put
all labels $1,\ldots,j$ first. \Cref{n:lem:polygon} on a basic
restriction requires $b_j>0$. The other direction requires
$b_j<0$ by using the complementary prefix. Thus at most one
orientation survives.

Replacing $(r_j,r_{j+1})=(a,b)$ by $(a+1,b-1)$ increases $b_j$
by one and preserves all the other heights. With the other edges
oriented as above, the two labels can be made consecutive in either
order, with the same factors before and after them. For this, contract
their edge and choose a linear extension of the resulting oriented tree.
Induce the triangles \eqref{r:3} with the remaining factors and restrict
to the basic stratum. Eliminating their common term $B(a,b)$ gives
the following table, in which we suppress the unchanged factors.
\[
 \begin{array}{c|c|c}
   (\sgn b_j,\sgn(b_j+1))&\text{vanishing terms}&\text{isomorphism}\\ \hline
   (+,+)&Y'(a,b),\ Y'(a+1,b-1)&Y(a+1,b-1)\simeq Y(a,b)\\
   (-,-)&Y(a,b),\ Y(a+1,b-1)&Y'(a+1,b-1)\simeq Y'(a,b)[2]\\
   (-,+)&Y(a,b),\ Y'(a+1,b-1)&Y(a+1,b-1)\simeq Y'(a,b)[1]
 \end{array}
\]
Reversing each isomorphism permits a decrement. Since the change
at the $j$-th cut leaves all other $b_k$ fixed, we may arrange
$\sum_{i\le j}r_i=\ceil{js/m}$ independently for every $j<m$.
All edges are then forward, so the label order is the induction
order. The resulting word has the required partial degrees.

For descent, localizing a word at an element of the coefficient
ring is the telescope of that endomorphism. In particular it
belongs to the localizing subcategory of the word after
forgetting the coefficients, as do further localizations.
Complete the cover by finitely many principal opens in the
complement of the union of the translates of $\Sigma$, where the
restriction is zero. Apply the finite \v Cech complex of this cover. In this argument the coefficients of a re-ordered
word are permuted along with the letters. The argument works
also for module objects in a presentable stable category by
tensoring with the ordinary \v Cech resolution of the ring.
This proves generation after descent.
\end{proof}

\begin{proposition}[Rounded generators]\label[proposition]{r:prop:rounded}
In degree $s$ every object of a pure block of length $m$ is
generated under colimits and cones by words satisfying
\begin{equation}\label{r:4}
                  \gamma_j\leq\ceil{js/m} .
\end{equation}
For $!$-extensions from a stratum with ascending polygon
$C$ one can use $\gamma_j\leq\ceil{C(j)}$. In particular, for
$s=1$ or $-1$ and a nonbasic stratum, at least one internal
cut of every such word can be required to be strictly below
the bound in \eqref{r:4}.
\end{proposition}
\begin{proof}
For the basic restriction at nonprimitive $(m,s)$ group the
rounded word at all integral points of its chord. The smaller
restrictions generate by \Cref{r:lem:primitive}. In
restricting the grouped induction to the basic stratum only
the basic restrictions of the factors contribute. A
nonbasic factor dips strictly below its own chord, contradicting
the polygon bound after refinement into strata using $!$-extensions. On the equal-slope locus use ordinary induction and \Cref{n:prop:basic}. This gives
generation on the basic stratum, including at nonprimitive
degree.

Now induct on length. For a nonbasic polygon use the normalized induction from its ascending basic blocks, each strictly
shorter, and apply the induction hypothesis there. Concatenating
the bounds gives exactly the rounded polygon because breakpoints
are integral. Here the order of increasing geometric slopes
gives the $!$-extension in \eqref{n:eq:strata}. Such a polygon lies below
the basic chord. At a proper break its height is an integer
strictly below the chord, hence strictly below its ceiling.
For the basic open start with the rounded words just shown
to generate on restriction. Remove the nonbasic complement
by the open--closed triangle. Its $!$-extensions have already
been treated, since they have smaller basic blocks. This
proves the bound on basic $!$-extensions as well. The
stratum arguments may be made first on bounded open unions
and then by extension by zero and colimits. For a single word
the slopes lie between the extreme input slopes, so that
only finitely many strata enter. Finally the $!$-extensions
generate, which gives \eqref{r:4}.
\end{proof}
\section{Detection by initial and final segments}\label{r:sec:overlap}
This section gives a vanishing criterion for functors of parabolic
induction. It applies both to the cofiber of \eqref{r:8} at $\OO$ and to
the cofibers obtained by refining one block of a flag. In the latter
application all other blocks are held fixed. The only transitivity
required concerns two \emph{proper} parabolics.

\begin{definition}\label[definition]{n:def:system}
Fix a component $s$ of $\Par_H$ for $H=\GL_n$. For a proper standard
parabolic $R\subset H$ let $\CC_{M_R,s}$ be the sum of the summands of
$\CC_{M_R}$ indexed by Levi components mapping to $s$. This sum is
finite. A \emph{defect system} on $s$ assigns to each such $R$ an exact
colimit-preserving functor
$\DD_R\colon\CC_{M_R,s}\to D(k)$, subject to the following conditions.
\begin{enumerate}
\item[(D1)] For $R\subset R'\subsetneq H$ with $R''=R\cap L'$, where $L'$ is the
Levi of $R'$, there is an equivalence $\DD_R(X)\simeq\DD_{R'}(\Eis_{R''}X)$,
natural in $X$.
\item[(D2)] If $R$ has two blocks, then $\DD_R(X)=0$ for $X$ of bidegree
$(\lambda_1,\lambda_2)$ with $\lambda_1+\lambda_2\ne0$, or $\lambda_1<0$, or
$\lambda_1=\lambda_2=0$.
\end{enumerate}
\end{definition}

For the parabolic $R$ of a word of length $m\ge2$ we call
\[
 \DD_R\bigl(A_{\sigma_1}(\lambda_1)\boxtimes\cdots
                  \boxtimes A_{\sigma_m}(\lambda_m)\bigr)
\]
its defect. The input here is the inducing family. By (D1) we may
induce any consecutive group of letters into one block, provided
at least two blocks remain. The equivalence for this grouping respects
the action of the Laurent ring of the original letters by naturality.
We shall use one grouping at a time.

\begin{theorem}[Detection]\label{r:th:test}
Let $\DD$ be a defect system for $H$. If $\DD$ vanishes on all words of two
letters, then $\DD_R=0$ for all $R$.
\end{theorem}
\begin{proof}

\smallskip\noindent\emph{Positivity of partial degrees.}
By \Cref{n:prop:generate}, applied in each factor, it suffices to
test on inductions of the universal families $A_{\sigma_i}(\lambda_i)$.
Property (D1) identifies this test with the value for the fully refined
parabolic. The case of two factors is the hypothesis, so suppose that
the length $m$ is at least three. Write
$\gamma_j=\sum_{i=1}^j\lambda_i$, with $\gamma_0=0$. All the
coarsenings used below retain at least two blocks. If a word
gives a nonzero defect, then its total degree is zero and
$\gamma_j>0$ for $0<j<m$. One can group at the $j$-th cut
and apply (D2).

\smallskip\noindent\emph{Reduction to one inertial class.}
For different inertial classes
one may switch adjacent letters, by grouping the two,
applying \Cref{n:prop:exchange}(1) in this proper block and refining again.
If two or more inertial classes occur, move all occurrences of a fixed inertial class
to the front, preserving their relative order. Their total degree is
positive. Moving the same occurrences to the end makes their total
degree negative, a contradiction.

\smallskip\noindent\emph{The minimal degree sequence.}
Fix the resulting pure type and the length. Suppose there is
a nonzero defect and choose a degree list minimizing
$\sum_{j=1}^{m-1}\gamma_j$ among universal words. Let $h$ be
the maximum partial degree. If $h>1$ take a maximal plateau
at height $h$. Thus for some $0\le a<b\le m$ the heights at
$a$ and $b$ are less than $h$, and all heights strictly between them
are $h$. Take the interval of letters $a+1,\ldots,b$.
If the interval thus spanned is proper, group it into one
block. By \Cref{r:prop:rounded} this input is generated
by words lying below the rounded chord of the two endpoints.
At cut $a+i$ the cumulative degree in a generating
word is at most
\[
 \gamma_a+\left\lceil i\,\frac{\gamma_b-\gamma_a}{b-a}\right\rceil
 \le h-1\qquad(0<i<b-a).
\]
The heights outside the interval are unchanged. Each resulting defect vanishes by the cut or by
minimality. If the interval is the whole word, every internal
height equals $h$. Grouping the first two letters now gives
a first height of at most $\ceil{h/2}<h$.
Consequently
\begin{equation}\label{r:5}
         (\lambda_1,\ldots,\lambda_m)=(1,0,\ldots,0,-1).
\end{equation}
\begin{center}
\begin{tikzpicture}[x=1.75cm,y=1.16cm,font=\small,>=Stealth]
\draw[thin,->] (-.25,0)--(5.4,0) node[right] {$j$};
\draw[thin,->] (0,-.15)--(0,1.5) node[above] {$\gamma_j$};
\foreach \x in {1,2,3,4} {\draw[dashed,gray] (\x,0)--(\x,1);}
\draw[ink,thick] (0,0)--(1,1)--(4,1)--(5,0);
\foreach \x/\y in {0/0,1/1,2/1,3/1,4/1,5/0}
 {\fill[ink] (\x,\y) circle (1.5pt); \node[below] at (\x,0) {$\x$};}
\node[left] at (0,1) {$1$};
\node[above] at (2.5,1.05) {$\gamma_1=\cdots=\gamma_4=1$};
\end{tikzpicture}

\small Partial degrees for $m=5$. The slopes are the degrees of the
letters, in induction order.
\end{center}

\smallskip\noindent\emph{Segments at both ends.}
Fix a proper prefix of \eqref{r:5} of length $j\geq2$. In the
coarsened defect vary this block in the pure component of
length $j$ and degree one, keeping the other inputs fixed.
This functor vanishes on each extension by zero from a
nonbasic stratum. The bound of \Cref{r:prop:rounded} for $s=1$ is
one on the internal cuts, and at a nonbasic break the bound
is at most zero. Thus the functor factors through basic
restriction by the open--closed triangle. For a proper suffix
use $s=-1$ and add the incoming height one. The same proof
applies. By \Cref{n:prop:generate,n:prop:basic} and \Cref{n:lem:support} it follows that in the support of the
defect of \eqref{r:5} with respect to its external Laurent variables,
\emph{every proper prefix and suffix is an unordered single
segment}. Length one is automatic. One can localize the
induced objects before applying the functor, since continuous
functors commute with inverting the acting endomorphisms.

Use $\Laur{m}$ in the original ordering. A nonzero cohomology
class of the defect has a proper annihilator in $\Laur{m}$. At a prime $\mathfrak p$ containing
that annihilator the class remains nonzero. Localizing the input at this
prime and taking the defect agrees on cohomology with ordinary module
localization, since a telescope is a filtered colimit and filtered
colimits of $k$-vector spaces are exact.
We use support in the sense of localization, as in \Cref{n:lem:support}. The single-segment
locus is closed, as its ordered inverse image is a finite union
of permuted closed chains and ordering is finite. If a prime
misses it one can invert a central function vanishing on it
and not in that prime. Its action on the coprime basic block
is zero by the parameter calculation, so the localization
of the functor factoring through this block vanishes.
We can therefore work over the fraction field of $\Laur{m}/\mathfrak p$
to test the equations on the labels, while keeping all objects over
$(\Laur{m})_{\mathfrak p}$.

\smallskip\noindent\emph{Exchange of the last two labels.}
The last two labels are distinct and linked by the suffix
of length two. Localize at this prime,
grouping the last pair before applying \eqref{r:3}. The order of
the two labels can be switched \emph{while leaving positional
degrees $(0,-1)$ unchanged}. In \eqref{r:3} the terms with these positional
degrees are $Y'(-1,0)$ and $Y(0,-1)$. Write $T(C)$ for
the coarsened defect on a last block $C$ with the first $m-2$ inputs
fixed, followed by localization at $\mathfrak p$ with respect to all
$m$ labels. The terms $Y(-1,0)$ and $Y'(0,-1)$ have positional degrees $(-1,0)$. The penultimate cut thus
gives $T(Y(-1,0))=T(Y'(0,-1))=0$. The two triangles give
\[
 T(Y'(-1,0))[1]\simeq T(B(-1,0))\simeq T(Y(0,-1)).
\]
Both triangles are linear over the same two external variables and
place no restriction on the other labels. Whichever term gives the
original order, the switched defect is nonzero at the same prime.
Thus the prefix condition holds in both orders over
$\operatorname{Frac}(\Laur{m}/\mathfrak p)$.

The first $m-2$ roots form a segment
$\{a,\qs a,\ldots,\qs^{m-3}a\}$. By the prefix of length $m-1$
before and after the switch, either of the two last labels
extends this segment to a longer one. Since they are distinct,
they have to be $\qs^{-1}a$ and $\qs^{m-2}a$. Their ratio, up to
inversion, is $\qs^{m-1}$, contradicting the last link. Here
$m\geq3$ and $\qs$ has infinite order. This proves the theorem.
\end{proof}

\begin{example}[Four factors]
In degree $(1,0,0,-1)$, consider first the multiset $\{z,z,\qs z,\qs z\}$. Every ordering fails the
three-letter prefix condition. The ordered sequence
$(z,\qs z,\qs^2z,\qs^3z)$ passes all interval tests before the exchange.
After switching the last two entries the first three roots are
$z,\qs z,\qs^3z$, which skip $\qs^2z$. The equivalence through
$T(B(-1,0))$ forces the prefix test in both orders. The argument allows repetitions in the whole word and uses
only the last link to force the last two entries to be distinct.
\end{example}
\section{Induction inside a fixed group}\label{r:sec:ambient}
We prove \Cref{thm:eisenstein} and, together with the next section,
\Cref{thm:categorical}. The outer induction is on $n$. We assume $\mathrm H(<n)$ and
prove that \eqref{r:1} is an equivalence for all proper parabolics of $\GL_n$.
\Cref{t:sec:orders} then proves the remaining assertions of $\mathrm H(n)$.

To establish (D1) we keep the target category $\CC_{\GL_n}$ fixed.
The inner induction is on the semisimple rank of the Levi of the
outer parabolic. This permits comparison of two counits on a single
stack of flags.

\subsection{An assertion for each outer flag}
Let $G=\GL_n$ and let $Q\subseteq G$ be a standard parabolic with
Levi $L$, allowing $Q=G$. For a standard parabolic $R\subseteq L$
with Levi $M$ write $P$ for its inverse image in $Q$. There is a
Cartesian square
\[
\begin{array}{ccc}
 \Par_P &\xrightarrow{\ i_{P,Q}\ }& \Par_Q\\
 {\scriptstyle r_{P,Q}}\downarrow &&\downarrow{\scriptstyle q_Q}\\
 \Par_R &\xrightarrow{\ p_R\ }& \Par_L .
\end{array}
\]
A $P$-flag is a $Q$-flag together with an $R$-flag on its
graded pieces. This description is derived, by the identity
$\widehat P=\widehat Q\times_{\widehat L}\widehat R$ and passage
to Weil parameters. In particular $q_P=q_R r_{P,Q}$.
For $X$ of $M$-degree $\lambda$ let $\bar\lambda$ be the vector of
sums over the blocks of $L$. For $D\in\Perf(\Par_R)$ put
\[
 F^Q_R(D,X)=\Ht_G\big(\KK_P(r_{P,Q}^*D)(X)\big).
\]
\begin{definition}\label[definition]{n:def:balanced}
The pair $(D,X)$ is \emph{balanced} if $D$ has weight $-\bar\lambda$ under
$Z(\widehat L)$.
\end{definition}
This group acts trivially on the framed equations
of $R$, so every perfect coefficient splits as a finite sum of
homogeneous coefficients on our chart.

\begin{proposition}[Comparison for a refinement of flags]\label[proposition]{n:prop:balanced}
Assume $\mathrm H(<n)$. For every $Q,R,P$ as above and every
balanced pair $(D,X)$, the following morphism is an equivalence.

\begin{equation}\label{r:16}
 F^Q_R\big(q_R^*(q_{R*}D)_{-\lambda},X\big)
       \longrightarrow F^Q_R(D,X).
\end{equation}
The arrow is induced by the weight inclusion and counit on $\Par_R$,
pulled back to $\Par_P$.
\end{proposition}

We prove \Cref{n:prop:balanced} in the remainder of this section.
For $R=L$ it is the identity. When $Q=G$
it is \eqref{r:8} on the indicated weights. In that case both
terms vanish for every other weight by total degree, first on
Levi pullbacks and then by generation. For proper $Q$ we make
no such vanishing assertion. In particular the induction must
allow nonzero $\bar\lambda$ even to prove the unit case for $G$.

The two restrictions we use, with \emph{different} balance
conditions, are
\begin{equation}\label{r:17}
 \begin{aligned}
 F^Q_R(q_R^*A,X)&\simeq\Ht_M(A\star X)
                    &&(\operatorname{wt}_M A=-\lambda),\\
 F^Q_R(p_R^*V,X)&\simeq\Ht_L(V\star\Eis_R X)
                    &&(\operatorname{wt}_L V=-\bar\lambda).
 \end{aligned}
\end{equation}
The first is the normalized comparison of \Cref{n:prop:natural}.
It is asserted only for the $M$-weight $-\lambda$. The condition on the $L$-weight alone
may allow other contributions on the left. For the second
use $r_{P,Q}^*p_R^*V=i_{P,Q}^*q_Q^*V$, the identity \eqref{s:eq:i} and then the normalized comparison for $Q$. For $Q=G$
this is the ordinary spectral action. The identifications
are natural in the indicated perfect tests.

It suffices to prove \eqref{r:16} at $D=\OO$ with $\bar\lambda=0$.
For $D=q_R^*U$ with $U$ a representation of
$M$-weight $\mu$ the projection formula and \eqref{s:eq:u} turn \eqref{r:16}
into the unit case on $U\star X$, whose $L$-degree is zero.
These coefficients generate within the required weight by \Cref{n:lem:weights}. More explicitly, on a full
wild chart generate by pullbacks of algebraic representations
of the dual Levi before projecting to a component. Split
these generators into their central weights and retain those
of the required coarse weight. Taking these summands commutes
with thick closure followed by idempotent completion and
with the clopen projection. This proof works for all
$\lambda$, and \Cref{n:lem:weights} supplies the perfect
arguments in \eqref{r:17}.

\subsection{Factorization of the counit}
Induct simultaneously over all $Q$ by the semisimple rank
of $L$. At rank zero there is no cut. Suppose
$R\subset R'\subsetneq L$, where $R'$ has Levi $L'$.
Let $P'$ denote its inverse image in $Q$, and $R''=R\cap L'$.
Write $\lambda'$ for the degree in $L'$. For $\bar\lambda=0$
put
\[
 A=(q_{R'*}\OO)_{-\lambda'},\qquad
 B=(q_{R''*}p_{R''}^*A)_{-\lambda}.
\]
Apply the preceding square inside $L$, so that
$\Par_R=\Par_{R'}\times_{\Par_{L'}} \Par_{R''}$. Base change gives
\[
 q_{R*}\OO \simeq q_{R''*}p_{R''}^*q_{R'*}\OO,\qquad
 (q_{R*}\OO)_{-\lambda}\simeq B .
\]
For the second identity $q_{R''*}p_{R''}^*$ preserves
$Z(\widehat L')$-weights, and $-\lambda$ restricts to
$-\lambda'$ on this center. Both $A$ and $B$ are perfect by
\Cref{n:lem:weights}. On $\Par_P$ the coefficient
arrow of \eqref{r:16} factors as
\begin{equation}\label{r:18}
 r_{P,P'}^*q_{R''}^*B\longrightarrow
 r_{P,P'}^*p_{R''}^* A
 =i_{P,P'}^*r_{P',Q}^*q_{R'}^*A
 \longrightarrow\OO.
\end{equation}
The inner graded-block maps compose, and forgetting
the inner cuts commutes with taking the outer graded blocks.
Base change for the derived product identifies the composite
of the two counits with the original counit. For the base
change in this assertion one can also use the binary
extension presentation in the proof of \Cref{n:lem:weights}. The
Koszul functions and the finite Chevalley cochains commute
with derived extension of scalars degree by degree. The
direct sums by weight commute with it as well. Iteration
gives the assertion for any list of cuts.

After applying $\Ht_G\KK_P(-)(X)$ the first arrow is
\eqref{r:16} for the outer flag $P'$, the refinement $R''$ and
the coefficient $p_{R''}^*A$. This coefficient has
$Z(\widehat L')$-weight $-\lambda'$, so the pair is balanced
even if $\lambda'\ne0$. As
$\operatorname{rk}_{\rm ss}L'<\operatorname{rk}_{\rm ss}L$,
the inner induction makes this arrow invertible.

Write $\DD^Q_R(X)$ for the cofiber of \eqref{r:16} at $\OO$.
The second arrow in \eqref{r:18} is pulled back from $\Par_{P'}$.
Apply \eqref{s:eq:i} to that arrow. The map from its composite
with the first arrow to the second arrow induces an equivalence
\begin{equation}\label{r:eq:coarse-defect}
 \DD^Q_R(X)\simeq\DD^Q_{R'}(\Eis_{R''}X).
\end{equation}
All maps before taking cofibers are natural in $X$, so this
equivalence preserves every external action on $X$.

\subsection{Reduction to one factor of the Levi}
If $R\ne L$, keep one of its cuts and forget all the others.
Equation \eqref{r:eq:coarse-defect} reduces vanishing to the
resulting maximal parabolic. Write $L=H\times J$ with $H$ the
factor containing this cut. We consider all $R=R_H\times J$ with
$R_H$ proper, so that \eqref{r:eq:coarse-defect} remains available
for refinements in $H$. Take exterior inputs $X_H\boxtimes Y$ by
\Cref{n:prop:generate}. At the unit $Y$ has multidegree zero
and $X_H$ has total degree zero. By \eqref{r:17} the source and target
functors of $Y$ have the forms
\[
 C(X_H)\otimes\RHom(\Wh_J,Y),\qquad
 D(X_H)\otimes\RHom(\Wh_J,Y)
\]
on the given component. In fact, writing $M_H$ for the Levi of
$R_H$ and $\lambda_H$ for the degree of $X_H$, we have
\[
 \begin{aligned}
 C(X_H)&=\Ht_{M_H}\bigl((q_{R_H*}\OO)_{-\lambda_H}\star X_H\bigr),\\
 D(X_H)&=\Ht_H(\Eis_{R_H}X_H).
 \end{aligned}
\]
The parameter projection for $J$ is the identity. Both formulas
then follow by the product decomposition of the Whittaker sheaf
and the K\"unneth formula of \Cref{t:sec:weil}. Here and below
$\Wh_J$ denotes the appropriate summand. It
suffices to check the arrow at $Y=\Wh_J$. To see this write
$A_J=\RHom(\Wh_J,\Wh_J)$. For either functor $T$ the
evaluation map
\[
 \RHom(\Wh_J,Y)\otimes^{\mathbf L}_{A_J}T(\Wh_J)\longrightarrow T(Y)
\]
is invertible by its displayed form and is natural also for
transformations in $T$. If $J$ is trivial, this formula reduces to evaluation at $k$.

Fix $Y=\Wh_J$. For each proper $R_H$ take the functor
$X_H\mapsto\DD^Q_{R_H\times J}(X_H\boxtimes\Wh_J)$ on the summands of
$\CC_{M_H}$ of total degree zero, and extend it by zero in other
degrees. This is a continuous $D(k)$-valued functor on the inducing
category. The weight projection is fixed on each
multidegree and $\Ht_G$ is taken on a fixed component. The multidegrees
form a disjoint union. Equation \eqref{r:eq:coarse-defect} gives (D1) in degree zero,
and induction preserves total degree, so (D1) holds on the other
components as well. For (D2) the
vanishing for a negative prefix follows from the weight bound on
$q_{R*}\OO$ and the second line of \eqref{r:17} with $V=\OO$,
using the polygon inequality in $H$. With both degrees zero
the arrow is the identity. This proves (D2).
The exchange and generation statements concern only the
input blocks of $H$. Consequently it remains to check the
two-factor case with $\Wh_J$ in the remaining factors, by \Cref{r:th:test}. All passages to
localizations and colimits are still allowed by the
fixed-component support argument.

\subsection{Two factors in a larger flag}
When $Q=G$ the two-letter assertion is \Cref{n:prop:two}.
Suppose henceforth that $Q\ne G$. Each factor of $L$ now has
rank strictly less than $n$. Fix the two inertial classes in $H$
in their given order and a component for $J$. Write $\Par_M$ for
this Levi component and $\Par_L$ for the component obtained by
forgetting the order. Throughout this calculation $\Par_R$ denotes
the inverse image of the chosen $\Par_M$ under $q_R$. This selects
one order even if two different Levi components map to $\Par_L$.
Start with
\[
 X=A_{\sigma_1}(0)\boxtimes A_{\sigma_2}(0)\boxtimes\Wh_J .
\]
Then $c_M X\simeq\OO$ by \Cref{n:prop:letter} and the isomorphism
$\OO\to c_Ja_J(\OO)$ proved in \Cref{n:prop:natural} using
$\mathrm H(<n)$.

\paragraph{Representing the balanced tests.}
For $D\in\Perf(\Par_R)$ and $V\in\Perf(\Par_L)$ let
$D_V=(p_R^*V\otimes D)_0$, where the subscript denotes
$Z(\widehat L)$-weight zero. Apply \eqref{r:16} to $(D_V,X)$.
This gives an exact functor of either variable with values in
the category of arrows in $D(k)$. Its source is naturally
\[
 \begin{aligned}
 F^Q_R\bigl(q_R^*(q_{R*}D_V)_0,X\bigr)
 &\simeq\Ht_M\bigl((q_{R*}D_V)_0\star X\bigr)\\
 &\simeq\Gamma(\Par_M,q_{R*}D_V)\\
 &\simeq\RHom_{\Par_L}(V^\vee,p_{R*}D).
 \end{aligned}
\]
In the first line the inner projection is to $Z(\widehat M)$-weight
zero. The second line uses $c_M X\simeq\OO$ and the fact that
sections on $\Par_M$ see only that weight. In the last line sections
on $\Par_R$ see only $Z(\widehat L)$-weight zero, so the first
projection can also be omitted. Restricted Yoneda in $V^\vee$
now gives a morphism of exact functors on $\Perf(\Par_R)$
\[
 \Upsilon(D)\colon p_{R*}D\longrightarrow \mathcal Y(D),\qquad
 \RHom_{\Par_L}(V^\vee,\mathcal Y(D))\simeq F^Q_R(D_V,X).
\]
For $V_0\in\Perf(\Par_L)$ the equality
$(D\otimes p_R^*V_0)_V=D_{V\otimes V_0}$ identifies the tests
of both arrows, naturally in $V$. Hence
\begin{equation}\label{r:eq:balanced-reindex}
 \Upsilon(D\otimes p_R^*V_0)\simeq \Upsilon(D)\otimes V_0 .
\end{equation}
In particular these arrows respect localization at invariant functions.
The reindexing takes place in the counit.

\paragraph{The unit.}
The second line of \eqref{r:17} gives
$\mathcal Y(\OO)\simeq c_L\Eis_R X$, since the latter has weight zero.
By \eqref{r:1} in the smaller factors this is isomorphic to
$p_{R*}\OO$. We must check that $\Upsilon(\OO)$ itself is an
isomorphism. Its test at $V=\OO$ is invertible since
$(q_{R*}\OO)_0=\OO$ by \Cref{n:lem:weights} and the coefficient
map in \eqref{r:16} is the identity.

\smallskip
\noindent\emph{Distinct inertial classes.}
The map $p_R$ is an isomorphism on the
chosen components by \Cref{r:lem:noexcess}. Thus $\Upsilon(\OO)$ is
a map between copies of the structure sheaf, invertible on sections.
It is multiplication by a unit, and \eqref{r:eq:balanced-reindex}
gives invertibility for every $D$.

\smallskip
\noindent\emph{One class, distinct roots.}
Write $V_\sigma$ for the multiplicity bundle, with return
endomorphism $M_\sigma$. Let $\mathcal S$ and $\mathcal Q$
denote the tautological subline and quotient on its projective
bundle. In the ordered chart of \Cref{n:sec:ordered} the two
objects are both
$R_0\oplus R_0/(y)$ for $R_0=\OrdA[y]/(ty)$, tensored externally
with $\OO_{\Par_J}$ on the selected component. The subline is
one of the two eigenlines. Stability under $N$ is automatic for the
first and imposes $y=0$ for the second. The two constant sections
$(1,0)$ and $(0,1)$ generate on this chart.

\smallskip
\noindent\emph{One class, unlinked roots (including a double root).}
When the ratio of the two roots is neither $\qs$ nor $\qs^{-1}$,
the equation on $N$ is invertible, so $N=0$. On $\mathbb P(V_\sigma)$
the incidence of an $M_\sigma$-stable line is the zero scheme of
$\mathcal S\to\mathcal Q$, a section of
$\mathcal S^{-2}\otimes\det V_\sigma$. It is Cartier on the
total space since, with the line fixed, it imposes one
linear equation on the matrix. Its Koszul resolution has terms
\[
 \mathcal S^2\otimes(\det V_\sigma)^{-1}\longrightarrow\OO.
\]
The projective bundle formula gives a rank-two direct image in
degree zero, an extension of $\OO$ by $\OO$. Both terms have
invariant generators. The quotient by the framing group is
cohomologically affine in characteristic zero, so the extension
splits there. This argument includes a repeated eigenvalue.

The above charts use only invariant localizations and a finite
\'etale ordering of distinct roots. Invariants on the affine framed
charts commute with these flat changes of scalars. Hence the map on
sections remains invertible on each chart, and the sections just
described generate the target. It follows that $\Upsilon(\OO)$ is
surjective on stalks. Pull back to the affine framed chart,
identify the two modules by any isomorphism and apply the
surjective endomorphism criterion for a Noetherian module.
Linearity over invariant functions here follows from test
naturality. This proves invertibility over the entire component of $\Par_J$
using the two isomorphisms of \eqref{r:17} separately.

\paragraph{The tautological lines.}
For distinct roots the two tautological lines are summands of
the pullback of $V_\sigma$. With $x_{\mathcal S}$ and $x_{\mathcal Q}$
the roots of $M_\sigma$ on the subline and quotient, the endomorphism
\[
   \pr_{\mathcal Q}=
     \frac{M_\sigma-x_{\mathcal S}\id_{V_\sigma}}
          {x_{\mathcal Q}-x_{\mathcal S}}
\]
projects onto the eigenline mapping isomorphically to $\mathcal Q$.
The image of $1-\pr_{\mathcal Q}$ is $\mathcal S$.
Since $(x_{\mathcal Q}-x_{\mathcal S})^2$ is the discriminant,
the formula uses only
the localization at an ambient invariant. Its numerator after
clearing this denominator is a morphism on the original flag stack.
Thus naturality of $\Upsilon$ and reindexing by $V_\sigma$ give the comparison
on the summands.
For two unlinked twists of the same representation consider the tautological
sequence on the multiplicity projective line. For the two end terms $\mathcal S$ and $\mathcal Q$ the direct images
are again vector bundles of rank two in degree zero. Tensor
the preceding resolution with $\mathcal S$ and with $\mathcal S^{-1}\otimes\det V_\sigma$,
respectively. On the fibers the two computations reduce to
$H^1(\mathbb P^1,\OO(-3))$ and $H^0(\mathbb P^1,\OO(1))$,
since $\OO(-1)$ is acyclic. The corresponding target terms are
also rank-two bundles. Write $d$ for the dimension of the common
irreducible Weil representation. Take $U$ to be the standard
representation of either $\GL_d$ factor, of coarse weight
$\eta$ on $Z(\widehat L)$. For $V$ of weight $-\eta$ we have
\[
 F^Q_R(p_R^*V\otimes q_R^*U,X)
 \simeq F^Q_R(p_R^*V,U\star X)
 \simeq \Ht_L\bigl(V\star\Eis_R(U\star X)\bigr)
\]
by \eqref{s:eq:u} and \eqref{r:17}. The first equivalence uses
one fixed $U$ and is natural in $V$. The new $L$-degree is
$\eta$, so all other tests vanish on both sides after the weight
projection defining $\mathcal Y$. Hence by Yoneda and the outer induction
\[
 \mathcal Y(q_R^*U)\simeq c_L\Eis_R(U\star X)\simeq p_{R*}q_R^*U.
\]
Here the representation
gives $d$ copies of the respective line. Therefore the $d$-fold
direct sum of each target is a vector bundle of rank $2d$ in degree
zero. The target itself is a direct summand and has rank two.
Applying $\Upsilon$ to the tautological sequence gives a map of
short exact sequences of bundles. Its middle arrow is invertible
by \eqref{r:eq:balanced-reindex}. Locally its matrix in splittings
of the two sequences is block upper triangular with square
diagonal blocks. The product of their determinants is a unit,
so both end arrows are invertible.

Suppress pullbacks to the flag. The triangles
\[
  \mathcal Q^{j-1}\otimes\det V_\sigma\longrightarrow \mathcal Q^j\otimes V_\sigma
           \longrightarrow \mathcal Q^{j+1},\qquad j\in\Z,
\]
and \eqref{r:eq:balanced-reindex} give invertibility on all powers
of $\mathcal Q$, starting with $j=0,1$ and proceeding in both directions.
As $\mathcal S=\mathcal Q^{-1}\otimes\det V_\sigma$, these powers and their twists by
pullbacks generate on the two-letter
flag by \Cref{n:lem:weights}, since the two varying Levi factors
have multiplicity one and the bundles on $\Par_J$ come from $\Par_L$.
Thus $\Upsilon(D)$ is invertible for every perfect $D$. If $D$ has
$Z(\widehat L)$-weight zero, the test at $V=\OO$ recovers
\eqref{r:16} for the starting input.

For the other two-factor degrees of total zero, move the
desired multiplicity lines from the input to the coefficient
by \eqref{s:eq:u} as in the unit reduction. For degrees $(s,-s)$,
$s\geq 0$, take the single representation
$\Sym^s(\mathrm{Std}_1)\boxtimes
\Sym^s(\mathrm{Std}_2^\vee)$, trivial on $J$,
and its dual for the opposite degrees. On the selected Levi
components it gives a nonempty finite sum of the required
line, which detects invertibility.
The regular generators in all degrees are obtained in this way
by the single-letter assertion. This finishes the two-factor
test. By \Cref{r:th:test} the defect vanishes, completing the
induction inside $G$ and the proof of \Cref{n:prop:balanced}.

Take $Q=G$. Then \eqref{r:16} at $D=\OO$ says that $\Theta_{P,X}(\OO)$ is
invertible for all $X$, and \Cref{n:prop:natural} gives the following theorem.

\begin{theorem}\label{n:th:ambient}
Assume $\mathrm H(<n)$. For every standard parabolic $P$ of $\GL_n$ with Levi $M$
the arrow $p_{P*}q_P^*c_M(X)\to c_G(\Eis_PX)$ is an equivalence, natural in $X$ on
each component.
\end{theorem}

\paragraph{The role of the two inductions.}
Passing from $Q$ to $P'$ in \eqref{r:18} keeps the group $\GL_n$ and strictly
reduces the semisimple rank of the outer Levi. The computation of the two end
objects of $\Upsilon$ for $Q\ne G$ uses \eqref{r:1} at smaller values of $n$. At $Q=G$
this computation would be circular. There the calculation of the logarithm in
\Cref{r:sec:gap} and the argument at a double root in \Cref{r:sec:pair} take its
place.
\clearpage
\part{Equivalence and change of group}\label{part:four}
\section{Opposite semiorthogonal decompositions}\label{t:sec:orders}
Assume $\mathrm H(<n)$, let $G=\GL_n$ and let $P$ be a proper
standard parabolic with Levi $M$. Apply \Cref{n:th:ambient} to $P$
and to the standard parabolic obtained from $P^-$ by reversing the
blocks. The block permutation preserves the order within each block,
so on $M$ it transports the induced Whittaker data by permutation.
On $G$ inner conjugation identifies the two bundle stacks and the
two parameter stacks with their given actions. Whittaker data for
$\GL_n$ are conjugate, and we use the transported datum in the
second application.

In the Weil--Deligne presentation of \cite[\S7.2]{BMK} arithmetic
Frobenius is the inverse of our geometric Frobenius. Thus
$\operatorname{Ad}(\phi)N=q^{-1}N$ becomes
$\operatorname{Ad}(\phi^{-1})N=qN$. This change of generator
preserves both maps of the parameter correspondence and the
action of the scalar centers.
The functor $E_P=p_{P*}q_P^*$ on bounded
coherent complexes agrees with spectral Eisenstein induction in
\cite[Proposition 8.2.1, Definition 8.2.2 and Remark 8.2.3]{BMK}.
$p_P$ is schematic and proper, while $q_P$ is quasi-smooth
with trivial relative dualizing complex in degree zero. Hence its
exceptional pullback on the ind-coherent category agrees on coherent
objects with derived pullback. In particular $E_P$ carries
$\Coh_{\rm qc}(\Par_M)$ to $\Coh_{\rm qc}(\Par_G)$. Since $c_M$ takes
compact objects to $\Coh_{\rm qc}(\Par_M)$ by $\mathrm H(<n)$, we
obtain equivalences of exact functors
$\CC_M^\omega\to\Coh_{\rm qc}(\Par_G)$
\begin{equation}\label{t:eq:compat}
 c_G(\Eis_{P^-!}X)\simeq E_P c_M(X),\qquad
 c_G(\Eis_{P!}X)\simeq E_{P^-}c_M(X)\qquad (X\in\CC_M^\omega).
\end{equation}
Here the left sides take values a priori in $\QC(\Par_G)$. The
equivalences there factor through its full subcategory of bounded
coherent objects with quasicompact support by the preceding observation.
A compact input has only finitely many degrees and parameter
components. Thus the natural transformations on the summands of
\Cref{n:th:ambient} give the displayed transformations by finite sums.
For $P=G$ the identities in $\QC(\Par_G)$ are tautological.

\begin{theorem}\label{n:th:GL}
The functor $c_G$ restricts to an equivalence
$\CC_G^\omega\simeq\Coh_{\rm qc}(\Par_G)$, linear over $\Perf(\Par_G)$. It identifies
the objects supported on each basic stratum with the corresponding basic piece of
$\Coh_{\rm qc}(\Par_G)$. In particular $\mathrm H(n)$ holds.
\end{theorem}

Hansen and Mann deduce the categorical conjecture for $\GL_n$ from
Eisenstein compatibility for every standard parabolic in every
standard Levi \cite[Theorem 1.1.1]{HM}. For the action of
\cite[Corollary X.1.3]{FS} we give a direct argument using the two
semiorthogonal decompositions of \cite{BMK}. It only uses
orthogonality within each decomposition.

\subsection{Heights and the two systems}
Write the isocrystal slopes $\nu_1\ge\cdots\ge\nu_n$ of a Newton class $b$ in
decreasing order, let $b_M$ be the basic class in the slope Levi, and put
$h_b=\sum_{i<j}(\nu_i-\nu_j)$. At fixed total degree there are finitely many
classes below each bound on $h_b$, and a strict increase in Newton order increases
$h_b$ strictly. $h_b$ is twice the sum of the first $n-1$ partial sums minus
$(n-1)\sum_i\nu_i$. The involution $b\mapsto b^\vee$ negates and reverses the
slopes. It preserves the partial order between the two components, because each
partial sum becomes a complementary partial sum minus the total.

For nonbasic $b$ let $C$ be a compact object supported on the
basic stratum $b_M$ of $M$. By
\eqref{n:eq:strata} and \eqref{t:eq:compat} the two extensions of $C$ have the
following descriptions.
\[
\begin{array}{c|c|c|c}
 &\text{geometric induction}&\text{spectral induction}
       &\text{order of \cite{BMK} at }b^\vee\\ \hline
 J_b^!=i_{b!}^{\rm ren}&\Eis_{P^-!}&E_P&\text{opposite}\\
 J_b^\sharp=i_{b\sharp}^{\rm ren}&\Eis_{P!}&E_{P^-}&\text{standard}
\end{array}
\]
Recall the basic subcategory $\Bas(\Par_M)^\mu$ of central weight
$\mu$ from \Cref{r:sec:arrow}. We use the coherent versions
of their decompositions, in which the generators of each piece are
taken under finite colimits, shifts and retracts. By $\mathrm H(<n)$,
$c_M$ identifies the compact objects supported on $b_M$ with
$\Bas(\Par_M)^{-\kappa(b_M)}$. If the distinct isocrystal slopes are
$\alpha_1>\cdots>\alpha_r$ with multiplicities $n_i$, this weight is
$(-n_1\alpha_1,\ldots,-n_r\alpha_r)$. Its normalized entries increase,
so it is strictly $P$-antidominant. Reversing the blocks gives the
dominant lift of $b^\vee$ and sends $P$ to the opposite of its
standard parabolic. By
\cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=3}{Theorem 1.1.4}]{BMK} and
\cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=143}{Corollary 18.3.3 and Theorem 18.3.4}]{BMK},
$E_P$ and $E_{P^-}$ are fully faithful on these pieces. In the
decomposition using $E_P$ in the table, maps from the piece at $b$
to that at $b'$ vanish unless $b\ge b'$. In the one using $E_{P^-}$
they vanish unless $b\le b'$. This includes incomparable indices of
equal height. At the basic index we use the common basic piece of
the two orders, as in
\cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=142}{Corollary 18.2.7}]{BMK}.
Its identification with the image of the geometric basic stratum
in degree zero will be proved below.

On the geometric side $J_b^!$ factors through extension by zero
from the open of generalizations of $b$. Adjunction for this open
gives the first vanishing. Normalized restriction to $b$ is right
adjoint to $J_b^\sharp$, and $J_{b'}^\sharp$ is supported on
generalizations of $b'$, giving the second vanishing.
The latter adjunction also shows that $J_b^\sharp$ preserves compacts,
since restriction preserves colimits. By
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=273}{Propositions VII.7.3--4}]{FS},
compactness is equivalent to finite support and compact restrictions
to the strata. In particular $J_b^!$ preserves compacts and every
compact object is built from its $J^!$-layers by finitely many
open--closed triangles. The map
\[
             J_b^\sharp C\longrightarrow J_b^! C
\]
adjoint to the identity on $b$ has compact cone supported on strict
generalizations of $b$. Its $J^!$-layers therefore have smaller height.
Induction on the height bound shows that the two systems generate
the same subcategory below each bound.

\begin{lemma}[Two triangular tests]\label[lemma]{r:lem:diagonal}
In an idempotent-complete stable category take fully faithful exact embeddings
$J_i^!,J_i^\sharp$ of categories $A_i$, indexed by heights $h_i$ in a discrete
nonnegative set finite below each bound. Both systems thickly generate. Suppose
that for each $i$ and each object $C$ there is a morphism $J_i^\sharp C\to J_i^! C$
whose cone belongs to the thick subcategory of strictly smaller heights, and that
the two systems generate the same bounded initial subcategories. Suppose that in
the source and for the images under an exact functor $\Phi$ one has
\[
 \RHom(J_i^!,J_j^!)=0\quad (h_i<h_j),\qquad
 \RHom(J_i^\sharp,J_j^\sharp)=0\quad(h_i>h_j),
\]
with the same vanishings for distinct indices at equal heights. If $\Phi J_i^!$ is
fully faithful for every $i$, then $\Phi$ is fully faithful. If the images of the
$\Phi J_i^!$ also generate, then $\Phi$ is an equivalence.
\end{lemma}
\begin{proof}
It suffices by thick generation in each variable to compare the
mapping complexes from $J_i^\sharp C$ to $J_j^!D$ before and after
applying $\Phi$. If $h_i>h_j$, express the target by sharp
generators of height at most $h_j$. If $h_i<h_j$, express the
source by $!$-generators of height at most $h_i$. In both cases
the two mapping complexes vanish. When $h_i=h_j$, consider the square
\[
\begin{array}{ccc}
 \RHom(J_i^! C,J_j^! D)&\longrightarrow&\RHom(J_i^\sharp C,J_j^! D)\\
 \downarrow && \downarrow\\
 \RHom(\Phi J_i^! C,\Phi J_j^! D)&\longrightarrow&
 \RHom(\Phi J_i^\sharp C,\Phi J_j^! D).
\end{array}
\]
The horizontal arrows are precomposition with the given map and
its image. Both are equivalences by vanishing from the lower
$!$-layers of the cone. On the left we have an equivalence by
full faithfulness for $i=j$ and by vanishing otherwise. This proves
full faithfulness of $\Phi$. Its image is then thick since the source
is idempotent complete, which proves the last assertion.
\end{proof}

\subsection{The neutral stratum}
\paragraph{Spectral generators.}
At total degree zero a basic class has slope zero. In the
decomposition of \cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=143}{Theorem 18.3.5}]{BMK}, any Levi inducing
to it therefore has central weight zero on \emph{each} factor.

\begin{lemma}\label[lemma]{t:lem:neutral}
On a general linear factor of an inducing Levi in central weight
zero, a discrete parameter $\sigma\otimes{\rm Sp}_a$ with $\sigma$
irreducible satisfies the cuspidality condition of
\cite[Definition 12.1.3]{BMK} precisely when $a=1$.
\end{lemma}
\begin{proof}
Write $\phi_0=\sigma\otimes{\rm Sp}_a$ for the parameter. Its
centralizer $S_{\phi_0}$ is scalar, so the enhancement is trivial.
Let $\lambda$ denote its semisimplification.
By \cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=44}{Example 7.1.17}
and \href{https://arxiv.org/pdf/2611.00220v1\#page=82}{\S12.2}]{BMK}
we can take $I_\lambda$ to be the identity component of the
centralizer of $W_F$ in the $W_F\times\SL_2$ description of
$\phi_0$. Here $W_F$ acts by $\sigma$ on the first tensor factor
and trivially on the multiplicity space of dimension $a$.
Consequently $I_\lambda=\GL_a$ and
\[
 I_{\lambda,{\rm der}}=\SL_a,\qquad
 S_{\phi_0}\cap I_{\lambda,{\rm der}}=\mu_a
 \quad\text{diagonally}.
\]
For $a>1$ the trivial restriction fails the cuspidality condition
of \cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=80}{Definition 12.1.3}]{BMK}.
The nilpotent of $\mathrm{Sp}_a$ is regular in
$\mathfrak{sl}_a$. The Springer resolution is an isomorphism over
the regular orbit, so the trivial local system there occurs in
Springer induction from the proper Levi given by a maximal torus.
For $a=1$ the derived group is trivial and the condition holds.

\end{proof}

For a factor with $a=1$ the parameter component is a scalar
gerbe over $X/K$, where $X$ is the torus of unramified twists and
$K$ the finite unramified self-twist group. Weight zero descends
to $X/K$. The Vogan stack at the chosen $\sigma$ is
$B\mathbb G_m$, since the logarithm must vanish. Thus the
universal generator of
\cite[\href{https://arxiv.org/pdf/2611.00220v1\#page=82}{\S12.3}]{BMK}
descends in weight zero to the direct image of $\OO_X$ along
$X\to X/K$. This is free of rank $|K|$ by decomposition into
cosets of the character sublattice for $X/K$. We may therefore
replace the generator by the structure sheaf without changing
its thick closure, also after Eisenstein induction.

Group the factors by inertial class. To interchange consecutive
factors of different classes, use transitivity
\cite[Lemma 8.2.4]{BMK} to isolate an adjacent pair. In that pair
the map forgetting the refinement is an isomorphism by
\Cref{r:lem:noexcess}, including the derived structure. Either order
of the two summands therefore gives the same induction.
For a block datum $s$ with this ordering write $M$ for its Levi,
$P$ for its standard parabolic and $s_M$ for the ordered component
of $\Par_M$. Consequently the neutral piece on $\Par_{G,s}$ is
thickly generated by the single object
$\mathcal S_s=E_P\OO_{\Par_{M,s_M}}$ of
\cite[\href{https://arxiv.org/pdf/2606.00983v2\#page=223}{Theorem 7.2.4}]{HM}.

\paragraph{The map on the projective generator.}
Let $\tau_s$ be the multiplicity-one compact projective of the
supercuspidal block $s_M$ of $M(F)$, so that
$i_{1!}\tau_s\simeq\Wh_{M,s_M}$
\cite[\href{https://arxiv.org/pdf/2606.00983v2\#page=222}{the paragraph before Lemma 7.2.3}]{HM}.
The spectral central idempotents and the semisimple parameter
comparison give support of $c_M(i_{1!}\tau_s)$ on $\Par_{M,s_M}$.
Its central weight is zero. Denote by $X_M/K_M$ the product
of the twist tori modulo self-twists for these factors. We have
\[
 R\Gamma\, c_M(i_{1!}\tau_s)
 =\RHom(\Wh_M,i_{1!}\tau_s)
 =\End(\tau_s)
 =\OO(X_M/K_M).
\]
The middle complex is concentrated in degree zero by projectivity.
The module structure in the last equality is the Bernstein center
map, which gives the unramified coordinates by the semisimple
comparison of \cite[Theorem I.9.6]{FS}. Since weight zero descends
to the affine base, $c_M(i_{1!}\tau_s)\simeq\OO_{\Par_{M,s_M}}$.

Let $\Pi_s$ be the normalized induction of $\tau_s$ along $P^-$.
It is a compact projective generator of the split Bernstein block
$s$ \cite[\S7.2]{HM}. The equal-slope formula of
\Cref{n:sec:parabolic} and \eqref{t:eq:compat} give
$c_G(i_{1!}\Pi_s)\simeq\mathcal S_s$. For $M=G$ this is the
single-factor calculation above. By projectivity and
\cite[\href{https://arxiv.org/pdf/2606.00983v2\#page=223}{Theorem 7.2.4}]{HM},
derived endomorphisms on either side are concentrated in degree
zero and abstractly isomorphic over the Bernstein center $Z$.
We must show that the homomorphism
\[
 \End_{G(F)}(\Pi_s)\xrightarrow{\,c_G i_{1!}\,}
                      \End_{\Par_G}(\mathcal S_s)
\]
is itself invertible. We include the
following variant of \cite[Lemma 7.1.4]{HM}, which also allows a
finite extension of fraction fields.

\begin{lemma}[Endomorphisms of an order]\label[lemma]{t:lem:orders}
Let $Z$ be a normal domain, $R$ finite torsion-free over its center
$Z$, with central simple generic algebra. Suppose an endomorphism
of this unital algebra fixes a subdomain $A\subset Z$ pointwise and
$[\operatorname{Frac} Z:\operatorname{Frac} A]$ is finite.
Then the endomorphism is invertible.
\end{lemma}
\begin{proof}
Localizing at $A\setminus0$ turns $Z$ into its fraction field
since a domain algebraic over a field is a field. Simplicity and
finite dimension over $\operatorname{Frac} A$ give an automorphism
there. The induced automorphism of
$\operatorname{Frac} Z$ has finite order over $\operatorname{Frac} A$.
Thus a positive power fixes $\operatorname{Frac} Z$ and is inner
by Skolem--Noether. It maps $R$ into itself and acts $Z$-linearly on it.
Its characteristic polynomial on the generic algebra has coefficients
in $Z$ by the determinant trick and normality. Its determinant is
one, as seen after splitting the central simple algebra. Thus
Cayley--Hamilton makes the inverse preserve $R$. The conclusion
for the original map follows.
\end{proof}

We check the hypotheses for $R=\End(\Pi_s)$ with $A=Z$.
In the tensor product of affine Hecke algebras of type $A$
in \cite[\S7.2]{HM}, let $B$ be the Laurent subalgebra and
$W$ the product of the symmetric groups. In the Bernstein
presentation \cite[\href{https://arxiv.org/pdf/1702.01259v2\#page=3}{\S2}]{CS},
$B$ is finite free over the normal ring $Z=B^W$ and the algebra
is free over $B$ with basis $T_w$, $w\in W$.
Over $\operatorname{Frac}Z$ the subalgebra $B$ becomes the field
$L=\operatorname{Frac} B$. For an adjacent transposition $u=(j,j+1)$
with Hecke parameter $v$ put
\[
 b_u=\frac{(v-1)x_j}{x_j-x_{j+1}},\qquad I_u=T_u-b_u .
\]
The Bernstein and quadratic relations give
$I_u f=u(f)I_u$ for $f\in L$ and
$I_u^2=v+b_u u(b_u)\in L^\times$.
Products $I_w$ along chosen reduced expressions form an $L$-basis
by triangularity in length. In a nonzero two-sided ideal take a
nonzero element with the fewest terms in this basis. If two terms
at $w,w'$ occur, choose $f\in L$ with $w(f)\ne w'(f)$. Right
multiplication by $f$ minus left multiplication by $w(f)$ gives
a shorter nonzero element. Thus the ideal contains a unit. Also
the centralizer of $L$ is $L$, so the center is
$L^W=\operatorname{Frac}Z$. This proves central simplicity.

Choose a $Z$-algebra isomorphism from the spectral
endomorphism ring back to $R$ by \cite[Theorem 7.2.4]{HM}. Its composite
with the map induced by $c_G$ fixes $Z$. Every central
function is a symmetric Laurent polynomial in the unramified coordinates.
Its spectral action on $\Pi_s$ is the corresponding Bernstein
endomorphism by the semisimple parameter comparison, and $c_G$
intertwines this action with multiplication on $\mathcal S_s$.
The lemma applies to this composite,
so the original map is invertible independently of the choice.

\subsection{Conclusion of the induction}
\begin{proof}[Proof of \Cref{n:th:GL}]
First take degree zero. By \eqref{t:eq:compat} and $\mathrm H(<n)$ the functor
$c_GJ_b^!$ is fully faithful for nonbasic $b$, with image $E_P$ of a basic piece.
For basic $b$ it sends the compact generators $\Pi_s$ to the generators of the
neutral piece and is an isomorphism on their endomorphism algebras, by the
preceding subsection. Different $s$ are orthogonal on both sides by
the component idempotents. Passage to thick closures therefore gives
full faithfulness on the whole neutral stratum. The
$J^!$-layers generate, so $c_G$ maps all compact objects of degree
zero to $\Coh_{\rm qc}(\Par_G)$. \Cref{r:lem:diagonal} applies to this
exact functor, and the images generate by
the decomposition of \cite{BMK}. This is the equivalence in weight zero.

Fix a degree $s$. Let $V$ be a nonzero algebraic representation of
$\widehat G$ of central weight $-s$. We can take a tensor power of the
standard representation or its dual. Put $d=\dim V$. The projection onto
the unit in $V^\vee\otimes V$ is the composite of evaluation with
$d^{-1}$ times coevaluation. For compact $X$ of degree $s$, $V\star X$
is compact of degree zero. Thus $c_G X$ is a retract of
$V^\vee\otimes c_G(V\star X)$, which is bounded coherent with
quasicompact support. For compact $X,Y$ of this degree consider
\[
 \RHom(X,Y)\xrightarrow{\,V\star-\,}
 \RHom(V\star X,V\star Y)
 \xrightarrow{\,d^{-1}\operatorname{Tr}_V\,}\RHom(X,Y).
\]
The second map inserts coevaluation, applies $V^\vee\star-$ to the
given map and then evaluates. The composite is the identity. Perfect
linearity gives a commutative diagram with the same retraction on
the spectral side. The middle vertical map is an equivalence by the
degree-zero case. Its retract is the desired comparison. Objects of
distinct degrees are orthogonal.

For essential surjectivity let $D$ be coherent of weight $s$ with
quasicompact support. Lift $V\otimes D$ to a compact object $X_0$ of
degree zero. The object $D$ splits off $c_G(V^\vee\star X_0)$, and the
projector lifts by full faithfulness. Compact objects form an
idempotent-complete category. This also treats a general bounded
coherent complex, since on finitely many components its cohomology has
only finitely many central weights.

Finally fix a total degree. For every nonbasic $b$ in this degree,
\eqref{t:eq:compat} and the induction hypothesis still identify the
image of $J_b^!$ with the corresponding spectral piece. The left
orthogonal to all these pieces is the basic piece. Geometrically,
for the basic open $j$ and its closed complement $i$, the triangle
$j_!j^*X\to X\to i_*i^*X$ of a compact $X$ has compact outer
terms by the finite support and stalk criterion. The last term is
built from nonbasic $J^!$-layers. If $X$ is left orthogonal to them,
the second map vanishes. Restricting it by $i^*$ gives the identity,
so $i^*X=0$. The converse follows by adjunction for $j$.
Spectrally this is the opposite decomposition of
\cite[Theorem 18.3.4]{BMK}. For the full decomposition let $\mathcal N$ be the thick subcategory generated by
the nonbasic terms and $\mathcal B$ the basic term. The vanishing
$\RHom(\mathcal B,\mathcal N)=0$ gives uniqueness of the projections
in a triangle $B\to X\to N$ with $B\in\mathcal B$, $N\in\mathcal N$.
Maps between two such triangles are determined by the map of
middle terms, since the obstruction complex from the first basic term
to the last nonbasic term is zero. The objects admitting these triangles
are closed under cones and retracts and contain the generators. Thus
every object admits one. When $X\in{}^\perp\mathcal N$ the second
map is zero and $X$ is a retract of $B$. This identifies the basic
piece in each degree and proves $\mathrm H(n)$.
\end{proof}

In this argument the singular coherent objects occur in the semiorthogonal
decompositions themselves.

By induction on $n$, starting with $\GL_1$ (\Cref{n:prop:letter}),
\Cref{n:th:ambient} and \Cref{n:th:GL} hold for all $n$ and for all finite
extensions of $\mathbb Q_p$. This proves \Cref{thm:categorical}
and \Cref{thm:eisenstein} on compact objects.
\Cref{t:prop:continuous} below gives the comparison on all inputs
and for products. At each stage the product argument of
\Cref{t:sec:weil} is applied only to factors for which the
induction has already been proved. The decompositions for a product
are obtained by taking exterior products of the generators and
of the basic restrictions.
\section{Central quotients with the Whittaker normalization}
\label{t:sec:central}

Let $1\to D\to H\to J\to1$ be a central quotient of quasi-split
groups with $D$ an induced torus. In this section $H$ and $J$
have connected center, so the restriction on $\ell$ in
\cite[Conjecture 1.3]{Zou26} is automatic. We fix the same Whittaker
datum on the common maximal unipotent. The implication
\[
                       C_F(H)\ \Longrightarrow\ C_F(J)
\]
is the characteristic-zero case of \cite[Theorem 5.13]{Zou26}.
Shapiro and Hilbert 90 give $H^1(F,D)=0$. Every non-banal
prime is invertible in $k$, and the nilpotent support condition
is automatic \cite[Remark 1.5]{Zou26}. We use the comparison
of left adjoints in \cite[Proposition 5.14]{Zou26} and give the
ind-coherent base change explicitly. This also proves preservation
of compact objects by $a_J$.

\begin{lemma}\label[lemma]{t:lem:xi}
Suppose $C_F(H)$ holds and $a_H$ preserves compact objects.
Under the induced equivalence $\CC_H\simeq\IC(\Par_H)$ the functor
$a_H$ identifies with $\Xi_H:\QC(\Par_H)\to\IC(\Par_H)$, the continuous
extension of the inclusion of perfect complexes of quasicompact
support.
\end{lemma}
\begin{proof}
For $V\in\Perf_{\rm qc}(\Par_H)$ and $K\in\CC_H^\omega$,
precomposition with the unit is the composite
\[
 \RHom(c_Ha_HV,c_HK)\simeq\RHom(a_HV,K)
       \simeq\RHom(V,c_HK).
\]
The first equivalence uses full faithfulness on compact objects
and compactness of $a_HV$. Since the $c_HK$ exhaust
$\Coh_{\rm qc}(\Par_H)$, Yoneda there makes the unit invertible.
Duality makes the unit linear over perfect coefficients.
For a coefficient pulled back from $\Perf_{\rm qc}(\Par_D)$
the support of the pullback may fail to be quasicompact, but its
tensor product with $V$ still has quasicompact support.
Continuous extension in both variables gives the identification
of $\QC(\Par_D)$-module functors needed for base change.
\end{proof}

For general linear groups \Cref{n:lem:continuous} gives the
compactness assumption. More generally, it follows from $C_F(H)$
if each spectral component of $\Wh_H$ is a direct sum of compact
objects. Choose a compact $K$ mapping to $\OO_\beta$ for a
connected component $\beta$. The counit
$a_H\OO_\beta\to K$ induces an isomorphism on maps into every
compact object. Each compact summand of its source has a projection
factoring through $K$. Two nonzero summands would therefore split
off $K$ simultaneously, contrary to the absence of nontrivial
idempotents in $\Gamma(\beta,\OO)$. Compactness of $a_H\OO_\beta$
now gives the assertion by perfect linearity. For the products
below, the direct sum condition follows from projectivity and
finite generation of the Whittaker summands in the individual
Bernstein blocks. For tori it follows directly by decomposing
under the maximal compact subgroup.

\begin{lemma}[The central fiber]\label[lemma]{t:lem:center}
Under the hypotheses of this section, for the trivial framed
parameter of $D$ there are natural identifications
\[
 \Vect_k\otimes_{\QC(\Par_D)}\IC(\Par_H)\simeq\IC(\Par_J),
 \qquad
 \Vect_k\otimes_{\QC(\Par_D)}\Xi_H\simeq\Xi_J .
\]
The analogous formula for $\QC$ is understood in the second
identification.
\end{lemma}
\begin{proof}
Write $d:\widehat H\to\widehat D$ for the dual quotient, with
kernel $\widehat J$. Put $B=\widehat D^\Gamma$, a split torus over
$k$, where $\Gamma$ denotes the finite pinned action. Write
$D=\prod_i\Res_{E_i/F}\mathbb G_m$ and let $U$ be the torus of
unramified characters of $\prod_i E_i^\times$. By Shapiro's
equivalence of parameter groupoids, the component of the trivial
parameter in $\Par_D$ is $U\times\mathrm{B}B$. A choice of coset
section and induction of the universal unramified characters
trivialize the gerbe.
The clopen projector discards all other components. On the
corresponding part $S$ of $\Par_H$ we take the fiber over $1\in U$
and then frame the remaining $B$-torsor, giving
\[
 X=S\times_U\{1\},\qquad \Par_J=X\times_{\mathrm{B}B}\Spec k.
\]
A trivialization of the projected cocycle reduces the structure
group to $\widehat J$ and retains the full automorphism group
of the reduction.

\paragraph{Unramified coordinates.}
There is a $\Gamma$-equivariant homomorphism
$\alpha:\widehat D\to Z(\widehat H)^0$ with $d\alpha=[m]$ for some
$m>0$. To construct it, split the surjection on rational
cocharacter spaces, average over $\Gamma$ and clear denominators.
After the finite \'etale cover $U'\to U$, $u\mapsto u^m$, twisting
by the image under $\alpha$ of the chosen family of cocycles gives
$X\times U'\simeq S\times_U U'$, with inverse given by the inverse
twist. Multiplicativity of the Shapiro section gives the identity
on derived fiber products, and the twist is trivial at the unit
lift. The right side is \'etale over the classical stack $S$.
Faithful flatness of $X\times U'\to X$ implies that $X$ is classical.

For either $\QC$ or $\IC$ extension of scalars along $U'\to U$
computes the category on the pullback. For $\IC$, the finite
\'etale pushforward and pullback preserve bounded coherence, and
the pushforward remains conservative on the ind-category since
the open-and-closed diagonal splits each coherent object upstairs
off the pullback of its pushforward. The monad is
tensor by the finite \'etale algebra, giving the assertion.
Moreover $\IC(X\times U')=\IC(X)\otimes\QC(U')$. To see generation
one works on the affine reductive quotient presentations of the
parameter components, extends an equivariant coherent sheaf across
the open torus in $(\mathbb P^1)^{\dim U'}$, and applies the
projective bundle formula. The extension can be taken inside the
quasicoherent direct image by taking finite-dimensional spans
of generators after an ample twist. The Hom formula follows from
bounded-above equivariant finite free resolutions with bounded
target and exact invariants. Equivalently one can use
categorical K\"unneth as in \cite[\href{https://arxiv.org/pdf/2606.22747v1\#page=16}{the proof of Theorem 5.13}]{Zou26}.
These arguments commute with the inclusion of perfect complexes.
By associativity, tensoring over $\QC(U')$ with the unit lift
computes the original base change over $\QC(U)$.

\paragraph{The frame.}
Writing $Z^1_J$ for the framed cocycle space for $J$, we have
\[
 X=[Z^1_J/H_*],\qquad \Par_J=[Z^1_J/\widehat J],\qquad
 H_*=d^{-1}(B)\subset\widehat H .
\]
Locally setting the projected cocycle equal to the trivial cocycle
before taking the quotient leaves the group $H_*$. As an extension
of $B$ by $\widehat J$, it is reductive. The map $f:\Par_J\to X$
is a $B$-torsor. The tensor product over $\QC(\mathrm{B}B)$ with $\Vect_k$ is the
category of modules for the regular commutative algebra
$\OO(B)$ acting on $\IC(X)$. This follows by the free-module
bar resolution since $\Vect_k=\operatorname{Mod}_{\OO(B)}
(\QC(\mathrm{B}B))$. Free modules on compact generators are compact
generators. For such generators the Hom formula is
\[
 \RHom_{\Par_J}(f^*V,f^*V^{\prime})=
 \bigoplus_{\lambda\in X^*(B)}
      \RHom_X(V,V^{\prime}\otimes\mathcal L_\lambda),
\]
where $\mathcal L_\lambda$ are the summands of $f_*\OO$ with
their multiplication maps. The same resolution argument with
uniformly bounded targets proves the formula for all bounded
coherent complexes, including nonperfect sources.

For generation, a subtorus $T'\subset Z(\widehat H)^{\Gamma,0}$
maps isogenously to $B$ by the averaging argument above and
acts trivially on $Z^1_J$. Then $H_*=\widehat J T'$.
Every $\widehat J$-equivariant coherent sheaf splits for
$T'\cap\widehat J$, and each character of this finite group
extends to a character of $T'$. Extending each summand gives
an $H_*$-equivariant coherent sheaf. This proves generation
after pullback. The free-module functor is identified with
$f^*$, so the resulting equivalence also identifies $\Xi$
on perfect generators. This completes the second base change.
\end{proof}

\begin{corollary}\label[corollary]{t:cor:quotient}
Assume the hypotheses of \Cref{t:lem:xi}. Then $C_F(J)$ holds
and $a_J$ preserves compact objects.
In particular the assertions $C_F(\GL_n)$ in all ranks imply
$C_F(J)$ for all split reductive groups of type A with connected
center.
\end{corollary}
\begin{proof}
By \cite[Theorem 4.1, Corollary 5.2 and Proposition 5.14]{Zou26}
there is an equivalence
$\Vect_k\otimes_{\QC(\Par_D)}\CC_H\simeq\CC_J$ under which the
base change of $a_H$ is $a_J$. The torus action used here is
the spectral one, and the augmentation is pullback at the
trivial framed parameter. The Whittaker datum on the quotient is
the specified one since $H\to J$ identifies the maximal unipotents.
\Cref{t:lem:xi,t:lem:center}
therefore identify $a_J$ with $\Xi_J$, which preserves compacts.
Taking right adjoints after base change now identifies $c_J$ on
compact objects with the inclusion of $\Coh_{\rm qc}(\Par_J)$
in $\QC(\Par_J)$.

For the application write $J_{\rm ad}=\prod_i\PGL_{n_i}$
and $Z=Z(J)$. Extend the restriction of
$\prod_i\SL_{n_i}\to J$ on $\prod_i\mu_{n_i}$ to
$f:\prod_i\mathbb G_m\to Z$ by lifting exponents coordinatewise.
The map
\[
 \left(\prod_i \GL_{n_i}\right)\times Z\longrightarrow J,\qquad
 ((t_i s_i)_i,z)\longmapsto \bar s\, f(t)\,z
\]
is defined by descent from $s_i\in\SL_{n_i}$ and scalars
$t_i$. Its kernel consists of the central graph
$((t_i I_{n_i})_i,f(t)^{-1})$. It is surjective by its maps on the
derived group and center. The product and torus cases of
\Cref{t:sec:weil} give the assertion for the source. Every
Whittaker datum pulls back along the common unipotent group.
\end{proof}

\section{Products and Weil restriction}\label{t:sec:weil}

\paragraph{Products.}
For two factors $H_1,H_2$, the bundle and parameter stacks are
products. The lisse K\"unneth equivalence
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=276}{Proposition VII.7.10}]{FS}
identifies $\CC_{H_1\times H_2}$ with $\CC_{H_1}\otimes\CC_{H_2}$.
The Hecke correspondences for external representations are the
products with common legs and the Satake kernels are exterior
products over the legs. With a common finite Weil quotient $Q$,
one uses the diagonal $Q$-action on these products. To see that
this gives the full system, pass over the legs to the finite
cover trivializing $Q$. There the Satake identification for the
product is the exterior tensor product on the two dual groups,
also on morphisms, by the product weight functors. It commutes
with the pinned action, hence descends with the given $Q$-action
on any representation. These identifications commute with
repetition of legs since the ordered convolution diagrams are
products over the leg space. At finite wild levels,
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=341}{Theorem X.1.1}]{FS}
therefore identifies the spectral actions. The Whittaker sheaf
is the exterior product.

Suppose each $a_{H_i}$ sends compact perfect complexes to compact
objects. For compact $K_i\in\CC_{H_i}$, adjunction gives
\[
 c_{H_1\times H_2}(K_1\boxtimes K_2)
 \simeq c_{H_1}(K_1)\boxtimes c_{H_2}(K_2).
\]
It suffices to test against exterior products of compact perfect
complexes, which generate the quasicoherent category. When
$C_F(H_i)$ holds for both factors, one can also use \Cref{t:lem:xi}.

The coherent exterior products generate even on singular components.
We work componentwise with affine reductive quotient presentations.
For $[X/L]\times[Y/M]$ the
exterior Hom formula follows by equivariant finite free
resolutions bounded above, with bounded targets and exact
invariants. For generation, finite filtrations reduce the claim
to the case of reduced schemes. On the product of the smooth loci all bounded
coherent complexes are perfect. Restrictions of exterior
products of free equivariant bundles generate there since pushforward
to the affine quotient is conservative and continuous for this
quasicompact open immersion, and representations of $L\times M$
are generated by exterior products. The bundles therefore generate
the compacts by finite operations and retracts.

Coherent localization modulo complexes supported on the complement
follows by extending bounded complexes and roofs from the invariant
open. One takes finite
equivariant subcomplexes generating over the open inside the
termwise direct image, using finite-dimensional spans and adjoining
their differentials. For a roof with endpoints already extended,
first pull back the two maps along the endpoints' maps to their
termwise direct images. The left arrow becomes an isomorphism
modulo the complement. The same construction extends common
refinements and homotopies, giving the localization assertion.
The complement is the union of the two products with one
singular factor. A module supported on this union is killed by
a power of the product of their ideals. Filtration by these ideals
reduces the claim to the two smaller products. Induction on
dimension gives the ind-coherent K\"unneth equivalence.

\begin{proposition}[Eisenstein series for Levi subgroups]\label[proposition]{t:prop:continuous}
Let $H$ be a standard Levi of a general linear group and $P\subset H$
a standard parabolic with Levi $M$. The comparison of
\Cref{thm:eisenstein} is an equivalence of continuous functors
$\CC_M\to\QC(\Par_H)$. Write $E_P=p_{P*}q_P^*$ and set
\[
 \begin{aligned}
 \mathbb L_H&=\Ind(c_H|_{\CC_H^\omega})
      \colon \CC_H\xrightarrow{\ \sim\ }\IC(\Par_H),\\
 \mathcal I_P&=\Ind\bigl(E_P|_{\Coh_{\rm qc}(\Par_M)}\bigr)
      \colon \IC(\Par_M)\longrightarrow\IC(\Par_H).
 \end{aligned}
\]
For the constant term $K_P$ of \Cref{s:sec:one} we have
\begin{equation}\label{t:eq:mates}
 \mathbb L_H\Eis_P\simeq\mathcal I_P\mathbb L_M,\qquad
 \mathbb L_M K_P\simeq\mathcal I_P^{\mathrm R}\mathbb L_H ,
\end{equation}
where $\mathrm R$ denotes the right adjoint on ind-coherent categories.
In the notation of \cite[\S5.4]{HM}, this adjoint is
$q_{P*}^{\IC}p_P^{!,\IC}$.
\end{proposition}
\begin{proof}
For $H=\GL_n$ and a compact input the comparison
\eqref{t:eq:compat} is a sum over finitely many open and closed
parameter components and finitely many bundle degrees. Both
decompositions are functorial. For two inputs one can take the
union of their finite sets of indices, extending by zero. This
gives a natural transformation on the entire category
of compact objects.

The geometric Eisenstein functor is a left adjoint and preserves
compact objects \cite[Proposition 2.8 and Definition 2.10]{Tak}.
On quasicoherent complexes $q_P^*$ is continuous, as is $p_{P*}$.
For the latter assertion one can work over affine charts of the
target by flat base change. There the map is a quasicompact
separated morphism of schemes, and a finite affine cover with affine
intersections computes the pushforward by a finite alternating
\v Cech complex. Together with \Cref{n:lem:continuous} this proves
continuity of both composites. Since $\CC_M$ is compactly generated
\cite[Proposition VII.7.4]{FS}, restriction to its compact objects
is fully faithful on continuous functors out of $\CC_M$.
The comparison therefore extends, uniquely up to contractible
choice, to all inputs.

For $H=\prod_i H_i$ write $P=\prod_i P_i$. Under the product
equivalences above, $c_H$ is the tensor product of the $c_{H_i}$.
The adjunction calculation on exterior products is natural
in each variable, and all these functors are continuous. The same
argument applies to $M$. The spectral correspondences are products,
so base change over $k$ and the projection formula identify
$E_P$ with the tensor product of the $E_{P_i}$. On the geometric
side the formula for $K_P$ in \Cref{s:sec:one} has the same property.
The projections are products, the characters multiply and the shifts
add. More explicitly, factor $u_1\times u_2$ into the maps in
each variable. Base change and the projection formula for the
functor $u_\natural$ \cite[Proposition VII.3.1(i), (iii)]{FS} give
\[
 (u_1\times u_2)_\natural(A_1\boxtimes A_2)
 \simeq u_{1\natural}A_1\boxtimes u_{2\natural}A_2.
\]
Taking left adjoints gives the assertion for $\Eis_P$. The
universal property of the tensor product of presentable categories
now carries the comparisons for the $P_i$ to an equivalence of
functors for $P$. This proves \Cref{thm:eisenstein}.

Finally on compacts both sides of the comparison land in
$\Coh_{\rm qc}(\Par_H)$ by \eqref{t:eq:compat} and the product formula.
This is a full subcategory of $\QC(\Par_H)$. Taking the ind-extension
of the comparison with this smaller target gives the first
equivalence of \eqref{t:eq:mates}. The second is its right adjoint,
using the equivalences $\mathbb L_H,\mathbb L_M$.
\end{proof}

The continuous extension of the inclusion
$\Coh_{\rm qc}(\Par_H)\hookrightarrow\QC(\Par_H)$ sends $\mathbb L_H$
to $c_H$ by \Cref{n:lem:continuous}. In \eqref{t:eq:mates} we take
the adjoint before applying this functor, keeping all bounded
coherent complexes on $\Par_H$, including the nonperfect ones,
compact in $\IC(\Par_H)$.

\paragraph{Transport of the comparison.}\hypertarget{t-transport}{}
Consider a second realization $\CC'_J$ for $J=M,H$,
with continuous functors
$a'_J:\QC(\Par_J)\to\CC'_J$, right adjoints $c'_J$, and an Eisenstein
functor $\Eis'_P$. Suppose given equivalences $u_J:\CC'_J\simeq\CC_J$
together with identifications
\[
 u_H\Eis'_P\simeq\Eis_P u_M,\qquad
 u_Ja'_J(V)\simeq a_J(V)\quad
              (V\in\Perf_{\rm qc}(\Par_J)),
\]
the latter natural in the perfect test $V$. For $Y\in\CC'_J$
adjunction gives
\[
 \RHom(V,c'_JY)\simeq\RHom(u_Ja'_J(V),u_JY)
                 \simeq\RHom(V,c_Ju_JY).
\]
By restricted Yoneda, $c'_J\simeq c_Ju_J$ is continuous and
agrees with the continuous extension from compacts. We obtain
\[
 E_P c'_M\simeq E_P c_Mu_M\simeq c_H\Eis_Pu_M
              \simeq c'_H\Eis'_P .
\]
For the realization in \cite[\S5.4]{HM}, the two identifications
would give their square with $c_\psi^{\rm cts}$. In addition to
an equivalence of the underlying sheaf categories, the second
identification requires compatibility with the action on the
Whittaker sheaf, including morphisms in $V$. These hypotheses
concern only the transport of \Cref{thm:categorical,thm:eisenstein}.

\paragraph{Tori.}
For a torus $T$ the functor $a_T$ gives an equivalence on compact
objects by \cite[Theorem 6.4.1 and Remark 6.4.7]{Zou22}, the latter
giving the coefficient change to $k$. The stack $\Par_T$ is a gerbe
banded by the diagonalizable group $\widehat T^\Gamma$ over
the space of smooth characters of $T(F)$, a disjoint union of
Laurent tori \cite[\S4.1]{Zou22}. In characteristic zero $\Par_T$
is therefore smooth and $\Coh_{\rm qc}(\Par_T)=\Perf_{\rm qc}(\Par_T)$.

In our normalization weight zero descends to the character space.
On each compact character component the corresponding
summand of $C_c^\infty(T(F),k)$ is the regular module of the
valuation lattice, with the action of its Laurent
algebra given by \cite[Propositions IX.6.4 and IX.6.5]{FS}.
Every character of $\widehat T^\Gamma$ extends to a character of
$\widehat T$. The corresponding line bundle on $\Par_T$ gives an
invertible operation translating the neutral weight and the
neutral bundle degree to the matching summands, as in
\cite[Lemma 6.2.5]{Zou22}. Passing to ind-categories and taking
right adjoints gives $C_F(T)$.

\begin{proposition}[Restriction of scalars]\label[proposition]{t:prop:res}
Let $E/F$ be finite and $H/E$ quasi-split connected reductive. With
$G=\Res_{E/F}H$ and the corresponding Whittaker data,
\[
                         C_E(H)\quad\Longleftrightarrow\quad C_F(G).
\]
\end{proposition}

We use the diagram in the proof of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=332}{Proposition IX.6.3}]{FS}
to compare the actions of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=343}{Corollary X.1.3}]{FS}.
A lift of each leg from $F$ to $E$ selects a summand of an induced
representation. We first describe the tensor product and repetition
of legs on these summands, then identify the corresponding Hecke
kernels.

Choose an embedding of $E$ in a separable closure of $F$ and
a finite Galois extension containing its normal closure and
splitting $H$. Write $Q$ for its group over $F$ and $Q_0$ for
the subgroup over $E$. Put $\bar Q=Q/Q_0$, with distinguished
coset $o=Q_0$. Then
$\widehat G=\prod_{\omega\in\bar Q}\widehat H$ in pinned
coset coordinates. For coset representatives $c_\omega$
with $c_o=1$, an element $w\in Q$ sends factor $\omega$ to
$w\omega$ by the pinned action of
$c_{w\omega}^{-1}wc_\omega\in Q_0$.

The natural equivalence of bundle stacks identifies the unipotents
on rational points and the two Whittaker sheaves. On the spectral
side we identify $\Par_G=\Par_H$ by restriction to $W_E$ followed
by evaluation at $o$. A $\widehat G$-torsor with twisted Weil
transport is a family of $\widehat H$-torsors indexed by $\bar Q$
with transport in
the action groupoid of $W_F$ on $\bar Q$. This groupoid
is equivalent via $o$ to $\mathrm{B}W_E$. The argument applies on families, retaining
automorphisms, and on the discretizations of \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=340}{Theorem X.0.2}]{FS}.
The universal bundle for $H$ is the distinguished factor of the
restricted universal bundle for $G$.

For a finite set $I$ and $V\in\Rep((\widehat H\rtimes Q_0)^I)$ put
\[
 M_I(V)=\Ind_{(\widehat G\rtimes Q_0)^I}^{(\widehat G\rtimes Q)^I}
              \pr_o^*V,\qquad
 B_I=k^{\bar Q^I}.
\]
The projection $\pr_o:\widehat G\rtimes Q_0
\to\widehat H\rtimes Q_0$ retains the action on the distinguished
factor. Functions on the cosets make $M_I(V)$ a $B_I$-module.
After restricting Weil transport to $W_E^I$, the idempotent at
the constant assignment $i\mapsto o$ selects a summand.

\begin{lemma}[The distinguished summand]\label[lemma]{t:lem:weil-summand}
For $G=\Res_{E/F}H$ with the pinned coset coordinates above,
the multi-leg system obtained from $M_I(V)$ by selecting the
distinguished summand is monoidal and $\Rep(Q_0^I)$-linear,
compatibly with maps of finite sets. Under $\Par_G=\Par_H$
it is the system given by universal evaluation for $H$ applied
to the spectral action for $G$.
\end{lemma}
\begin{proof}
As a $\widehat G^I$-module the summand of $M_I(V)$ at
$a:I\to\bar Q$ is $V$ evaluated in the respective factors $a(i)$.
The action of $Q^I$ permutes these summands by the pinned
transport above, including the action on $V$. The formula for
the transporter is multiplicative along composable arrows of
the action groupoid, so that it agrees with descent at every
composition and with the diagonal action on repeated factors.

The tensor product on the selected summands is induced by
\[
 M_I(V\otimes V')\simeq
 M_I(V)\otimes_{B_I}M_I(V'),
\]
since the right side retains just the pairs of equal assignments.
For $V''\in\Rep(Q_0^I)$ the same formula reads
$M_I(V\otimes V'')=M_I(V)\otimes_{B_I}\Ind_{Q_0^I}^{Q^I}V''$
with inflation understood. It gives $\Rep(Q_0^I)$-linearity
on the distinguished summands.

For a map $\gamma:I\to J$ the comparison from the restriction
of $M_I(V)$ along the repetition of coordinates to
$M_J(\gamma^*V)$ has $a$-component for $a:J\to\bar Q$
given by projection onto $a\gamma$, followed by the tautological
identification of that component. This also covers the insertion
of unit legs. Compositions agree since the index selected for
two successive maps is their composite. On selected summands
the maps are isomorphisms. These formulas use only the unit,
multiplication and orthogonal idempotents of finite function
algebras, giving the coherence for iterated diagonals.

Linearity of the multi-leg functors over $\Rep(Q^I)$ turns the
idempotents into projections after restriction of the Weil
transport. These constructions are functorial on complexes.
Since the universal bundle for $H$ is the distinguished factor,
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=341}{Theorem X.1.1}]{FS}
identifies the projected system with the asserted universal evaluation.
\end{proof}

\begin{lemma}[Hecke kernels on the lifted legs]\label[lemma]{t:lem:weil-kernel}
Let $G=\Res_{E/F}H$ and let $V\in\Rep((\widehat H\rtimes Q_0)^I)$.
Under the equivalence of bundle stacks, the $G$-Hecke functor for
$M_I(V)$, restricted to $W_E^I$ and projected to the distinguished
summand of \Cref{t:lem:weil-summand}, is the $H$-Hecke functor
for $V$. The identification respects morphisms, tensor products
and maps of finite sets.
\end{lemma}
\begin{proof}
The map $\Div^1_E\to\Div^1_F$ is finite
\'etale with geometric fiber $\bar Q$. The diagram in the proof
of \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=332}{Proposition IX.6.3}]{FS} identifies the Hecke kernel for $M_I(V)$
with finite pushforward from the lifted legs, with the modification
on the specified sheet at each leg. For one leg, pull back to
the cover of choices of a lift. In the formal neighborhood of
the base divisor the chosen lift is now an open-and-closed factor.
The Grassmannian for the restriction of scalars has the chosen
$\widehat H$-representation on that factor and trivial
representations on the others. This description over the common
splitting field descends by the pinned action on the local kernels
and the coset transporters. The Satake kernel is the exterior
product of the kernel for $H$ with unit kernels on the other
factors. These units force the other bundles to remain unchanged,
giving the closed immersion of Hecke stacks in \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=332}{Proposition IX.6.3}]{FS}. Taking all lifts gives
the induced kernel with its $B_{\{1\}}$-action by functions on
the lifts. The normalizations agree since the active Schubert
variety has the same dimension and descent to $W_E$ restricts
the half Tate twist with the chosen square roots.

For several legs the ordered convolution correspondence gives
the preceding identification at each step, with its two
endpoints, so their fiber products give the same identification
for chains. Proper convolution on bounded supports and finite
base change give it for the composite. This proves the assertion
for exterior representations, which generate by semisimplicity.

On a diagonal the summand where the lifts agree uses convolution
on the single selected factor and units elsewhere. The
identification there is the product Satake tensor constraint.
Where two distinct lifts over the same base point are retained,
the modifications on distinct factors commute and the projection
onto equal lifts discards that summand. We use the product
splitting only for an individual leg or on a specified diagonal.

On disjoint legs the permutation constraints are the exterior
product constraints. Their fusion gives the Satake commutativity
constraint on the selected factors. The identifications on a
diagonal are pushforwards
of the maps on chains with the unchanged factors inserted.
These identify the product Satake fiber functors by K\"unneth,
including the symmetry sign since unchanged factors have
degree zero. The same identifications are compatible with
the maps of Satake objects, before applying them to any
particular input in $\CC_G$. The base-change maps and contractions
of unit kernels are maps of ordered correspondences. They commute
with further repetitions since the map on assignments is
$a\mapsto a\gamma$ as in \Cref{t:lem:weil-summand}. After
passage to $W_E^I$ the constant assignment $o$ is
the diagonal section of the pullback of the finite cover, and
its Hecke functor is the $H$-functor, compatibly with these
monoidal and finite-set maps.
\end{proof}

\begin{proof}[Proof of \Cref{t:prop:res}]
Let $N$ be an open subgroup of wild inertia, normal in $W_F$
and contained in the kernel of $W_F\to Q$. Finite intersections
of conjugates give a cofinal family of such subgroups on both
sides. We use a discretization in $W_F/N$ and its inverse image in $W_E/N$
as in \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=331}{Proposition IX.6.3}]{FS}.
Writing $P_F,P_E$ for wild inertia, we have
$P_E=P_F\cap W_E$. In $W_F/P_F$ the tame inertia of $E$
is an open subgroup of index $e$ prime to $p$ in that of $F$.
Its intersection with the discretized inertia $\mathbb Z[1/p]$
is $e\mathbb Z[1/p]$. Density gives a Frobenius lift for $E$
in the intersection with the discretized group, and its action
on this subgroup is the required residue-field power action.
This gives a discretization for $E$ with the same wild kernel.

The two compact categories at level $N$ agree. Restriction and
projection as in \Cref{t:lem:weil-kernel} carry the $G$-level
into the $H$-level. Conversely, if
the $H$-legs have trivial $N$-action, all coset summands of the
induced leg do too by normality. For a faithful representation of
$\widehat H\rtimes Q_0$, the induced leg together with the regular
representation of $Q$ is faithful on $\widehat G\rtimes Q$.
Adding its dual if needed gives a tensor generator, so the
independence-of-legs argument of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=327}{Proposition IX.5.1}]{FS}
gives the reverse inclusion. Full faithfulness of inflation
there carries the comparison of diagrams to the quotient levels.

By \Cref{t:lem:weil-summand,t:lem:weil-kernel} the two multi-leg
systems now agree. Applying
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=341}{Theorem X.1.1}]{FS}
identifies the two actions on each level. The comparisons commute with
change of level since projection to the distinguished sheet
does. This identifies the actions on compact objects and
therefore the continuous action functors on the Whittaker
sheaves. If $L:\CC_G\simeq\CC_H$ denotes the bundle equivalence,
then $L a_G\simeq a_H$ and, by adjunction, $c_G\simeq c_H L$.
The bundle equivalence preserves compact objects, and the
identification of parameter stacks preserves bounded coherent
complexes of quasicompact support. This proves both implications.
\end{proof}

\section{Kernels with induced torus quotient}\label{t:sec:kernel}

\begin{proposition}[Taking the kernel]\label[proposition]{t:prop:kernel}
Suppose $1\to J\to M\xrightarrow{q}D\to1$ is exact with $J,M$
quasi-split connected reductive and
$D=\prod_i\Res_{E_i/F}\mathbb G_m$ an induced torus. Identify the
maximal unipotents and fix a common generic character. If $C_F(M)$
holds with $a_M$ preserving compact objects, then $C_F(J)$ holds
and $a_J$ preserves compact objects.
\end{proposition}

Fix the exact sequence and Whittaker datum of \Cref{t:prop:kernel}.
A pair of finite torsors will relate the categories for $M$ to the
categories for $J$ with an extra character space factor. After
comparing the lisse spectral actions, we recover the assertion for
$J$ by evaluating at the unit of this character space.

\paragraph{The central twist.}
Choose compatible pinnings and a finite Galois group $\Gamma$
through which the pinned actions factor. Since $Z(M)^0\to D$
is surjective, splitting the map on rational cocharacters,
averaging over $\Gamma$ and clearing denominators give an
$F$-homomorphism
\[
 a:D\longrightarrow Z(M)^0,\qquad qa=[b]\quad(b>0).
\]
For uniformizers $\varpi_i$ take
\[
 T_0=\prod_i\varpi_i^{\mathbb Z}(1+\mathfrak p_{E_i}^{e_i})
       \ \subset D(F)
\]
with $e_i$ large enough that the logarithm identifies each
principal unit group with an additive lattice. The restriction
$[b]|_{T_0}$ is injective with open image of finite index.
The central subgroup $a(T_0)$ acts on bundles. Put
\[
 Q=D(F)/[b]T_0,\qquad R=Q^\vee,\qquad X_0=X(T_0).
\]
For $T_0$ and $D(F)$, the space $X(-)$ of smooth characters
is a disjoint union of Laurent tori indexed by the characters of
the maximal compact subgroup. The dual maps are
\[
 \widehat D\subset Z(\widehat M),\quad
 r:\widehat M\twoheadrightarrow\widehat J,\quad
 d=\widehat a:\widehat M\to \widehat D .
\]
We have $\ker r=\widehat D$ and $d|_{\widehat D}=[b]$.

\paragraph{Weight zero and quotient degree zero.}
Write $Z^1_H$ for the framed cocycle scheme of $H$. The group
$\widehat D$ acts on $Z^1_M$ by coboundaries with kernel
$\widehat D^\Gamma$. We use the two stacks
\[
 Y=[Z^1_M/(\widehat M/\widehat D^\Gamma)],\qquad
 \mathcal B=\Bun_M\times_{\Bun_D}\mathrm{B}D(F).
\]
The map $\Par_M\to Y$ is a gerbe banded by $\widehat D^\Gamma$.
Equivariance in weight zero factors through
$\widehat M/\widehat D^\Gamma$, identifying the weight-zero
category with $\QC(Y)$ and likewise for $\Coh_{\rm qc}$.
On the bundle side $\mathcal B$ is the open-and-closed locus of
quotient degree zero, since
$\pi_0(\Bun_D)=X_*(D)_\Gamma=X^*(\widehat D^\Gamma)$ by
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=102}{Example III.4.6}]{FS}.
We write $\mathcal D(\mathcal B)=D_{\rm lis}(\mathcal B,k)$.
The degree rule of \Cref{n:sec:degrees} restricts $a_M\dashv c_M$
to an adjunction
\[
 a_M^0:\QC(Y)\ \rightleftarrows\ \mathcal D(\mathcal B):c_M^0 .
\]

A geometric $\widehat D$-weight on a leg changes the quotient
degree by its class in the coinvariants,
which is the same for all conjugate weights
\cite[\href{https://arxiv.org/pdf/2202.13238v2\#page=21}{Lemmas 5.3.1--5.3.2}]{Zou22}.
We use the Kottwitz indices of \Cref{n:sec:degrees}. For the passage
to spectral coefficients, \cite[Lemma 5.3.3]{Zou22} assumes
$\ell\nmid|\pi_0 Z(M)|$. Over $k$ the following generation argument
works for every $\ell\ne p$. Free bundles on representations of
$\widehat M$ thickly generate the perfect category on each clopen
affine-quotient chart by the argument of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=342}{Lemma X.1.2}]{FS}.
Each representation is a summand of the restriction of its induction
to $\widehat M\rtimes\Gamma$. Projection to a $\widehat D^\Gamma$-weight
is exact, and induction retains this weight because $\Gamma$ fixes
$\widehat D^\Gamma$. The component projector of the chart acts by a
summand of the identity and preserves degrees. This proves the rule
for perfect tests and then by colimits for all coefficients.
Orthogonality gives the matching gradings for the right adjoint.

\paragraph{Cocycles for the induced torus.}
For a factor of $D$ indexed by $E/F$, choose
representatives $g_s$ of $s\in W_F/W_E$ with $g_o=1$ at the
identity coset $o$. A character $\xi$ of $E^\times$, viewed
as a character of $W_E$, defines the cocycle
\begin{equation}\label{t:eq:shapiro}
 z_\xi(w)_{ws}=\xi(g_{ws}^{-1}wg_s).
\end{equation}
Conversely for a cocycle $z$ take $\xi=z|_{W_E,o}$ and put
$t_s=z(g_s)_s$. The cocycle identity gives
$z(w)_{ws}=t_{ws}z_\xi(w)_{ws}t_s^{-1}$. These formulas
hold in families on the framed charts, where evaluation at
a fixed Weil element is algebraic. Taking products yields
\[
 Z^1_D\simeq(\widehat D/\widehat D^\Gamma)\times X(D(F)).
\]
For $\eta\in R$, taking the product over its factors in
\eqref{t:eq:shapiro} gives a multiplicative lift $\eta\mapsto z_\eta$
of $R$ to cocycles. The twist $\rho\mapsto\rho z_\eta$ acts on
$\Par_M$ and descends to $Y$.

\begin{lemma}[Two finite torsors]\label[lemma]{t:lem:torsors}
For the exact sequence of \Cref{t:prop:kernel}, let
$a:D\to Z(M)^0$ satisfy $qa=[b]$ and choose $T_0$ as above.
Consider the maps
\[
 \begin{aligned}
 u &: Y\longrightarrow \Par_J\times X_0,
       &\rho&\longmapsto(r\rho,(d\rho)|_{T_0}),\\
 \pi &: \Bun_J\times\mathrm{B}T_0\longrightarrow \mathcal B,
       &(\mathcal F,\mathcal T)&\longmapsto
        \mathcal F_M\otimes a(\mathcal T),
 \end{aligned}
\]
where local reciprocity gives the character of $d\rho$ before
restriction to $T_0$ and $\otimes$ denotes the central twist of
the extended $M$-bundle $\mathcal F_M$. Then $u$ is a representable
finite \'etale $R$-torsor and $\pi$ is a finite \'etale $Q$-torsor.
For $\eta\in R$ write $L_\eta$ for the character line on
$\mathrm{B}D(F)$ and its pullback to $\mathcal B$.
Inverse pullback by the parameter twists and tensor product with
$L_\eta$, respectively, give equivalences
\begin{equation}\label{t:eq:equiv}
 \QC(Y)^R\simeq\QC(\Par_J\times X_0),\qquad
 \mathcal D(\mathcal B)^R\simeq \CC_J\otimes\QC(X_0).
\end{equation}
\end{lemma}
\begin{proof}
We construct $u$ on framed cocycles and $\pi$ by pullback from
$\mathrm{B}D(F)$.

\paragraph{The parameter torsor.}
The morphism $Z^1_M\to Z^1_J\times Z^1_D$ induced by $(r,d)$ is
\'etale. On each common discretized wild level the schemes are
classical and locally of finite presentation
\cite[Proposition 3.1.16 and Theorem 3.2.6]{HM}. Across a
nilpotent thickening each prescribed lift of a cocycle on the
closed subscheme extends uniquely, value by value, since $(r,d)$
is a central isogeny in characteristic zero. The cocycle identity
follows from uniqueness and equivariance for the pinned action.
As $Z^1_D$ is smooth, $Z^1_M\to Z^1_J$ is smooth.

For surjectivity on geometric closed points, lift a Weil parameter
through $\ker d\to\widehat J$. The obstruction lies in continuous
$H^2(W_F,\widehat D[b])$. A continuous set-theoretic lift exists
by taking local sections over small $\ell$-adic opens after extending
coefficients. Since $W_F=I_F\rtimes\langle\phi\rangle$, a finite
clopen refinement on compact inertia and a lift of $\phi$ suffice.
For finite coefficients the Galois and
Weil groups give the same cohomology here, by inertia and the
comparison of the procyclic and cyclic quotients. By local Tate
duality and Shapiro the map on $H^2$ induced by
$\widehat D[b]\to \widehat D[bm]$ is dual factorwise to
$\mu_{bm}(E_i)\to\mu_b(E_i)$, $z\mapsto z^m$, since the
torsion groups in the dual torus are permutation modules
with trivial action on the individual coefficient groups.
Taking $m$ divisible by every $|\mu(E_i)|$ kills the
obstruction. A correction by a finite-valued cochain then gives
a lift to $\widehat M$. The smooth map $Z^1_M\to Z^1_J$ is therefore
surjective, since its target is locally of finite type over $k$.

Taking the ratio of two lifts of a framed cocycle gives
$Z^1_M\times_{Z^1_J}Z^1_M\simeq Z^1_M\times Z^1_D$ in families,
making $Z^1_M$ a $Z^1_D$-torsor over $Z^1_J$ for the smooth topology.
After pullback along $Z^1_J\to \Par_J$ the source of $u$ is
$[Z^1_M/(\widehat D/\widehat D^\Gamma)]$, since
$\widehat D/\widehat D^\Gamma$ is the kernel of
$\widehat M/\widehat D^\Gamma\to\widehat J$. This quotient removes
the coboundaries in $Z^1_D$. By \eqref{t:eq:shapiro} the result is
an $X(D(F))$-torsor over $Z^1_J$. On a local trivialization the
map to $X_0$ is a translate of
\[
 X(D(F))\longrightarrow X_0,\qquad
 \xi\longmapsto\big(t\mapsto \xi([b]t)\big).
\]
This is a finite \'etale surjection with kernel $R$. On unit
characters it is restriction to a finite-index open subgroup,
using the isomorphism of $T_0$ with $[b]T_0$. Each character
extends, and the choices on units differ by characters of a
finite quotient. On the uniformizer coordinates it is the
$b$-th power map. Descent gives the representable finite \'etale
$R$-torsor $u$ and the first equivalence of \eqref{t:eq:equiv}.
Self-twists of isomorphism classes can still occur, as in
\Cref{t:ex:self-twists}.

\paragraph{The bundle torsor.}
Pulling the $Q$-torsor $\mathrm{B}T_0\to\mathrm{B}D(F)$ given
by $[b]$ back to $\mathcal B$ gives $\pi$.
An $M$-bundle and a $T_0$-torsor with the prescribed identification
of quotient bundles give a $J$-bundle by inverse central twist via $a$.
The inverse construction is central twist of the extended
$J$-bundle. This proves the asserted description on families.
The algebra $\pi_*k$ is pulled back from $\mathrm{B}D(F)$,
where it is $k^Q$ with left translation. Write
$\ell_\eta(x)=\eta(x)^{-1}$ for $x\in Q$. Then
$\pi_*k=\bigoplus_{\eta\in R} L_\eta$, with $L_\eta$ spanned
by $\ell_\eta$ and $\ell_\eta\ell_{\eta'}=\ell_{\eta\eta'}$.

For the second equivalence of \eqref{t:eq:equiv}, finite
\'etale pushforward is conservative and continuous.
Its monad $\pi_*\pi^*$ is tensor by $\pi_*k$ by the projection
formula, with multiplication given by that of $k^Q$. A module
structure therefore consists of maps $L_\eta\otimes K\to K$
with the group law, necessarily invertible by the maps for
$\eta^{-1}$. This identifies the monad with the free equivariance
monad, including its multiplication.

Pullback preserves lisse objects. Since $\pi$ is finite \'etale,
$\pi_*=\pi_\sharp$ also preserves them by composition on the
generators of \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=268}{\S VII.6}]{FS}. The product with $\mathrm{B}T_0$ follows
from \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=276}{Proposition VII.7.10}]{FS} on the neutral stratum for $D$,
then the same finite \'etale module calculation for
$\mathrm{B}T_0\to\mathrm{B}D(F)$ on the second factor.
Smooth $T_0$-modules decompose into characters of the compact
unit subgroup, each summand a module over the group algebra of
the valuation lattice. We use the equivalence with $\QC(X_0)$
that takes translation by $t$ to multiplication by evaluation
at $t$.
\end{proof}

\begin{lemma}[Twisting by a character]\label[lemma]{t:lem:twist}
For the torsors of \Cref{t:lem:torsors} and $\eta\in R$, let
$\tau_\eta$ be the parameter twist by the product $z_\eta$ of the
cocycles \eqref{t:eq:shapiro}. Extend the character line $L_\eta$
from the neutral stratum to all degrees by the multiplicative
splitting of $\Bun_D$ given by powers of $\OO(1)$ over the
fields $E_i$, and let $U_\eta$
denote tensoring with its pullback to $\Bun_M$. For
$V\in\QC(\Par_M)$ and $K\in\CC_M$ there is an equivalence
\[
 U_\eta(V\star K)\simeq(\tau_{\eta^{-1}}^* V)\star U_\eta K
\]
compatible with the group law of $R$. With the linearization
\[
 U_\eta\Wh_M\longrightarrow\Wh_M,\qquad
 f(g)\longmapsto\eta(q(g))f(g)
\]
in the right-translation model, $a_M^0$ is equivariant for the
actions in \eqref{t:eq:equiv}.
\end{lemma}
\begin{proof}
Choose a common finite Weil quotient $\overline W$ mapping to
$\Gamma$ through which all $z_\eta$ factor. Such a quotient
exists since their values have bounded finite order. On
$\widehat M\rtimes\overline W$ centrality and the cocycle identity
make $\alpha_\eta(g,w)=(g z_\eta(w),w)$ an automorphism.
For the multi-leg Hecke functor $H^M_{V'}$ with Weil action,
where $V'\in\Rep((\widehat M\rtimes\overline W)^I)$, we claim
\begin{equation}\label{t:eq:twist-leg}
 H^M_{V'}U_\eta\simeq U_\eta H^M_{(\alpha_\eta^I)^* V'}.
\end{equation}
A geometric $\widehat D^I$-weight prescribes the quotient
modification at every leg. The ratio of the source character
line to the target one is the exterior product of the
corresponding Abel--Jacobi lines by the torus Hecke graph.
The Weil action may permute these weights.

Consider the permutation basis for one factor $E/F$ of $D$.
The orbit of a basis vector amounts to choosing a lift of
the divisor to $\Div^1_E$. On the chosen sheet the
torus modification is the one for $\mathbb G_m$ over $E$,
with the other sheets unchanged, by \Cref{t:lem:weil-kernel}.
On the identity sheet $o$ the torus excursion over $E$ with weights $1,-1$ and second
Weil element the identity fixes the $W_E$-character as the
corresponding factor $\xi$ of $\eta$ by \cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=333}{Proposition IX.6.5}]{FS}.

To choose compatible frames, fix a geometric leg and a point
on the identity sheet of the finite $Q$-torsor of the degree-zero
Abel--Jacobi ratio (source divided by target, normalized by
$\OO(1)$ over $E$). Its transport to sheet $s$ by $g_s$ gives
the frame there. For Weil transport on this finite torsor we apply
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=165}{Proposition IV.7.3}]{FS}
to its finite function algebra with auxiliary finite field
coefficients of characteristic different from $p$. The symmetric
monoidal equivalence transports the algebra and its $Q$-action.
Its primitive idempotents then recover the finite Weil set, from
which we may form the associated lines over $k$. On the character
line the transport from $s$ to $ws$ has multiplier
$\xi(g_{ws}^{-1}wg_s)$. Contracted products and inverses of
the chosen frames give all weights and the identity frame for
weight zero. Transport from $\lambda$ to $w\lambda$ therefore has
additional multiplier $(w\lambda)(z_\eta(w))$, as required by
the order of factors in $\alpha_\eta$. The same frames work for
all $\eta$. Taking exterior products on independent legs and
using the projection formula gives \eqref{t:eq:twist-leg}.

On a chain the intermediate line contracts with its dual.
Repeated legs add weights, and multiplying two characters takes
the contracted product of their lines. These
are maps of the ordered diagrams before passage to endofunctors,
so the comparison respects convolution, finite-set maps and
the group law simultaneously.

The normal wild levels contained in the kernel of
$W_F\to\overline W$ are cofinal. At each of them $U_\eta$
and $U_{\eta^{-1}}$ preserve the level category of compacts,
since \eqref{t:eq:twist-leg} leaves the transport of that level
unchanged on every geometric weight, for all representations
and finite sets of legs. This is the condition of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=327}{Proposition IX.5.1}]{FS}
and the discussion following it. Universal evaluation in
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=341}{Theorem X.1.1}]{FS}
takes $(\alpha_\eta^I)^*V'$ to the pullback by $\tau_\eta$
of the evaluation for $V'$. Moving the twist to the other side
of \eqref{t:eq:twist-leg} gives the stated inverse pullback
for perfect coefficients and then by continuity for all $V$.
The group law on the multi-leg identifications passes to the
spectral action because the cited theorem gives an equivalence
of spaces of actions.

We have worked with the full $M$-action since a presentation
of a coefficient of total $\widehat D^\Gamma$-weight zero may
use legs of nonzero weight. Restricting now to weight zero gives
the action on $\QC(Y)$. The displayed linearization of $\Wh_M$
intertwines right translations and is multiplicative in $\eta$,
so evaluation on $\Wh_M$ makes $a_M^0$ equivariant.
\end{proof}

\begin{lemma}[The two actions of the parameter stack of $J$]
\label[lemma]{t:lem:neutral-legs}
Use the torsors of \Cref{t:lem:torsors} with the equivariance of
\Cref{t:lem:twist}. Under the second equivalence of
\eqref{t:eq:equiv}, the $\QC(\Par_J)$-action obtained from the
$M$-action by pullback along $Y\to\Par_J$ agrees with the
$J$-action on the first factor of $\CC_J\otimes\QC(X_0)$.
This identification is natural in the coefficients.
\end{lemma}
\begin{proof}
Each leg inflated along $r:\widehat M\to\widehat J$ has
$\widehat D$-weight zero. The quotient modification lies in the
unit section of the torus Grassmannian and therefore extends
uniquely across the leg.

\paragraph{The neutral Grassmannian.}
For compatible maximal tori, $T_M\cap J$ centralizes $T_J$ in $J$
and hence equals $T_J$. Since $T_M$ surjects onto $D$, we have
$1\to T_J\to T_M\to D\to1$. The cocharacter sequence splits over
$\mathbb Z$ after forgetting the Galois action, giving a section
over a splitting field. A loop in the neutral locus maps to a
positive loop of $D$. Lifting the latter by this section and
dividing on the right gives a $J$-loop, unique modulo positive
$J$-loops. This identifies the neutral locus with the Grassmannian
of $J$ independently of the section. Intrinsically, the
trivialization of the quotient torsor on the punctured formal
divisor extends across the divisor and reduces the torsor to $J$.
Extension to $M$ is inverse. This description descends over the
whole divisor of legs, including collisions.

The common coroots give the same Schubert bounds and $2\rho$.
Under $(j,t)\mapsto j a(t)$, restricting positive-loop equivariance
to $J\times D$ gives the exterior product of the $J$-kernel with
the unit. The Satake kernel for $(V_J,\unit_D)$ is
supported on the closed subspace with identity $D$-modification.
This subspace maps isomorphically to the neutral Grassmannian,
so we can restrict the pushforward comparison in the proof of
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=330}{Theorem IX.6.1}]{FS}
along this isomorphism. The unipotent orbits and pinned rank-one
maps are unchanged, giving compatibility with convolution and fusion.

\paragraph{The lifted Hecke correspondence.}
Let $h_1,h_2$ be the endpoints on this support. The canonical
identification of quotient bundles identifies the pullbacks of
$\pi$, making the lift cartesian at both endpoints. Undoing the
common central twist gives the ordered $J$-diagram times the
identity on $\mathrm{B}T_0$. The algebra isomorphism
$h_1^*\pi_*k\simeq h_2^*\pi_*k$ acts on character lines by the
weight-zero comparison of \Cref{t:lem:twist}. Uniqueness at each
leg gives the same linearizations for compositions and diagonals.

Choose a finite Weil quotient $\overline W$ through which the
pinned actions and all $z_\eta$ factor. For
$V\in\Rep((\widehat J\rtimes\overline W)^I)$ and $K$ upstairs,
finite \'etale base change and the projection formula for the
Hecke functors of \cite[\S IX.2]{FS} give
\[
 H^M_{r^*V}(\pi_*K)\simeq
       \pi_*\big((H^J_V\otimes\id)K\big)
       \qquad\text{as $\pi_*k$-modules}.
\]
Pullback at $h_1$ commutes with finite pushforward, the Satake
kernel pulls back, and the pushforwards at $h_2$ compose. This
compares the equivariant structures in \eqref{t:eq:equiv}.

\paragraph{Passage to the spectral action.}
Let $N$ be an open subgroup of wild inertia, normal in $W_F$
and contained in the kernel of $W_F\to\overline W$. Under the
second equivalence in \eqref{t:eq:equiv}, intersect the two thick
subcategories of compact objects defined by the following conditions.
\begin{enumerate}
\item The underlying object on $\mathcal B$ has $M$-level $N$ in
the sense of \cite[Proposition IX.5.1]{FS}.
\item The object on the product lies in the thick closure of the
$K\boxtimes V$ with $K$ compact of $J$-level $N$ and
$V\in\Perf_{\rm qc}(X_0)$.
\end{enumerate}
These intersections exhaust the compacts as $N$ shrinks.
Forgetting finite equivariance preserves compacts, exterior products
generate the compacts on the other side, and finite families admit
a common level.

Both actions factor on their respective subcategories through
$\Perf(\Par_{J,N})$, where $\Par_{J,N}$ is the clopen locus of
parameters trivial on $N$. For the first, $r$ carries the $M$-level
into $\Par_{J,N}$ and all twists preserve the level. The leg systems
agree on the intersection and each preserves its own subcategory,
so both preserve the intersection. By the affine quotient
presentation, representation bundles generate $\Perf(\Par_{J,N})$.
Each is a summand of a bundle from $\widehat J\rtimes\overline W$,
so both actions preserve the intersection.

The comparison of legs descends with its structure maps to
$W_F/N$ by full faithfulness of inflation
\cite[proof of Proposition IX.5.1]{FS}, which persists under finite
equivariance by taking invariant mapping spaces. After restriction
to a discretization, \cite[Theorem X.1.1]{FS} compares both actions
on the intersection, including the maps of coefficients.
The comparisons agree on refinement since they come from the
same multi-leg identifications under universal evaluation. Passing
to the union and extending continuously compares the actions from
$\Par_J$, even when pullback along $Y\to\Par_J$ gives a coefficient
of nonquasicompact support.
\end{proof}

\begin{lemma}[The character space factor]\label[lemma]{t:lem:character-factor}
Let $a_M^0$ carry the Whittaker linearization of \Cref{t:lem:twist}.
Under \eqref{t:eq:equiv} the functor on $R$-equivariant objects
satisfies
\begin{equation}\label{t:eq:functor}
                 (a_M^0)^R\simeq a_J\otimes\id_{\QC(X_0)}.
\end{equation}
In particular it takes $\OO_{\Par_J}\boxtimes L$ to
$\Wh_J\boxtimes L$ for $L\in\QC(X_0)$.
\end{lemma}
\begin{proof}
Over the neutral stratum for $M$ the covering stack is
$[Q/M(F)]$. For $x\in Q$ its idempotent in $k^Q$ acts under the
Whittaker linearization by
\[
 e_x=|Q|^{-1}\sum_{\eta\in R}\eta(x)\ell_\eta,\qquad
 (e_x f)(g)=\unit_{\{\overline{q(g)}=x^{-1}\}}f(g).
\]
Only the identity orbit contributes, even when $q:M(F)\to D(F)$
fails to be surjective as in \Cref{t:ex:norm}. The fiber at the identity consists of
functions supported on $q(g)\in[b]T_0$. The stabilizer of the
identity is $J(F)\times T_0$ under $(j,t)\mapsto j a(t)$, since
$q(g)=[b]t$ determines $t$ uniquely. Restriction identifies the
selected module with $W_J\boxtimes C_c^\infty(T_0,k)$, where $W_J$
is the Whittaker representation. The orbit corresponds to the
neutral stratum for $J$ times $\mathrm{B}T_0$. Extension by zero
along $i_1$ therefore gives $\Wh_J\boxtimes\OO_{X_0}$.

For $t\in T_0$, evaluation $\rho\mapsto(d\rho)(t)$ acts on
$\Wh_M$ by central translation by $a(t)$. To see this, apply
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=330}{Theorem IX.6.1}]{FS}
to $M\times D\to M$, $(m,t)\mapsto m a(t)$. The function on the
torus factor pulls back along the dual graph $(1,d)$, and its
action is given by
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=333}{Proposition IX.6.5}]{FS}.
On the neutral stratum $(m,t)$ acts on the pullback representation
by $m a(t)$. Naturality for $i_{1!}$ followed by restriction
identifies the central operator with the ordinary one.
Translation by $a(t)$ commutes with the linearizations since every $\eta\in R$ kills $[b]t$.
After descent this operator is right translation on the regular
module of $T_0$.

Each compact character idempotent now acts by its usual projector.
If $u_i$ topologically generate the maximal compact subgroup of
$T_0$, the functions $\chi(u_i)-\omega(u_i)$ generate the ideal of the
component $\omega$, since on each other component at least one
is a nonzero constant. On each component the lattice variables
act by their usual Laurent operators. These maps specify the
functor on $\QC(X_0)$. The endomorphism complex of $\Wh_M$
is discrete by \cite[Corollary 8.6]{CS} and full faithfulness of
extension by zero. The same holds for equivariant endomorphisms
by exactness of finite group invariants, and for component
retracts. The ordinary ring map therefore specifies the associative
action of the Laurent algebra, giving the functor
$L\mapsto\Wh_J\boxtimes L$ in the second variable.

For $V\in\Perf_{\rm qc}(\Par_J)$ the pullback of $V\boxtimes L$
along $u$ is the tensor product of the two pullbacks, with
their descent data. Acting on $\Wh_J\boxtimes L$ by $V$ via
\Cref{t:lem:neutral-legs} gives $a_J(V)\boxtimes L$, naturally
in both variables. Continuous extension proves \eqref{t:eq:functor}.
\end{proof}

\begin{lemma}[Evaluation at the unit]\label[lemma]{t:lem:torus-unit}
Let $J$ be quasi-split connected reductive with fixed Whittaker
datum, and let $L$ be the coordinate algebra of a split torus over
$k$. Suppose that $a_J\otimes\id_{\QC(\Spec L)}$ preserves compact
objects and that its right adjoint $\bar c$ induces an equivalence
\[
 \bigl(\CC_J\otimes\QC(\Spec L)\bigr)^\omega
       \xrightarrow{\ \sim\ }\Coh_{\rm qc}(\Par_J\times\Spec L).
\]
Then $a_J$ preserves compact objects and $C_F(J)$ holds.
\end{lemma}
\begin{proof}
For $V\in\Perf_{\rm qc}(\Par_J)$ the object $a_J(V)\boxtimes L$
is compact by hypothesis. Evaluation at the unit of $\Spec L$
preserves compact objects, as one sees on the exterior generators.
It follows that $a_J(V)$ is compact.

For $K\in\CC_J^\omega$ we have
\[
 \bar c(K\boxtimes L)\simeq c_J(K)\boxtimes L .
\]
By adjunction, testing either side against $V\boxtimes L$ gives
$\RHom(a_J V,K)\otimes_k L$, naturally in the perfect tests and
the Laurent operators. Since the unit is a regular embedding in
the torus, pullback along it preserves bounded coherence. Evaluating
the formula at the unit gives $c_J(K)\in\Coh_{\rm qc}(\Par_J)$.
For two such compacts the map on Hom becomes an isomorphism after
tensoring with $L$, by full faithfulness of $\bar c$ and the exterior
Hom formula. Faithful flatness gives full faithfulness over $k$.

For an arbitrary $D'\in\Coh_{\rm qc}(\Par_J)$, including one of
infinite projective dimension, $D'\boxtimes L$ has a compact lift
under $\bar c$. The lift lies in the thick closure of the objects
$K\boxtimes L$ for compact $K$. Applying $\bar c$ and evaluating
the resulting coherent complexes at the unit puts $D'$ in the
thick closure of the $c_J(K)$. Full faithfulness and idempotent
completeness identify this thick closure with the essential image.
\end{proof}

\begin{proof}[Proof of \Cref{t:prop:kernel}]
Assume $C_F(M)$ and that $a_M$ preserves compact objects. The
weight and degree projectors preserve compacts, so $a_M^0$
also preserves them. The restriction of $c_M^0$ to compacts is
fully faithful. Given a weight-zero coherent object of quasicompact
support, project a compact preimage under $c_M$ to quotient
degree zero. By the degree rule this is still a preimage. Hence
$c_M^0$ induces an equivalence
$\mathcal D(\mathcal B)^\omega\simeq\Coh_{\rm qc}(Y)$.

By \Cref{t:lem:twist} the adjunction passes to $R$-equivariant
objects. Taking invariant mapping complexes identifies the right
adjoint of $(a_M^0)^R$ with the equivariant lift of $c_M^0$.
Compactness can be tested on the underlying object, since induction
is also coinduction and averaging over the finite group $R$ in
characteristic zero splits each object off its induced underlying
object. Bounded coherence with quasicompact support can be tested
under the finite \'etale torsor $u$ of \Cref{t:lem:torsors}.
Thus $(a_M^0)^R$ preserves compacts and its right adjoint
identifies them with $\Coh_{\rm qc}(\Par_J\times X_0)$.

By \Cref{t:lem:character-factor} this left adjoint is
$a_J\otimes\id_{\QC(X_0)}$. Restricting to the identity component
$\Spec L\subset X_0$ preserves both assertions since it selects
an open-and-closed factor on both sides. The algebra $L$ is a
Laurent algebra, so \Cref{t:lem:torus-unit} gives the result.
\end{proof}

\begin{corollary}[Split groups of type $A$]\label[corollary]{t:cor:allA}
Assume $C_F(\GL_n)$ in the required ranks. Then $C_F(J)$ holds
for every split connected reductive $J$ of type A, for every
Whittaker datum, without a connectedness hypothesis on the center.
\end{corollary}
\begin{proof}
For $\SL_n$ the result follows from \Cref{t:prop:kernel} applied
to $\det:\GL_n\to\mathbb G_m$. In general choose a split maximal
torus $T$ of $J$ and put $M=(J\times T)/Z(J)$ with the
antidiagonal embedding. The center of $M$ is $T$ and $M/J$ is
the split torus $T/Z(J)$. \Cref{t:cor:quotient} supplies
$C_F(M)$ with $a_M$ preserving compact objects via its identification
with $\Xi_M$. Now \Cref{t:prop:kernel} gives $C_F(J)$. Each step
uses the common maximal unipotent and hence works for the given
Whittaker datum of $J$.
\end{proof}

\begin{example}[Self-twists at a singular parameter]
\label[example]{t:ex:self-twists}
Let $d\ge2$. For the determinant sequence with $M=\GL_{2d}$
and $J=\SL_{2d}$, take $a(t)=tI_{2d}$ and $b=2d$.
Choose an unramified character $\xi$ of order $d$ and put
\[
 \rho=\bigoplus_{i=0}^{d-1}\xi^i\otimes(1\oplus k(1)),
 \qquad N=0 .
\]
Since $\xi^{2d}=1$, the twist $\xi$ belongs to $R$. The matrix
$\varphi=\rho(\phi)$ has eigenvalues $\zeta^i,c\zeta^i$, where
$\zeta=\xi(\phi)$ is a primitive $d$-th root of unity and $c$
is the value of the Tate character at $\phi$. The matrix rotating the
two rows simultaneously centralizes the projective parameter and
has order $d$ in $\PGL_{2d}$. The group of scalar ratios
permuting this spectrum is exactly $\langle\zeta\rangle$, since
$c$ has infinite order. The component group of the projective
centralizer is therefore cyclic of order $d$.

On the chart of ordered distinct roots, denote the two rows of
eigenvalues by $a_i,b_i$. Near this point the relation
$\operatorname{Ad}(\varphi)N=cN$ leaves only the off-diagonal
entries $y_i=N_{b_i,a_i}$, with equations
\[
             t_i y_i=0,\qquad t_i=b_i-ca_i,\quad 0\le i<d.
\]
All other entries are multiplied by units. The $t_i$ are independent
even after removing the common scalar, for example by fixing $a_0$.
This gives $d$ nodal factors up to smooth coordinates and the
change of frame. The finite twist rotates all $d$ factors.

The structure sheaf of the locus $N=0$ here is not perfect. For one factor
the quotient by $y_i$ has the alternating resolution by $y_i,t_i$
and infinite Tor with the residue field. Tensoring these resolutions
over the ground field and localizing at the displayed point retains
infinite Tor.

On the unipotent inertia component of the projective parameter
stack $\Par_J$, take the exterior product of the structure sheaf
of $N=0$ with the structure sheaf of the component of $X_0$
through the image of $\rho$. Its pullback along $u$ includes
all scalar inertia translates in that preimage and has a canonical
$R$-linearization. We can twist this linearization by characters
of $R$. At the image of $\rho$ the component group of
the projective centralizer acts on the lifts by the subgroup
$\langle\xi\rangle$ of $R$, since a rotation changes the lift
by that scalar twist. Characters of this subgroup extend to
$R$, so the resulting descents realize all $d$ characters on
the ordinary fiber. The finite group on this fiber comes from
automorphisms of the base point of the stack, in agreement with
\Cref{t:lem:torsors}.
\end{example}

\section{Groups with permuted adjoint factors}\label{t:sec:range}

\begin{corollary}[Permutation action on split adjoint factors]
\label[corollary]{t:cor:perm}
Let $J$ be quasi-split connected reductive over $F$ with
\[
 J_{\rm ad}\simeq\prod_i\Res_{E_i/F}\PGL_{n_i}.
\]
Assume $C_{E_i}(\GL_{n_i})$ for each factor. Then $C_F(J)$
holds for every Whittaker datum and $a_J$ preserves compact
objects. The center of $J$ may be disconnected.
\end{corollary}
\begin{proof}
First suppose that the center $Z$ is connected and that the
homomorphism from the center of the simply connected cover admits
an extension $f$ of the form
\[
 \prod_i\Res_{E_i/F}\mu_{n_i}\longrightarrow Z
 \quad\text{extends to}\quad
 f:\prod_i\Res_{E_i/F}\mathbb G_m\longrightarrow Z.
\]
As in \Cref{t:cor:quotient}, this gives a central quotient
\[
 \left(\prod_i\Res_{E_i/F}\GL_{n_i}\right)\times Z
          \longrightarrow J.
\]
The kernel is the graph of $t\mapsto f(t)^{-1}$ on the
induced scalar torus. By \Cref{t:prop:res} on each factor and
the product and torus assertions of \Cref{t:sec:weil}, the
categorical assertion holds for the source. Preservation of
compacts for the general linear factors passes through the
identification of left adjoints in the proof of \Cref{t:prop:res}.
Now \Cref{t:cor:quotient} gives $C_F(J)$ and identifies $a_J$
with $\Xi_J$, which preserves compacts.

For arbitrary center choose a rational Borel torus $T$ and put
$M=(J\times T)/Z(J)$ with antidiagonal embedding. Then $Z(M)=T$
and $M/J=T_{\rm ad}$ is induced since the simple roots give a
permutation basis of its character lattice. To construct the
extension for $M$, use on each simply connected factor the
cocharacter
\[
 t\longmapsto\operatorname{diag}(t,\ldots,t,t^{1-n_i})
 \longrightarrow T
\]
via the map from the simply connected maximal torus to $T$,
and take restriction of scalars. Its restriction on $\mu_{n_i}$
is the scalar inclusion. For the diagonal tori obtained from the
preimage of the adjoint Borel pair, the cocharacters on conjugate
factors are permuted, so their product descends. The two copies of
$Z(J)$ agree in $M$, giving the required extension.
The first case gives $C_F(M)$ and preservation of compacts.
Finally \Cref{t:prop:kernel} applies to $M\to T_{\rm ad}$. All
comparisons use the common maximal unipotent and the given
generic character.
\end{proof}

\Cref{thm:categorical} over each field $E_i$ supplies the hypothesis of
\Cref{t:cor:perm}. This proves \Cref{thm:descent}.

\begin{example}[The norm of the determinant]
\label[example]{t:ex:norm}
Let $E/F$ be unramified of degree $m>1$ and put
$M=\Res_{E/F}\GL_n$. Consider $q=N_{E/F}\circ\det:M\to\mathbb G_m$.
Over a splitting field this is the product of the $m$
determinants. Its kernel $J$ is connected, with derived
group $\Res_{E/F}\SL_n$ and quotient the norm-one
torus. The standard Borel intersects $J$ in a rational Borel.
We have $M(F)=\GL_n(E)$ and $a(t)=tI_n$ gives $b=mn$.
The action of $M(F)$ on $Q=F^\times/[mn]T_0$ has $m$ orbits
because
\[
 q(M(F))=N_{E/F}(E^\times)
         =\varpi_F^{m\mathbb Z}\OO_F^\times.
\]
The norm on residue fields is surjective, and on successive quotients
of principal units the norm is the residue trace. This trace is
surjective even when $p\mid m$, since the residue extension is
separable. Successive approximation and completeness give the asserted
formula. As $[mn]T_0\subset q(M(F))$, the orbits are indexed by
$v_F$ modulo $m$. The Whittaker linearization in
\Cref{t:lem:character-factor} selects the orbit of valuation
zero modulo $m$. The stabilizer of the identity is
\[
 \{g:N_{E/F}(\det g)\in [mn]T_0\}
   =J(F)\times a(T_0).
\]
For such a $g$ there is a unique $t\in T_0$ with
$t^{mn}=N_{E/F}(\det g)$, and $ga(t)^{-1}\in J(F)$.
The idempotent $e_1$ recovers the required module on this orbit
even though the action on $Q$ is not transitive.
\end{example}
\clearpage
\part{The stable Bernstein center}\label{part:five}
\section{The center seen by the Whittaker sheaf}\label{n:sec:center}

For a quasi-split connected reductive group $G/F$ put
\[
  \Zsp(G)=H^0(\Par_G,\OO),\qquad
  Z(G(F))=\End(\id_{\Rep G(F)}).
\]
Write $\Psi_G:\Zsp(G)\to Z(G(F))$ for the map of
\cite[Definition IX.7.1]{FS}. As in the introduction, $\Wh_G=i_{1!}W_G$.
We first work over a finite extension of $\mathbb Q_p$ to relate this
map to \Cref{thm:descent}. We transport results on complex smooth
representations and distributions along a fixed isomorphism
$k\simeq\mathbb C$.

\subsection{The action of the spectral center}

Call a Bernstein component $\mathfrak s$ \emph{$\psi$-generic} if the
projection $W_{G,\mathfrak s}$ of $W_G$ to it is nonzero. Equivalently
it contains an irreducible $\pi$ with $\Hom_{G(F)}(W_G,\pi)\ne0$.
$W_{G,\mathfrak s}$ is finitely generated, and the pairing of compact
and smooth induction identifies this Hom space with
$\Hom_{U(F)}(\pi^\vee,\psi^{-1})$. In the notation of Bushnell and Henniart,
these are exactly the components with $d(\mathfrak s,\psi)>0$. For a
quasi-split group this multiplicity is at most one. Thus
\cite[\S2.1, Corollary 4.1, Theorems 4.2--4.3 and Example 4.5(1)]{BH}
give
\begin{equation}\label{n:eq:block-action}
 Z(G(F))_{\mathfrak s}\xrightarrow{\ \sim\ }
 \End_{G(F)}(W_{G,\mathfrak s})
 \qquad(\mathfrak s\text{ $\psi$-generic}).
\end{equation}
Here $Z(G(F))_{\mathfrak s}$ denotes the center of the block.

\begin{proposition}\label[proposition]{n:prop:center}
Assume $C_F(G)$ for the chosen Whittaker datum.
\begin{enumerate}
\item For each connected component $\beta$ of $\Par_G$ the object
$a_G(\OO_\beta)$ is compact and the unit
$\OO_\beta\to c_Ga_G(\OO_\beta)$ is an isomorphism.
\item The spectral action gives an isomorphism
$\Zsp(G)\xrightarrow{\sim}\End_{G(F)}(W_G)$.
\item There is a bijection $\beta\mapsto\mathfrak s(\beta)$ from the
connected components of $\Par_G$ to the $\psi$-generic Bernstein
components of $G(F)$, characterized by
$a_G(\OO_\beta)=i_{1!}W_{G,\mathfrak s(\beta)}$. On this summand the
endomorphism ring is $\Gamma(\beta,\OO)$.
\item The isomorphism in \textup{(2)} is the composite of $\Psi_G$ with
the action of $Z(G(F))$ on $W_G$. In particular $\Psi_G$ is injective.
\end{enumerate}
\end{proposition}
\begin{proof}
We first compare the two actions in (4), without assuming $C_F(G)$.
The stack $\Par_G$ is a disjoint union of classical quotients of
finite type affine schemes by $\widehat G$ \cite[Theorem 3.2.6]{HM}.
Its components are open, closed and quasicompact. Exactness of
invariants in characteristic zero gives
\[
  R\Gamma(\Par_G,\OO)=\prod_\beta\Gamma(\beta,\OO)[0].
\]
On a compact object of $\CC_G$ the spectral action factors through a
finite wild level. At that level the algebra of excursion functions
is the full ring of invariant functions, by the characteristic-zero
statement preceding \cite[Definition VIII.3.4]{FS}. For an excursion
datum $(I,V,\alpha,\delta,(\gamma_i))$ the corresponding endomorphism
of $\OO$ is the composite of $\alpha$, the action of $(\gamma_i)$ on
the universal bundle attached to $V$, and $\delta$. Under the spectral
action these three arrows give the excursion operator of
\cite[\S VIII.4, Theorem IX.5.2 and Corollary X.1.3]{FS}. Thus the two
actions agree on compact objects. In particular they agree on the
extensions by zero of compact projective generators of smooth
representations, which determines the action on all smooth
representations. This proves the comparison by
\cite[Definition IX.7.1]{FS}.

Each $W_{G,\mathfrak s}$ is projective by \cite[Corollary 8.6]{CS}
and finitely generated as above. Hence it is a summand of a finite
sum of compact inductions from compact open subgroups and is compact
in the derived category. The fully faithful functor $i_{1!}$ preserves
compactness since $i_1^*$ preserves sums. Write $e_\beta$ for the
idempotent of $\beta$. Its image under $\Psi_G$ selects a union of
Bernstein components, since each block center is a domain
\cite[\S3.5]{BH}. By the comparison just proved,
\[
   A_\beta:=a_G(\OO_\beta)=e_\beta\Wh_G
\]
is a direct sum of some of the compact objects $i_{1!}W_{G,\mathfrak s}$.
Moreover $\Wh_G=\bigoplus_\beta A_\beta$ by continuity of $a_G$.

By $C_F(G)$ choose a compact $K$ and an isomorphism
$h:\OO_\beta\xrightarrow{\sim}c_GK$. Let $u:A_\beta\to K$ be its
adjoint. For every compact $L$, precomposition with $u$ is the
composite of equivalences
\[
 \RHom(K,L)\xrightarrow{c_G}\RHom(c_GK,c_GL)
   \xrightarrow{h^*}\RHom(\OO_\beta,c_GL)
   \simeq\RHom(A_\beta,L).
\]
The first arrow uses full faithfulness on compact objects.
In particular $A_\beta\ne0$ by taking $L=K$. For any finite subsum
$B$ of its compact summands the projection $A_\beta\to B$ factors
through $u$. Composing with the inclusion of $B$ shows that $B$
is a retract of $K$. As $\End(K)=\Gamma(\beta,\OO)$ has no nontrivial
idempotents, two nonzero summands are impossible. Thus $A_\beta$
itself is compact. The displayed equivalence now implies that $u$
is invertible by Yoneda. Since $h=c_G(u)\circ\eta_{\OO_\beta}$ for the
adjunction unit $\eta$, this proves (1).

The unit identifies the action
$\End(\OO_\beta)\to\End(A_\beta)$ with the isomorphism given by
adjunction. Each nonzero Bernstein summand occurs for exactly one
$\beta$, by orthogonality of the projectors and the direct sum
decomposition of $\Wh_G$. This proves (3). Taking products of the
action maps gives (2) since distinct Bernstein summands are
orthogonal and $i_{1!}$ is fully faithful. Together with the initial
comparison this proves (4).
\end{proof}

\begin{remark}
The composite in (4) is axiom (vi) of \cite[\S8]{HM}. The proof
deduces it from the compact equivalence, without assuming that a
spectral component meets only finitely many Bernstein components.
\end{remark}

For $J$ in \Cref{thm:descent}, this proves the assertion on
$\End(W_J)$ for the composite in the introduction. We next compute
the intermediate ring of adjoint invariants directly. This will also
give a proof of the assertion on $\End(W_J)$ over fields of positive
characteristic.

\section{Central descent in arbitrary characteristic}\label{v:sec:presentation}

From now to the end of \Cref{part:five}, let $F$ be a nonarchimedean
local field, with $\ell$ invertible in its residue field. For a group $R$ with a chosen
Whittaker datum put
\[
  \mathscr S_R=\Zsp(R),\qquad Z_R=Z(R(F)),\qquad
  \mathscr E_R=\End_{R(F)}(W_R).
\]
Here $Z_R$ acts on all smooth representations. We identify it with
the conjugation-invariant essentially compact distributions
\cite[\S\S1--2]{BD}. A distribution is essentially compact if its
convolution with every test function is compactly supported.

\begin{proposition}\label[proposition]{v:prop:three}
For $J$ as in \Cref{thm:stable}, both arrows
\[
  \mathscr S_J\xrightarrow{\Psi_J}Z_J^{J_{\rm ad}(F)}
                \longrightarrow\mathscr E_J
\]
are isomorphisms.
\end{proposition}

We prove the proposition in this section. The identification of
$Z_J^{J_{\rm ad}(F)}$ with the stable center will follow in
\Cref{v:sec:main} from a statement about arbitrary distributions.

\subsection{A central extension with prescribed determinants}

Fix the identification $Q=J_{\rm ad}$ in \Cref{thm:stable}.
Put
\[
 H=\prod_i\Res_{E_i/F}\GL_{n_i},\qquad
 B=\prod_i\Res_{E_i/F}\mathbb G_m,\qquad
 L=J\times_Q H .
\]
We use $B$ as the target of $\det:H\to B$. We write $T$ for a
second copy of this torus, embedded as the scalars in $H$.
Projection $\pi:L\to J$ is a smooth central extension by $T$.
It follows that $L$ is connected reductive. Its derived group is
the graph of the canonical map $H_{\rm der}=Q_{\rm sc}\to J_{\rm der}$
inside $J\times H$. This graph is perfect, and every
geometric point of $L$ differs from a point of the graph by a
central element, as one sees by projecting to $Q$. This proves
the assertion on derived groups since these are smooth.

Put $D=L/L_{\rm der}$. The determinant of the projection to $H$
induces a morphism $\lambda:D\to B$. With $A=H\times D$ we have
\begin{equation}\label{v:eq:two}
 L=\ker\bigl(b:A\longrightarrow B,\quad
       (h,d)\longmapsto \det(h)\lambda(d)^{-1}\bigr),
 \qquad J=L/T .
\end{equation}
The map from $L$ to this kernel is a map of extensions of $D$
inducing the identity on $D$ and an isomorphism on $H_{\rm der}$.
The homomorphism $b$ has a section $\varsigma$ given in each matrix
factor by $\operatorname{diag}(u_i,1,\ldots,1)$, with trivial
$D$-coordinate. Also $\pi:L(F)\to J(F)$ is open by smoothness
and surjective by Hilbert 90. The group $\mathcal A=Q(F)$ acts by
conjugation on all three groups of points, and $A(F)\to\mathcal A$
is surjective. The two maps from $L$ identify the respective maximal
unipotent subgroups. We transport the given character $\psi$ along
these isomorphisms.

The determinant records the part of $T(F)$ needed for descent. With
normalized field valuations put
\[
 \mathbf v(h,d)=(v_{E_i}(\det h_i))_i,\qquad
 \Lambda=\mathbf v(L(F)),\qquad
 \Lambda_T=\mathbf v(T(F))=\bigoplus_i n_i\mathbb Z,\qquad
 C=\Lambda/\Lambda_T .
\]
The kernel on $T(F)$ is $T^0=\prod_i\mathcal O_{E_i}^\times$.
Thus $C$ is finite and $\mathbf v$ induces $\overline{\mathbf v}:J(F)\to C$.
Writing $J_c=\overline{\mathbf v}^{-1}(c)$, we obtain an isomorphism of topological
groups
\begin{equation}\label{v:8}
 (\pi,\mathbf v): L(F)/T^0 \xrightarrow{\ \sim\ } J(F)\times_C\Lambda .
\end{equation}
A lift of an element of $J_c$ can be moved to any prescribed degree
above $c$ by a scalar, unique modulo $T^0$. Openness follows on
each clopen slice from openness of $\pi$. All these gradings are
$\mathcal A$-invariant.

\subsection{Functions on parameters and functoriality}

We recall the description of the characteristic-zero spectral center
used below \cite[\S I.9, p.~35]{FS}, \cite[pp.~2--3]{Sch25},
\cite[Proposition 6.2]{DHKM25}. Fix $W_F=I_F\rtimes\langle\phi\rangle$.
For each $W_F$-normal open subgroup $N$ of $I_F$ acting trivially
on the pinned dual group, put
\[
 X_R(N)=Z^1(W_F/N,\widehat R),\qquad
 \mathscr S_R=\varprojlim_N
          \mathcal O(X_R(N))^{\widehat R}.
\]
In each comparison take a cofinal system of $N$ acting trivially on
all the dual groups involved. Conjugation on cocycles is twisted by the pinned action. The formula
with finite inertia computes the functions on the affine quotient.
Functions may be nonzero on infinitely many inertial components.

The schemes $X_R(N)$ are smooth. On restriction to $I_F/N$ each
orbit of cocycles is open, since its tangent space exhausts the
space of cocycles by vanishing of first cohomology of a finite
group in characteristic zero. More explicitly, the orbit is smooth,
and equality of its dimension with the ambient tangent dimension
gives smoothness along it and openness. There are finitely many
such orbits. Over a representative, the choices of Frobenius are
empty or a torsor under its smooth stabilizer. Transport along the
orbit gives the assertion. A further finite inertia level adds open
and closed components, since factoring through the old inertia
quotient is constant on each inertia orbit.

We use the functorialities of the \emph{specified} map $\Psi_R$ in
\cite[Theorem IX.6.1, Propositions IX.6.2--IX.6.5 and Definition IX.7.1]{FS}.
For $f:R'\to R$ inducing an isomorphism of adjoint groups and
$a\in\mathscr S_{R'}$, the action of $\Psi_{R'}(a)$ on the restriction
of a smooth $R(F)$-module is that of $\Psi_R(\widehat f^*a)$.
Here $\widehat f$ maps parameters for $R$ to parameters for $R'$.
One applies the compatibility of excursions to extension by
zero from the neutral stratum and restricts back to that
stratum for $R'$. The result there is ordinary restriction, and
naturality for the map from extension by zero of the restriction
to the pullback identifies the endomorphisms. In particular
$\Psi_R$ takes values in the adjoint invariants since an adjoint
automorphism acts trivially on the parameter quotient.
Applying the same argument to the graph of a torus quotient and
to multiplication by a central torus gives compatibility with
character twists and with the central character, respectively.
For the induced tori $B$ and $T$ this uses local reciprocity for
$\GL_1$ and compatibility with Weil restriction
\cite[Propositions IX.6.3--IX.6.5]{FS}.

\subsection{Lifting cocycles and descending functions}

\begin{lemma}\label[lemma]{v:lem:lift}
Consider a central exact sequence of complex dual groups with
compatible pinned actions factoring through a finite Galois group,
\[
        1\longrightarrow S\longrightarrow\widehat R_1
          \longrightarrow\widehat R_2\longrightarrow1 ,
\]
where $S$ is a torus. Every finite-inertia cocycle of $W_F$ in
$\widehat R_2$ lifts to one in $\widehat R_1$. Pullback identifies
$\mathscr S_{R_2}$ with the functions in $\mathscr S_{R_1}$
invariant under twists by finite-inertia $S$-cocycles.
\end{lemma}
\begin{proof}
There is an equivariant homomorphism
$d:\widehat R_1\to S$ restricting to a power map $[a]$ on
$S$ for some $a>0$. $S$ maps with finite
kernel into the abelianization of $\widehat R_1$. Split the resulting
injection of rational cocharacter spaces equivariantly by averaging
over the finite group of pinned automorphisms and clear denominators.
Consequently $\ker d\to\widehat R_2$ is surjective with kernel
$S[a]$.

Choose lifts in $\ker d$ of the values of the given cocycle on
$W_F/N$. Their defect is a continuous two-cocycle with coefficients
in $S[a]$. This class vanishes after the inclusion into
$S[am]$ for some $m$. This also holds when the characteristic of $F$ divides $a$. For a finite Galois
module the restriction from the absolute Galois group to $W_F$
induces an isomorphism in degree two. Compare the inertia
Hochschild--Serre sequences. On discrete torsion modules with
continuous procyclic action, $\widehat{\mathbb Z}$ and its dense
$\mathbb Z$ have the same invariants and first cohomology, and no
higher cohomology. A cocycle on the generator extends
continuously since its value has finite orbit generating a finite
subgroup. These observations apply to the continuous cohomology
of inertia with finite coefficients.

In characteristic $p>0$ the $p$-primary part of $S[a]$ has
zero second cohomology. The Artin--Schreier sequence and the
vanishing of higher cohomology of the additive separable closure
give $H^2(K,\mathbb Z/p)=0$ for every finite separable $K/F$.
For a finite $p$-primary module one first restricts to the fixed
field of a Sylow $p$-subgroup of a finite splitting group. There the
module admits a filtration with trivial factors of order $p$.
Restriction is injective by corestriction since the index is prime
to $p$.

Let $a'$ be the prime-to-$p$ part of $a$ in this case, and $a'=a$
in characteristic zero. Take a finite Galois extension $K/F$ killing
the action on $S$, and put $m=|\mu(K)|$, the number of roots of
unity in $K$. By local duality \cite[I, Corollary 2.3]{MilneADT}
the dual of the map in degree two induced by
$S[a']\hookrightarrow S[a'm]$ is restriction
\[
 \Hom_{\operatorname{Gal}(F^{\rm sep}/F)}
    (S[a'm],(F^{\rm sep})^\times)
 \longrightarrow
 \Hom_{\operatorname{Gal}(F^{\rm sep}/F)}
    (S[a'],(F^{\rm sep})^\times).
\]
Every homomorphism on the left has image in $\mu(K)$. Every element
of $S[a']$ is the $m$th power of one in $S[a'm]$, so restriction is
zero. This kills the remaining obstruction.
Correcting the lifts by a continuous finite-valued cochain now gives
a cocycle in $\widehat R_1$. Its inertia image is still finite.

It remains to descend regular functions. For a fixed $N$ use all
smaller levels $N'\subset N$ in the source and take the inverse
image of $X_{R_2}(N)$ in $X_{R_1}(N')$. The maps of these inverse images to
$X_{R_2}(N)$ are smooth. The tangent maps at level $N'$ are maps
on one-cocycles with coefficients in the twisted adjoint Lie
algebras. The quotient of Lie algebras has a splitting equivariant
for $\widehat R_1$ and the finite pinned action, by reductivity.
The tangent maps are therefore surjective. The schemes on both
sides are smooth and the prescribed level in the target is open
and closed. The images cover all closed points by the lifting
argument, hence cover $X_{R_2}(N)$ by openness and finite type.

On overlaps, two lifts of the same point differ by a finite-inertia
$S$-cocycle. These twists preserve the function by hypothesis.
The overlap schemes are smooth and hence reduced, so equality on closed points gives
equality of regular functions. Smooth descent produces a unique
regular function on $X_{R_2}(N)$, invariant under $\widehat R_2$ since
$\widehat R_1$ surjects onto it. Uniqueness gives compatibility as
$N$ varies. This proves both assertions.
\end{proof}

\subsection{The initial comparison}

\begin{lemma}\label[lemma]{v:lem:base}
The two natural arrows $\mathscr S_A\to Z_A\to\mathscr E_A$
are isomorphisms.
\end{lemma}
\begin{proof}
\smallskip\noindent\emph{Tori.}
For an induced torus the assertion on the first map follows from
$\GL_1$ by products and Weil restriction. For a general torus $D$, embed $D$ in an induced torus
$P$, and $P/D$ in an induced torus $P'$, by taking permutation
lattices surjecting onto their respective character lattices.
Write $h:P\to P'$ for the composite, with kernel $D$.

On the parameter side, apply \Cref{v:lem:lift} to
$\widehat P\to\widehat D$ and $\widehat P'\to\widehat{P/D}$.
The first map describes $\mathscr S_D$ as invariants in
$\mathscr S_P$ under twists by $\widehat{P/D}$-cocycles.
The second shows that all these twists come from $P'$.
For $P'$ they are precisely twists by smooth characters of $P'(F)$,
by Shapiro's lemma and local reciprocity, modulo coboundaries.

On the ordinary side the same twists act by multiplication of
distributions by $\chi\circ h$. Since the characters separate points
of $P'(F)$, the fixed distributions are exactly those supported on
$D(F)$. Extension from $D(F)$ identifies their essentially compact
part with $Z_D$. The map $P(F)\to(P/D)(F)$ is locally a
product over its open image by smoothness. Over such a chart a
convolution by a distribution supported on $D(F)$ acts only in
the $D(F)$-coordinate. A finite cover of the projection of the
support of a test function proves the assertion, and testing over
one chart gives the converse. Functoriality for the graph of $h$
identifies the twisting actions. Functoriality for $D\hookrightarrow P$
then identifies the map of invariant rings with $\Psi_D$, as can
be checked on the regular test representation of $P(F)$ in a chart.
This proves the torus comparison.

\smallskip\noindent\emph{General linear groups.}
By compatibility with Weil restriction it remains to compare the
centers for $\GL_n$ over a local field $E$. The Bernstein center
is the ring of regular functions on the disjoint union of varieties
of supercuspidal supports \cite[Proposition 2.10 and Theorem 2.13]{BD}.
A supercuspidal inertial line consists of unramified twists modulo
the finite self-twist stabilizer. Repeated copies of the line give
its symmetric powers.

On the parameter side decompose the inertia representation into isotypic spaces,
permuted by Frobenius. For an orbit of length $r$ of irreducible inertia types with
common multiplicity $b$, choose intertwining maps on their irreducible factors. The
remaining data are $r$ invertible maps between multiplicity spaces. Independent
changes of bases reduce them to one return operator in $\GL_b$ up to
conjugation. Multiplying the matrices in cyclic order and taking the section with all
but one equal to the identity identifies the invariant rings. Restriction to the
diagonal identifies the last quotient with $\Sym^b\mathbb G_m$ by the
characteristic polynomial. Regular semisimple matrices are dense and the
elementary symmetric functions and inverse determinant extend regularly. For $b=1$
this is the family of irreducible Weil representations on the orbit, since each
inertia summand has multiplicity one and Frobenius acts transitively. For $b>1$ an
eigenline of the return operator generates a proper Weil subrepresentation. An
unramified twist of value $z$ on a Frobenius lift for $E$ multiplies the return operator by $z^r$, so for
a single irreducible summand the twist line modulo $\mu_r$ has exactly the indicated
algebraic coordinate.

The local Langlands bijection for supercuspidals of general linear groups identifies
the individual lines with these families, compatibly with unramified twists. The
agreement of Fargues--Scholze with this correspondence and compatibility with
twisting and normalized induction are
\cite[\href{https://arxiv.org/pdf/2102.13459v4\#page=36}{Theorem I.9.6(ii), (viii),
(ix)}]{FS}. Thus $\Psi_{\GL_n}$ over $E$ is the product of the indicated isomorphisms on symmetric
powers, equivariant for all scalar twists via class field theory.

For products these comparisons apply on each tuple of components.
One takes tensor products of the corresponding coordinate rings
within the tuple and then the product over all tuples.

\smallskip\noindent\emph{Evaluation on the Whittaker representation.}
For the second arrow, the block formula \eqref{n:eq:block-action}
holds over local fields of either characteristic by
\cite[\S\S1.1, 1.3, Corollary 4.1, Theorems 4.2--4.3 and Example 4.5(1)]{BH}.
For any standard supercuspidal pair of $A(F)$ the representation
of the Levi is an exterior product of supercuspidals of general
linear groups and a torus character. Each factor has multiplicity
one in the sense of \cite[\S4.1 and Examples 4.5(2)--(3)]{BH}.
Tensoring the nonzero Whittaker functionals gives a nonzero
functional on the product. Hence every component is $\psi$-generic.
Taking products of the block formulas proves the lemma.
\end{proof}

\subsection{Restriction to the kernel of the determinant quotient}

Write $\mathcal X$ for the group of smooth characters of $B(F)$.
On $Z_A$ it acts by $(\chi z)_V=z_{V\otimes(\chi\circ b)}$ on the
underlying space. On $\mathscr S_A$ it acts by pullback along
twisting by the corresponding cocycle in $\widehat B$.
The first step of descent is the following diagram, in which $i$ is
the inclusion of $L$ into $A$.
\begin{equation}\label{v:eq:fixed}
\begin{array}{ccccc}
 \mathscr S_A^{\mathcal X} &\longrightarrow& Z_A^{\mathcal X}
       &\longrightarrow&\mathscr E_A^{\mathcal X}\\
 \uparrow\scriptstyle{\widehat i^*}&&
 \uparrow\scriptstyle{i_*}&&\downarrow\scriptstyle{\mathrm{ev}_1}\\
 \mathscr S_L &\xrightarrow{\Psi_L}& Z_L^{\mathcal A}
       &\longrightarrow&\mathscr E_L .
\end{array}
\end{equation}
For the first vertical arrow apply \Cref{v:lem:lift}
to $\widehat A\to\widehat L$. The kernel of this dual map
is $\widehat B$, whose finite-inertia cocycles modulo coboundaries
correspond to $\mathcal X$ by Shapiro's lemma and local reciprocity.
Thus $\widehat i^*$ identifies $\mathscr S_L$ with the indicated
invariant ring.

\begin{lemma}\label[lemma]{v:lem:twist}
The last two vertical arrows of \eqref{v:eq:fixed} are isomorphisms
and the diagram commutes.
\end{lemma}
\begin{proof}
On distributions a twist multiplies by $\chi\circ b$. Since smooth
characters separate points of $B(F)$, an invariant distribution
is supported on $L(F)$. Test functions vanishing there vanish in
a neighborhood of that subgroup, and test functions on $L(F)$
extend to $A(F)$. The distribution therefore has the form $i_*z$,
with conjugation invariance equivalent to $\mathcal A$-invariance
of $z$. In coordinates $x\varsigma(u)$, test functions are finite
sums of products $f(x)g(u)$. Convolution by $i_*z$ sends this
product to $(z*f)(x)g(u)$. Thus $i_*z$ is essentially compact exactly when $z$ is,
and extension respects composition. It also shows
that $i_*z$ acts by $z$ on restriction of representations, first
on the regular test module and then on its sums and quotients.
The left square now follows from the functoriality of $\Psi$.

In the same coordinates
$W_A=C_c^\infty(B(F),W_L)$ with the discrete topology on $W_L$.
Right translation by $\varsigma(B(F))$ translates the argument, and
$y\in L(F)$ acts on the fiber at $u$ by $\varsigma(u)y\varsigma(u)^{-1}$.
Multiplication $P_\chi$ by $\chi(u)$ identifies the twisted module
with $W_A$. The action on endomorphisms is
$R\mapsto P_\chi^{-1}RP_\chi$.

If $R$ commutes with all $P_\chi$, it commutes with multiplication
by each compact open indicator. On the union of the supports
of $w$ and $Rw$ an indicator is a linear combination of characters.
Reduce the valuation lattice modulo a large integer separating
the finitely many degrees there and the units modulo a sufficiently
small open subgroup, and apply finite Fourier inversion.
Consequently $R$ preserves the kernel of evaluation at each $u$.
Commutation with translations makes all fiber operators identical.
At $1$ the operator is $L(F)$-linear. Conversely any $L(F)$-linear
operator on $W_L$ acts pointwise and commutes with the indicated
translations and multipliers. This gives the isomorphism
$\mathrm{ev}_1$. Evaluation at $1$ is an $L(F)$-equivariant
quotient, so the description of $i_*z$ also proves commutativity
on the right.
\end{proof}

Taking invariants in \Cref{v:lem:base} now gives
\begin{equation}\label{v:eq:L}
       \mathscr S_L\xrightarrow[\sim]{\Psi_L}
              Z_L^{\mathcal A}\xrightarrow{\ \sim\ }\mathscr E_L .
\end{equation}

\subsection{Fixing the central character}

Choose $t_i\in T(F)$ equal to a uniformizer in the $i$th factor and
to $1$ in the other factors. Let $e$ be the probability Haar measure
of $T^0$. On $\mathscr S_L$ write $e_{\rm sp}$ for the idempotent
of parameters whose central character is trivial on $T^0$, and $u_i$
for evaluation of that character at $t_i$. They correspond under
\eqref{v:eq:L} to $e$ and $\delta_{t_i}$, respectively, by the
central character compatibility above. We will take the quotient
by $1-e$ and $\delta_{t_i}-1$ in both rings on the right of
\eqref{v:eq:L}. Throughout, ideals are algebraic ideals.

\begin{lemma}\label[lemma]{v:lem:special}
Composition with the dual inclusion $\widehat J\to\widehat L$ induces
\begin{equation}\label{v:10}
 \mathscr S_L/(1-e_{\rm sp},u_1-1,\ldots,u_r-1)
                 \xrightarrow{\ \sim\ }\mathscr S_J .
\end{equation}
\end{lemma}
\begin{proof}
At a common finite inertia level use the dual exact sequence
\[
  1\longrightarrow\widehat J\longrightarrow\widehat L
        \xrightarrow{a}\widehat T\longrightarrow 1 .
\]
The subgroup $\mathcal B$ of coboundaries in $X_T(N)$ is the image
of the torus $\widehat T$ under the coboundary map. It is a closed
subtorus. The cocycle equations cut out a closed subgroup of
a finite product of tori, and twisted conjugation acts by translation
through $\mathcal B$. The quotient $X_T(N)/\mathcal B$ is the
group of character classes at this level. Thus the inverse image of
the trivial \emph{class} in $X_L(N)$ is the inverse image $Y$ of
$\mathcal B$.

The orbit map $\widehat L\to\mathcal B$ through the trivial projected
cocycle is smooth surjective, with stabilizer
$M_0=a^{-1}(\widehat T^{W_F})$. Over this cover the pullback of $Y$
is $\widehat L\times X_J(N)$, by undoing twisted conjugation.
Descent therefore gives
\[
           \mathcal O(Y)^{\widehat L}
              =\mathcal O(X_J(N))^{M_0}.
\]
Since $T$ is induced, $\widehat T^{W_F}$ is a product of diagonal
tori and is connected. The map
$(Z(\widehat L)^{W_F})^\circ\to\widehat T^{W_F}$ is onto.
The map on Lie algebras from the center to the torus quotient
is surjective, and taking invariants under the finite pinned action
is exact. Thus $M_0=\widehat J\,(Z(\widehat L)^{W_F})^\circ$.
The second factor acts trivially on cocycles, so the right hand
side is the invariant ring for $\widehat J$.

On the character group of $T(F)$ the equations $1-e_{\rm sp}=0$
and $u_i=1$ cut out the trivial character scheme-theoretically.
On the component trivial on $T^0$ the $u_i$ are Laurent coordinates.
This statement restricts to each level, an open and closed union of
components. Taking $\widehat L$-invariants commutes with the fiber.
Invariants are exact, and a Reynolds projection on the coefficients
of a linear combination of the invariant equations gives the same
generators in the invariant ring. This proves the formula at finite
level. Each enlargement adds disjoint components. The same finite
list of generators works in the product, by choosing coefficients
component by component.
\end{proof}

\begin{lemma}\label[lemma]{v:lem:4}
Restriction of central endomorphisms to representations inflated
from $J(F)$ induces
\begin{equation}\label{v:7}
 Z_L^{\mathcal A}/(1-e,\delta_{t_1}-1,\ldots,\delta_{t_r}-1)
             \xrightarrow{\ \sim\ } Z_J^{\mathcal A}.
\end{equation}
\end{lemma}
\begin{proof}
For the first generator in \eqref{v:7}, the $e$-factor of the center is the center of
$L(F)/T^0$. Invariants under the compact central group split off by averaging,
and smooth representations on that summand are exactly those of the quotient. The
identification respects $\mathcal A$.

A central distribution on \eqref{v:8} amounts to a family $D_\lambda$ of central
distributions on $J(F)$ supported in $J_{\bar\lambda}$, with the additional condition
\begin{equation}\label{v:9}
 \text{for each test function }f,\quad
 D_\lambda*f=0\text{ for all but finitely many }\lambda .
\end{equation}
To check this, restrict a distribution to its open slices and extend each by zero on
$J(F)$. Conjugation invariance follows from surjectivity onto $J(F)$. For $f$
supported in $J_c$ lift it to the slice of any $\mu$ above $c$. The convolution in
degree $\lambda+\mu$ is exactly $D_\lambda*f$. Compactness of the output is
equivalent to essential compactness for each slice and \eqref{v:9}, since every test
function on \eqref{v:8} has only finitely many degrees. This calculation proves the converse as well.

Descent sums the $D_\lambda$. This sum is defined on test functions by \eqref{v:9},
using $D_\lambda(f)=(D_\lambda*\check f)(1)$, where $\check f(g)=f(g^{-1})$. It is
essentially compact. The formula agrees with the action on inflated representations
by applying the convolution calculation to the quotient of regular test modules given
by summing over the discrete kernel in \eqref{v:8}, then using that regular test
modules generate smooth representations. Choose representatives $s(c)\in\Lambda$. An
equivariant linear section of summation places the restriction of a central
distribution to $J_c$ in degree $s(c)$. Restriction to a grade preserves essential
compactness, as one sees by testing on a homogeneous function.

Write $j_\mu$ for placement in degree $\mu$ and $X^\alpha$ for translation of degree
by $\alpha\in\Lambda_T$. The difference between a family and the section of its sum is
\[
 \sum_{\lambda\in\Lambda}
 (X^{\lambda-s(\bar\lambda)}-1)\,j_{s(\bar\lambda)}D_\lambda .
\]
Express each Laurent difference as $\sum_i(X^{\mathbf v(t_i)}-1)P_{\lambda i}(X)$ by finite
telescoping. For each $i$ the coefficient family obtained by summing $P_{\lambda
i}(X)j_{s(\bar\lambda)}D_\lambda$ is well defined and satisfies \eqref{v:9}. For a
fixed test function only finitely many original terms act, and each contributes
finitely many translates. This division preserves $\mathcal A$-invariance term by
term. It proves \eqref{v:7} with an ordinary algebraic ideal.
\end{proof}

\begin{lemma}\label[lemma]{v:lem:wh}
Integration along $T(F)$ identifies the coinvariants $(W_L)_{T(F)}$
with $W_J$ and gives
\[
 \mathscr E_L/(1-e,\delta_{t_1}-1,\ldots,\delta_{t_r}-1)
                 \xrightarrow{\ \sim\ }\mathscr E_J .
\]
\end{lemma}
\begin{proof}
Use volume one on $T^0$. The summand $e\mathscr E_L$ is the
endomorphism ring of $eW_L$, since extension by zero on $(1-e)W_L$
is inverse to restriction. Write $V_c$ for the subspace of $W_J$
supported on $J_c$. By \eqref{v:8},
\[
 W_J=\bigoplus_{c\in C} V_c,\qquad
 eW_L=\bigoplus_{\alpha\in\Lambda} V_{\bar\alpha}.
\]
$U(F)$ is in degree zero and compactness of support modulo
$U(F)$ permits only finitely many degrees per vector. For right
translation on functions, an element of degree $\mu$ takes degree
$\alpha$ to $\alpha-\mu$. Translation by $t^{-1}$, for $t\in T(F)$,
is the shift $X^{\mathbf v(t)}$ increasing degrees. Hence summing the
copies of a vector in a common residue class gives exactly the
coinvariant quotient.

Let $R$ be an equivariant endomorphism of $eW_L$. Its entry from
degree $\alpha$ to $\alpha+\lambda$ depends on $\alpha$ only
through $\bar\alpha$, by commutation with the shifts. For fixed
$\lambda$ these entries assemble to an operator $R_\lambda$ on
$W_J$ taking $V_c$ to $V_{c+\bar\lambda}$. To check that it commutes with $J(F)$,
lift any group element to a homogeneous element of $L(F)$ and
compare the entries of difference $\lambda$ in the commutation
relation. The family is locally finite on each vector because $C$
is finite and the source and target are direct sums. Conversely
these conditions define an equivariant endomorphism by placing
the specified entries on the corresponding diagonals.

The operator induced on coinvariants is $\sum_\lambda R_\lambda$.
Every endomorphism of $W_J$ decomposes into its finitely many degree
differences in $C$. Each difference again commutes with $J(F)$,
since translations shift the two indices together. Placing each
difference in one chosen lift proves surjectivity. Subtract this
lift of the sum and telescope the resulting shift differences as
in \Cref{v:lem:4}. For each vector only finitely many of the
original operators act, so the coefficient of each shift generator
again defines an endomorphism. The generators $X^{\mathbf v(t_i)}-1$
and $\delta_{t_i}-1$ differ by units. This proves the kernel
assertion.
\end{proof}

\begin{proof}[Proof of \Cref{v:prop:three}]
Apply the three quotient formulas to \eqref{v:eq:L}.
The left arrow on the quotients is $\Psi_J$ by functoriality for
$\pi$ on inflated representations. The right arrow is the action
on $W_J$ since integration is an $L(F)$-equivariant surjection
onto the inflated module. This proves the proposition.
\end{proof}

\begin{corollary}\label[corollary]{v:cor:generic}
For each Whittaker datum, every $\mathcal A$-orbit of Bernstein
components of $J(F)$ contains exactly one $\psi$-generic component.
The stabilizer of that component acts trivially on its center.
By conjugation the same is true of every component in the orbit.
\end{corollary}
\begin{proof}
The idempotent of an orbit must act nontrivially on $W_J$, by
injectivity in \Cref{v:prop:three}. Two generic components in one
orbit could be separated by the projector on either summand of
$W_J$. Surjectivity would then give an invariant central element
with restrictions $1$ and $0$ on two components in the same orbit,
by \eqref{n:eq:block-action}. This is impossible. The same
surjectivity and \eqref{n:eq:block-action} allow any element of the
generic block center to be extended to an invariant element,
which proves the last assertion.
\end{proof}
\section{Stable distributions and fixed determinants}\label{v:sec:main}

We keep the groups of \eqref{v:eq:two}. For a totally disconnected
locally compact space $X$ put $\mathcal D(X)=C_c^\infty(X,\mathbb C)$.
If a group $R$ acts on $X$, the subscript $R$ denotes coinvariants,
the quotient by the linear span of $f-rf$. Write
\[
 K_J=\bigcap_{g\in J(F)_{\rm srs}}\ker SO_g
        \subset\mathcal D(J(F)),
\]
where $SO_g$ is the sum of orbital integrals in the stable class of
$g$. We use compatible Haar measures on the centralizer tori within
each stable class. Strong regularity here means that the full
centralizer is a torus.

\begin{proposition}\label[proposition]{v:prop:kernel}
For $\mathcal A=J_{\rm ad}(F)$ one has
\[
 K_J=\ker\bigl(\mathcal D(J(F))\longrightarrow
                     \mathcal D(J(F))_{\mathcal A}\bigr).
\]
\end{proposition}

We need density on each determinant fiber. In
characteristic $p$ the scalar action on determinants can have image
with empty interior. We keep the determinant fixed even when
approximating an inseparable characteristic polynomial. The argument
uses no local integrability assertion for representation characters.
For the difficulties concerning such assertions in small positive
characteristic see \cite[\S1.2.1 and Appendix B]{AGK}.

\subsection{A density statement with the determinant prescribed}\label{v:sec:1}

In this subsection $F$ is any nonarchimedean local field,
$G=\GL_n(F)$ and $X_{n,a}=\{x\in G:\det x=a\}$ for $a\in F^\times$.

\begin{lemma}\label[lemma]{v:lem:1}
For every $a$, the orbital integrals over the $G$-orbits with separable
characteristic polynomial separate $\mathcal D(X_{n,a})_G$.
\end{lemma}

For comparison,
\cite[\href{https://www.numdam.org/article/MSMF_1997_2_70__R1_0.pdf\#page=96}{\S\S3.3--3.4 and Theorem 6.2.2}]{Lem} treats descent of orbital integrals and density on the ambient group. Restriction of a test function to one determinant fiber loses information about nearby fibers. We give the argument for the prescribed fiber directly.

\paragraph{Localization at a polynomial.}

Let $c$ take a matrix to its monic characteristic polynomial, with constant
coefficient $(-1)^na$ fixed. Write $Y_P=c^{-1}(P)$. Rational canonical form gives
finitely many orbits in $Y_P$, all locally closed. For each irreducible
factor $h$ of $P$ the ranks of $h(x)^j$ determine its primary partition. Rank
conditions give a filtration by closed invariant subsets with individual orbits as
successive differences.

Every orbit admits a nonzero invariant positive measure, finite on compact subsets of
the ambient fiber. We justify this below by induction from closed orbits. If such
measures exist, they span all the invariant distributions on $Y_P$. On an individual
orbit an invariant distribution is unique up to scalar by uniqueness of Haar measure
on a homogeneous space. The orbit has the quotient topology by the open mapping
theorem for transitive actions of second countable locally compact groups on locally
compact Hausdorff spaces. One can also see openness by covering the orbit with
countably many translates of a compact neighborhood acting on a point and applying
Baire's theorem. Subtract a multiple of the extended measure on an open orbit, then
restrict the remaining distribution to its closed complement. Iteration proves the
assertion. Here we use exactness of restriction to a closed subset for compactly
supported locally constant functions, which follows by extending characteristic
functions of compact open subsets.

Consequently, if the integrals of $f$ on all orbits of $Y_P$ vanish, its restriction
belongs to the span of conjugation differences there. Lift the finitely many test
functions in that expression to $X_{n,a}$. The difference between $f$ and the lifted
expression has compact support disjoint from $Y_P$. Its support has compact image
under $c$. Thus the expression works throughout $c^{-1}(U)$ for some open
neighborhood $U$ of $P$. In particular every regular orbital integral there vanishes.
If this holds around every $P$, take a finite disjoint compact open refinement
covering $c(\supp f)$ and multiply each lifted expression by the
corresponding invariant cutoff. This gives $[f]=0$ globally.

\paragraph{Proper parabolic induction.}

Let $B=MN$ be a block upper triangular parabolic, with block sizes $n_i$, and
$K=\GL_n(\mathcal O_F)$. For $m=(m_i)\in M$ of total determinant $a$ set
\[
f_B(m)=\int_K\int_N f(k^{-1}muk)\,du\,dk .
\]
This is a test function on the total-determinant fiber of $M$. The integrand has
support in a fixed compact set of $(m,u)$ since multiplication $M\times N\to B$ is a
homeomorphism onto a closed subgroup and $K$ is compact. A conventional modulus
factor would be constant on each product of block orbits.

For a product of block orbits with invariant measures $d\mu_i$, the functional
\begin{equation}\label{v:1}
f\longmapsto\int f_B(m)\prod_i d\mu_i(m_i)
\end{equation}
is invariant under $G$ and finite on test functions provided each $d\mu_i$ is finite
on compact sets of its ambient fiber. To check invariance set
$A(g)=\int f(g^{-1}mug)\,du\,\prod_i d\mu_i(m_i)$.
For $b\in B$ one has $A(bg)=\delta_B(b)A(g)$, where $\delta_B$ is the absolute
determinant of conjugation on $\operatorname{Lie}N$. For the Levi this is change of
variables in $N$ and invariance of the block measures. For $b\in N$ it is left and
right translation in $N$. The Iwasawa integration formula gives right invariance of
$A\mapsto\int_K A(k)\,dk$ on functions with this transformation rule.

If the block polynomials are pairwise coprime, every $mu$ is conjugate to the direct
sum $m$. This follows by primary decomposition. In this case \eqref{v:1} is a
positive multiple of its orbital integral.

More generally, a primary module of type
\[
\bigoplus_i F[T]/(h^{\lambda_i}),\qquad d=\deg h,
\]
is obtained by taking the diagonal blocks $(F[T]/h)^{b_j}$ with $b_j=\lambda'_j$ the
column lengths. For any such block upper triangular matrix $x$,
\[
\dim\ker h(x)^k\ \geq\ d\sum_{j\leq k}b_j .
\]
In fact $h(x)$ lowers the block filtration. All equalities are attained
simultaneously by using the filtration by the kernels of $h^j$ on the displayed
module, with bases on the quotients chosen to give the prescribed diagonal blocks.
Thus the equalities hold for almost every $u$ for each fixed diagonal, since the
exceptional conditions are proper polynomial rank conditions over the infinite local
field $F$. The equalities specify the desired orbit. Combine different primary
factors using coprime blocks. This proves that \eqref{v:1} gives a nonzero measure
concentrated on the specified orbit. Its restriction to the orbit is invariant, and
the exceptional set contributes no mass.

The only orbits for which the construction uses no proper parabolic are
\begin{equation}\label{v:2}
P=h^m,\qquad \beta\ \text{of module type}\ (F[T]/h)^m .
\end{equation}
Such an orbit is closed, being cut out inside $Y_P$ by $h(x)=0$. Its centralizer is
$\GL_m(F[T]/h)$ and is unimodular, so the quotient measure is locally finite
on the ambient fiber. This proves existence also for inseparable $h$.

\paragraph{Eliminating the induced orbits.}

We prove \Cref{v:lem:1} by induction on $n$, the case $n=1$ being a point.
Assume first only that the orbital integrals of $f$ vanish on regular semisimple
elements whose characteristic polynomial is reducible. For any proper $B$,
\eqref{v:1} vanishes on tuples of regular semisimple blocks with mutually coprime
characteristic polynomials.

This conclusion holds on \emph{all} regular semisimple block tuples of total
determinant $a$. To see this, map the product of blocks to the tuple of
characteristic polynomials, with the product of the signed constants equal to $a$. On
the blockwise regular semisimple set this is a submersion. In each block the
companion matrix gives a section, and every regular semisimple matrix is conjugate to
the companion matrix. Restricting the source and target by the same determinant
equation preserves the submersion. Each fiber there is a single $M$-orbit. Push
forward $f_B$ against a smooth invariant measure on the total-determinant fiber of
$M$ and divide by a nowhere vanishing smooth measure in polynomial coordinates. On
the regular set the resulting function is locally constant, by submersion coordinates
and compact support over compact neighborhoods. Its value is the orbital integral up
to a nonzero factor by invariance of the fiber measure.

Coprime tuples are dense in this parameter space. The product equation on the nonzero
constants defines a split torus, and the other coefficients are free. The product of
the discriminants and the pairwise resultants is not identically zero there. For
instance one may choose $n$ distinct nonzero roots with prescribed product over the
algebraic closure and distribute them among the blocks. Each equality of two roots
cuts out a proper closed subset of the product torus, including for two roots in
characteristic two. This also handles coincident size-one blocks. Nonempty analytic
open sets of this torus times affine space are Zariski dense.

Now fix each block determinant $a_i$ individually, with $\prod_i a_i=a$. The
restriction of $f_B$ to $\prod_i X_{n_i,a_i}$ has zero integral on every product of
regular semisimple orbits. Applying the induction hypothesis one variable at a time
gives vanishing on every product of orbits. Integration in any of the other
variables leaves a test function, by the finite decomposition into products of test
functions. By \eqref{v:1} every induced orbit integral of $f$ vanishes. This argument
used only vanishing at the reducible regular semisimple polynomials.

\paragraph{An elliptic test and the last orbit.}

We need a test function $e_a$ on $X_{n,a}$ with zero integral on every reducible
regular semisimple orbit and nonzero integral on every irreducible regular semisimple
orbit. The following building argument is a version of that in \cite{Rog}. We include
the determinant and lattice details.

Choose a uniformizer $\varpi$, put $\Delta=\langle\varpi I_n\rangle$, and write
$G'=G/\Delta$. This group acts on the barycentric subdivision $\mathscr B$ of the
reduced building of $\PGL_n(F)$. We use the standard facts that the building
is locally finite and complete CAT(0), with finitely many simplex orbits. Stabilizers
in $G'$ are compact open since the kernel of $G'\to\PGL_n(F)$ is compact.
Subdivision ensures that each simplex stabilized as a set is fixed pointwise. With
one representative ${\mathfrak f}$ for each orbit, put
\[
e=\sum_{{\mathfrak f}}(-1)^{\dim\mathfrak f}
       \frac{\mathbf1_{G'_{\mathfrak f}}}{\operatorname{vol}(G'_{\mathfrak f})},
\qquad
e_a(x)=e(\bar x) \quad (x\in X_{n,a}).
\]
The restriction has compact support. The inverse image of a compact set modulo
$\Delta$ admits a compact set of representatives, and translating by $\varpi^j I_n$
changes the determinant valuation by $nj$.

For regular semisimple $\gamma\in X_{n,a}$ write its centralizer as
$T=\prod_{i=1}^{r}L_i^\times$ using the irreducible factors of $c(\gamma)$. In
$T'=T/\Delta$ choose a discrete cocompact subgroup $\Gamma\simeq\mathbb Z^{r-1}$. The
valuations give a quotient of $\mathbb Z^r$ by one nonzero vector with compact kernel
on the group side, so one can lift a basis of the free part. The map $T'\backslash
G'\to X_{n,a}$ given by conjugating $\gamma$ is a homeomorphism onto a closed orbit.
The whole characteristic-polynomial fiber is its orbit, and the orbit topology
was checked above. The orbital integral of $e_a$, multiplied by
$\operatorname{vol}(\Gamma\backslash T')$ with consistent quotient measures, is
\[
\int_{\Gamma\backslash G'} e(g^{-1}\bar\gamma g)\,dg
   =\sum_j (-1)^j\#\{\Gamma\text{-orbits of fixed }j\text{-simplices of }\gamma\}.
\]
The left integrand has compact support on this quotient by the closed-orbit statement
and compactness of $\Gamma\backslash T'$. Each contributing double coset has volume
$\operatorname{vol}(G'_{\mathfrak f})$ because $\Gamma$ intersects compact stabilizers
trivially. This proves both the counting identity and finiteness of the sum.

If nonempty, the fixed set is convex and contractible. The action of $\Gamma$ on it
is free and proper with finite quotient complex, whose Euler characteristic is
therefore $\chi(\mathbb Z^{r-1})$. For $r>1$ the sum vanishes, including the empty
case. For $r=1$, $T'$ is compact and fixes a point by the CAT(0) fixed point theorem,
so the sum is $1$. This proves the asserted test property. The preceding induction
argument now shows that $e_a$ has zero integral on every properly induced orbit.

\paragraph{Fixed constant term.} For each $P=h^m$ as in \eqref{v:2}, there are
separable irreducible polynomials arbitrarily close to $P$ with the same constant
term. Here $h$ is monic and irreducible, and $h(0)\ne 0$. Write $d=\deg h$. For
$m=1,d>1$ one may perturb by a sufficiently small multiple of $T$, avoiding an
identically zero derivative. Irreducibility is open among monic polynomials of fixed
degree over a local field. In fact any convergent sequence of reducible monic
polynomials admits a subsequence with converging monic factors of fixed positive
degrees, by boundedness of the roots and local compactness. For $m=d=1$ use $P$ itself.

For $m>1$ let $\alpha_0$ be a root of $h$ and $L=F(\alpha_0)$, with ramification index
$e_L$ and residue degree $f_L$. The relation $[L:F]=e_Lf_L$ holds also
for inseparable $L/F$, by computing the length of
$\mathcal O_L/\varpi\mathcal O_L$ over $\mathcal O_F$. Normalize
$v(\varpi)=1$ on the algebraic closure. Choose $b(T)\in F[T]$ of degree less than $d$
such that $\alpha_0 b(\alpha_0)$ is a uniformizer of $L$. Take positive multiples $A$ of
$m$ tending to infinity and set
\[
Q_A(T)=h(T)^m+\varpi^A T b(T)+\varpi^{B}T,\qquad B\gg A .
\]
For each $A$ choose $B$ large enough that $Q_A'\ne 0$ and that the last perturbation
is strictly smaller than the first at points close to any root of $h$. These are
monic polynomials of degree $dm$ with unchanged constant term. All their roots
$\alpha$ approach the set of roots of $h$, since they remain bounded and
$h(\alpha)\to 0$. Near any conjugate of $\alpha_0$ one has $v(\alpha b(\alpha))=1/e_L$. Thus
\[
v(h(\alpha))=\frac{e_L A+1}{e_Lm}.
\]
The numerator is prime to $e_Lm$ by the choice of $A$, forcing ramification index at
least $e_Lm$ for $F(\alpha)/F$. Choose a polynomial in $\alpha_0$ representing a lift
of a generator of the residue field of $L$ over that of $F$. Evaluation at $\alpha$
has the same residue as evaluation at the nearby conjugate for large $A$, so the
residue degree is at least $f_L$. This uses only the common residue field of the
valued algebraic closure. Consequently
$[F(\alpha):F]\geq e_Lmf_L=dm$.
This proves irreducibility and, by the nonzero derivative, separability.

To finish \Cref{v:lem:1}, let $f$ have zero integrals on all the regular
semisimple orbits. Only \eqref{v:2} can remain. For such a $P$ we must have
$O_\beta(e_a)\ne 0$. Otherwise all orbit integrals of $e_a$ on $Y_P$ would vanish and
localization would imply vanishing over an entire neighborhood of $P$, contradicting
the fixed-constant-term construction. Apply localization instead to
\[
f-\frac{O_\beta(f)}{O_\beta(e_a)}\,e_a .
\]
All its integrals on $Y_P$ vanish. Evaluation on a nearby regular elliptic orbit
forces the displayed scalar to be zero. Thus $O_\beta(f)=0$ as well. The global
localization argument proves the lemma.

\subsection{Testing the central extension}

Return to \eqref{v:eq:two}. Write $l=(h,d)\in L(F)$ with
$h=(h_i)_i$. We shall use only points satisfying
\begin{equation}\label{v:eq:tests}
 \text{each $h_i$ has separable characteristic polynomial and }
                 \operatorname{tr}(h_i)\ne0 .
\end{equation}

\begin{lemma}\label[lemma]{v:lem:test}
The $\mathcal A$-orbital integrals on $L(F)$ at the points
\eqref{v:eq:tests} separate $\mathcal D(L(F))_{\mathcal A}$.
Moreover, $\pi(l)$ is strongly regular semisimple at every such point.
\end{lemma}
\begin{proof}
Fix $d$. Its fiber is the product, over $i$, of the matrix spaces
over $E_i$ with determinant $\lambda_i(d)$. In each factor of size
at least two, trace is a free polynomial coefficient even after the
constant coefficient has been fixed. On the separable locus the
companion section and conjugation show that the coefficient map is
a submersion. The invariant measure argument in the proof of
\Cref{v:lem:1} shows that the vanishing of orbit integrals on the
nonzero-trace locus implies vanishing on the whole separable locus.
For size one the trace is already nonzero.

Apply \Cref{v:lem:1} over each $E_i$. Test functions on a finite
product are the algebraic tensor product of the test function
spaces, and passage to coinvariants for the product action commutes
with this product. To see that the product tests separate, restrict to
finite-dimensional spaces containing the factors of a given tensor.
On each of these spaces the restricted tests span the dual. Hence the tests detect the
coinvariants on every $d$-fiber. To pass to $L(F)$, lift a finite
expression by conjugation differences from that closed fiber.
The difference from the original function has compact support
whose projection misses $d$. Thus the same expression works over
a neighborhood of $d$. A finite disjoint compact open refinement
over the image of the support and multiplication by the corresponding
invariant indicators give the required expression globally.

For $l$ as in \eqref{v:eq:tests}, set $K_i=E_i[h_i]$,
a finite \'{e}tale $E_i$-algebra. The centralizer in $L$ is
\[
 L_l=\left(\prod_i\Res_{K_i/F}\mathbb G_m\right)\times_B D ,
\]
where the first map to $B$ is given by the norms to $E_i$.
Geometrically each norm multiplies a separate set of coordinates.
The norm map is smooth and onto with torus kernel. The displayed
fiber product is a torus of dimension $\sum_i n_i[E_i:F]+\dim D-\dim B$,
the rank of $L$. An element centralizing $\pi(l)$ lifts geometrically
to an element of $L$ carrying $l$ to $tl$ for $t\in T$.
Taking traces in every geometric matrix factor gives $t=1$.
The trace calculation holds over test algebras as well, since
all the traces are units. Thus the inverse image of the centralizer
is $L_l$, a maximal torus, and $J_{\pi(l)}=L_l/T$ is a torus.
\end{proof}

For example, in characteristic different from two, interchanging
the two axes conjugates $\operatorname{diag}(1,-1)$ to its negative.
This element of trace zero therefore acquires an extra centralizer
component upon passage to $\PGL_2$.

\needspace{10\baselineskip}
\subsection{Stable classes and their measures}

\begin{lemma}\label[lemma]{v:lem:orbits}
Let $g\in J(F)$ be strongly regular semisimple and let $l\in L(F)$
lie above it. Projection identifies the $\mathcal A$-orbit of $l$
with the rational points of the stable class of $g$. The invariant
orbit measure on the former projects to a nonzero multiple of the
stable orbital measure on the latter.
\end{lemma}
\begin{proof}
The inverse image of the maximal torus $J_g$ is a maximal torus of
$L$. A maximal torus above it maps onto it and contains $T$.
The preimage therefore equals $L_l$, and all the matrix components of $l$
are semisimple since $l$ belongs to this torus. They are also
regular. A repeated eigenvalue in any
geometric matrix factor would give a root subgroup of $H_{\rm der}$
centralizing $l$.

For $g'$ stably conjugate to $g$, take a conjugator over a separable
closure and lift it to $L$ there. Its Galois differences lie in
$L_l$, so the conjugate $l'$ of $l$ is rational and independent of
the conjugator and lift. Conversely every rational geometric
conjugate of $l$ arises this way. Its $D$-coordinate is unchanged,
and the matrix coordinates are rationally conjugate under $H(F)$
by rational canonical form over each $E_i$. Conjugation on $L$ by
$H$ factors through $Q$, and $H(F)\to Q(F)$ is onto. The resulting
$\mathcal A$-orbit is contained in the stable class, since
geometric conjugators between these points can be chosen over a
separable closure by smoothness of the torus centralizer. In
particular the stabilizers in $\mathcal A$ of $l$ and $g$ agree.

The passage from this orbit to ordinary rational
conjugacy classes involves a finite sum even in the inseparable
isogeny case. In $A(F)$ the stabilizer of $l$ is
\[
          \prod_i E_i[h_i]^\times \times D(F).
\]
Its image under $b$ contains a product of norm groups of finite
separable field extensions of the $E_i$. Each is open since the
differential of the norm is the surjective trace. Each has finite
index since the valuation image has finite index and the unit
group is compact. Thus $L(F)$ has finitely many open orbits on
the $A(F)$-orbit. $L(F)$ is the kernel of $b$, so these
orbits are parametrized by the quotient of $B(F)$ by the indicated
stabilizer image. They correspond to the $J(F)$-orbits downstairs
by surjectivity of $\pi$. Writing $S_l$ for the stabilizer in $A(F)$, the orbit
through $l$ under $L(F)$ is the open piece
\[
  (S_l\cap L(F))\backslash L(F)
       \xrightarrow{\ \sim\ }J_g(F)\backslash J(F).
\]
This is a homeomorphism because $\pi$ is open and
$S_l\cap L(F)=\pi^{-1}(J_g(F))$. The other pieces are its translates.

Conjugation by $\mathcal A$ preserves Haar measure on $J(F)$,
since the determinant of the adjoint action on $\operatorname{Lie}J$
is an algebraic character of the semisimple group $Q$, hence
trivial. It transports the centralizer measures by the chosen
stable identifications. The sum of the quotient measures is
therefore $\mathcal A$-invariant. Uniqueness of invariant measure on
the common homogeneous space proves the assertion.
\end{proof}

\begin{proof}[Proof of \Cref{v:prop:kernel}]
By \Cref{v:lem:orbits} stable orbital integrals annihilate
$\mathcal A$-differences. Conversely let $f\in K_J$. Choose a
set-theoretic section $s:C\to\Lambda$. On $L(F)$ put
\[
  \widetilde f(l)=f(\pi(l))\,
   \mathbf1_{\{\mathbf v(l)=s(\overline{\mathbf v}(\pi(l)))\}} .
\]
This is a test function by \eqref{v:8} and compactness of $T^0$.
On each orbit tested in \eqref{v:eq:tests} the indicator is constant.
The remaining factor has integral zero by \Cref{v:lem:test,v:lem:orbits}.
Thus $\widetilde f$ is a sum of $\mathcal A$-differences by
\Cref{v:lem:test}. Integration along $T(F)$ with $T^0$ of volume
one sends $\widetilde f$ to $f$ and commutes with $\mathcal A$.
This proves the reverse inclusion.
\end{proof}

\begin{proof}[Proof of \Cref{thm:stable}]
Taking annihilators in \Cref{v:prop:kernel} gives the assertion for
arbitrary distributions. For central distributions the result now
follows from \Cref{v:prop:three}. Convolution by an invariant
central distribution commutes with the adjoint action and takes
test functions to test functions. It therefore preserves the span
of the differences in \Cref{v:prop:kernel}.
\end{proof}

\needspace{17\baselineskip}
\paragraph{An inseparable central isogeny.}

Take $F=\mathbb F_p((t))$, $L=\GL_p$, $T=\mathbb G_m$ the scalar matrices,
$J=\PGL_p$. The image of $\SL_p(F)$ in $J(F)$ is not open. The
determinant classes of $\operatorname{diag}(1+t^b,1,\dots,1)$ are nontrivial for
$p\nmid b$, although these elements approach the identity. Here $\mathbf v=v_F(\det)$,
$\Lambda=\mathbb Z$ and $\Lambda_T=p\mathbb Z$. Each test function on $J(F)$ lifts by
keeping exactly those matrices with
\[
 0\le v(\det)<p.
\]
Two lifts of a given element differ by a scalar, which changes
the determinant valuation by a multiple of $p$. Exactly one translate
of that valuation lies in the displayed interval. The lifts in this
interval form one orbit under the scalar units. Giving this compact
group volume one, we obtain a section of integration along $T(F)$ by
pulling back the function and multiplying by the indicator of the
interval. For instance, a function supported on the image of
$\operatorname{diag}(t,1,\dots,1)\GL_p(\mathbb F_p[[t]])$
lifts to determinant degree one, and no translate by a scalar meets
degree zero.

A scalar of valuation one transports degree $j$ to $j+p$. The identity
\eqref{v:7} identifies precisely these translates on the factor fixed
by scalar units. On the dual side \eqref{v:10} imposes trivial determinant on inertia
and value one for the determinant on Frobenius, cutting out the
$\SL_p(\mathbb C)$ parameters. The argument uses all $p$ grades even though
the coefficient field has characteristic zero.

\paragraph{A norm condition in characteristic \texorpdfstring{$p$}{p}.}

Let $E/F$ be a nontrivial finite separable extension of residue
degree $f$, with $\operatorname{char}F=p>0$. Inside
$H=\Res_{E/F}\GL_p\times\GL_p$ take
\[
 J=\{(x,y):N_{E/F}(\det x)=\det y\}.
\]
This group contains $H_{\rm der}$ and its quotient by $H_{\rm der}$
is $\Res_{E/F}\mathbb G_m$ by the first determinant. In particular
it is connected reductive and quasi-split with adjoint group
$\Res_{E/F}\PGL_p\times\PGL_p$. Its center is not smooth.
On scalars $(z,w)$ its defining equation is
$(N_{E/F}(z)/w)^p=1$.

Here $L$ has coordinates $((x,y),z,w)\in J\times T$ with projection
to $H$ given by $(zx,wy)$. For $a=\det x$ the two degrees are
\[
     \mathbf v=\bigl(v_E(a)+p v_E(z),\ f v_E(a)+p v_F(w)\bigr).
\]
Every $a\in E^\times$ occurs by taking diagonal matrices.
Consequently $\Lambda_T=p\mathbb Z^2$ and
\[
 C=\{(\bar u,f\bar u):\bar u\in\mathbb Z/p\mathbb Z\}
       \subset(\mathbb Z/p\mathbb Z)^2 .
\]
There are precisely $p$ grades, including when $p$ divides $f$.
One may use the representatives $(u,fu)$ for $0\le u<p$ in the
proof of \Cref{v:prop:kernel}. The two determinants are constrained,
but on fixing the torus coordinate in $D(F)$ the two conjugations
are independent. Hence \Cref{v:lem:1} applies separately
over $E$ and $F$.
\clearpage
\appendix
\crefalias{section}{appendix}
\section{Finitely presented solid sheaves}\label{o:sec:main}
\begingroup
\newcommand{\Zh}{\widehat{\Z}}\newcommand{\F}{\mathcal F}\newcommand{\G}{\mathcal G}%
\newcommand{\R}{\mathcal R}\newcommand{\qt}{\mathrm{qpro\acute et}}\newcommand{\et}{\mathrm{\acute et}}%
\newcommand{\cC}{\mathcal C}\newcommand{\cts}{\mathrm{cts}}\newcommand{\ul}{\underline}%
\newcommand{\cH}{\mathcal H}\newcommand{\twohead}{\twoheadrightarrow}\newcommand{\Pro}{\operatorname{Pro}}%
The formalism of \cite{FS} rests on solid sheaves on spatial diamonds. This
appendix answers the question about these sheaves raised in
\cite[Question VII.1.4]{FS}. Its proof uses the theory of sheaves on diamonds and elementary Pontryagin duality.

\subsection{The question and the result}
Let $X$ be a spatial diamond, $\nu:X_{\qt}\to X_{\et}$ the projection,
and $\Zh=\varprojlim_m\ul{\Z/m}$ on $X_{\qt}$, with $m$ ordered by divisibility.
All sheaves are small. We work in a sufficiently large universe throughout.
A sheaf of sets is \emph{qcqs} if it is quasicompact with quasicompact
diagonal, in the topos sense. For objects on the small site this also agrees
with the criterion on the associated $v$-sheaf by \cite[Proposition 14.2]{Dia}.
Write $\lambda_X:X_v\to X_{\qt}$ for the projection. Spatial
representability below concerns the associated $v$-sheaf
$\lambda_X^*\F$ (\cite[Lemma 14.4 and Proposition 14.7]{Dia}).
This includes representability by a spatial object of the small site.
We make no assertion about taking an arbitrary diamond over $X$ and
restricting its functor of points to a smaller class of test objects.

For $j:U=\varprojlim_i U_i\to X$ with $j_i:U_i\to X$ qcqs \'etale, write
$j_\natural\Zh=\varprojlim_i j_{i!}\Zh$. Solidity of a $\Zh$-module $\F$ means
that evaluation at the tautological section induces an isomorphism
\[
 \Hom_{\Zh}(j_\natural\Zh,\F)\longrightarrow\F(U)
\]
for each such $j$ (\cite[Definition VII.1.1]{FS}). No prime is inverted here.

\begin{theorem}\label{o:main}
For a $\Zh$-module $\F$ on $X_{\qt}$ the following conditions are equivalent.
\begin{enumerate}
\item Its underlying sheaf of sets is qcqs.
\item It is a cofiltered limit of pullbacks $\nu^*B$ of torsion constructible
\'etale sheaves.
\item It is solid and finitely presented among all $\Zh$-module sheaves.
\item It is finitely presented in the category of solid $\Zh$-module sheaves.
\item The underlying $v$-sheaf $\lambda_X^*\F$ is represented by a
spatial diamond over $X$.
\end{enumerate}
\end{theorem}

Theorem VII.1.3 of \cite{FS} gives the equivalence of (2)--(4) and their
implication (5). Conversely, a spatial diamond is quasicompact
and quasiseparated as a $v$-sheaf. Since $X$ is a sheaf of sets,
\cite[Proposition 14.2]{Dia} detects both properties of an object
of $X_{\qt}$ on its associated $v$-sheaf. This gives (5) $\Rightarrow$
(1). It remains to prove (1) $\Rightarrow$ (2). A finite quotient of a fiber
may fail to extend to a constant target. We allow the target to vanish
on a quasicompact open and use tests with these targets twice.
The second use ensures that the image of the simultaneous tests is exactly
the sheaf cut out by their finite relations.

\subsection{Fiber functors on a strictly totally disconnected base}
Up to the end of \Cref{o:sec:rel} let $X$ be a strictly totally disconnected perfectoid space.
Write $S=|X|$. We call an affinoid pro-\'etale $T\to X$ a chart.
Such objects form a basis stable under fiber products, with finite covering
families sufficient. They are strictly totally disconnected. These facts
follow from \cite[Lemma 7.19 and the proof of Lemma 14.4]{Dia}. Finite disjoint
unions of charts are charts. A map of charts surjective on underlying
points is a cover by \cite[\S8 and Definition 14.1]{Dia}.

For $x\in S$ let $X(x)$ be the intersection of all quasicompact open
neighborhoods of $x$, formed as an inverse limit. Its points are all the
generalizations of $x$, including $x$ itself. This is a chart by \cite[Lemma 7.6]{Dia}. For a sheaf $H$ put
\[
 H_x=H(X(x)).
\]

\begin{lemma}\label[lemma]{o:chart}
For each chart $T$ the map $T_x\to |T|\times_S\{x\}$ given by the image
of $x$ is bijective. With its patch topology this fiber is canonically a closed
subspace of the profinite set $\pi_0T$. Maps between charts induce continuous
maps of these fibers. The functor $H\mapsto H_x$ preserves limits and sends
epimorphisms to surjections.
\end{lemma}
\begin{proof}
By \cite[Definition 7.20 and Corollary 7.22]{Dia}, the map
\[
 |T|\hookrightarrow S\times_{\pi_0 X}\pi_0T
\]
is a pro-constructible generalizing embedding. A lift of $x$ with component
label $c$ gives the unique lift on $X(x)$ by keeping $c$ fixed. This map is
spectral, since the embedding is pro-constructible and the map to the ambient
product is spectral. Conversely a lift on the connected space $X(x)$ has
constant component label. The patch fiber is compact and embeds in $\pi_0T$.
Continuity follows from spectrality, and the topology on a product fiber
is the product topology by compactness and the set-theoretic product formula.
Every covering of $X(x)$ admits a section of one member after refinement by
charts, by lifting its closed point $x$. This proves the epimorphism assertion.
Limits are computed on sections.
\end{proof}

A qcqs sheaf of sets $H$ admits charts
\begin{equation}\label{o:pres}
 U\twohead H,\qquad V\twohead U\times_H U.
\end{equation}
Take a finite subcover by charts and then use quasicompactness of
the diagonal. More generally, a fiber product of quasicompact objects over
a quasiseparated object is quasicompact, by pulling back the diagonal and
using quasicompactness of products. The latter follows by taking covers
by charts. Finite limits of qcqs objects are qcqs. These arguments also
apply to the coherent qcqs basis over a spatial diamond.

\begin{lemma}\label[lemma]{o:compact}
For $H$ qcqs, $H_x$ has a canonical compact Hausdorff topology, functorial
in $H$ and compatible with finite products. For a $\Zh$-module $\F$
with qcqs underlying sheaf, $\F_x$ is a profinite topological $\Zh$-module.
\end{lemma}
\begin{proof}
Give $H_x$ the quotient topology from $U_x$ in \eqref{o:pres}.
The relation is the image of $V_x$ in $U_x\times U_x$ by \Cref{o:chart},
hence closed. For a map $H\to H'$ and a chart $U'\twohead H'$, cover
$U\times_{H'}U'$ by a chart. On fibers this chart maps onto $U_x$,
hence by a quotient map, and continuously to $U'_x$. This proves
functoriality and independence of the presentation.
For products use that a continuous bijection from a compact space to
a Hausdorff space is a homeomorphism.

The sheaf $\Zh$ is the chart $X\times\Zh$ obtained as the inverse
limit of finite constant charts, with its usual profinite fiber.
Thus addition and scalar multiplication on $\F_x$ are continuous.
By Pontryagin duality, circle characters separate points of compact
Hausdorff abelian groups. Each continuous character $\chi$ kills
$m\F_x$ for some $m>0$. Choose an arc about zero containing
no nontrivial subgroup. Continuity of $(a,v)\mapsto\chi(av)$ at
$\{0\}\times\F_x$ and compactness give a single $m$ with
$\chi(m\Zh\cdot\F_x)$ in that arc. Such characters are $\Zh$-linear
into finite cyclic groups by density of $\Z$. The resulting embedding
into a product of finite groups is closed.
\end{proof}

\begin{lemma}\label[lemma]{o:detect}
On qcqs sheaves of sets the family of functors $H\mapsto H_x$, $x\in S$,
detects isomorphisms.
\end{lemma}
\begin{proof}
A quasicompact object over a chart $T$ surjective on these evaluations
covers $T$. In fact, a chart covering the object is then surjective on
points of $T$ by \Cref{o:chart}. If $H\to G$ is bijective on evaluations,
apply this observation to $T\times_G H\to T$ for each $T\to G$.
Apply it also to the equalizer in $T$ of two lifts to $H$ of the same
map to $G$. These are quasicompact by quasiseparatedness of $G$ and
$H$, respectively. The first argument gives local existence and the
second gives uniqueness.
\end{proof}
\subsection{Extending a finite observation}
For a closed constructible $W\subseteq S$ and a finite abelian group $A$
write
\begin{equation}\label{o:AW}
 A_W=\nu^*\operatorname{coker}
 \left(j_!\ul A\longrightarrow\ul A\right),\qquad
 j:S\setminus W\hookrightarrow S .
\end{equation}
We identify the \'etale topos of $X$ with sheaves on $S$.
This is a torsion constructible sheaf pulled to the quasi-pro-\'etale site
(\cite[Definition 20.1]{Dia}). The closed set $W$ need not define a subdiamond.
The value at $X(y)$ is $A$ if $y\in W$, zero otherwise. The
presentation identifies any two labels off $W$ and a map from $X(y)$
factors through the complementary open precisely when $y\notin W$.
Here $X(y)$ is connected and its covers split by \Cref{o:chart}.
Evaluation there preserves finite coproducts and effective quotients,
so the stated relations compute the quotient on sections.
For $W'\subseteq W$ we have the evident collapse $A_W\to A_{W'}$.

We will repeatedly use two facts.
\begin{itemize}
\item If $B\subset S$ is generalizing, quasicompact and misses $x$, there
is a closed constructible $W$ containing $x$ and disjoint from $B$.
For each $y\in B$, $x$ cannot be a generalization of $y$. Cover $B$
by finitely many quasicompact opens avoiding $x$ and take the complement.
The same holds for a finite union of such $B$.
\item A locally constant finite label on a chart $T$ becomes
zero in $A_W(T)$ if it vanishes at all points over $W$. Its nonzero
locus is open and closed and maps into $S\setminus W$.
\end{itemize}

\begin{theorem}[Finite observations]\label{o:obs}
Let $\F$ be a $\Zh$-module with qcqs underlying sheaf. For each $x\in S$
and each finite abelian group $A$, evaluation induces an isomorphism
\begin{equation}\label{o:obsformula}
 \varinjlim_{\substack{x\in W\\W\ {\rm closed\ constructible}}}
 \Hom_{\Zh}(\F,A_W)
 \ \xrightarrow{\ \sim\ }\
 \Hom_{\Zh,\cts}(\F_x,A),
\end{equation}
where the transition maps shrink $W$.
\end{theorem}
\begin{proof}
Choose $U,V$ as in \eqref{o:pres}. Given a continuous linear map
$\chi:\F_x\to A$, its pullback to $U_x$ extends to a continuous function
$\pi_0U\to A$ by \Cref{o:chart}. A finite clopen partition of a
closed subspace of a profinite set extends to a clopen partition of the
whole set, allowing empty parts. We obtain a locally constant label
$a:U\to\ul A$. This extension takes the same value on a
point and any of its generalizations.

Let $p:U\to\F$ be the presentation. Take charts $D$ and $L$ covering
the following sheaves, respectively,
\[
 \{(u,v,w)\in U^3:p(u)+p(v)=p(w)\},
 \qquad
 \{(r,u,w)\in\Zh\times U^2:rp(u)=p(w)\}.
\]
Both are quasicompact by the diagonal of $\F$. On $V,D,L$ in that order
form the three finite labels
\begin{equation}\label{o:errors}
 a(u)-a(v),\qquad a(u)+a(v)-a(w),\qquad
 \bar r\,a(u)-a(w),
\end{equation}
where $\bar r$ denotes reduction modulo the exponent of $A$.
They vanish on the fibers at $x$. Their nonzero loci are clopen
in the respective charts. The images in $S$ are quasicompact and
generalizing since generalizations lift with fixed component label.
We can therefore choose one closed constructible $W\ni x$ missing
all three images.

Compose $a$ with $\ul A\to A_W$. The first equality in
\eqref{o:errors} descends this map through the effective epimorphism
$U\to\F$. The other two make the descended map linear. $D$ covers
$\F^2$ via the first two entries and $L$ covers $\Zh\times\F$,
since a lift of the output exists locally. This proves surjectivity.

For injectivity, let $b:\F\to A_W$ vanish at $x$. Cover
$U\times_{A_W}\ul A$ by a chart $T$, which is possible since
$A_W$ is qcqs by \cite[Lemma VII.1.5]{FS}. Then $T$ covers $U$ and
the lifted label vanishes on $T_x$. Its nonzero locus again has
quasicompact generalizing image missing $x$. Shrinking $W$ inside
itself to avoid this image kills $b$.
\end{proof}

\begin{example}\label[example]{o:ex}
Suppose $S$ has two points, a closed point $s$ and its proper
generalization $\eta$, as for a rank-two valuation in Proposition 7.16
of \cite{Dia}. Take $\F=A_{\{s\}}$. Every map to a constant finite group
vanishes. Its value on $s$ maps to zero on $\eta$ and the target has
identity transition. Yet \eqref{o:obsformula} with $W=\{s\}$ recovers
every endomorphism of $A$.
\end{example}

\subsection{Recovering the sheaf from all finite relations}\label{o:sec:rel}
Index by $i\in I$ all maps $b_i:\F\to B_i=(A_i)_{W_i}$ as in
\eqref{o:AW}, using a small skeleton of finite abelian groups.
For $J\subset I$ finite put $P_J=\prod_{i\in J}B_i$ and write
$b_J:\F\to P_J$ for the simultaneous map. A relation is a triple
$(J,C,r)$ with $C=A_W$ of the same kind and
$r:P_J\to C$ linear such that $rb_J=0$. Denote the set of relations
by $\R$. In the category of all $\Zh$-module sheaves put
\begin{equation}\label{o:ker}
 K=\ker\left(\prod_{i\in I} B_i
 \xrightarrow{(r\,\mathrm{pr}_J)_{(J,C,r)}} \prod_{(J,C,r)\in\R} C\right).
\end{equation}

\begin{proposition}\label[proposition]{o:return}
The canonical map $\F\to K$ is an isomorphism, and $K$ is a cofiltered
limit of torsion constructible \'etale sheaves.
\end{proposition}
\begin{proof}
For the second assertion keep a finite set of coordinates and a finite
set of relations supported on them. This finite kernel is pulled back
from the \'etale site by full faithfulness of $\nu^*$ and its exactness
(\cite[Proposition 14.8]{Dia}). It is constructible by \cite[Remark 20.3]{Dia}, using
a common finite coefficient ring $\Z/m$. Enlarging both finite sets gives
a cofiltered system with limit \eqref{o:ker}. In particular $K$ is qcqs
by the already known direction of \cite[Theorem VII.1.3]{FS}.

Fix $x\in S$. By \Cref{o:compact,o:obs} the map from $\F_x$ to
$\prod_i(B_i)_x$ is injective with compact, hence closed, image.
Take a tuple $z$ outside the image. Some finite projection $z_J$ already
lies outside the image of $(b_J)_x$. Put
\[
 A=(P_J)_x/\operatorname{im}((b_J)_x).
\]
This is finite, and the quotient $\chi:(P_J)_x\to A$ detects $z_J$.
Apply surjectivity of \eqref{o:obsformula} to $P_J$ to lift $\chi$ to
$r:P_J\to A_W$ with $x\in W$. Now $rb_J$ is zero at $x$. Apply
\emph{injectivity} of \eqref{o:obsformula} to $\F$ to shrink $W$ so that
$rb_J=0$ as a morphism. The new $r$ still detects $z_J$ at $x$.

Thus precisely the tuples from $\F_x$ satisfy all the relations.
Since evaluation at $X(x)$ preserves limits, $\F_x\to K_x$ is bijective.
Apply \Cref{o:detect}.
\end{proof}

\subsection{Descent to a spatial diamond}
\begin{proof}[Proof of \Cref{o:main}]
Let $X$ be arbitrary spatial and suppose (1). By \cite[Proposition 11.24]{Dia},
take a surjective quasi-pro-\'etale $f:Y\to X$ with $Y$ strictly totally
disconnected. The pullback $f^*\F$ is qcqs. This is restriction
to a slice by a qcqs object, and presentations \eqref{o:pres} by qcqs
site objects pull back to such presentations. Equivalently use
\cite[Proposition 14.2]{Dia}, and base change of qcqs objects over $X$.
Pullback respects $\Zh$ by \cite[Lemma 14.4]{Dia}. By \Cref{o:return},
$f^*\F$ is pro-constructible, hence solid. By \cite[Proposition VII.1.8]{FS},
$\F$ is solid.

Finite presentation on $X$ uses a separate argument.
A qcqs sheaf of sets is finitely presented as a sheaf of sets. Take $U,V$ as in \eqref{o:pres}, now with qcqs site objects over $X$.
Maps to a sheaf $H$ are the equalizer of $H(U)\rightrightarrows H(V)$,
and sections on qcqs site objects commute with filtered colimits
by coherence (\cite[Proposition 14.2 and proof of Proposition 14.8]{Dia}, or the qcqs basis with finite
covers). For $\Zh$-linear maps impose in addition equality of the two
maps expressing addition on $\F\times\F$ and of the two maps expressing
scalar multiplication on $\Zh\times\F$. These sources too are qcqs.
Filtered colimits of modules are computed on underlying sheaves of sets
since filtered colimits commute with finite products. Thus $\F$ satisfies
(3). Now apply Theorem VII.1.3 of \cite{FS} and the implication (5)
$\Rightarrow$ (1) noted at the start.
\end{proof}

\subsection{Keeping the coefficient action at finite level}
Let $X$ again be any spatial diamond and let $R$ be a profinite unital
ring, possibly noncommutative. Write
$\ul R=\varprojlim_{I}\ul{R/I}$, where $I$ runs through open two-sided
ideals. All modules are left modules.
Write $\cC_R(X)$ for torsion constructible \'etale sheaves with an action
of some finite quotient $R/I$. Morphisms are $R$-linear. The category is
essentially small and closed under finite limits. We always pull its objects
to $X_{\qt}$ when forming limits there.

\begin{theorem}\label{o:prof}
Inverse limit induces an equivalence
\[
 \Pro(\cC_R(X))\ \xrightarrow{\ \sim\ }\
 \{\,\ul R\text{-module sheaves on }X_{\qt}
       \text{ with qcqs underlying sheaf}\,\}.
\]
\end{theorem}

\begin{proof}
Every such sheaf $M$ has the underlying $\Zh$-module via the continuous
map $\Zh\to R$. Write $M=\varprojlim_i M_i$ in $\Zh$-modules
using \Cref{o:main}. At this point the $M_i$ have no given $R$-action.
We use two consequences of the usual limit calculation.
For a torsion constructible \'etale sheaf $B$ we have
\begin{align}
 \Hom_{\Zh}(M,B)&=\varinjlim_i\Hom_{\Zh}(M_i,B),\label{o:limit1}\\
 \Hom_{\rm sets}(\ul R\times M,B)
 &=\varinjlim_{I,i}\Hom_{\rm sets}(\ul{R/I}\times M_i,B).
 \label{o:limit2}
\end{align}
Here the second line is about maps of sheaves of sets. The first is
\cite[Theorem VII.1.3]{FS}. The second follows by the same argument as in
its proof on pp.~247--248. The sources on the right are spatial
diamonds, their limit represents the source on the left, and a map to
$B$ is a section of the pulled-back \'etale sheaf. Apply \cite[Proposition 14.9]{Dia} with $j=0$, adjoining $X$ as a final index.
One can replace $\ul R$ in \eqref{o:limit2} by any constant profinite
space expressed by its finite quotients.

\paragraph{Refining observations.}
Given $f:M\to B$ linear over $\Zh$, apply \eqref{o:limit2} to the map
$(r,m)\mapsto f(rm)$. There exists an $I$ such that this map
depends only on $r\bmod I$ and $m$. Thus $f$ factors as
\begin{equation}\label{o:coinduce}
 M\longrightarrow \cH om_{\Z}(\ul{R/I},B)
   \xrightarrow{\ \mathrm{ev}_1\ }B,
 \qquad m\longmapsto [a\mapsto f(am)] .
\end{equation}
Here $a$ is lifted to $R$ to evaluate the formula. The first map
is $\ul R$-linear for $(r\lambda)(a)=\lambda(ar)$. The middle
object belongs to $\cC_R(X)$, since additivity cuts it out of a
finite power of $B$ by finitely many equations. Every identity used
in this construction holds for sections of the sheaves, since it
holds after pullback along the epimorphism $\ul R\to\ul{R/I}$.

Let $\mathcal D_R$ be the category of arrows $M\to B'$ with
$B'\in\cC_R(X)$ and $\ul R$-linear maps, and $\mathcal D_{\Zh}$
the corresponding category of underlying finite observations.
These categories are cofiltered by finite limits. The forgetful
functor $\mathcal D_R\to\mathcal D_{\Zh}$ is initial for taking limits.
\eqref{o:coinduce} proves nonemptiness of each refinement category.
Given two refinements of the same $f$, write them as
$M\to B_j'\xrightarrow{h_j} B$ for $j=1,2$. Inside $B_1'\times B_2'$
impose the equations
\[
 h_1(a b_1)=h_2(a b_2)
 \qquad (a\in R/I_0)
\]
for a common finite quotient acting on both factors.
The equations define an $R$-submodule, contain the map from $M$,
and give a common refinement. This proves connectedness as well.
Since $M$ is recovered from $\mathcal D_{\Zh}$ by the pro-Yoneda
formula (or \eqref{o:limit1}), it is recovered from $\mathcal D_R$.
The isomorphism respects the action, since it is given by the
universal map to all its equivariant observations.

\paragraph{Morphisms.}
For a system of finite $R$-objects $N_i$ and a finite $R$-object $B$,
a linear map $\lim N_i\to B$ factors at some stage as a $\Zh$-linear
map by \eqref{o:limit1}. For that stage and $B$ choose a common finite
ring quotient. At a later stage the finitely many linearity equations
for representatives of this quotient hold by \eqref{o:limit1}.
Those same equations suffice even if the later stage uses a larger
quotient, because its transition to the chosen stage is $R$-linear.
Equality of two maps is detected at a later stage in the same way.
Passing to limits in the target proves full faithfulness. The underlying
sheaf of any such limit is qcqs by \Cref{o:main}.
\end{proof}

\begin{corollary}\label[corollary]{o:gp}
Let $P$ be any profinite group. On qcqs $\Zh$-module sheaves, a group
action of $\ul P$ by linear automorphisms extends uniquely to a module
structure for the completed group algebra
\[
 \Zh[[P]]=\varprojlim_{m,N}(\Z/m)[P/N]
\]
as a profinite ring sheaf, with $N$ open normal. Equivalently, these
actions are pro-objects in the finite continuous $P$-equivariant
torsion constructible \'etale sheaves.
\end{corollary}
\begin{proof}
Repeat the proof of \Cref{o:prof} with $\ul P$ in \eqref{o:limit2} and
$B^{P/N}$ in \eqref{o:coinduce}. The observation is
$m\mapsto(g\mapsto f(gm))$, with action by right translation on
arguments. Common refinements impose the equations for every element
of a common finite group quotient. This gives the asserted equivalence
for actions using only the group action. At finite level such actions
are precisely modules for the displayed finite group rings, since
every finite continuous quotient of the completed ring factors
through a displayed quotient. Now apply \Cref{o:prof}. Both equivalences
commute with the underlying sheaf functor, so the extension exists and
is unique on the given sheaf.
\end{proof}

\begin{corollary}\label[corollary]{o:derived}
For any presentation $M=\lim_i B_i$ in \Cref{o:prof} or \Cref{o:gp}, the
underlying sheaf in degree zero satisfies
\[
  M[0]\simeq R\!\varprojlim_i B_i[0]
       \qquad\text{on }X_{\qt}.
\]
For $\lambda_X:X_v\to X_{\qt}$, it also satisfies
$M[0]\simeq R\lambda_{X*}\lambda_X^*M[0]$.
\end{corollary}
\begin{proof}
The first assertion is Proposition VII.1.6 of \cite{FS} applied to the
underlying torsion constructible system. For the second apply
Proposition VII.1.11 there to the solid sheaf from \Cref{o:main}.
\end{proof}

\begin{example}[An action with no common finite quotient]
Return to the base of \Cref{o:ex}. Let $\ell$ be a prime and
$P=\Z_\ell$ with its additive law. On
$B_m=((\Z/\ell^m)^2)_{\{s\}}$ use the action
\[
  b\cdot(u,v)=(u+bv,v).
\]
These actions commute with reduction. Their limit is qcqs and the
closed fiber is $\Z_\ell^2$. Each finite observation factors through
a finite level by \eqref{o:limit1}, yet the full action on the limit is
faithful. Modulo $\ell$ the invariant first coordinate line has no
invariant complement, since $(u,1)$ is sent to $(u+1,1)$ under $1\in P$.
The finite models therefore retain the nonsplit extension.
At the same time every linear map from the limiting sheaf to a
constant finite target vanishes by the argument of \Cref{o:ex}.
\end{example}

\begin{remark}
The result also applies when $P$ is an inertia group or a compact
open subgroup of a reductive group over a local field.
\end{remark}

\endgroup
\section{Monodromy and the exchange triangles}\label{r:sec:monotest}
\subsection{Equivalent forms of \eqref{r:15}}
Work on the directed chart of \Cref{r:sec:assembly}. Retain \eqref{r:14},
compactness of $\ProjA$, and the negative-prefix vanishings there, including
$\RHom(K,D\ProjB)=0$ for $K$ in the thick subcategory generated by
$\ProjA,\ProjB$. In place of \eqref{r:15} assume only an $A$-linear identification
$DT_0[-1]\simeq B_0[e]$, with $e$ an arbitrary integer. This is the
form suggested by the two vertex tests before determining the shifts.
Write
\[
   s=D\delta:B_0[e]\longrightarrow D\ProjA,\qquad
   \alpha=s\,p[e]:\ProjA[e]\longrightarrow D\ProjA.
\]
Use $H_X(n)=\RHom(\ProjA,D^nX)$ and form the exact colimit-preserving test
\[
  \mathcal T(X)=\operatorname*{colim}_{n\geq 0} H_X(n)[-ne].
\]
The transition before the common shift $[-ne]$ takes $f$ to
$(Df)\alpha$ in $\RHom(\ProjA[e],D^{n+1}X)=H_X(n+1)[-e]$.
The transition is natural in $X$ and independent of $y$.

\begin{proposition}\label[proposition]{r:prop:monotest}
For the spectral map $y:\id\to D$ put $C_y=\cofib(y(\ProjA))$.
The following four conditions are equivalent.
\begin{enumerate}
\item $e=0$ and $y(T_0[-1])=v p\delta$ with $v\in A_0^\times$.
\item $C_y$ belongs to the thick subcategory generated by $\ProjB,D\ProjB$.
\item $C_y$ belongs to the localizing subcategory generated by
      $D^m\ProjB$ for $m\in\Z$.
\item $\mathcal T(C_y)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $n\geq 0$ the translated second triangle identifies
$H_{B_0}(n)[e]$ with $H_{\ProjA}(n+1)$ via $D^ns$, since
$H_{\ProjB}(n+1)=0$. In the first triangle $H_{\ProjB}(0)\to H_{\ProjA}(0)$
is multiplication by $t$ in suitable bases, and $H_{\ProjB}(n)=0$
for $n>0$. Thus $H_{\ProjA}(0)=A$ and $H_{\ProjA}(n)=A_0[ne]$ for $n>0$.
Generators are the consecutive composites $\ProjA[ne]\to D^n\ProjA$
of translates of $\alpha$: postcompose with $D^n\alpha$ after
shifting by $e$ to obtain the next one. Precomposing the
$D$-translate instead gives the same consecutive composite
up to the sign of shift identifications. Hence
$\mathcal T(\ProjA)=A_0$, $\mathcal T(D\ProjA)=A_0[e]$, and
$\mathcal T(D^m\ProjB)=0$ by eventual vanishing. This proves
$2\Rightarrow 3\Rightarrow 4$.

If $\mathcal T(C_y)=0$, the two nonzero tests are isomorphic,
so $e=0$. For this shift $y(\ProjA)=v\alpha$ for a unique $v\in A_0$.
The induced map on the test is multiplication by $v$, by the
composite description, forcing $v$ to be a unit. Naturality for
$\delta$ gives $s\,y(T_0[-1])=y(\ProjA)\delta$. Postcomposing with
$s$ is invertible on maps from $T_0[-1]$ since its cone is $D\ProjB$.
This gives condition 1 and also proves the converse formula for
$y(\ProjA)$ given condition 1, since $p\delta$ generates the module
in \eqref{r:14}. Now the two factors $p,s$ have cones $\ProjB[1],D\ProjB$,
respectively, and $v$ acts invertibly on $B_0$. This gives condition 2.
\end{proof}

In particular, finite generation of the total cohomology of
$\bigoplus_{n\geq0}H_{\ProjA}(n)$ over $R$ with the spectral $y$-action
would suffice. Multiplication by $y$ must be surjective in
all large weights. The shifts force $e=0$, and the consecutive
composites then identify these maps with multiplication by $v$.
Here $y(D^n\ProjA)=D^ny(\ProjA)$ by the spectral line action.

\subsection{A contraction that retains the two triangles}
\begin{example}[Failure of the monodromy test]\label[example]{n:ex:contraction}
The following action has the prescribed two triangles, flag identities
and ordinary central support. It annihilates the monodromy coordinate.
Let $T=\mathbb G_m^2$,
$S=[\Spec R/T]$,
$S_0=[\Spec A/T]$, with trivial action on $A$. The function $y$
has weight $D^{-1}$, so multiplication gives $\OO\to D\OO$.
Write $\pi:S\to S_0$ for the projection, $i:S_0\to S$ for the
section $y=0$ and $h=i\pi$. Take
$\CC=\Ind(D^b\Coh(S))$,
$\ProjA=R$, $\ProjB=R/(y)$, $j$ the quotient and $\iota$ multiplication
by $t$. Then $B_0=R/(t)$, $T_0=(y)[1]$, and
$DT_0[-1]=B_0$ since $(y)=D^{-1}R/(t)$. The resolution of $\ProjB$
starts
\[
 R\xleftarrow{y}D^{-1}R\xleftarrow{t}D^{-1}R
 \xleftarrow{y}D^{-2}R\xleftarrow{t}D^{-2}R\longleftarrow\cdots.
\]
Taking invariant Hom to $\ProjA$ or $\ProjB$ leaves only the two
degree-zero corners $tA$ or $A$, respectively. Into $\ProjA$ the
first differential surjects onto $A_0y$ with kernel $tA$,
then the remaining pairs cancel under $y$. Into $\ProjB$ the positive
terms have no invariants. Into $D^a\ProjB$ for $a>0$ even the initial
term has no invariants. Also $H_{\ProjA}(a)=0$ for $a<0$.
Together with the free source this gives the two-column order,
\eqref{r:14} and the asserted prefix vanishings.

Now act by $V\star_0 X=h^*V\otimes X$. For the two flag
assignments $(p,q)=(\id,\pi),(i,\id)$ take respectively
\[
 \KK_1(F)(X)=h^*F\otimes\pi^*X,\qquad
 \KK_2(F)(X)=i_*(F\otimes X)
\]
on perfect arguments, extended by colimits. Their values at the
unit give the two inductions. The pullback identities \eqref{s:eq:q}, \eqref{s:eq:p} and \eqref{s:eq:u} follow from $\pi h=\pi$, $hi=i$ and projection formula,
including naturality in the arrows. Duality against $R$ on
compacts still intertwines perfect action with dual perfect
action. The resulting functor detects the vanishing of perfect complexes.
Every nonempty invariant closed support meets $y=0$ by scaling,
so $h^*V\otimes \ProjA=0$ implies $V=0$. Yet $h^*y=0$.
The right adjoint to $V\mapsto V\star_0\ProjA$ takes $\ProjA$ to
$h_*R$ by testing on perfects. Its weights agree with those
of $R$ and multiplication by $y$ is zero. In particular the two triangles and support do not determine
the unipotent inertia action. The calculation of \Cref{r:sec:gap}
determines it for the geometric action.
\end{example}

\section{Multiplicity in the lattice calculation}\label{d:sec:multi}
In \Cref{d:sec:dat} we need a lattice with
$m^\emptyset_{\rho_+,\Gamma}>0$. We prove a stronger inequality
between the multiplicities of the two constituents using an
Euler--Poincar\'e test function. We work over $\mathbb C$
through an isomorphism of coefficient fields preserving the
chosen square root of $q$. The fixed
central character is unitary since it is trivial on $Z'$.
Put $B'=\JL(\rho_+)=\stpi^\vee$ and $T'=\sppi^\vee$,
using the convention for transfer in \Cref{d:lem:framing}.
Both descend to $\bar G$. Let $Q_1\to Q_0\to B'$ be a length-one
resolution by finitely generated projectives in the smooth
$\bar G$ category, obtained as in \Cref{d:lem:projective}.
The Euler--Poincar\'e test $\psi\in C_c^\infty(\bar G)$
of this resolution satisfies, for every smooth irreducible
$\xi$,
\begin{equation}\label{d:11}
 \operatorname{tr}\xi(\psi)=
 \sum_j(-1)^j\dim\Ext^j_{\bar G}(B',\xi)
 =\begin{cases}
 1&\xi=B',\\
 -1&\xi=T',\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
Each projective is a summand of a finite
sum of compact inductions from compact open subgroups.
Take the alternating sum of the matrix traces of the
idempotents, with the convention that the right Hecke
action on the projective gives the left action on its
Hom test. This gives the first equality. For the second,
different central supports give no Ext. At the given
point apply \eqref{d:4} and \eqref{d:5} in the block of $\pi^\vee$.
The first sequence in \eqref{d:4} gives a projective resolution
of $B'$ after imposing the discrete central relation and
localizing at this point,
since the residual wall is reduced. Testing it against
the two simple vertices gives exactly \eqref{d:11}.

For this particular function $\psi(1)>0$. Apply
the Plancherel formula to the unimodular type-I group
$\bar G$. It is type I as a quotient of $G$, and its
irreducible unitary representations have admissible
smooth vectors. In the formula at the identity one may
use the compactly supported locally constant function
above, by writing it as a convolution with a compact
open idempotent and using the polarized $L^2$ identity.
By \eqref{d:11} only two singleton measures can enter. The
discrete series $B'$ contributes its strictly positive
formal degree, whereas $T'$ has no atom because it is
not square integrable modulo the center. This is also
the ordinary fixed-central-character pseudocoefficient
argument, since the center of $\bar G$ is compact.

Start with a torsion-free cocompact lattice $\Lambda'_0$
in $\SL_{2d}(F)$ as above. It is a uniform lattice also in
$\bar G$, since the determinant quotient modulo the
discrete scalar is compact. It is finitely generated
and linear in characteristic zero, hence residually
finite. Choose a compact set $K$ with
$\bar G=\Lambda'_0 K$. Shrink to a finite-index normal
subgroup $\Lambda'$ avoiding all nonidentity elements
of $\Lambda'_0\cap K\supp(\psi)K^{-1}$.
Then no nonidentity element of $\Lambda'$ is conjugate
into the support. The kernel trace on the compact
quotient gives
\[
 \operatorname{tr}R_{\Lambda'\backslash\bar G}(\psi)
       =\operatorname{vol}(\Lambda'\backslash\bar G)\psi(1)>0 .
\]
By \eqref{d:11} the multiplicity of $B'$ exceeds that of $T'$.
For $\Gamma=Z'\Lambda'$, inversion identifies the right regular
representation on $\Lambda'\backslash\bar G$ with the left regular
representation on $G/\Gamma$. Thus the larger multiplicity is
$m^\emptyset_{\rho_+,\Gamma}$, as required.
All multiplicities here can be read on finite-dimensional
spaces of compact-open invariants and are unchanged by
coefficient transport. The argument uses only the rank-one order at the reducibility divisor.
\clearpage
\phantomsection

\end{document}